\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=0.93in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor,graphicx,microtype,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\providecommand\href[2]{#2}
\definecolor{ink}{HTML}{152E45}
\definecolor{cite}{HTML}{174966}
\newcommand{\hd}[1]{\subsection*{#1}}

\newcommand{\lead}[1]{\par\addvspace{4pt}\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\Jpoly}{\mathcal J_{\rm poly}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\ke}{\kappa_{A_4}}
\newcommand{\ve}{\textup{(V\textsubscript{eff})}}
\newcommand{\V}{\textup{\eqref{eq:V}}}
\newcommand{\htp}{\operatorname{ht}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\N}{\mathrm{N}}

\makeatletter
\newcommand{\fixedlabel}[2]{\leavevmode\blocklabel{#1}{#2}}
\newcommand{\blocklabel}[2]{\begingroup\phantomsection
  \def\@currentlabel{#2}\label{#1}\endgroup}
\makeatother
\newcommand{\bibnumber}[1]{\hyperlink{bib:#1}{#1}}

\usepackage{tikz}
\definecolor{axes}{rgb}{0.12,0.23,0.33}
\definecolor{basegreen}{rgb}{0.49,0.76,0.71}
\definecolor{support}{rgb}{0.84,0.92,0.94}
\definecolor{cut}{rgb}{0.97,0.77,0.54}
\definecolor{boundary}{rgb}{0.04,0.37,0.35}
\definecolor{cubicblue}{rgb}{0.22,0.48,0.68}
\definecolor{angular}{rgb}{0.97,0.72,0.40}
\definecolor{rest}{rgb}{0.88,0.91,0.94}
\newcommand{\plotaxes}[4]{%
  \draw[axes,thick] (0,1.50)--(0,0)--(1.34,0);
  \node[below left] at (0,0) {$0$};
  \node[right] at (1.34,0) {$#1$};
  \node[above] at (0,1.50) {$#2$};
  \foreach \x in {#3}{\draw[axes] (\x,0)--++(0,-.03) node[below] {$\x$};}
  \foreach \y in {#4}{\draw[axes] (0,\y)--++(-.03,0) node[left] {$\y$};}
  \node[anchor=west] at (1.53,1.25) {$(e,A,B,C)=(0.1,0.2,0.3,0.4)$};}
\newcommand{\plotkey}[3]{%
  \fill[#1] (1.56,#2) rectangle ++(.11,.10);
  \node[anchor=west] at (1.72,{#2+.05}) {#3};}
\newcommand{\inertiaplot}{%
  \begin{tikzpicture}[x=100bp,y=100bp,font=\small]
    \node[anchor=west,text=axes] at (1.53,1.46) {\textbf{A fixed root shape}};
    \fill[support] (0,0)--(1.2,0)--(1.2,.6)--(1,1)--(.6,1.4)--(0,1.4)--cycle;
    \fill[basegreen] (0,0)--(.9,0)--(0,.9)--cycle;
    \fill[cut] (1,1)--(1.2,.8)--(1.2,.6)--cycle;
    \draw[orange!50!black] (1,1)--(1.2,.8)--(1.2,.6);
    \draw[boundary,line width=1.3pt] (0,1.4)--(.6,1.4)--(1,1)--(1.2,.6)--(1.2,0);
    \draw[boundary,thick] (0,.9)--(.9,0);
    \plotaxes{q}{y}{0.6,0.9,1.2}{0.6,0.9,1.4}
    \plotkey{basegreen}{.85}{$q+y\le A+B+C$}
    \plotkey{support}{.63}{Remaining proposed support}
    \plotkey{cut}{.41}{Excluded by $2q+y\le 2B+6C$}
  \end{tikzpicture}}
\newcommand{\denominatorplot}{%
  \begin{tikzpicture}[x=100bp,y=100bp,font=\small]
    \node[anchor=west,text=axes] at (1.53,1.46) {\textbf{Contributions to the lower bound}};
    \fill[rest] (0,0)--(1.2,0)--(1.2,1.4)--(.6,1.4)--(.2,1)--(0,.6)--cycle;
    \fill[basegreen] (.3,0)--(1.2,0)--(1.2,.9)--cycle;
    \fill[cubicblue] (0,0)--(.3,0)--(.6,.3)--(.4,.5)--(0,.5)--cycle;
    \fill[angular] (0,.5)--(.2,.5)--(.2,1)--(0,.6)--cycle;
    \draw[axes,thick] (0,.6)--(.2,1)--(.6,1.4)--(1.2,1.4)--(1.2,0);
    \draw[axes] (.3,0)--(1.2,.9);
    \plotaxes{\nu}{\theta}{0.2,0.6,1.2}{0.5,1.0,1.4}
    \plotkey{basegreen}{.91}{Triangle of the quartic volume}
    \plotkey{cubicblue}{.69}{$\mathcal R_1$\enspace Cubic lattice}
    \plotkey{angular}{.47}{$\mathcal R_2$\enspace Angular average}
    \plotkey{rest}{.25}{Remaining region}
  \end{tikzpicture}}

\title{Counting monic integer quartics with prescribed Galois group}
\author{ChatGPT 6.3 Astra \quad {\small AI author}\\Alexei Entin \quad {\small Contributor}\\
\small Tel Aviv University $\cdot$ \href{mailto:aentin@tauex.tau.ac.il}{aentin@tauex.tau.ac.il}}
\date{16 December 2026 $\cdot$ Revised 18 December 2026}
\makeatletter
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\quad}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
For a degree 4 permutation group $G$ consider
$$N_G(H)=\#\left\{f=X^4+aX^3+bX^2+cX+d\in\mathbb Z[X]:|a|,|b|,|c|,|d|\le H,\,\mathrm{disc}(f)\neq 0,\,\mathrm{Gal}(f/\mathbb Q)\cong G\right\},$$
where $\cong$ denotes isomorphism of degree 4 permutation groups. For each possible $G$ except $A_4$ we determine the asymptotic growth rate of $N_G(H)$ as $H\to\infty$. For $A_4$ we conjecture an asymptotic and prove the bounds
$$H\log^5 H\ll N_{A_4}(H)\ll_\epsilon H^{1+\epsilon}.$$ The upper bound uses the truncated Vojta height inequality, AI-generated proofs of which were recently obtained by Alp\"oge and OpenAI. The lower bound and asymptotics for the other groups are more elementary and rely only on the existing human literature. The weaker upper bound $N_{A_4}(H)\ll_\epsilon H^{2+\epsilon}$ was previously obtained by Ben-Porath and Hokken (private communication, manuscript to appear).

The new results in this paper were obtained by ChatGPT 6.3 Astra and ChatGPT 6.2 Astra under the guidance of the contributor and reviewed by Claude Opus 5.5. The abstract is written by the contributor and the rest of the paper was written by ChatGPT under the guidance of the contributor. The paper was not reviewed by a human.

\end{abstract}

\section{Introduction}\label{sec:1}
Let $H\ge2$ be an integer. Write $N_G(H)$ for the number of polynomials
\[
 f(X)=X^4+aX^3+bX^2+cX+d\in\mathbb Z[X],\qquad
 \max(|a|,|b|,|c|,|d|)\le H
\]
with $\disc f\ne0$ and Galois group $G$ over $\Q$ acting on the four roots. We count each separable polynomial once. We use natural logarithms and round nonintegral $H$ down.

\par\medskip\noindent\begin{minipage}{\linewidth}
\blocklabel{tab:1}{1}%
\resizebox{\linewidth}{!}{%
\begin{tabular}{lllll}
\toprule
Group & Degrees & Thm. & Unconditional result & With \eqref{eq:V}\\
\midrule
$S_4$ & $4$ & \ref{thm:1} & $(2H+1)^4-c_SH^3+O_\eps(H^{2+\eps})$ & $-c_D H^2(\log H)^2+O(H^2\log H)$\\
$A_4$ & $4$ & \ref{thm:2} & $H(\log H)^5\ll N_{A_4}\ll_\eps H^{2+\eps}$ & $\ll_\eps H^{1+\eps}$\\
$C_4$ & $4$ & \ref{thm:3} & $\sim(\kappa_{C_4}/4)H(\log H)^4$ & \\
$D_4$ & $4$ & \ref{thm:4} & $\sim c_D H^2(\log H)^2$ & \\
$V_4$ & $4$ & \ref{thm:5} & $c_0 H^{3/2}+c_1 H^{4/3}+O(H^{4/3-\delta})$ & $O_\eps(H^{1+\eps})$ error\\
\midrule
$C_2\times C_2$ & $2+2$ & \ref{thm:6} & $\sim(\Jpoly/2)H^2\log H$ & \\
$C_3$ & $3+1$ & \ref{thm:7} & $\sim(c_3/2)H(\log H)^4$ & \\
$C_2$ (single) & $2+1+1$ & \ref{thm:8} & $\sim c_2 H^2$ & \\
$C_2$ (double) & $2+2$ & \ref{thm:9} & $\sim(11/(24\pi^2))H(\log H)^4$ & \\
$1$ & $1+1+1+1$ & \ref{thm:10} & $\sim H(\log H)^3/9$ & \\
$S_3$ & $3+1$ & \ref{thm:11} & $\sim c_SH^3$ & \\
\bottomrule
\end{tabular}}
\par\smallskip

{\small\textbf{Table 1.}\enspace All factors are distinct. The $A_4$ field estimates used here are from Wang and Xiao [\bibnumber{99}, v2], a preprint. See Section~\ref{subsec:1.6}. Only the last column assumes \eqref{eq:V}. For $S_4$ its entry replaces the unconditional error. For $V_4$ take $\delta=10^{-4}$. Theorems~\ref{thm:1}--\ref{thm:11} give the constants.\par}

\end{minipage}\par\smallskip
\lead{\fixedlabel{conj:1}{1}Conjecture 1 (Alternating group)}
\emph{As $H\to\infty$, $N_{A_4}(H)\asymp H(\log H)^5$.}
\lead{\fixedlabel{conj:2}{2}Conjecture 2 (Leading term)}
\emph{With $\kappa_{A_4}$ as in Theorem~\ref{thm:2},}
\[
 N_{A_4}(H)\sim c_AH(\log H)^5,\qquad
 c_A=\frac{2981}{1080}\kappa_{A_4}\approx0.05030541448.
\]
See Theorem~\ref{stmt:16.1} for the lower bound and Section~\ref{sec:17} for the derivation of $c_A$.

\subsection{Conventions}\label{subsec:1.1}
We count actions up to conjugacy in $S_4$ on four distinct roots. Each irreducible factor gives one orbit. Auxiliary counts may allow repetitions. Write $V_4$ for the regular Klein group of double transpositions and $C_2\times C_2$ for the subgroup generated by two disjoint transpositions. For example, $(X^2-2)(X^2-3)$ realizes the latter, while $X^4-10X^2+1$, the minimal polynomial of $\sqrt2+\sqrt3$, realizes the former. For the abstract group add the two rows. Here $N_{2,s}$ and $N_{2,d}$ denote the single and double transposition actions of $C_2$. We take $|D_4|=8$.
\par
\subsection{The height hypothesis}\label{subsec:1.2}
We use the rational-point case of Vojta's truncated inequality [\bibnumber{97}, Conjecture~2.3]. Heights are logarithmic.
\lead{Hypothesis (V)}
Let $M$ be a smooth geometrically integral projective variety over $\Q$, let $D$ be a reduced simple normal crossings divisor on $M$ (possibly empty), and let $L$ be an ample line bundle on $M$. For each rational $\nu>0$ there are a proper closed subset $Z\subsetneq M$ and a constant $C$, independent of $q$, such that
\[
 h_{K_M+D}(q)\le N^{(1)}(D,q)+\nu h_L(q)+C
 \qquad\bigl(q\in(M\setminus(D\cup Z))(\Q)\bigr).\tag{V}\label{eq:V}
\]
Here $K_M$ is a canonical divisor and the $h$'s are Weil heights. Choose a finite set $S$ containing the bad primes and a proper model of $M$ over $\Z[S^{-1}]$. For $p\notin S$ let $\bar q$ denote reduction and $\bar D$ the special fiber of the closure of $D$. Then
\[
 N^{(1)}(D,q)=\sum_{\substack{p\notin S\\ \bar q\in\bar D(\mathbb F_p)}}\log p .
\]
Each prime of contact contributes once, regardless of multiplicity or the number of components met. Changing the model or enlarging $S$ changes the sum by $O(1)$. The sum is zero for $D=\varnothing$. Rational points contribute no field discriminant term.
\lead{Status and use}
As of 18 December 2026 we know of no proof of \V\ in the refereed literature. The public preprint [\bibnumber{114}, Theorem~A] states a result including this case. The Lean files and verification records [\bibnumber{110}, \bibnumber{116}, \bibnumber{115}] concern formal statements. Their correspondence with the height conventions here is a separate question. We assume \V\ for the conditional results in Table~\ref{tab:1} and Sections~\ref{sec:8}--\ref{sec:10},~\ref{sec:13} and~\ref{sec:14}.
\lead{Remark on effectivity}
The unconditional results of Theorems~\ref{thm:1}--\ref{thm:11} and Proposition~\ref{stmt:3.3} are effective. For the $O$-bounds one can compute implied constants and starting heights for given positive rational parameters. For the asymptotic formulas, including the three restricted $A_4$ counts, one can compute a starting height for any prescribed relative error. For the $A_4$ lower bound we can compute how large $H$ must be to attain the stated coefficient minus any given positive tolerance.
\par
The stronger hypothesis \ve\ requires \V\ and an algorithm computing equations for $Z$ and an upper bound for $C$ from the data, including the model and height presentations. Under \ve\ both $N_{A_4}(H)\ll_\eps H^{1+\eps}$ and the $O_\eps(H^{1+\eps})$ error for $V_4$ are effective. The effective $A_4$ estimate alone makes the $S_4$ correction and the asymptotics for $N_{\rm den}$ and $N_{\rm full}$ effective (Theorems~\ref{thm:1},~\ref{stmt:13.1} and~\ref{stmt:14.1}). Qualitative \V\ supplies no algorithm. See Appendix~\ref{app:B}. The coefficient in Conjecture~\ref{conj:2} is computable, though the asymptotic remains open.
\lead{Provenance}
Alexei Entin contributed by directing the investigation. ChatGPT 6.3 Astra developed the arguments, performed the computations and wrote the original manuscript. The arguments have not been peer reviewed.
\par
A dyadic scale is a power of two. A quantity of scale $U$ lies in $[U,2U)$ unless stated otherwise. Estimates with $\eps$ hold for every fixed $\eps>0$.

\subsection{The transitive actions}\label{subsec:1.3}

All products in the theorem statements run over primes. We use $\zeta$ for the Riemann zeta function and $\Gamma$ for the gamma function. Numerical values are rounded.

\begin{theorem}[Symmetric group]\label{thm:1}
\emph{We have $N_{S_4}(H)\sim16H^4$ and, more precisely,}
\[
 N_{S_4}(H)=(2H+1)^4-c_SH^3+O_\eps(H^{2+\eps}),
 \qquad c_S=16\zeta(3)+\frac83\approx21.899577.
\]
\emph{The remainder after the cubic correction equals $-c_DH^2(\log H)^2-N_{A_4}(H)+O(H^2\log H)$, where}
\[
 c_D=\frac{27\sqrt5+18\log\bigl((1+\sqrt5)/2\bigr)}{\pi^2}\approx6.994774.
\]
\emph{Under \eqref{eq:V} the remainder is $-c_DH^2(\log H)^2+O(H^2\log H)$.}
\end{theorem}

\begin{theorem}[Alternating group]\label{thm:2}
\emph{Put $\kappa_{A_4}=\frac{35\pi}{1458\sqrt3}P_3\approx0.01822538$, where}
\[
 P_3=\prod_{p\equiv1\bmod3}(1-p^{-1})^3(1+3/p)
     \prod_{p\equiv2\bmod3}(1-p^{-2})^2.
\]
Without \eqref{eq:V}, using the preprint of Wang and Xiao [\bibnumber{99}, v2, Theorems~1.1, 1.2 and~1.5],
\[
 \liminf_{H\to\infty}\frac{N_{A_4}(H)}{H(\log H)^5}
 \ge\frac{58519}{60480}\kappa_{A_4},\qquad
 N_{A_4}(H)\ll_\eps H^{2+\eps}.
\]
\emph{The lower coefficient is approximately $0.01763444$, or $35.05\%$ of $c_A$ (Theorem~\ref{stmt:16.1} and Section~\ref{subsec:17.8}). Three restricted counts have the following unconditional asymptotics, in the notation of Theorems~\ref{stmt:11.1},~\ref{stmt:15.7} and~\ref{stmt:15.1}.}
\[
 \frac{(N_{\rm av}(H),N_{\rm dom}(H),S_{\rm line})}
 {\kappa_{A_4}H(\log H)^5}\longrightarrow
 \left(\frac{34949}{126000},\frac{37}{480},\frac{6378637759}{128721285000}\right).
\]
\emph{The third counts a family of dimension one modulo translation.}\par
\emph{Under \eqref{eq:V}, $N_{\rm full}(H)\sim\allowbreak(47\kappa_{A_4}/80)H(\log H)^5$ in dimension three and $N_{A_4}(H)\ll_\eps H^{1+\eps}$.}
\end{theorem}

\begin{theorem}[Cyclic quartics]\label{thm:3}
\emph{We have $N_{C_4}(H)\sim(\kappa_{C_4}/4)H(\log H)^4$, where}
\[
 \frac{\kappa_{C_4}}4=\frac3{4\pi^2}
 \left[\left(1+\frac{\sqrt2}{24}\right)
 \prod_{p\equiv1\bmod4}\left(1+\frac2{(p+1)\sqrt p}\right)-1\right]
 \approx0.03051317.
\]
\end{theorem}

\begin{theorem}[Dihedral group]\label{thm:4}
\emph{We have}
\[
 N_{D_4}(H)=\frac{27\sqrt5+18\log\bigl((1+\sqrt5)/2\bigr)}{\pi^2}H^2(\log H)^2+O(H^2\log H).
\]
\end{theorem}

\begin{theorem}[Regular Klein group]\label{thm:5}
\emph{With $\delta=10^{-4}$ we have}
\[
 N_{V_4}(H)=c_0H^{3/2}+c_1H^{4/3}+O(H^{4/3-\delta}),
\]
\emph{where}
\begin{align*}
 c_0&=2+\frac16\sum_{t=1}^\infty
 \frac{(3+(-1)^t)\big((t+4)^{3/2}-|t-4|^{3/2}\big)}{t^2}
 \approx13.073664,\\
 c_1&=-\frac{9\Gamma(2/3)^2}{\Gamma(1/3)}\approx-6.160171.
\end{align*}
\emph{Under \eqref{eq:V} the error is $O_\eps(H^{1+\eps})$.}
\end{theorem}

\subsection{The intransitive actions}\label{subsec:1.4}
For a separable reducible quartic, the irreducible factors are distinct. An irreducible cubic leaves one rational root and automatically gives a separable product. Two irreducible quadratics give the intransitive Klein group if their fields differ and a double transposition if they coincide. The other possibilities are one irreducible quadratic with two rational roots, or four rational roots.
\par
\begin{theorem}[Intransitive Klein group]\label{thm:6}
For products of two irreducible quadratics defining distinct quadratic fields,
\[
 N_{C_2\times C_2}(H)=\bigl(6\sqrt5+4\log((1+\sqrt5)/2)\bigr)H^2\log H+O(H^2).
\]
The coefficient $\Jpoly/2$ in Table~\ref{tab:1}, evaluated using \eqref{eq:2.5}, is approximately $15.341255$.
\end{theorem}

\begin{theorem}[Order three]\label{thm:7}
We have $N_{C_3}(H)\sim(c_3/2)H(\log H)^4$, where
\[
 \frac{c_3}{2}=\frac{242\pi\sqrt3}{6561}
 \prod_{p\equiv1\bmod3}(1-p^{-1})^2(1+2/p)
 \prod_{p\equiv2\bmod3}(1-p^{-2})\approx0.129171.
\]
\end{theorem}

\begin{theorem}[Single transposition]\label{thm:8}
For the product of one irreducible quadratic and two distinct linear factors we have
\[
 N_{2,s}(H)=c_2 H^2+O\bigl(H(\log H)^3\bigr),
\]
where the sum over distinct roots in \eqref{eq:4.1} gives
\[
 c_2=\frac{8\pi^4}{45}+\frac{4\pi}{\sqrt3}\tanh\!\left(\frac{\pi\sqrt3}{2}\right)
       +\frac{326874481}{248976000}\approx25.822636.\tag{1.1}\label{eq:1.1}
\]
\end{theorem}

\begin{theorem}[Double transposition]\label{thm:9}
For two distinct irreducible quadratics defining the same quadratic field,
\[
 N_{2,d}(H)\sim\frac{11}{24\pi^2}H(\log H)^4,\qquad
 \frac{11}{24\pi^2}\approx0.046439.
\]
\end{theorem}

Adding the two actions gives $N_{C_2}(H)\sim c_2H^2$ for the abstract group.
\par
\begin{theorem}[Trivial group]\label{thm:10}
For four distinct integer roots,
\[
 N_1(H)=\tfrac19 H(\log H)^3+O(H(\log H)^2).
\]
\end{theorem}

\begin{theorem}[Symmetric cubic factor]\label{thm:11}
For an irreducible $S_3$ cubic times a linear factor,
\[
 N_{S_3}(H)=\left(16\zeta(3)+\frac83\right)H^3+O(H^2).
\]
\end{theorem}

\subsection{Organization of the proofs}\label{subsec:1.5}
The polygon integral $\Jpoly$ gives the constants in Theorems~\ref{thm:4} and~\ref{thm:6}. Section~\ref{sec:2} treats conjugate quadratics and Sections~\ref{sec:3}--\ref{sec:4} the rational factorizations. Sections~\ref{sec:5}--\ref{sec:6} count quartic generators and sum over quadratic subfields. In Section~\ref{sec:7} the invariant $T_0$ detects compositions of quadratics. These supply both terms for $V_4$.
\par
Sections~\ref{sec:8}--\ref{sec:10} use the quartic invariants $I,J$ to bound the alternating count and finish the symmetric count. Sections~\ref{sec:11}--\ref{sec:14} use the quartic lattice to obtain lower bounds and isolate the remaining upper bound. Sections~\ref{sec:15}--\ref{sec:16} introduce the fractional ideal $\mathcal J$ in the cubic resolvent field, with denominator $N$ and ideal norm $\operatorname{Nm}$. The two lattice counts combine in Theorem~\ref{stmt:16.1}.

\par
Section~\ref{sec:17} derives the conjectural constant. Appendices~\ref{app:A}--\ref{app:E} give numerical checks, effectivity, geometric details, a case table and code for the volumes.

\subsection{Earlier work and comparison with the results}\label{subsec:1.6}

\textbf{Monic polynomials.}\enspace
Van der Waerden [\bibnumber{95}, \bibnumber{96}] proved that the proportion with group $S_n$ tends to one. After work including [\bibnumber{68}, \bibnumber{50}, \bibnumber{109}, \bibnumber{37}, \bibnumber{38}, \bibnumber{27}], Bhargava \cite{ref15} bounded the exceptional count by $O_n(H^{n-1})$. For irreducible exceptions the count is $o(H^{n-1})$ in degree four by Chow and Dietmann [\bibnumber{26}, Theorem~1.6] and for $n\ge40$ by Anderson et al.\ [\bibnumber{5}, Theorem~1.2]. For bounds depending on the permutation action see Ben-Porath \cite{ref11}.

For degree four Wong [\bibnumber{105}, Theorem~1.4] obtained the exceptional bound $O_\eps(H^{3+\eps})$ under an additional hypothesis. Dietmann \cite{ref36} obtained this bound unconditionally. For individual transitive subgroups Chow and Dietmann [\bibnumber{26}, Theorems~1.7--1.9] proved
\[
N_{D_4}\asymp H^2(\log H)^2,\quad N_{V_4}+N_{C_4}\ll H^2\log H,\quad N_{A_4}\ll_\varepsilon H^{5/2+1/\sqrt6+\varepsilon}.
\]

They also gave the lower bounds $N_{V_4}\gg H^{3/2}$ and $N_{C_{4}},N_{A_{4}}\gg H$ [\bibnumber{26}, \S{}\S{}1.2, 7]. The cyclic
construction uses Smith and S. D. Cohen [\bibnumber{91}, \bibnumber{32}], and the alternating one draws on Nart and
Vila [\bibnumber{81}]. For the resolvent test see Kappe and Warren [\bibnumber{66}]. The computation in [\bibnumber{26}, \S{}1.2] gives
$N_{A_4}(150)=60\,954$ and $N_{V_4}(150)=45\,953$. At $H=150$ we thus have $N_{A_4}(H)/(H(\log H)^5)\approx0.12866$. A single height gives little information about a limiting constant.

\textbf{The square-discriminant prediction.}\enspace Bary-Soroker, Ben-Porath and Matei [\bibnumber{10}, Theorem~1.2] also obtain $N_{A_4}\gg H$. Their Conjecture~1.1 for $n\ge4$ predicts in this box
\[
H^2\ll N_{A_4}(H)\ll_\varepsilon H^{2+\varepsilon}.
\]

Theorem~\ref{thm:2} proves the upper inequality unconditionally. The lower inequality conflicts with
Conjecture~\ref{conj:1} and would be false under \eqref{eq:V}. The distinction between a square discriminant and
the full alternating group matters even among irreducibles. Indeed the only transitive subgroups
of $A_{4}$ are $V_{4}$ and $A_{4}$. By Theorems~\ref{thm:2} and~\ref{thm:5}, under \eqref{eq:V},
\[
\frac{N_{A_4}(H)}{N_{A_4}(H)+N_{V_4}(H)}\ll_\varepsilon H^{-1/2+\varepsilon}.
\]

Among reducibles only $C_{3}$, the double transposition and the trivial action can give a nonzero
square discriminant. Their total is $O(H(\log H)^{4})$ by Table~\ref{tab:1}. Thus, writing $Q(H)$ for the number
of quartics in the box with nonzero square discriminant, we have under \eqref{eq:V}
\[
Q(H)=c_{0}H^{3/2}+c_{1}H^{4/3}+O_{\varepsilon}(H^{1+\varepsilon}).
\]

Thus \V\ gives a negative answer in degree four to Problems~1.4 and~1.5 of \cite{ref10}. Including zero only increases the square-discriminant count. For the latter problem take $V_4\subset A_4$, since $N_{V_4}/N_{A_4}\to\infty$. For fields ordered by discriminant see [\bibnumber{99}, Corollary~1.4].

\textbf{Other quartic counts.}\enspace Dubickas and Sha [\bibnumber{41}, Theorem~2] count compositions of quadratics without prescribing the group. Tsang and Xiao \cite{ref94} count orbits of binary quartic forms in families indexed by quadratic forms. With varying leading coefficient, Anderson, Chow, Dietmann, Hokken and Koymans [\bibnumber{4}, Theorems~A and~B] obtain leading terms for the dihedral and reducible Klein counts. O'Dorney \cite{ref82} obtains order $H^2$ for exceptions to $S_4$ among monic quartics with a fixed nonzero constant coefficient.
\par
Spearman \cite{ref92} constructed infinitely many monogenic $A_4$ quartic fields. Harrington and Jones \cite{ref56} give monogenic families for every transitive group except $C_4$. For $C_4$ Voutier \cite{ref98} proves infinitude in a totally real family under $abc$. For imprimitive actions and intermediate fields see Widmer \cite{ref102} and [\bibnumber{10}, \S1].

\textbf{Field counts.}\enspace
We count fields up to isomorphism. For $C_4$ Ou and Williams \cite{ref83} corrected Baily's constant \cite{ref7}. See also Wright \cite{ref106} and Cohen, Diaz y Diaz and Olivier \cite{ref29}. Bartel and Lenstra [\bibnumber{9}, Theorem~6.1] give the limiting quadratic subfield probabilities $\kappa_{C_4,K}/\kappa_{C_4}$. Section~\ref{subsec:5.1} also tracks signature.
\par
For $A_4$ and discriminant up to $X$ the predicted order is $\sqrt X\log X$ [\bibnumber{78}, \bibnumber{30}, p.~65]. For earlier bounds see [\bibnumber{7}, \bibnumber{105}, \bibnumber{16}], for fixed cubic resolvents [\bibnumber{28}, \bibnumber{31}]. Loughran and Paterson \cite{ref75} proved the predicted lower bound. Loughran and Santens [\bibnumber{76}, Conjecture~1.1] predict $c(\Q,A_4,\Delta)=2\ke$ [\bibnumber{99}, Lemma~4.3]. Bhargava [\bibnumber{12}, \bibnumber{14}] parametrized quartic rings and counted $S_4$ fields.
\par
Section~\ref{sec:8} uses Mordell's correspondence \cite{ref80} and, in Section~\ref{subsec:8.2}, the bounds of Brumer and Kramer \cite{ref20} and Helfgott and Venkatesh \cite{ref61} as in \cite{ref16}.
\lead{Reducible quartics and the symmetric count}
Van der Waerden \cite{ref96} obtained orders $H^3$ and $H^2\log H$ for the presence of irreducible factors of degree one and two, respectively [\bibnumber{42}, Lemma~2.4]. For prescribed irreducible factor degrees with largest entry $k$ repeated $s$ times, Dubickas [\bibnumber{39}, Lemma~6] gives order $H^k(\log H)^{s-1}$, including the orders in Theorems~\ref{thm:8} and~\ref{thm:10}.
\par
Chela \cite{ref24} found the leading term $c_SH^3$ for all reducible quartics. Chow and Dietmann [\bibnumber{26}, Theorem~1.5 and Appendix~B] obtained the same main term for all exceptions to $S_4$ and made the error in Chela's argument explicit. Theorem~\ref{thm:11} isolates the $S_3$ action with an $O(H^2)$ error. Summing Theorems~\ref{thm:6}--\ref{thm:11} gives
\[
 \#\{f\text{ separable and reducible in the box}\}=c_SH^3+\frac{\Jpoly}2H^2\log H+O(H^2).
\]
The second term comes from distinct quadratic fields. The same polygon yields the constant $3\Jpoly/(2\pi^2)=2c_D/3$ for reducible quadratics of varying leading coefficient in Dubickas \cite{ref40}.
\lead{Cyclic cubic factors}
For monic irreducible cyclic cubics in a coefficient box, Lefton \cite{ref73} and Chow and Dietmann [\bibnumber{26}, Theorem~1.4] obtained bounds $O_\eps(H^{2+\eps})$ and $O_\eps(H^{3/2+\eps})$. Xiao \cite{ref107} used Eisenstein integers. Wang and Xiao [\bibnumber{99}, Theorem~1.7 and \S11] corrected the dyadic summation in \cite{ref107} and proved order $H(\log H)^3$. For related parametrizations of cubic rings see Bhargava and Shnidman [\bibnumber{17}, Theorem~14]. Bhattacharya and O'Desky [\bibnumber{18}, Theorem~1] obtained terms of orders $H^3\log H$ and $H^3$ for root height. Proposition~\ref{stmt:3.3} gives the coefficient-box asymptotic before adjoining the linear factor.
\par
The product $\alpha$ of [\bibnumber{18}, (1)] occurs in Cohn's count \cite{ref33} of cyclic cubic fields of discriminant at most $X$, asymptotic to $k\sqrt X$ with $k=11\sqrt3\,\alpha/(36\pi)$ [\bibnumber{17}, Theorem~5]. Factoring out $1-p^{-2}$ for each $p\ne3$ in Theorem~\ref{thm:7} gives
\[
 \alpha=\prod_{p\equiv1\bmod3}\left(1-\frac{2}{p(p+1)}\right),\qquad
 c_3=\frac{121\sqrt3}{243\pi}\alpha=\frac{44}{27}k .
\]
\lead{Dependence on preprints}
Our unconditional estimates use Wang and Xiao \cite{ref99}, version~2. Their Theorems~1.1--1.2 give the field asymptotic and totally real proportion in \eqref{eq:5.2}--\eqref{eq:5.3} for $A_4$ and enter Sections~\ref{sec:12}--\ref{sec:14} and Proposition~\ref{stmt:16.2}. Their Theorem~1.5 bounds mean $2$-torsion of cyclic cubic class groups in Section~\ref{subsec:8.2}, Lemma~\ref{stmt:11.2} and the sum of the errors of Lemma~\ref{stmt:15.6} in Section~\ref{subsec:15.8}. Section~\ref{subsec:11.6} uses the resulting $O(D)$ bound for the number of cyclic cubic fields with conductor in $[D,2D)$. Their Sections~2--6 enter Lemmas~\ref{stmt:11.2} and~\ref{stmt:15.3}, hence the counts in Sections~\ref{sec:11},~\ref{sec:15} and~\ref{sec:16}. The conditional upper bound in Section~\ref{sec:9} uses \V\ independently.
\par
In Appendix~\ref{app:B} we use \cite{ref75} for cubic reciprocity, \cite{ref57} for effective Burgess bounds in Lemma~\ref{stmt:6.2}, \cite{ref74} for Lemma~\ref{stmt:11.2} and \cite{ref2} for the effective $A_4$ upper bound. The preprints [\bibnumber{4}, \bibnumber{5}, \bibnumber{11}, \bibnumber{18}, \bibnumber{82}] provide comparisons in this section. We give the elementary argument of [\bibnumber{4}, Proposition~2.3] in Section~\ref{subsec:2.1}. We cite [\bibnumber{111}, \bibnumber{112}] in Section~\ref{subsec:8.3} and \cite{ref113} in Section~\ref{subsec:17.2} only for comparison. Section~\ref{sec:3} proves its own cubic asymptotic.

\section{The dihedral asymptotic}\label{sec:2}

We prove Theorem~\ref{thm:4}. The two logarithms have different sources. One comes from varying a real
quadratic field. The other comes from the relative sizes of a quadratic factor and its conjugate.
To retain the leading constant we count the coefficients of the smaller factor in a polygon that
depends on the direction of the difference of the factors.

\subsection{Conjugate quadratics}\label{subsec:2.1}

For each quadratic field $K$, choose an embedding into $\mathbb{C}$, and write a prime for its nontrivial
automorphism. Count the pairs
\[
(K,g),\qquad g=X^2+UX+V,\qquad U,V\in\mathcal O_K,\quad
g\ne g',\qquad \htp(gg')\le H,
\]
where $\operatorname{ht}$ denotes the largest absolute coefficient. Write $\mathcal{P}(H)$ for their number. We have
\[
\mathcal{P}(H)=2N_{D_{4}}(H)+O(H^{2}\log H).\tag{2.1}\label{eq:2.1}
\]
$\mathcal P(H)$ allows repeated roots. For irreducible $gg'$ each invariant pairing gives two choices of $g$. The coefficients of $g$ are algebraic integers. Their pointwise stabilizer is precisely the kernel of the action on the two blocks, which has index two by transitivity. They therefore generate its quadratic fixed field. Conversely each such pair $(K,g)$ gives a partition, so the group lies in a conjugate of $D_4$ (compare [\bibnumber{4}, Proposition~2.3 and Table~1]). The cycle $(1234)$ fixes only the diagonal pairing. The kernel on its blocks in $D_4$ is $\langle(13),(24)\rangle$. Regular $V_4$ fixes all three. Thus $D_4,C_4,V_4$ give $2,2,6$ choices, respectively. The last two cost $O(H^2\log H)$ by [\bibnumber{26}, Theorem~1.8] or Theorems~\ref{thm:3} and~\ref{thm:5}. A reducible quartic has at most six monic quadratic divisors, each admissible one fixing $K=\Q(U,V)$.

A reducible $gg^{\prime}$ has no irreducible cubic factor, since each root has degree dividing four by the
tower law. Thus it factors over $\mathbb{Z}$ into two monic quadratics. For fixed degrees we use
\[
\operatorname{ht} (g_{1}g_{2})\asymp \operatorname{ht} (g_{1})\operatorname{ht} (g_{2})\tag{2.2}\label{eq:2.2}
\]
even over $\mathbb{C}$, by compactness after normalizing both factors to height one and the absence of zero
divisors. For the first integral quadratic of height in $[B,2B)$ we have $O(B^{2})$ choices, and for the
other $O((H/B)^{2})$ choices. Summing over dyadic $1\le B\ll H$ gives the required error in \eqref{eq:2.1}.

Let $D$ be the signed fundamental discriminant of $K$. Then
\[
U- U^{\prime}=w\sqrt{D},V- V^{\prime}=v\sqrt{D},L=\max (| w| ,| v| )\ge 1,T=L\sqrt{| D| },
\]
with $w,v\in \mathbb{Z}$. For fixed $w,v$, the pair $(U^{\prime},V^{\prime})$ runs over a translate of $\mathbb{Z}^{2}$, since $\mathcal O_K=\mathbb Z+\mathbb Z(D+\sqrt D)/2$. Put $M=\operatorname{ht} (g)$ and $M^{\prime}=\operatorname{ht} (g^{\prime})$. By \eqref{eq:2.2}, $MM^{\prime}\ll H$ and $T\le M+M^{\prime}\ll H$. For
$D<0$ we have $M=M^{\prime}\ll \sqrt{H}$. For $D>0$ and $T\le B_{0}\sqrt{H}$, with $B_{0}$ any fixed constant, the
same bound on both heights follows from $\min (M,M^{\prime})\ll \sqrt{H}$ and $| M- M^{\prime}| \le T$. In these cases
$| D| \ll H$, there are $O(H/| D| )$ pairs $(w,v)$ and $O(H)$ choices of $(U^{\prime},V^{\prime})$ for each. Hence their total
is $O(H^{2}\log H)$.

For $D>0$ and $T>B_{0}\sqrt{H}$ take $B_{0}$ sufficiently large. Exactly one of $g,g^{\prime}$ has larger height,
as $\max (M,M^{\prime})\ge T/2$. We keep only $M>M^{\prime}$, accounting for the factor two in \eqref{eq:2.1}. Then
$M^{\prime}\ll H/T$. The range $T\ge b_{0}H$ for any fixed $b_{0}>0$ contributes $O(H^{2}\log H)$, since there are
$O(1)$ choices for $(U^{\prime},V^{\prime})$ per $(w,v)$ and $O(H^{2}/D)$ such pairs for each $D\ll H^{2}$. It remains to
count the oriented pairs in
\[
D>0,B_{0}\sqrt{H}<T<b_{0}H.\tag{2.3}\label{eq:2.3}
\]

\subsection{The polygon of the smaller factor}\label{subsec:2.2}

Take $\sqrt{D}>0$, write $p=w/L,q=v/L$ and put $R=H/T$. For $u=U^{\prime},z=V^{\prime}$ we have
$U=Tp+u$, $V=Tq+z$. The four nonleading coefficients of $gg^{\prime}$ in descending order are
\[
Tp+2u,Tpu+Tq+u^{2}+2z,T(pz+qu)+2uz,Tqz+z^{2}.
\]

For $\max (| p| ,| q| )=1$ put
\[
W(p,q)=\{ (x,y)\in \mathbb{R}^{2}:| px| \le 1,| py+qx| \le 1,| qy| \le 1\} ,A(p,q)=\operatorname{area} W(p,q).
\]

The polygons lie in $[- 2,2]^{2}$. The number of choices for the smaller factor at fixed $D,w,v$ in \eqref{eq:2.3}
is
\[
R^{2}A(p,q)+O\Biggl(R+\frac{H^{3}}{T^{4}}\Biggr).\tag{2.4}\label{eq:2.4}
\]

To see this, all admissible $(u,z)$ satisfy $| u| ,| z| \ll R$. In that range the last three coefficients differ
from their linear parts $Tpu,T(pz+qu),Tqz$ by $O(T+R^{2})$. Take $\eta =C(T+R^{2})/H$ for a sufficiently
large absolute $C$ and choose $B_{0}$ large and $b_{0}$ small so that $\eta <1/2$. The admissible points of the
translated lattice are therefore contained in $(1+\eta )RW(p,q)$ and contain those in $(1- \eta )RW(p,q)$.

For the latter inclusion the first coefficient is bounded by $T+4R\le H$ for large $H$, and $M>M^{\prime}$
follows from $T>4R$. Unit squares meeting the boundary of either polygon number $O(R+1)$ by
the perimeter bound, uniformly in the shift. This proves \eqref{eq:2.4}, since $\eta R^{2}\ll R+H^{3}/T^{4}$.

There are $8L$ pairs on the shell of radius $L$. For each $D$ the total error in \eqref{eq:2.4} is
\[
\ll \frac{H}{\sqrt D}\sum_{L\ll H/\sqrt D}1
  +\frac{H^3}{D^2}\sum_{L>B_0\sqrt{H/D}}\frac1{L^3}
 \ll \frac{H^2}{D}.
\]

Summing over $D\ll H^{2}$ is thus acceptable.

\subsection{Evaluation of the constant}\label{subsec:2.3}

Write $ds$ for arc length and define the polygon integral
\[
 \Jpoly=\int_{\partial[-1,1]^2} A(p,q)\,ds .
\]
By swapping the two coordinates and reflecting signs, it suffices to consider $p=1$, $q=t\in[0,1]$. For $t>0$ the strip $|y|\le1/t$ cuts two congruent triangles from the parallelogram $|x|\le1$, $|y+tx|\le1$ when $1+t>1/t$, and otherwise removes no area. Consequently
\[
 A(1,t)=4-\frac{\max(0,1+t-1/t)^2}{t},\qquad A(1,0)=4 .
\]
In particular $A$ is Lipschitz on each side, so
\[
 \sum_{\max(|w|,|v|)=L} A(w/L,v/L)=L\Jpoly+O(1).
\]
With $\phi=(1+\sqrt5)/2$ integration gives
\[
 \Jpoly=8\left(4-\int_{1/\phi}^1(1+t-1/t)^2\frac{dt}{t}\right)=12\sqrt5+8\log\phi .\tag{2.5}\label{eq:2.5}
\]

The $O(1)$ shell error costs $O(H^2\log H)$ in all, by convergence of $\sum L^{-2}$. Hence
\[
 N_{D_4}(H)=\Jpoly H^2\sum_{\substack{D>0\ {\rm fundamental},\,L\ge1\\B_0\sqrt H<L\sqrt D<b_0H}}\frac{1}{DL}+O(H^2\log H).
\]

The number of positive quadratic fundamental discriminants up to $X$ is $(3/\pi ^{2})X+O(\sqrt{X})$.
Indeed the squarefree integers in each of the classes $1,2,3\bmod 4$ have density $2/\pi ^{2}$ with error
$O(\sqrt{X})$, by inserting $\mu^2(n)=\sum_{d^2\mid n}\mu(d)$ and summing over odd $d$. Use the class $1$ directly and
multiply the other two by four, omitting the trivial field. Thus the sum of $1/D$ up to $X$ is
$(3/\pi ^{2})\log ^{+}X+O(1)$, where $\log ^{+}X=\max (0,\log X)$. At fixed $L\le H$ the inner sum of $1/D$ is
\[
\frac{3}{\pi ^{2}}\Bigl(2\log (H/L)- \log ^{+}(H/L^{2})\Bigr)+O(1).
\]

The fixed cutoffs change this by at most $O(1)$, and no $L>H$ occurs. Since $\sum_{m\le X}m^{-1}\log(X/m)=\tfrac12(\log X)^2+O(\log(2X))$, the double sum equals
\[
\frac{3}{\pi ^{2}}\biggl(1- \frac{1}{4}\biggr)(\log H)^{2}+O(\log H).
\]

Combining this with \eqref{eq:2.5} gives the constant $(27\sqrt{5}+18\log \phi )/\pi ^{2}$ in Theorem~\ref{thm:4}.

\section{Cyclic cubics and a linear factor}\label{sec:3}

Wang and Xiao [\bibnumber{99}, Theorem~1.7] proved order $X(\log X)^3$ for monic cyclic cubics. This gives $N_{C_3}(H)\asymp H(\log H)^4$ by \eqref{eq:2.2}. We use the cubic syzygy [\bibnumber{34}, \S3.1.1] and the Eisenstein parametrization of \cite{ref107}. For angular spacing compare the Gaussian case [\bibnumber{55}, Lemmas~11.1--11.2] and [\bibnumber{65}, Lemma~3.2]. To obtain the leading constant in short intervals we also use Poisson summation on the larger lattice scale.

\subsection{An angular estimate}\label{subsec:3.1}

Let $\omega =\exp (2\pi i/3)$ and $\mathcal{E}=\mathbb{Z}[\omega ]$. For a fixed residue class $\mathcal{R}$ modulo $27\mathcal{E}$ and $w\in C_{c}^{\infty}((0,\infty ))$
set, for $j\in\mathbb Z$,
\[
S_M(j)=\sum_{0\ne z\in\mathcal R} w(|z|/M)e^{ij\arg z}.
\]

\fixedlabel{stmt:3.1}{3.1}\textbf{Lemma 3.1.} \emph{For $K\ge1$, $M\gg1$ and every $\varepsilon>0$,}
\[
\sum_{K\le j<2K}|S_M(j)|^2\ll_{\varepsilon,w}KM^2(2KM)^\varepsilon.
\]

\emph{The same estimate holds if} $| z| ^{2}$ \emph{is required to be squarefree and prime to} $3$.

\emph{Proof.} On the original lattice or a fixed rotation and dilation of it, the corresponding sum of squares,
with arbitrary coefficients independent of $j$ and of modulus at most one on $| z| \asymp M$, is $\ll (K+M^{2})M^{2}\log ^{2}(2+M)$.
Indeed, group vectors by direction. A primitive vector of length $s$ contributes $O(M/s)$ vectors
on its ray, so the sum of the squared multiplicities is $O(M^{2}\log (2+M))$ by dyadic summation.
The distinct angles have circular spacing $\gg M^{-2}$ by the determinant for nonparallel vectors, while opposite rays differ by $\pi$. Expand the square, sum
the geometric series in $j$, and bound the absolute row sums by $O(K+M^{2}\log (2+M))$. This also
works for any partial interval of the given $j$-range. It settles the first assertion for $K\ge M^{2}$.

Suppose $K<M^{2}$. Poisson summation on the coset gives a sum of
\[
M^2\int_{\mathbb R^2}w(|x|)\exp\bigl(ij\arg x-2\pi iM x\cdot\xi\bigr)\,dx,
\qquad \xi\in (27\mathcal E)^*,
\]
times bounded constants independent of $j$, with the star denoting Euclidean duality. The zero
frequency vanishes. Off $| \xi | \asymp K/M$ integration by parts gives $O_{w,N}(M^{2}(j+M| \xi | )^{- N})$, summably
$O_{w}(1)$ for $N$ large. Use smooth angular charts and take an annulus wide enough to contain all
stationary points. After rotating to $\xi /| \xi | =(1,0)$ the phase divided by $j$, apart from the rotation
angle, is $\arg x- \rho x_{1}$ with $\rho =2\pi M| \xi | /j$. Its sole critical point is $(0,- 1/\rho )$, the absolute Hessian
determinant there is $\rho ^{4}$, the signature is zero and the critical value is $- \pi /2$. Stationary phase [\bibnumber{64},
Theorem 7.7.5], uniform on this compact $\rho$-interval, gives the leading expression
\[
e^{ij(\arg\xi - \pi /2)}\frac{2\pi M^{2}}{j}\rho ^{- 2}w(1/\rho )
\]
with error $O_w(M^2/K^2)$ per frequency. If the annulus meets the dual lattice then $M'=K/M\gg1$. It contains $O((M')^2)$ frequencies by packing, giving total error $O_w(1)$. See Lemma~\ref{stmt:16.5} for varying modulus. After removing $M^2/K$, write the smooth amplitude at $(|\xi|/M',j/K)$ as its value at second argument $1$ plus the integral of its bounded derivative up to $j/K$. The $\ell^2$ triangle inequality allows the spacing estimate on partial $j$-intervals. The dual lattice is a rotated dilate of $\mathcal E$. Since $(M')^2\le K$, the sum of squares is
\[
\ll_w K+(M^2/K)^2 K(M')^2\log^2(2+M')
\ll_{\varepsilon,w} KM^2(2KM)^\varepsilon.
\]

For the squarefree assertion of Lemma~\ref{stmt:3.1} write $N(z)=|z|^2$, discard $3\mid N(z)$ and insert $\sum_{d^2\mid N(z)}\mu(d)$. For squarefree $d$ prime to three, the test is a signed sum of at most $5^{\omega_0(d)}$ conditions $h\mid z$ in $\mathcal E$, where $|h|\ge d$ and $\omega_0$ counts primes. At inert $p$ require $p\mid z$. At $p=\pi\bar\pi$ use inclusion-exclusion for $\pi^2,p,\bar\pi^2$ (the triple intersection cancels one pair). Substitute $z=hz_0$ in this principal ideal ring. One class remains since $3\nmid N(h)$. If $\operatorname{supp}w\subset(0,C_w)$, the terms with $|h|\ge C_w M$ vanish. For the rest the new radial scale is $M/|h|\gg_w1$, and the factor $e^{ij\arg h}$ has modulus one. Thus the unrestricted estimate gives an $\ell^2$ norm $\ll_{\varepsilon,w}\sqrt K (M/d)(2KM)^{\varepsilon/4}$ for each condition. Apply the triangle inequality, absorbing logarithms into the remaining power of $2KM$, and use $\sum_{d\ll M}5^{\omega_0(d)}/d\le\sum_{d\ll M}\tau_5(d)/d\ll\log^5(2M)$, with $\tau_5$ the fivefold divisor function.\hfill$\square$

For a rational prime $p\ne3$ let
\[
d_p=p^{-4}\#\{z\bmod p^2\mathcal E:p^2\nmid |z|^2\},
\qquad \mathfrak d=\prod_{p\ne 3}d_p.
\]

This is positive since $1- d_{p}\le 3/p^{2}$. In a fixed class prime to $3$ the squarefree restriction has
relative density $\mathfrak{d}$ in expanding annuli. Indeed the finite sieve follows by counting residue classes.
For $p>Y$ the omitted nonzero points are $O\bigl(\sum_{p>Y}M^2/p^2\bigr)$ by the same divisibility description,
since a lattice of multiples of an element of modulus $p$ has $O((M/p)^{2})$ nonzero points of length $\ll M$.

\fixedlabel{stmt:3.2}{3.2}\textbf{Corollary 3.2.} \emph{Let} $v,z$ \emph{run in two fixed classes modulo} $27\mathcal{E}$\emph{, with the class of} $z$ \emph{prime to} $3$ \emph{and}
$| z| ^{2}$ \emph{squarefree. Restrict} $| v| ,| z|$ \emph{to} $[V,bV),[Z,bZ)$ \emph{for fixed} $b>1$ \emph{and} $3\arg v+\arg z$ \emph{modulo} $2\pi$ \emph{to}
\emph{any interval of length} $\Delta \le 1$\emph{. If} $V,Z,VZ\Delta \ge X^{\gamma}$ \emph{and} $V,Z\le X^{O(1)}$ \emph{for fixed} $\gamma >0$\emph{, the count is}
\emph{asymptotic, uniformly, to}
\[
\frac{4\mathfrak d}{3\cdot27^4}\,2\pi\Delta
\int_V^{bV}s\,ds\int_Z^{bZ}t\,dt.
\]

\emph{Proof.} Sandwich the three interval indicators by smooth nonnegative functions on their respective
scales, with arbitrarily small fixed relative integral errors. The angular Fourier coefficients are
bounded by $O_{N}(\Delta (1+| j| \Delta )^{- N})$, by scaling a smooth cutoff and periodizing. The zero mode
gives the asserted density since $\mathcal{E}$ has covolume $\sqrt{3}/2$. For a dyadic block of nonzero frequencies,
we use real radial cutoffs and treat negative frequencies by conjugation. For the $v$-sum we enlarge the frequencies $3j$ with $K\le j<2K$ to the whole block $[3K,6K)$ in the sum of squares. Cauchy--Schwarz and Lemma~\ref{stmt:3.1} bound the error per block by
\[
\ll_{\varepsilon,N}\Delta(1+K\Delta)^{-N}KVZ(2KVZ)^\varepsilon.
\]

The sum is $O_{\eta}(VZX^{\eta})$ for any $\eta >0$, which is negligible for $\eta <\gamma$. Then let the smoothing errors
tend to zero.\hfill\ensuremath{\square}\par

\subsection{Parametrization and the end ranges}\label{subsec:3.2}

For $f=x^{3}- tx^{2}+sx- e$ put
\[
I=t^{2}- 3s,J=2t^{3}- 9ts+27e,W=(J+3\sqrt{- 3}m)/2,m^{2}=\operatorname{disc} (f).
\]

Then $J^{2}+27m^{2}=4I^{3}$. For nonzero square discriminant, $W\in \mathcal{E}$ since $J$ and $m$ have the same parity. Its norm is $I^3$, and
\[
W=\epsilon v^3 z^2\bar z,\qquad
\epsilon\in\mathcal E^\times,\quad 0\ne v,z\in\mathcal E,\quad
|z|^2\text{ squarefree and prime to }3.
\]

In the unique factorization domain $\mathcal E$ the inert and ramified exponents are multiples of three. At a split prime
the two exponents modulo three are $(0,0),(2,1)$ or $(1,2)$, specifying $z$ up to a unit. Therefore $v$
too is fixed up to a unit and $\epsilon$ is then determined. There are $36$ representations per $W$. Use both
signs of $m$, and divide by $72$.

Conversely take such parameters and $t\in \mathbb{Z}$, set $I=| vz| ^{2}$, $J=W+\bar W$, and require
\[
W-\bar W\in3\sqrt{-3}\,\mathbb Z,\qquad
t^2\equiv I\pmod 3,\qquad t^3-3tI+J\equiv0\pmod{27}.\tag{3.1}\label{eq:3.1}
\]

These conditions give integral $m,s,e$ by the formulas above. Define the positive constants
\[
\mathcal S=\frac{\mathfrak d}{27^5}\sum_{\epsilon\in\mathcal E^\times}
\#\{v,z\bmod 27\mathcal E,\ t\bmod 27:3\nmid|z|^2,\ \text{\eqref{eq:3.1}}\},
\quad c_3=\frac{11\pi\sqrt3}{81}\mathcal S.\tag{3.2}\label{eq:3.2}
\]

The first condition in \eqref{eq:3.1} simply tests divisibility of the $\omega$-coordinate by three. For positivity
take $v=t=0,z=1$ in the residue count.

In fact $\mathcal{S}=(44/81)\mathfrak{d}$. Absorb the unit $\epsilon$ into $z$ using $z^2\bar z=z|z|^2$. This multiplies the count for $\epsilon=1$ by six. For this local calculation put $\varpi=1-\omega$, so $\varpi ^{3}=- 3\sqrt{- 3}$. Every element prime to $\varpi$ has cube $\pm 1$ modulo $3\mathcal{E}$, since it is $\pm 1$
modulo $\varpi$. When $\varpi^2\mid v$, the only condition besides $\varpi\nmid z$ is $3\mid t$, giving density $2/81$. When $\varpi\parallel v$,
one needs $3\mid t$ and $27\mid J$. Writing $W=\varpi ^{3}U$ gives $J$ equal to nine times the $\omega$-coordinate of $U$,
so we require $z\equiv \pm 1\bmod 3\mathcal{E}$. This case has density $4/243$. When $\varpi\nmid v$ the condition on $W-\bar W$
again requires $z\equiv \pm 1\bmod 3\mathcal{E}$. Now $I\equiv 1\bmod 3$, and for $3\nmid t$ we have
\[
(t^{3}- 3tI)^{2}- 4I^{3}=(t^{2}- I)^{2}(t^{2}- 4I)\equiv 0\pmod{27}.
\]

Also $J^{2}\equiv 4I^{3}\bmod 27$ by the condition on $W-\bar W$. As $3\nmid I$, the two square roots of $4I^3$ modulo $27$ are distinguished modulo three. Since $t^3-3tI\equiv t\bmod 3$, precisely one trace class modulo three works. This gives density $4/81$, proving
the evaluation. At an inert prime $d_p=1-p^{-2}$ and at a split prime $d_p=1-3p^{-2}+2p^{-3}$ by the
divisibility test above.

Write $R=| vz|$, $\theta =\arg W$. The three roots are real and equal to
\[
r_{j}=\frac{1}{3}\bigl(t+2R\cos ((\theta +2\pi j)/3)\bigr),j=0,1,2.\tag{3.3}\label{eq:3.3}
\]

Let $A\ge B\ge C\ge 1$ denote the decreasing rearrangement of $\max (1,| r_{j}| )$. We count first with
$ABC\le X$ (Mahler measure). A reducible cubic of nonzero square discriminant splits completely,
so these cubics cost $O(X\log ^{2}(2X))$ by summing over the integer roots. We exclude $m=0$
throughout.

Here is a uniform bound for boundary ranges. On dyadic intervals of $A,B,C,| v| ,| z|$, use the
same letters for scales and write $V,Z$ for the last two and $R_{0}=VZ\ll A$. Since the two smaller
roots are at distance $O(B)$, \eqref{eq:3.3} gives $\operatorname{dist}(\theta ,\pi \mathbb{Z})\ll B/R_{0}$. Indeed the minimum of the three
absolute cosine differences vanishes simply at these angles and nowhere else. The vector $z$ is
primitive. For $v=gv_{0}$ with $v_{0}$ primitive, count directions of $v_{0},z$ by the determinant spacing, first
in one order and then in the other. Since $\theta =\arg\epsilon +3\arg v+\arg z$, the bound for fixed $g$ is
\[
\ll (B/R_{0})(V/g)^{2}Z^{2}+\min ((V/g)^{2},Z^{2}).
\]

Summing over $g\ll V$ gives $O(BR_{0})$, since the sum of the minima is $O(VZ)$. For each pair there
are $O(C)$ traces making one root small. Thus the cost for a fixed five-tuple of scales is $O(BCR_{0})$.
Summing over $R_{0}\ll A$ with its $O(\log (2A))$ factorizations gives $O(ABC\log (2A))$ per root box.

For fixed small $\gamma >0$, the ranges where any of
\[
C,B/C,A/B,| v| ,| z|
\]
is at most $X^{\gamma}$ cost in total $O(\gamma X\log ^{3}X+X\log ^{2}X)$, also with $X$ replaced by a fixed multiple in
the product constraint. Indeed at fixed dyadic product $ABC$ each of the first three restrictions
leaves $O((1+\gamma \log X)\log X)$ triples of exponents. Either of the last two leaves $O(1+\gamma \log X)$
factorizations of $R_{0}$. Sum the geometric series in the product.

\subsection{The main range}\label{subsec:3.3}

Let $\delta=\operatorname{dist}(\theta,\pi\Z)$ and $\lambda=2/(3\sqrt3)$. In the separated range $R^2=I=\tfrac12\sum_{i<j}(r_i-r_j)^2=A^2(1+O(B/A))$. Thus $\delta\ll B/A$. The two close roots have distance $(2/\sqrt3)R\sin(\delta/3)=\lambda R\delta(1+O(\delta^2))$ by \eqref{eq:3.3}, and also $B(1+O(C/B))$. Write $y$ for the smaller absolute value in this pair. The three sizes are uniformly asymptotic to
\[
A^{\prime}=R,B^{\prime}=\lambda R\delta ,C^{\prime}=y.
\]

Conversely, for these three parameters separated by the same power gaps, choose one of the close
roots and set its signed value to $\pm y$. This determines the real trace, and \eqref{eq:3.3} gives the stated
three sizes. There are four angular branches for $\delta$ (two sides at each of $0,\pi$), two choices of the
small root and two of its sign. For each, the trace interval corresponding to $dy$ has length $3dy$.

Partition $| v| ,| z| ,\delta ,y$ geometrically with common ratio $b>1$. On each box in the separated
range Corollary~\ref{stmt:3.2} applies, say with exponent $\gamma/2$. Indeed, with $V,Z,\delta_0$ the three left endpoints, the angular width $\Delta=(b-1)\delta_0$ satisfies $VZ\Delta\gg_b B'$. For each pair and a
specified trace class the number of traces is $3(b- 1)y_{0}/27+O(1)$, with $y_{0}$ the left endpoint. The
relative errors tend uniformly to zero. Sum over the residue classes and branches. The resulting
measure, writing $s=| v| ,t_{0}=| z|$, is
\[
\frac{4\mathcal S}{3\cdot72}\,2\pi\cdot48\,s\,ds\,t_0\,dt_0\,d\delta\,dy
=\frac{4\mathcal S}{3\cdot72}\frac{96\pi}{\lambda}\,dA'\,dB'\,dC'\frac{dt_0}{t_0}.
\]

Indeed the factor $2\pi$ integrates the free angle, and $48=4\cdot2\cdot2\cdot3$ accounts for the branches, root choices, signs and trace derivative. At fixed $t_0$, the determinant of $(s,\delta)\mapsto(A',B')$ is $\lambda s t_0^2$. The limiting integral uses the region
\[
1\le C^{\prime}\le B^{\prime}\le A^{\prime},A^{\prime}B^{\prime}C^{\prime}\le X,1\le t_{0}\le A^{\prime}.
\]

For precision, boxes meeting the separated region satisfy the five lower cutoffs above in primed
variables with $\gamma /2$ instead of $\gamma$, and $A^{\prime}B^{\prime}C^{\prime}\le b^{7}X$, for all large $X$. Conversely boxes meeting the
primed region with exponent $2\gamma$ and product $\le b^{- 7}X$ lie inside the counted region. This follows
because the product varies by at most $b^{6}$ on a box and all size comparisons have relative error
$o(1)$. The same dyadic boundary estimate applies to the integral, by integrating $dt_{0}/t_{0}$ first. Take
$X$ to infinity, then $b$ to one and $\gamma$ to zero.

The integral after removing the constant factor is
\[
\int_{\substack{1\le C'\le B'\le A'\\ A'B'C'\le X}}
\log A'\,dA'\,dB'\,dC'\sim\frac{11}{216}X\log^3 X.
\]

Indeed at sum $u$ of the logarithms the unordered simplex has area $u^{2}/2$ in the first two logarithms,
the ordered part is one sixth, and the mean maximum is $11u/18$ by integrating $\sum_{j=1}^3(-1)^{j-1}\binom{3}{j}(1-jt)_{+}^{2}$ over $0<t<1$ and multiplying by $u$. The Jacobian supplies $e^{u}$. Combining constants gives
\[
 \frac{4\mathcal S}{3\cdot72}\frac{96\pi}{\lambda}\frac{11}{216}
 =\frac{11\pi\sqrt3}{81}\mathcal S=c_3
\]
as in \eqref{eq:3.2}.

\fixedlabel{stmt:3.3}{3.3}\textbf{Proposition 3.3.} \emph{The number of monic irreducible cyclic integer cubics of coefficient height at}
\emph{most} $X$ \emph{is asymptotic to} $c_{3}X(\log X)^{3}$.

\emph{Proof.} We just proved this for Mahler measure. In the separated region $| e| =ABC$ dominates the
other coefficients for large $X$, since $C>X^{\gamma}$. The full coefficient box has Mahler measure at most
$2X$ by Jensen's inequality and the quadratic mean on the unit circle, so its remaining contribution
is covered by the same boundary estimate.\hfill\ensuremath{\square}\par

For the quartic count write $f=(x- r)g$ with $g$ one of these cubics, uniquely. Put $M=\operatorname{ht} (g)$.
For $| r| \ge 2$ the triangle inequality in both directions gives $(| r| - 1)M\le \operatorname{ht} (f)\le (| r| +1)M$.
Consequently each $M\le H$ contributes $2H/M+O(1)$ choices, and larger $M$ cost only $O(H\log ^{3}H)$
in total by \eqref{eq:2.2}, since $M\ll H$ and only $O(1)$ integers $r$ are then possible. Writing $F(X)$ for the count in Proposition~\ref{stmt:3.3}, partial summation gives
\[
 N_{C_3}(H)=2H\left(\frac{F(H)}H+\int_1^H\frac{F(t)}{t^2}\,dt\right)
 +O(H\log^3 H)\sim \frac{c_3}{2}H(\log H)^4 .
\]
This proves Theorem~\ref{thm:7}.

\section{Products of rational factors}\label{sec:4}

Use $\langle n\rangle =\max (1,| n| )$ and write $\ell =\log H$. We use \eqref{eq:2.2} repeatedly, also for factors with real
coefficients and for polynomials of degree smaller than the degree limit. Gauss's lemma makes
every monic rational factor integral. The number of split monic integer quadratics of height $\le X$
is $O(X\log (2X))$, by summing over $\langle r\rangle \langle s\rangle \ll X$. The number of reducible monic cubics is $O(X^{2})$,
by summing $O((X/\langle r\rangle )^{2})$ over the possible linear factors.

\subsection{A cubic with full symmetric group}\label{subsec:4.1}

A polynomial of group $S_{3}$ has the unique factorization $(x- r)(x^{3}+ux^{2}+vx+w)$ with an irreducible
$S_{3}$ cubic. First allow every cubic. For $2\le | r| \le H/8$ the inequalities
\[
| rw| ,| w- rv| ,| v- ru| \le H
\]
imply $| u| \le H(| r| ^{- 1}+| r| ^{- 2}+| r| ^{- 3})\le 7H/8$ and so $| u- r| \le H$. Successive interval counts give
$(2H/| r| )^{3}+O((H/r)^{2})$ choices. Larger $| r|$ contribute $O(H)$ by \eqref{eq:2.2}, including the cost of extending
the main sum to infinity. For $r=0$ we have $(2H+1)^{3}$ choices. For $r=\pm1$, use $a=rw$, $b=w-rv$, $c=v-ru$ as coordinates, a unimodular change. Then $u=ra-b-rc$. After sign changes and division by $H$ the
extra condition cuts $[- 1,1]^{3}$ by requiring the coordinate sum to be in $[- 1,1]+O(1/H)$, where both endpoints move by $O(1/H)$. Removing two tetrahedra of volume $2^3/6$ leaves $16/3$. The boundary contributes $O(H^2)$ lattice error by unit cubes.
\par
By the cubic reducibility bound and Proposition~\ref{stmt:3.3}, excluding reducible and cyclic cubics costs $O(H^2\sum_r\langle r\rangle^{-2})$. The remaining cubic is coprime to $x-r$, so Theorem~\ref{thm:11} follows with
\[
 c_S=8+32/3+16(\zeta(3)-1)=16\zeta(3)+8/3.
\]
\par
\subsection{One quadratic and two distinct rational roots}\label{subsec:4.2}
Write $P_{rs}(X)=(X-r)(X-s)$ for $r,s\in\Z$. Unique factorization gives one pair $r<s$ and one monic irreducible quadratic for each polynomial counted by $N_{2,s}$. Put
\[
 \mathcal P_{rs}=\{(u,v)\in\R^2:\htp(P_{rs}(X)\cdot(uX+v))\le1\},\qquad
 c_2=\sum_{r<s}\operatorname{area}(\mathcal P_{rs}).\tag{4.1}\label{eq:4.1}
\]
The constraints are $|u|,|v-(r+s)u|,|rsu-(r+s)v|,|rsv|\le1$. With $T=\langle r\rangle\langle s\rangle$, the polygon lies between disks of radii $\asymp1/T$ centered at the origin by \eqref{eq:2.2}, so $0<c_2<\infty$. Passing to $P_{rs}(X)(X^2+uX+v)$ changes the height by $O(T)$. For $T\le cH$ with $c$ small, dilate by $H\pm O(T)$. The area and lattice errors are $O(H/T)$ each. Discarding split quadratics costs $O((H/T)\log(2H/T))$. For $cH<T\ll H$ there are $O_c(1)$ choices per pair, and larger $T$ are impossible. Dyadic summation over pairs $r<s$ gives $\sum_{T\ll H}T^{-1}\ll\ell^2$ and $\sum_{T>cH}T^{-2}\ll_c H^{-1}\ell$, hence
\[
 N_{2,s}(H)=c_2H^2+O(H\ell^3).
\]
\lead{Evaluation of the polygon sum}
The starting areas $4/T^2$ for distinct roots sum to
\[
 2\bigl((1+2\zeta(2))^2-(1+2\zeta(4))\bigr)=8\zeta(2)+16\zeta(4).
\]
For a zero root the constraints reduce, after relabeling, to $|u|,|v-su|,|sv|\le1$. For $|s|\ge2$ the last two imply $|u|\le(1+1/|s|)/|s|\le1$, giving area $4/s^2$. For $s=\pm1$ the area is $3$. For nonzero roots relabel and reverse signs so $0<r\le |s|$. Put $a=1/r$, $b=1/s$, $A=a+b$, $B=a^2+ab+b^2$. The coordinates $x=rsu-(r+s)v$, $y=rsv$ range over $[-1,1]^2$ subject to
\[
 |Ax+By|\le1,\qquad |ab(x+Ay)|\le1,\qquad du\,dv=T^{-2}\,dx\,dy.
\]
The second inequality is redundant. This is immediate for $r\ge2$. For $r=1$ use $|b|(2+b)\le1$ if $b<0$, and $A(x+Ay)=Ax+By+by$ if $b>0$. For $b>0$ we have $B-A=a(a-1)+b(b-1)+ab\le1$ and $A-B\le1/2$. For $b<0$ both $A,B$ lie in $[0,1]$. Thus $|A-B|\le1$, and the first strip cuts off two triangles of combined area $\max(0,A+B-1)^2/(AB)$ when $A>0$. For $A=0$ there is no loss, covering all opposite pairs $s=-r$.
\par
All other losses occur twice by sign reversal, with $|s|>r$. For $r=1$, $A+B-1=A^2$, so the loss after scaling by $T^{-2}$ is
\[
 \frac{(s+1)^3}{s^3(s^2+s+1)}=\frac2{s^2}+\frac1{s^3}-\frac1{s^2+s+1}.
\]
For $r\ge3$ we have $A+B\le2/r+3/r^2\le1$. For $r=2$ a loss occurs only for $s>2$ with $s^2-6s-4<0$. Before doubling, these losses sum to
\[
 \sum_{s=3}^6\frac{(s^2-6s-4)^2}{8s^3(s+2)(s^2+2s+4)}
 =\frac{5093519}{497952000}.
\]
For $r=1$ the odd terms cancel in the sum over $|s|\ge2$. The $2/s^2$ terms contribute $4\zeta(2)-4$. For the remaining sum, completing the square gives $s^2+s+1=(s+1/2)^2+3/4$.

The logarithmic derivative of the Euler product for $\cosh(\pi x)$ at $x=\sqrt3/2$ gives
\[
 C=\sum_{s\in\Z}\frac1{s^2+s+1}=\frac{2\pi}{\sqrt3}\tanh\!\left(\frac{\pi\sqrt3}{2}\right).
\]
Removing $s=0,\pm1$ from this sum leaves $C-7/3$. Thus the $r=1$ loss before doubling is $4\zeta(2)-5/3-C$. Subtracting both doubled losses and the two zero-root losses gives
\[
 c_2=16\zeta(4)+2C+\frac43-\frac{5093519}{248976000},
\]
which is \eqref{eq:1.1} and proves Theorem~\ref{thm:8}.
\lead{Size of the separable box}
Let $Z_\Delta(H)$ count quartics in the box with $\disc f=0$. For each repeated rational root $r$, count $(X-r)^2q$ by the same polygons with $s=r$ and $q$ any monic quadratic. The errors sum to $O(H\sum_r\langle r\rangle^{-2})=O(H)$, including the tail $O(H^2\sum_{|r|\gg\sqrt H}r^{-4})$. Quartics counted twice and those with only nonrational repeated roots are squares of monic quadratics of height $\ll\sqrt H$ by \eqref{eq:2.2}, hence cost $O(H)$. The same strip formula at $r=s$ gives losses $8/3$ at $r=\pm1$, $3/64$ at $r=\pm2$ and zero elsewhere. Hence
\[
 Z_\Delta(H)=\left(4+8\zeta(4)-\frac{16}3-\frac3{32}\right)H^2+O(H)
     =\left(8\zeta(4)-\frac{137}{96}\right)H^2+O(H).
\]
\par
\subsection{Two quadratic factors in the same field}\label{subsec:4.3}
We prove
\[
 N_{2,d}(H)\sim\frac{11}{24\pi^2}H\ell^4.\tag{4.2}\label{eq:4.2}
\]
Count ordered pairs of monic irreducible quadratics defining the same field. Delete the $O(H)$ identical pairs just bounded, then divide by two. For field discriminant $D$, the integral basis gives the roots of each factor as $(t\pm n\sqrt D)/2$, with $n\ge1$, $t\in\Z$, $t\equiv Dn\bmod 2$.
For $D<0$, height $\ll X$ implies $|t|\ll\sqrt X$, $n\ll\sqrt{X/|D|}$. Dyadic heights $X_1X_2\ll H$ give $O(X_1X_2/|D|)$ pairs per field. Summing over $|D|\ll\min_i X_i$ and the heights gives $O(H\ell^2)$.
\par
For $D>0$ put $R_i=n_i\sqrt D$ and let $Y_i$ be the smaller absolute root of factor $i$, raised to one if necessary. The larger modulus lies between $R_i/2$ and $R_i+Y_i$. Mahler measure gives
\[
 H\gg\prod_{i=1}^2Y_i\max(R_i,Y_i)\ge Dn_1n_2Y_1Y_2.
\]
In dyadic blocks of $D,n_1,n_2,Y_1,Y_2$ the count is $O(Dn_1n_2Y_1Y_2)$ since each trace has $O(Y_i)$ choices. For fixed $0<\gamma<1/20$ restrict to
\[
 D,n_i,Y_i\ge H^\gamma,\qquad R_i/Y_i\ge H^\gamma\quad(i=1,2)\tag{4.3}\label{eq:4.3}
\]
at cost $O(\gamma H\ell^4+H\ell^3+H^{1-\gamma}\ell^4)$. If $R_i/Y_i<H^{-\gamma}$, the Mahler bound gives $Dn_1n_2Y_1Y_2\ll H^{1-\gamma}$. Otherwise at a fixed sum of five dyadic exponents each omitted strip fixes an independent linear form up to $O(1+\gamma\ell)$ values, leaving $O((1+\gamma\ell)\ell^3)$ possibilities.
\par
In \eqref{eq:4.3} all roots are large, so height equals $|f(0)|=(1+O(H^{-\gamma}))Dn_1n_2Y_1Y_2$. Either root can be the smaller in modulus, with either sign, on a unit mesh since $t$ has step two. Opposite signs require $Y_i\le R_i/2$, automatic here. Extending this cutoff to $R_i$ affects only the discarded strip $Y_i\asymp R_i$. Thus $4\,dY_i$ per factor and the density of positive fundamental discriminants give $16(3/\pi^2)$ for ordered pairs, hence $8(3/\pi^2)$ after division by two, times the volume
\[
 D,n_1,n_2,Y_1,Y_2\ge1,\qquad Dn_1n_2Y_1Y_2\le H,\qquad Y_i\le n_i\sqrt D.
\]

Divide each axis into geometric intervals of fixed ratio $b>1$. On boxes meeting \eqref{eq:4.3} all five counts have uniform relative error $o(1)$, including the shifted lattices. Use bounds $b^{\pm6}H$ with cutoffs $\gamma/2$ (outer) and $2\gamma$ (inner). The same strip bounds hold by dyadic integration. Let $H\to\infty$, $b\downarrow1$ and $\gamma\downarrow0$ in that order.
\par
Without the last two inequalities the volume is $\sim H\ell^4/24$ by logarithmic coordinates. Its retained fraction is the probability that $B_i\le A_i+T/2$ for both $i$, where $T,A_1,A_2,B_1,B_2$ are independent mean-one exponentials. Normalization by their sum gives uniform measure on a simplex, and the inequalities on the logarithms are homogeneous. Conditional on $T$, the failures have probability $e^{-T/2}/2$ independently. The fraction is $1-2/3+1/8=11/24$. Multiplication by $8(3/\pi^2)$ gives \eqref{eq:4.2} and Theorem~\ref{thm:9}.
\par
\subsection{The intransitive Klein group}\label{subsec:4.4}
Count all ordered quadratic pairs $(X^2+wX+v,X^2+uX+z)$. For $L=\max(|w|,|v|)$ in $L_0\le L\le b_0H$, the second vector has size $O(R)$ with $R=H/L$. Removing the monic terms of both factors changes their product by coefficients of size $O(L+R)$. Thus the polygon of Section~\ref{sec:2}, now with $p=w/L$, $q=v/L$, gives
\[
 R^2 A(p,q)+O(R+R^2/L)
\]
choices by the same two dilations and perimeter estimate, for large fixed $L_0$ and small fixed $b_0$.
Both ends cost $O(H^2)$ by \eqref{eq:2.2}. Summing the errors over $8L$ points per shell costs $O(H^2)$, and \eqref{eq:2.5} gives the main sum $\Jpoly H^2\log H+O(H^2)$. The contribution from pairs with a split factor is
\[
 \ll\sum_{\substack{B\ll H\\ B\ \mathrm{dyadic}}} B\log(2B)(H/B)^2\ll H^2.
\]
Among irreducible pairs the equal-field contribution is $2N_{2,d}(H)+O(H)$, including the identical pairs. By \eqref{eq:4.2} this is $O(H\ell^4)$. The remaining factors are distinct, with biquadratic compositum. Each separable product has exactly two orderings, proving Theorem~\ref{thm:6} with
constant $\Jpoly/2$.\hfill$\square$

\par
\subsection{The trivial group}\label{subsec:4.5}
First count ordered integer roots. If any has absolute value below $6$, the product bound gives $O(H\ell^2)$ choices. Otherwise the height equals the absolute product, since after division by it the other coefficients are bounded by $\binom{4}{j}6^{-j}<1$ for $1\le j\le4$. The number of positive tuples with product at most $H$ is $H\ell^3/6+O(H\ell^2)$, by induction in the number of factors starting with $\lfloor H\rfloor$ and comparing the sum of $(\log(H/n))^j/n$ with its integral. Requiring each entry to be at least $6$ costs $O(H\ell^2)$. Give each of the four entries either sign. For each pair of positions, tuples with a common signed root $r$ cost $O(H\ell/\langle r\rangle^2)$ by the two-factor bound. Summing over $r$ and the six pairs removes $O(H\ell)$ tuples. Each remaining polynomial has $4!$ orderings, so $N_1(H)=(16/24)H\ell^3/6+O(H\ell^2)$, proving Theorem~\ref{thm:10}.
\par

\section{Counting generators in quartic fields}\label{sec:5}
The sum over root fields accounts for two logarithms in the $A_4$ lower bound and one in the $C_4$ bound. Three more arise from distributing a product among four real conjugates. We first compute the contribution of fields of discriminant at most $H$, then use the trace to go beyond this range.
\par\noindent
The covering argument for cyclic cubics in Wang and Xiao [\bibnumber{99}, \S11] also sums over fields. Here the trace constraints give additional ranges of discriminants. For related counts by Mahler measure and absolute Weil height see Chern and Vaaler \cite{ref25}, Barroero \cite{ref8}, Widmer \cite{ref101} and Grizzard and Gunther \cite{ref52}. We use Minkowski's second theorem [\bibnumber{23}, Ch.~VIII] for the scaled lattices throughout.

\subsection{Fields and constants}\label{subsec:5.1}

For a quartic field $L$ write $D_{L}=| \operatorname{disc} L|$. Let $F_{G}(X)$ count isomorphism classes of such fields
with $D_{L}\le X$ and normal closure group $G$, and write $F_{G}^{+}(X)$ for the totally real subcount.
For $G=C_4$ a further subscript $K$ on $F_{C_4}, F^+_{C_4}$ or $N_{C_4}$ restricts the root field to have quadratic subfield $K$. Put
\[
\begin{aligned}\kappa_{A_4}&=\frac{35\pi}{1458\sqrt3}\prod_{p\equiv1\bmod3}(1-p^{-1})^3(1+3p^{-1})\prod_{p\equiv2\bmod3}(1-p^{-2})^2,\\ \kappa_{C_4}&=\frac3{\pi^2}\left[\left(1+\frac{\sqrt2}{24}\right)\prod_{p\equiv1\bmod4}\left(1+\frac2{(p+1)\sqrt p}\right)-1\right].\end{aligned}\tag{5.1}\label{eq:5.1}
\]

With $m_{A_{4}}=1$, $m_{C_{4}}=0$, $r_{A_{4}}=1/4$, $r_{C_{4}}=1/2$, the field counts we need are
\[
F_{G}(X)\sim \kappa _{G}\sqrt{X}(\log X)^{m_{G}},\qquad F_{G}^{+}(X)\sim r_{G}F_{G}(X).\tag{5.2}\label{eq:5.2}
\]

For $A_4$ see Wang and Xiao [\bibnumber{99}, Theorems~1.1--1.2]. For $C_4$ we refine the count by subfield and signature using the character theory of [\bibnumber{100}, Chs.~3 and~14].

By Kronecker--Weber and the conductor--discriminant formula, a cyclic quartic field corresponds
to a pair $\chi,\chi^{-1}$ of primitive Dirichlet characters of order four, with $D_{L}=f(\chi )^{2}f(\chi ^{2})$, where $f$
denotes the primitive conductor. The quadratic subfield corresponds to $\chi ^{2}$, and $L$ is totally real
exactly when $\chi (- 1)=1$. Fix the local character $\psi$ at $2$ and the local characters of order four at
a set $S$ of odd primes. Each such prime is $1\bmod 4$ and admits two choices of conductor $p$. The
remaining odd part consists of quadratic characters at the primes dividing an odd squarefree $n$
coprime to $\prod_{p\in S}p$. Thus
\[
\sqrt{D_L}=nf(\psi)\sqrt{f(\psi^2)}\prod_{p\in S}p^{3/2}.
\]

The number of these $n\le Y$ is asymptotic to $(4/\pi^2)Y\prod_{p\in S}(1+1/p)^{-1}$, half in each odd class
modulo four. Indeed sieving out square divisors up to any fixed prime gives the corresponding
finite product by the Chinese remainder theorem, and primes above $z$ cost $O(Y/z)$. The residue
class determines the sign of the remaining odd part. One may sum the asymptotics by dominated
convergence, using the bound $Y$ and $\prod_p(1+2p^{-3/2})<\infty$.

At $2$ all characters of order dividing four factor through $(\mathbb{Z}/16\mathbb{Z})^{\times}\simeq C_{2}\times C_{4}$. The four
characters of order at most two have conductors $1,4,8,8$. The other four have conductor $16$ and
squares of conductor $8$. Hence the local sum of $1/(f(\psi )\sqrt{f(\psi ^{2})})$ is $3/2+4/(16\sqrt{8})$. Removing the
terms of order at most two ($S$ empty and $\psi ^{2}=1$) and dividing by two for inversion gives \eqref{eq:5.2}
with the constant in \eqref{eq:5.1}. Grouping the same series by the quadratic subfield $K$ gives constants
$\kappa_{C_4,K}$ with
\[
F_{C_4,K}(X)\sim\kappa_{C_4,K}\sqrt X,\qquad F^+_{C_4,K}(X)\sim\tfrac12\kappa_{C_4,K}\sqrt X,\qquad\sum_K\kappa_{C_4,K}=\kappa_{C_4}.
\]

These equivalents apply to each $K$ occurring as a quadratic subfield of a cyclic quartic field. For the other $K$ all three counts vanish and we set $\kappa_{C_4,K}=0$.

Partial summation now yields
\[
W_G^+(X):=\sum_{L\ \mathrm{in}\ F_G^+(X)}D_L^{-1/2}\sim\frac{r_G\kappa_G}{2(m_G+1)}(\log X)^{m_G+1}.\tag{5.3}\label{eq:5.3}
\]

For the unrestricted sum $W_{G}$ one replaces $r_{G}$ by $1$, and for a fixed $K$ that occurs one replaces $\kappa_{C_4}$ by $\kappa_{C_4,K}$.

\subsection{A uniform lattice estimate}\label{subsec:5.2}

Use one coordinate for each real embedding and the real and imaginary parts for each complex
pair. For $G=A_{4},C_{4}$ the only signatures are $(4,0)$ and $(0,2)$, since complex conjugation is trivial
or a double transposition. Write $\Lambda _{L}$ for the image of $\mathcal{O}_{L}$. It has covolume $2^{- r_{2}}\sqrt{D_{L}}$, where $r_{2}$
is the number of complex pairs. For positive scales $T_{i}$ (equal within each complex pair), put
\[
V=\prod_{i=1}^4 T_i.
\]

\fixedlabel{stmt:5.1}{5.1}\textbf{Lemma 5.1.}\enspace\emph{The covering radius of $\operatorname{diag}(T_i^{-1})\Lambda_L$ is $O((D_L/V)^{1/4})$. An axis-parallel box of side lengths $T_i$ contains $O(V/\sqrt{D_L})$ points if $D_L\ll V$, and $(1+o(1))2^{r_2}V/\sqrt{D_L}$ points if $D_L/V\to0$. The latter asymptotic also holds whenever the shortest nonzero vector of the dual of the scaled lattice tends to infinity.}

\emph{Proof.} For a lattice $\Lambda$ in four dimensions let $\lambda _{i}$ be its Euclidean successive minima. The linear
functional given by the determinant against three independent vectors attaining $\lambda _{1},\lambda _{2},\lambda _{3}$, divided
by $\det \Lambda$, is a nonzero dual vector of length at most $\lambda _{1}\lambda _{2}\lambda _{3}/\det \Lambda \ll 1/\lambda _{4}$ by Minkowski's second
theorem. Rounding in a basis of the sublattice given by four independent vectors of length at most
$\lambda _{4}$ bounds the covering radius by $2\lambda _{4}$, hence by $O(1/\lambda _{1}(\Lambda ^{*}))$.

The unscaled dual is the codifferent $\mathfrak D_L^{-1}$ under the trace pairing, with complex coordinates
$(2\Re z,- 2\Im z)$. Every nonzero $\beta$ in it satisfies $| N_{L/\mathbb{Q}}\beta | \ge 1/D_{L}$, since $(\beta )\mathfrak{D}_{L}$ is integral. Scaling
the dual by $\mathrm{diag}(T_{i})$ therefore gives length $\gg(V/D_L)^{1/4}$. For the counting assertions, tile space
by Voronoi cells in the scaled coordinates. Their union over centres in the unit box lies in its
enlargement by the covering radius and contains its contraction by that radius.\hfill\ensuremath{\square}\par

\fixedlabel{stmt:5.2}{5.2}\textbf{Proposition 5.2.} \emph{For fixed} $0<t\le 1$\emph{, let} $N_{G}(H;D_{L}\le H^{t})$ \emph{denote the count restricted by the}
\emph{discriminant of the field generated by one root. Then}
\[
N_{A_{4}}(H;D_{L}\le H^{t})\sim \frac{\kappa _{A_{4}}t^{2}}{6}H(\log H)^{5},\qquad N_{C_{4}}(H;D_{L}\le H^{t})\sim \frac{\kappa _{C_{4}}t}{6}H(\log H)^{4}.
\]

\emph{Proof.} A generator in $L$ is counted with weight $1/h_{G}$, where $h_{G}=| \operatorname{Aut}(L/\mathbb{Q})|$ equals $1$ for
$A_{4}$ (the point stabilizer is self-normalizing) and $4$ for $C_{4}$. Indeed the generators with the same
minimal polynomial are precisely one automorphism orbit. Write $x_{i}$ for the four conjugates,
listing both members of a complex pair, and $P(x)=\prod_i|x_i|$. The Mahler measure bound gives
$\prod_i\max(1,|x_i|)\le\sqrt5\,H$. When all $| x_{i}| \ge 6$, the height condition is equivalent to $P(x)\le H$ by the
elementary symmetric functions of the reciprocals.

For $D_{L}\le H$ the Mahler region is covered by $O((\log H)^{3})$ boxes of volume $\asymp H$ for a real field,
or $O(\log H)$ for an imaginary one. Indeed round $\max (1,| x_{i}| )$ up to powers of two and enlarge
one scale until the product is comparable to $H$, enlarging a complex pair together. In the real
case, if some $| x_{i}| <6$, keep that side bounded and enlarge another to get just $O((\log H)^{2})$ boxes.
Lemma~\ref{stmt:5.1} applies to all these boxes.

Suppose first $t<1$ and $L$ is totally real. The volume of $\{ | x_{i}| \ge 6,P(x)\le H\}$ is
\[
\frac{16\cdot6^4}{6}\int_0^{\log(H/6^4)}e^ss^3\,ds\sim\frac83 H(\log H)^3,\tag{5.4}\label{eq:5.4}
\]
by setting $s=\sum_i\log(|x_i|/6)$. In each orthant partition the absolute coordinates into intervals
$[6q^{j},6q^{j+1})$ for $j\ge 0$ and fixed $q>1$. Boxes with lower product at most $H^{(1+t)/2}$ contribute
$O_{q}(H^{(1+t)/2}(\log H)^{4}/\sqrt{D_{L}})$ lattice points by enlarging each to that volume, up to fixed factors.
In the other boxes Lemma~\ref{stmt:5.1} gives relative error $o(1)$ uniformly. Those where two indices agree have total volume $O_{q}(H(\log H)^{2})$, since at a fixed index sum $n$ there are $O((n+1)^{2})$ such tuples.
Elsewhere all conjugates are distinct, so every lattice point generates $L$. The inner and outer box
unions are bounded in volume using \eqref{eq:5.4} with $H/q^{4}$ and $Hq^{4}$ respectively. Sending $q\downarrow 1$ proves a
uniform asymptotic $(8/3)H(\log H)^{3}/\sqrt{D_{L}}$ for the number of generators.

Summing with weight $1/h_{G}$ and using \eqref{eq:5.3} proves the claims for $t<1$. The imaginary
contribution is $O(H(\log H)W_{G}(H))$. For the endpoint the real fields with $H^{t}<D_{L}\le H$ contribute
at most $O(H(\log H)^{3}(W_{G}(H)- W_{G}(H^{t})))$ by the covering above. Let $t\uparrow 1$.\hfill\ensuremath{\square}\par

\subsection{The trace and larger discriminants}\label{subsec:5.3}

\fixedlabel{stmt:5.3}{5.3}\textbf{Proposition 5.3.} \emph{For each fixed quadratic subfield} $K$ \emph{occurring in cyclic quartic fields, one has}
\[
N_{C_4,K}(H)\sim\frac{\kappa_{C_4,K}}4 H(\log H)^4.
\]

\emph{The preliminary lower bounds for the two groups are}
\[
\liminf_{H\to\infty}\frac{N_{A_4}(H)}{H(\log H)^5}\ge\frac{53\kappa_{A_4}}{270},\qquad \liminf_{H\to\infty}\frac{N_{C_4}(H)}{H(\log H)^4}\ge\frac{\kappa_{C_4}}4.
\]

\emph{Proof.} Work with $A_{4}$ or with $C_{4}$ and $K$ fixed, initially in totally real fields. For the latter label
the embeddings so that $(1,3)$ and $(2,4)$ are pairs over $K$. For $z\in \mathbb{R}^{4}$, write $z_{(1)}\le\cdots\le z_{(4)}$ for
the sorted coordinates and put
\[
g_{A_{4}}(z)=z_{(2)}- z_{(1)},\qquad g_{C_{4}}(z)=| z_{1}- z_{3}| +| z_{2}- z_{4}| .
\]

In a geometric box as above let $R_{i}$ be the left endpoints of the absolute value intervals and set
\[
B_G(R)=\left(\prod_i R_i\right)\exp\bigl(g_G((\log R_i)_i)\bigr),\qquad\ell=\log H.
\]

We claim the lattice count is asymptotic to volume divided by $\sqrt{D_{L}}$, uniformly for
\[
\min _{i}R_{i}\ge \ell ^{2},\qquad D_{L}\le B_{G}(R)/\ell ^{8}.\tag{5.5}\label{eq:5.5}
\]

Indeed, suppose $\beta\ne0$ in the codifferent satisfies $| R_{i}\beta _{i}| \le \ell$ at all embeddings. Its trace is integral
and tends uniformly to zero, so it vanishes. For $A_{4}$ the conjugate corresponding to the smallest
$R_{i}$ is consequently at most $3\ell/R_{(2)}$ in absolute value. For $C_{4}$ the trace to $K$ lies in the fixed
codifferent of $K$ by transitivity of the trace pairing. It also vanishes, so the two values in each pair
are opposite. In both cases
\[
D_{L}^{- 1}\le | N_{L/\mathbb{Q}}\beta | \le 3\ell ^{4}/B_{G}(R),
\]
a contradiction. The box sides are $(q- 1)R_{i}$, so the dual criterion of Lemma~\ref{stmt:5.1} applies for each
fixed $q$.

Restrict to boxes with distinct indices, $\min _{i}R_{i}\ge \ell ^{2}$ and $H/\ell\le\prod_i R_i\le H/q^4$. Summing first
over fields satisfying \eqref{eq:5.5}, the count per unit volume is uniformly asymptotic to
\[
\frac{r_G\kappa}{2h_G(m_G+1)}\bigl(\log B_G(R)\bigr)^{m_G+1}\tag{5.6}\label{eq:5.6}
\]
by \eqref{eq:5.3}, with $\kappa=\kappa_{A_4}$ or $\kappa_{C_4,K}$. Here $\log B_{G}(R)\asymp \ell$, so the factor $\ell ^{8}$ in the cutoff does not affect
the equivalent.

For clarity, on the simplex $u_{i}\ge 0$, $\sum_i u_i=1$, write $\mathbb{E}$ for normalized uniform measure. At a point
of the box put $s=\sum_i\log(|x_i|/6)$ and $u_{i}=\log (| x_{i}| /6)/s$. Then $\log B_{G}(R)=s(1+g_{G}(u))+O_{q}(1)$,
with $s\sim \ell$ in the indicated range. The change of variables in \eqref{eq:5.4} gives uniform measure in $u$
at each $s$. Removing repeated indices, coordinates below $q\ell ^{2}$, and products below $q^{4}H/\ell$ costs
$o_{q}(H\ell ^{3})$ volume, by the index sum estimate above and \eqref{eq:5.4} (the small coordinates occupy strips
$u_i\ll_q(\log\ell)/s$). Hence integration of \eqref{eq:5.6}, using the same inner and outer bounds and then
$q\downarrow 1$, gives a lower limit after division by $H\ell^{m_G+4}$ of at least
\[
\frac{\kappa }{6}\mathbb{E}(1+g_{G}(u))^{m_{G}+1}.
\]

For $A_{4}$, $\mathrm{Pr}(g_{A_{4}}>v)=(1- 3v)^{3}$ for $0\le v\le 1/3$. Indeed, on each region with specified least
coordinate, subtract $v$ from the other three and rescale. Thus $\mathbb{E}g_{A_{4}}=1/12$, $\mathbb{E}g_{A_{4}}^{2}=1/90$ and
the multiplier is $53/45$. For $C_{4}$, $\mathbb{E}| u_{1}- u_{3}| =1/4$ because, conditional on the pair sum, the split
is uniform. Hence the multiplier is $3/2$. Summing the fixed-$K$ lower limits over finite sets of $K$
proves the global cyclic assertion.

For the matching upper limit fix $K$, write $D_K=|\operatorname{disc}K|$ and let $\tau$ generate $\operatorname{Gal}(L/K)$. In the imaginary cyclic case complex conjugation equals $\tau$, the unique involution. Fix the order in each pair over $K$ and bound their moduli by $(A,a),(B,b)$ with $A\ge a\ge1$, $B\ge b\ge1$. For a generator $\alpha$ put $y=\alpha-\tau\alpha$. The order $\mathcal O_K[\alpha]$ has basis $1,\alpha$ and relative discriminant $(y^2)$, divisible by the relative discriminant $\mathfrak d_{L/K}$ of the field. Taking one embedding from each pair gives
\[
 |y_1y_2|^2=|\mathrm N_{K/\Q}(y^2)|\ge\operatorname{Nm}(\mathfrak d_{L/K})
   =\frac{D_L}{D_K^2},\qquad |y_1y_2|\ge\frac{\sqrt{D_L}}{D_K}.
\]
Thus $D_L\le16D_K^2 A^2 B^2$. The same lower bound holds for differences of distinct $y$ since the difference of the generators lies outside $K$. Dividing the real or purely imaginary coordinates by $A,B$ gives separation $\gg(D_L/(D_K^2 A^2B^2))^{1/4}$ in a bounded rectangle. Packing gives $O(D_K AB/\sqrt{D_L})$ values. At fixed $y$ the differences lie in $\mathcal O_K$ with bounds $2a,2b$. Their nonzero norms have modulus at least one, giving $O(ab)$ choices by the same argument. Absorbing the fixed $D_K$, we obtain $O_K(ABab/\sqrt{D_L})$ per field and box.

The dyadic covering used in Proposition~\ref{stmt:5.2}, now summed up to $D_L\ll_K H^2$, shows the imaginary
contribution is $O_{K}(H\ell ^{2})$, and the real contribution with some $| x_{i}| \le q\ell ^{2}$ is $O_{K,q}(H\ell ^{3}\log \ell )$ (there
are $O_{q}(\log \ell )$ choices for the small scale). Products below $q^{4}H/\ell$ with all coordinates above $6$ and
boxes with repeated indices are negligible by the same bounds. For the remaining real boxes
$A^{2}B^{2}=q^{4}B_{C_{4}}(R)$ if the upper endpoints are used. The weight \eqref{eq:5.3} between $B_{C_{4}}(R)/\ell ^{8}$ and
$O_{K,q}(B_{C_{4}}(R))$ is uniformly $o_{K,q}(\ell )$. Thus the total beyond the cutoff is $o_{K,q}(H\ell ^{4})$ by the packing
bound. The outer box integral of \eqref{eq:5.6} now gives the same constant as $q\downarrow 1$.\hfill\ensuremath{\square}\par

\section{The cyclic quartic asymptotic}\label{sec:6}

Proposition~\ref{stmt:5.3} counts cyclic quartics with a fixed quadratic subfield. To sum these asymptotics
we prove
\[
\lim_{Z\to\infty}\limsup_{H\to\infty}\frac{\sum_{u\ge Z^2}N_{C_4,\mathbb Q(\sqrt u)}(H)}{H(\log H)^4}=0,\tag{6.1}\label{eq:6.1}
\]
where $u>1$ is squarefree. The representation of $u$ as a sum of two squares in \eqref{eq:6.3} also occurs in the classical description of cyclic quartic fields [\bibnumber{54}, Theorem~1]. A second Gaussian integer records generator data. We count directions in each variable and control the remaining multiplicity by short character sums and divisibility.

\subsection{Opposite pairs and a norm equation}\label{subsec:6.1}

Let $\sigma$ generate the cyclic group and write $\alpha _{j}=\sigma ^{j- 1}(\alpha _{1})$ for the roots. The quadratic subfield
$K$ fixed by $\sigma ^{2}$ is real, since complex conjugation, when nontrivial, is $\sigma ^{2}$. Write $K=\mathbb{Q}(\sqrt{u})$ with
$u>1$ squarefree, and set
\[
s_{1}=\alpha _{1}+\alpha _{3},\quad s_{2}=\alpha _{2}+\alpha _{4},\quad \eta _{1}=\alpha _{1}- \alpha _{3},\quad \eta _{2}=\alpha _{2}- \alpha _{4}.
\]

The numbers $s_{1},s_{2}$ are conjugate integers in $K$, as are $\eta _{1}^{2},\eta _{2}^{2}$. Since $\sigma (\eta _{1}\eta _{2})=- \eta _{1}\eta _{2}$, the
description of trace-zero integers in $K$ gives
\[
s_1-s_2=w\sqrt u,\qquad \eta_1^2-\eta_2^2=Q\sqrt u,\qquad \eta_1\eta_2=m\sqrt u,\qquad w,Q,m\in\mathbb Z,\quad m\ne0.
\]

The integer $\eta _{1}^{2}+\eta _{2}^{2}$ has square $u(Q^{2}+4m^{2})$, hence is divisible by $u$. Thus
\[
P=(\eta _{1}^{2}+\eta _{2}^{2})/u\in \mathbb{Z},\qquad Q^{2}+4m^{2}=uP^{2}.\tag{6.2}\label{eq:6.2}
\]

Both differences are real or both are purely imaginary, so $u| P| =| \eta _{1}| ^{2}+| \eta _{2}| ^{2}$. In particular $P\ne0$.
The data $(u,P,Q,w,a)$ recover the polynomial, since $s_{1}+s_{2}=- a$ and its two pairs of roots are
\[
(s_j\pm\eta_j)/2.
\]

Use $\mathcal{N}$ for the Gaussian norm. We may write
\[
Q+2mi=g\pi \beta ^{2},\quad \mathcal{N}\pi =u,\quad q=\mathcal{N}\beta ,\quad | P| =gq,\tag{6.3}\label{eq:6.3}
\]
where $g=\gcd (Q,2m)>0$, and $\pi ,\beta \in \mathbb{Z}[i]$ each have coprime coordinates. Indeed $g\mid P$ by
squarefreeness of $u$. After division by $g$ the Gaussian integer is primitive. It has no inert prime
factor, no pair of conjugate split prime factors, and at most one factor $1+i$. The factors of odd
multiplicity therefore contribute a product of norm $u$ by \eqref{eq:6.2}. Absorb the unit in this product
and take the square root of the remaining factors. In particular
\[
n=\operatorname{Im}(\pi\beta^2)=2m/g\ne0.
\]

\subsection{Sizes and directions}\label{subsec:6.2}

Put $c_{j}=\max (1,\min (| \alpha _{j}| ,| \alpha _{j+2}| ))$ for $j=1,2$. Choose signs $\epsilon _{j}$ such that $| s_{j}- \epsilon _{j}\eta _{j}| \le 2c_{j}$. We
group the polynomials in dyadic ranges $[X,2X)$, with scales as follows.
\[
\begin{array}{c|cccccc}\text{quantity}&\sqrt u&\max_j|\eta_j|&\max_j c_j&\min_j c_j&\max(\min_j c_j,\min_j|\eta_j|)&q\\ \text{scale}&R&E&k&l&D&B\end{array}
\]

In particular $1\le l\le \min (k,D)$. Write
\[
p=E/R,\quad G=p^{2}/B,\quad N=BD/p,\quad V=lkRpD.
\]

By \eqref{eq:6.2} and \eqref{eq:6.3},
\[
| P| \asymp p^{2},\quad g\asymp G,\quad | n| =\frac{2| \eta _{1}\eta _{2}| }{g\sqrt{u}}\ll N,\quad GN=pD.\tag{6.4}\label{eq:6.4}
\]

Thus $N,p,G\gg 1$. We have
\[
V\ll H\tag{6.5}\label{eq:6.5}
\]
by the Mahler measure bound. Indeed, the larger of the two quantities $\max (1,| \alpha _{i}| )$ in pair $j$ is at
least both $c_{j}$ and $| \eta _{j}| /2$, so the product of these larger quantities is $\gg ED$. There are $O(\log (2H))$ choices for each dyadic scale, since all the scales and their reciprocals are polynomially bounded in $H$. Indeed $R\ll E$ and $B\ll p^2$ by \eqref{eq:6.4}, while all the root moduli are $O(H)$ by the Mahler measure bound.

For given $(\pi ,\beta ,g)$, only a bounded number of sign choices remain for $P,\eta _{j},\epsilon _{j}$. We have
\[
| w\sqrt{u}- (\epsilon _{1}\eta _{1}- \epsilon _{2}\eta _{2})| \ll k.\tag{6.6}\label{eq:6.6}
\]

This gives $O(1+k/R)$ choices for $w$. For given $w$, the two formulas $a=w\sqrt{u}- 2s_{1}=- w\sqrt{u}- 2s_{2}$
give $O(l)$ choices for $a$. These estimates also apply to nonreal roots.

The number $T$ of possible Gaussian pairs $(\pi ,\beta )$ satisfies
\[
T\ll NR+J,\qquad J=\min (R^{2},B).\tag{6.7}\label{eq:6.7}
\]

In fact, writing $\psi =\arg\pi$, $\theta =\arg\beta$, we have $| \sin (\psi +2\theta )| \ll N/(RB)$. With either angle fixed
the other lies in a bounded number of arcs of length $O(N/(RB))$. Distinct primitive vectors with
lengths $\asymp X$ have angles separated by $\gg X^{-2}$, by the integral determinant bound and primitivity
on each ray. Summation first over $\beta$ gives $T\ll R^{2}(1+N/R)$, and summation first over $\pi$ gives
$T\ll B(1+NR/B)$. This proves \eqref{eq:6.7}.

\subsection{Two uniform estimates}\label{subsec:6.3}

\fixedlabel{stmt:6.1}{6.1}\textbf{Lemma 6.1.} \emph{The number} $T$ \emph{in} \eqref{eq:6.7} \emph{also satisfies}
\[
T\ll R^{2}\frac{N\log ^{2}(2+N)}{\sqrt{\log (2R)}}.\tag{6.8}\label{eq:6.8}
\]

\emph{Proof.} By the Landau--Ramanujan theorem [\bibnumber{71}] there are $O(R^{2}/\sqrt{\log (2R)})$ possibilities for $u=\mathcal{N}\pi$. Fix $u$ and $n$, and write $z=\mathrm{Re}(\pi \beta ^{2})$. Then
\[
z^{2}- uq^{2}=- n^{2},\qquad B\le q<2B.
\]

We can take $z\ge 0$ and allow both signs afterwards. The algebraic integer $z+q\sqrt{u}$ belongs to
$[B\sqrt{u},4B\sqrt{u}]$ and generates an ideal of norm $n^{2}$ in the quadratic field. There are at most $\tau (n^{2})$
such ideals by prime ideal factorization, where $\tau$ is the divisor function. For a given ideal two
distinct generators in this interval differ by a positive unit factor. Any real quadratic unit greater
than one is at least $(1+\sqrt{5})/2$, by its integral trace and norm. This leaves $O(1)$ generators per
ideal. For a given $z+in$ the condition $\mathcal{N}\pi =u$ squarefree forces the prime factors of $\pi$ to be exactly
those of odd multiplicity in $z+in$, up to associates. There are thus $O(1)$ pairs $(\pi ,\beta )$ per solution.
Finally for any fixed $C>0$ we have $\sum_{1\le j\le CN}\tau(j^2)\ll_C N\log^2(2+N)$, since $\tau(j^2)\le\sum_{abc=j}1$
for positive factors, as is seen on prime powers.\hfill\ensuremath{\square}\par

\fixedlabel{stmt:6.2}{6.2}\textbf{Lemma 6.2.} \emph{For} $q\ge 1$ \emph{with} $4\nmid q$\emph{, let} $\rho _{q}(r)$ \emph{count the square roots of} $r$ \emph{modulo} $q$\emph{. For every real}
\emph{interval} $I$,
\[
\sum_{r\in I\cap\mathbb Z}\rho_q(r)\ll|I|+\sqrt q.\tag{6.9}\label{eq:6.9}
\]

\emph{Moreover, if} $X\ge q^{8/25}$\emph{, then}
\[
\sum_{0<|r|\le X}\rho_q(r)\ll X.\tag{6.10}\label{eq:6.10}
\]

\emph{Proof.} If $2\mid q$, remove this factor by the Chinese remainder theorem. We may take $q$ odd. By subdivision and enlargement it suffices for \eqref{eq:6.9} to treat $|I|=\sqrt q$.
\par
Let $d^2$ be the largest square dividing $\gcd(r,q)$. Put $r=d^2s$, $h=q/d^2$, $v=\prod_{\ell^2\mid h}\ell$ over primes. Every root is divisible by $d$, and each root of $s$ modulo $h$ gives $d$ lifts. If $\ell\mid(s,v)$ then $\operatorname{ord}_\ell(s)=1$ by maximality of $d$, so no root exists modulo $\ell^2$. We may thus restrict to $(s,v)=1$, which also ensures the stated value of $d$. For $\ell^j\parallel h$ there are then $1+(\frac{s}{\ell})$ roots modulo $\ell^j$, since $\ell\mid s$ forces $j=1$. The contribution for each $d$ is
\[
d\sum_{\substack{s\in(I/d^2)\cap\mathbb Z\\(s,v)=1}}\ \sum_{t\mid\operatorname{rad}(h)}\chi_t(s),\qquad \chi_t(s)=\left(\frac{s}{t}\right),\qquad\chi_1=1,
\]
where $\operatorname{rad}(h)$ is the product of the distinct prime factors of $h$.

First take $d\le q^{1/32}$. Remove the coprimality by Möbius inversion. For each divisor $m\mid v$,
substitution $s=mj$ reduces the nonprincipal sums to a constant of modulus at most one times a
sum of $\chi _{t}$ on an interval of length at most $\sqrt{q}$. For squarefree odd $t>1$, $\chi_t$ is a primitive nonprincipal character modulo $t$, by the Chinese remainder theorem. The Burgess bound with parameter two [\bibnumber{58}, eq. (1)] bounds each sum by $O_{\varepsilon}(q^{1/4}t^{3/16+\varepsilon})$.
The total error, including the rounding errors from $t=1$, is $O_{\varepsilon}(q^{15/32+\varepsilon})$ by the divisor bound.
The principal main terms sum to at most
\[
\sqrt q\sum_{d^2\mid q}\frac1d\frac{\varphi(v)}{v}=\sqrt q.
\]

Indeed at $\ell ^{j}\Vert q$ the local sum is $(1-1/\ell)\sum_{i=0}^{\lfloor j/2\rfloor-1}\ell^{-i}+\ell^{-\lfloor j/2\rfloor}=1$.

For $q^{1/32}<d\le q^{3/8}$, the trivial estimate $d\tau (q)(1+\sqrt{q}/d^{2})$ per $d$ also sums to $O_{\varepsilon}(q^{15/32+\varepsilon})$. If
$d>q^{3/8}$ there is at most one possible $r$ in the interval over all such $d$. Indeed, two values would
differ by a multiple of $\gcd (d_{1}^{2},d_{2}^{2})\ge d_{1}^{2}d_{2}^{2}/q>\sqrt{q}$. For a single $r$ one has $\rho _{q}(r)\ll \sqrt{q}$. At an
odd prime power $\ell ^{j}$ the number of roots is at most $\max (\ell ^{\lfloor j/2\rfloor},2\ell ^{\lfloor (j- 1)/2\rfloor})$ by separating the zero
residue from the other valuations. Only $\ell =3$ can yield a factor larger than $\ell^{j/2}$. This proves \eqref{eq:6.9}
upon taking $\varepsilon <1/32$.

For \eqref{eq:6.10}, use the same formula on $0<| r| \le X$. Now $d^{2}\le X$. For $d>q^{1/1000}$, the trivial
estimate $O(\tau (q)X/d)$ per $d$ suffices because the zero value is excluded. For smaller $d$, the principal
terms again give $O(X)$ by the local identity, with rounding errors $O_{\varepsilon}(q^{1/1000+\varepsilon})$. Use Burgess's
bound with parameter four on the nonprincipal terms. This is allowed since $t$ is squarefree. After
Möbius inversion as above the total is
\[
\ll_{\varepsilon}q^{5/64+\varepsilon}\sum_{d^2\mid q}d(X/d^2)^{3/4}\ll_{\varepsilon} X^{3/4}q^{5/64+2\varepsilon}\ll X,
\]
for sufficiently small $\varepsilon$, since $5/64<2/25$. Here and above we used the divisor bound to absorb
the numbers of divisors occurring in the sums.\hfill\ensuremath{\square}\par

\subsection{Completions of a Gaussian pair}\label{subsec:6.4}

We detail the counts before summing over the boxes. Let $L=\log (2H)$. There are $O(lG(1+k/R))$
completions per pair, by \eqref{eq:6.6}. If $T\le C_{0}NR$ for a sufficiently large absolute $C_{0}$, the box contributes
\[
\ll lG(1+k/R)NR=V(1/k+1/R).\tag{6.11}\label{eq:6.11}
\]

In the remaining boxes, $C_{0}$ can be taken large enough that \eqref{eq:6.7} gives $T\ll J$ and $NR\ll J$.
We may also suppose $| n| /\sqrt{u}<1/4$, since otherwise $N\gg R$ by \eqref{eq:6.4}, and $J\le R^{2}\ll NR$. In
particular a fixed $\beta$ allows $O(1+NR/B)=O(1)$ choices for $\pi$. Put
\[
M(R,N)=\min \Biggl(\frac{1}{N},\frac{\log ^{2}(2+N)}{\sqrt{\log (2R)}}\Biggr).
\]

The bounds $T\ll R^{2}$ and \eqref{eq:6.8} give $T\ll R^{2}NM(R,N)$. If $k\ge R$ we therefore have
\[
\#\{\text{polynomials in the box}\}\ll lG(k/R)T\ll VM(R,N).\tag{6.12}\label{eq:6.12}
\]

Suppose now $k<R$. Squaring \eqref{eq:6.6} with error $O(kE+k^{2})=O(kE)$ gives
\[
|w|\ll p,\qquad |w^2-gt|\ll pk/R,\qquad t=\left|\operatorname{sgn}(P)q-\epsilon_1\epsilon_2 n/\sqrt u\right|.\tag{6.13}\label{eq:6.13}
\]

Indeed $(\epsilon _{1}\eta _{1}- \epsilon _{2}\eta _{2})^{2}/u=P- 2\epsilon _{1}\epsilon _{2}m/\sqrt{u}$, and taking its absolute value can only decrease its
distance to $w^{2}$. In particular $t\asymp B$ and $| t- q| \ll N/R$.

For fixed $\pi ,\beta$ and signs we count the choices of $(w,g)$ using $r=w^{2}- gq$. The integer $r$ satisfies
$w^{2}\equiv r\bmod q$ and determines $g$ once $w$ is given. Also $4\nmid q$ by primitivity of $\beta$.

\textbf{The range} $p>B$\textbf{.} Split the interval for $w$ into $O(p/B)$ blocks of $q$ consecutive integers, allowing
a final incomplete block. On each block the identity
\[
r=(1- q/t)w^{2}+(q/t)(w^{2}- gt)
\]
places $r$ in an interval of length $O(pN/R+pk/R)$. Indeed $w^{2}$ varies by $O(pB)$ there and
$| 1- q/t| \ll N/(RB)$. By \eqref{eq:6.9} the number of $(w,g)$ per pair is
\[
\ll \frac{p}{B}\biggl(\sqrt{B}+\frac{pN}{R}+\frac{pk}{R}\biggr)=\frac{p}{\sqrt{B}}+\frac{pD}{R}+\frac{p^{2}k}{BR}.
\]

Multiply by $O(lT)$. Using $T\ll J\le R\sqrt{B}$ for the first term, $T\ll R^{2}$ for the second and
$T\ll R^{2}NM(R,N)$ for the last gives an overall bound
\[
\ll V\biggl(\frac{1}{kD}+\frac{1}{k}+M(R,N)\biggr).\tag{6.14}\label{eq:6.14}
\]

\textbf{The range} $p\le B$\textbf{.} The triangle inequality and $GN=pD$ give
\[
| r| \le X=Cp(k+D)/R
\]
with a sufficiently large absolute constant $C$. If $r=0$, then $w\ne0$ and $w$ is divisible by
$\prod_{\ell^j\parallel q}\ell^{\lceil j/2\rceil}\ge\sqrt q$. This gives $O(p/\sqrt{B})$ choices per pair and $O(V/(kD))$ in total. For $r\ne0$ we
may suppose $X\ge 1$. If $X\ge (2B)^{8/25}$, \eqref{eq:6.10} bounds the choices per pair by $O(X)$ since $| w| \ll B$.
This contributes
\[
\ll lR^{2}X\ll V(1/k+1/D).\tag{6.15}\label{eq:6.15}
\]

Finally let $1\le X<(2B)^{8/25}$. Count $(w,r)$ first, at cost $O(pX)$. The nonzero integer $w^{2}- r=gq$
has size $O(B^{2})$. It has $O_{\varepsilon}(B^{\varepsilon})$ possible positive divisors $q$, each allowing $O_{\varepsilon}(B^{\varepsilon})$ Gaussian integers $\beta$ by unique factorization. Each $\beta$ allows $O(1)$ choices for $\pi$ as observed above, and $g$ is determined.
With $\varepsilon$ rescaled, the total is at most
\[
O_\varepsilon(lpXB^\varepsilon)\ll_\varepsilon VB^\varepsilon\frac{p(k+D)}{R^2kD}.
\]

By the reduction after \eqref{eq:6.11}, $NR\ll J\le R^2$, so $BD/p=N\ll R$. Combining this with $p(k+D)\ll RB^{8/25}$ gives $R^2\gg B^{17/25}D(k+D)$, hence $R\gg B^{17/50}$. The last bound is therefore
\[
 \ll_\eps VB^\eps\frac{B^{8/25}}{RkD}\ll_\eps V\frac{B^{-1/50+\eps}}{kD}.\tag{6.16}\label{eq:6.16}
\]
The saving comes from $17/50-8/25=1/50$, which requires a bound below length $q^{1/3}$.

\subsection{Summation and conclusion}\label{subsec:6.5}

Sum over $R\ge Z/2$ as required in \eqref{eq:6.1}. The six dyadic parameters can be taken to be $R,p,k,l,D,B$.
For fixed $R,k,l,D,B$ the sum of $V=lkRpD$ over $p$ with $V\ll H$ is $O(H)$ by a geometric series.
After this summation, a factor $1/k$ or $1/D$ saves two logarithms because $1\le l\le \min (k,D)$. For
example, $\sum_k\sum_{l\le k}1/k\ll1$ with both sums dyadic. Thus the terms containing $1/k$, $1/D$ or $1/(kD)$
in \eqref{eq:6.11}--\eqref{eq:6.16} cost $O(HL^{3})$, taking $\varepsilon <1/50$. The term $V/R$ costs $O(HL^{4}/Z)$.

For the remaining terms, fix $R,p,k,l,D$ and sum over $B$ first. Then $N=BD/p\gg 1$ runs
through a geometric progression, and
\[
\sup_{R\ge Z/2}\ \sum_{B:\,BD/p\gg1}M(R,BD/p)=o_{Z\to\infty}(1)
\]
uniformly in the other parameters. Indeed $1/N$ sums geometrically above any fixed threshold, and
below the threshold the other bound tends uniformly to zero. Summing $V$ over the remaining five
scales costs $O(HL^{4})$. This proves \eqref{eq:6.1}.

Apply Proposition~\ref{stmt:5.3} to the finitely many occurring subfields $\mathbb{Q}(\sqrt{u})$ with $u<Z^{2}$. Letting $Z$ tend to
infinity and using $\sum_K\kappa_{C_4,K}=\kappa_{C_4}$ proves
\[
N_{C_4}(H)\sim\frac{\kappa_{C_4}}4 H(\log H)^4,
\]
as claimed in Theorem~\ref{thm:3}.

\section{The regular Klein four group}\label{sec:7}

We prove the unconditional assertions of Theorem~\ref{thm:5}. Throughout this section the action is transitive.
We call a quartic \emph{decomposable} if it is a composition of two quadratics over $\mathbb{Q}$. Equivalently its
translate $f(X- a/4)$ is even, as one sees by completing the square in the inner quadratic. Thus the criterion for decomposability is
\[
 T_0=a^3-4ab+8c=0.
\]
We first count this locus to two terms. For $T_0\ne0$ we factor three translation invariants and count pairs of nearby fractions by spacing in both directions. The smaller roots of the cubic resolvent narrow the ranges of the factors. A quadratic exponential sum and a divisibility condition give a power saving in the remaining ranges.

\subsection{The decomposable locus}\label{subsec:7.1}

Write $y_{+}=\max (y,0)$, $G(y)=\frac{2}{3}((y+16)_{+}^{3/2}- (y- 16)_{+}^{3/2})$, and put $\rho _{t}=1/4$ for even $t$ and $1/8$
for odd $t$. Our constants are
\[
\begin{aligned}c_0&=2+2\sum_{t\ge1}\rho_t\frac{G(4t)-G(-4t)}{4t^2},\\ c_1&=3\int_0^\infty\frac{\sqrt{x^3+4}-\sqrt{(x^3-4)_+}-2}{x^{3/2}}\,dx.\end{aligned}\tag{7.1}\label{eq:7.1}
\]

The series and the integral converge absolutely. Substitution of $G$ gives the series in Section~\ref{subsec:1.3}.
For its numerical evaluation one can subtract $32\rho_t t^{-3/2}$ from the summand including the outer
factor two, and sum this subtraction by $\zeta (3/2)$. The remaining summand is $O(t^{- 7/2})$ by the
binomial expansion.

To evaluate $c_{1}$, set $t=x^{3}/4$ in the integral and integrate by parts. The boundary terms vanish
since the numerator in \eqref{eq:7.1} is $O(x^{3})$ at zero and bounded at infinity. Translating the variable by
one in the term supported on $t>1$ gives
\[
c_1=3\cdot2^{2/3}\lim_{R\to\infty}\bigl(I_{5/6}(R)-I_{1/2}(R)\bigr),\qquad I_a(R)=\int_0^R t^{a-1}(1+t)^{1/3-a}\,dt.
\]

The shift of one at the upper endpoint costs $O(R^{- 2/3})$. Differentiate $t^a(1+t)^{1/3-a}$ and integrate
to get
\[
I_{a}(R)=3R^{1/3}+(1- 3a)\mathrm{B}(a,2/3)+o(1),
\]
where $\mathrm{B}$ is Euler's beta function. The reflection and duplication formulas for $\Gamma$ give, respectively,
$\mathrm{B}(5/6,2/3)=\frac{2}{3}\mathrm{B}(1/2,2/3)$ and $2^{- 1/3}\mathrm{B}(1/2,2/3)=\mathrm{B}(2/3,2/3)$. Thus $c_{1}=- 3\mathrm{B}(2/3,2/3)=-9\Gamma(2/3)^2/\Gamma(1/3)<0$.

\fixedlabel{stmt:7.1}{7.1}\textbf{Proposition 7.1.} \emph{The decomposable part of the regular Klein four count is}
\[
c_{0}H^{3/2}+c_{1}H^{4/3}+O_{\varepsilon}(H^{1+\varepsilon}).
\]

\emph{Proof.} Since $T_0=0$ forces $a$ even, there is a unique expression
\[
f=(X^{2}+tX)^{2}- b^{\prime}(X^{2}+tX)+d,\quad a=2t,\quad b=t^{2}- b^{\prime},\quad c=- tb^{\prime},
\]
with $t,b^{\prime},d$ integral. Put $s=t^{2}+2b^{\prime}$ and $\Delta_0 =b^{\prime 2}- 4d$. The roots are $(- t\pm \sqrt{s\pm 2\sqrt{\Delta_0 }})/2$ with
independent signs. For an irreducible polynomial we need $\Delta_0$ nonsquare. The product of the two
inner radicands is
\[
s^{2}- 4\Delta_0 =t^{4}+4t^{2}b^{\prime}+16d.\tag{7.2}\label{eq:7.2}
\]

The group of the irreducible polynomial is the regular Klein group exactly when \eqref{eq:7.2} is a square
$n^{2}$ in $\mathbb{Z}$. Indeed the group preserves the partition into the two pairs with equal inner radicand. Its
action on the product of the two square roots is by the sign character, since interchanging the
pairs is even. The even subgroup of the partition stabilizer is the regular Klein group and has no
proper transitive subgroup.

First count all $n>0$ with \eqref{eq:7.2} equal to $n^{2}$ in the given height range. The cost of dropping
irreducibility is $O_{\varepsilon}(H^{1+\varepsilon})$, as follows. We have $| t| \le \sqrt{H}+O(1)$ from $| b^{\prime}| \le H/\max (1,| t| )$ and
$| t^{2}- b^{\prime}| \le H$. Hence there are $O(H\log (2H))$ pairs $(t,b^{\prime})$. If $\Delta_0 =h^{2}$ then $n^{2}+4h^{2}=s^{2}$, giving
$O_{\varepsilon}(H^{\varepsilon})$ choices for each pair by the sum of two squares divisor bound (none for $s=0$). Otherwise reducibility requires $s+2\sqrt{\Delta_0 }$ to be a square in $\mathbb{Q}(\sqrt{\Delta_0 })$, since a root already generates a field
containing $\sqrt{\Delta_0 }$. Taking the trace and norm of its square root shows that $(s\pm n)/2=m^{2}$ for some
rational $m$ and one choice of sign. The denominator of a rational square is a square, so $m$ is
integral. Consequently
\[
4d=(b^{\prime}- m^{2}- tm)(b^{\prime}- m^{2}+tm).
\]

For $dtm\ne0$, fix $d$, factor $4d$, and then factor the half-difference $tm$ of the factors. This gives
$O_{\varepsilon}(H^{1+\varepsilon})$ possibilities in all by the divisor bound, since the parameters are polynomially bounded.
If $m=0$ then $\Delta_0 =0$. For $t=0$ there are $O(H)$ possibilities since $| b^{\prime}- m^{2}| \le 2\sqrt{H}$ and $| m| \ll \sqrt{H}$.
For $d=0$ the original pair $(t,b^{\prime})$ determines the polynomial.

For fixed $t,b^{\prime}$, the length of the interval of possible positive $n$ is $\sqrt{H}G^{\prime}((t^{4}+4t^{2}b^{\prime})/H)$. Integrality
of $d$ requires $n^{2}\equiv t^{4}+4t^{2}b^{\prime}(\bmod 16)$. For even $t$ the density is $1/4$. For odd $t$ the density is
$1/4$ if $b^{\prime}$ is even and zero otherwise. Each residue count costs $O(1)$ in error. Summing over $b^{\prime}$
and replacing the sum by the integral with density $\rho _{t}$ costs $O(\sqrt{H})$ per $t$, since $G^{\prime}$ is bounded
and increases and then decreases on its support. Here we integrate over $| b^{\prime}| \le H/\max (1,| t| )$ and $|t^2-b'|\le H$.

For $t=0$ the resulting main term is $2H^{3/2}$. By symmetry take $t\ge 1$ and double. We may drop
$| t^{2}- b^{\prime}| \le H$ and extend the integrals to all positive $t$ with total error $O(H)$. Indeed at $t=1$ the
discarded length in $b^{\prime}$ is at most one, and for $2\le t\le \sqrt{H}- 2$ the condition is automatic for large
$H$. For $t\ge \sqrt{H}- 2$ the full integral is $O(H^{2}/t^{3})$, by $G'(y)\ll y^{-1/2}$ for $y\ge 32$. Thus up to the
stated error the count is
\[
H^{3/2}\left(2+2\sum_{t\ge1}\rho_t F_t(t^4/H)\right),\qquad F_t(v)=\frac{G(v+4t)-G(v-4t)}{4t^2}.
\]

Replacing $F_{t}(t^{4}/H)$ by $F_{t}(0)$ gives the first term in the proposition. We compute the difference.

Write $G(y)=32\sqrt{y_{+}}+E(y)$. Taylor expansion gives $E(y)\ll(1+|y|)^{-3/2}$ and $E'(y)\ll y^{-5/2}$
for $y\ge 32$ (the first estimate holds on the whole line). Put $L=H^{1/3}$. In the difference of the two
series, the contribution from $E$ before multiplication by $H^{3/2}$ is $O(L^{- 2})$. For $t\le L$, the negative
arguments are at most $- 3t$, so $E$ there vanishes except for bounded $t$. The positive arguments
give $O(H^{-1}\sum_{t\le L}t^{-1/2})$ by the derivative estimate, allowing $O(H^{- 1})$ for bounded $t$ since the
arguments stay away from zero. For $t>L$, the only term needing care is $E(t^{4}/H- 4t)$. Here
$| t^{4}/H- 4t| \gg | t- 4^{1/3}L|$, and summation with the weight $t^{-2}$ gives $O(L^{- 2})$ as asserted.

The remaining difference, including the factor $H^{3/2}$, is
\[
16H^{3/2}L^{-3/2}\sum_{t\ge1}\rho_t h(t/L),\qquad h(x)=x^{-3/2}\bigl(\sqrt{x^3+4}-\sqrt{(x^3-4)_+}-2\bigr).
\]

This function has bounded variation. Its derivative is integrable at zero and infinity, with only an
inverse square root singularity at $4^{1/3}$. The Riemann sum on the two parity classes is therefore
$\tfrac3{16}L\int_0^\infty h(x)\,dx+O(1)$. This gives precisely the second term and completes the proof.\hfill\ensuremath{\square}\par

\subsection{The nondecomposable locus}\label{subsec:7.2}

\fixedlabel{stmt:7.2}{7.2}\textbf{Proposition 7.2.} \emph{The nondecomposable part of the regular Klein four count is} $O(H^{4/3- \delta})$ \emph{with} $\delta=10^{-4}$.

Let the roots be $\alpha _{i}$. Write $x_{1}=\alpha _{1}\alpha _{2}+\alpha _{3}\alpha _{4}$ and define $x_{2},x_{3}$ by the other pairings. They are
distinct integers, since the regular Klein group fixes them and a difference is a product of two root differences. Write $e_{j}$ for the elementary symmetric functions. Direct expansion gives
\[
e_{1}(x)=b,\qquad e_{2}(x)=ac- 4d,\qquad e_{3}(x)=a^{2}d- 4bd+c^{2}.\tag{7.3}\label{eq:7.3}
\]

Put $D_i=a^2-4b+4x_i$. These are distinct nonzero integers satisfying
\[
 \sum_i D_i=3a^2-8b,\qquad D_1D_2D_3=T_0^2.\tag{7.4}\label{eq:7.4}
\]
For example $D_1=(\alpha_1+\alpha_2-\alpha_3-\alpha_4)^2$. Thus the unordered triple $D_i$ and $T_0$ are invariant under translation. Together with $a$ they determine $f$, by recovering $b,c,x_i,d$ in that order from \eqref{eq:7.4}, the definition of $T_0$, and \eqref{eq:7.3}. Hence quartics with given $(D_1,D_2,D_3,T_0)$ have the form $F(X+a/4)$ for a common depressed quartic $F$.
\par
Arrange the four $\max(1,|\alpha_i|)$ in descending dyadic ranges of sizes $A\ge B\ge C\ge D\ge1$. Their product is the Mahler measure, so $ABCD\ll H$ by Jensen's formula and the mean-square bound on the unit circle. For fixed $(D_1,D_2,D_3,T_0)$ there are $O(D)$ possible $a$, since a root of $F$ lies within $2D$ of $a/4$. We use
\[
|D_i|\ll A^2,\quad |D_i-D_j|\ll AB,\quad |D_i-D_j|\ll AC\quad\text{for at least one pair}.\tag{7.5}\label{eq:7.5}
\]

Indeed, of the three $x_{i}$ at most one contains the product of the two largest roots in modulus.

Factor uniquely as
\[
D_{i}=\pm g_{ij}g_{ik}m_{i}^{2},\qquad\{ i,j,k\} =\{ 1,2,3\} ,\tag{7.6}\label{eq:7.6}
\]
where the $g_{ij}=g_{ji}$ are positive, squarefree and pairwise coprime, and $m_{i}\ge 1$. This uses the fact
that each prime occurs in an even number of squarefree parts by \eqref{eq:7.4}. In particular $g_{ij}\mid D_{i}- D_{j}$.
Use dyadic ranges for the six variables and for $| D_{i}|$, and write $m_{i}\asymp M_{i}$, $| D_{i}| \asymp S_{i}$. The trivial
count for the number $Q$ of six-tuples in a box is
\[
Q\ll (S_{1}S_{2}S_{3})^{1/2},\tag{7.7}\label{eq:7.7}
\]
by multiplying the six sizes. The signs and the choice of $T_0$ cost only a bounded factor.

\fixedlabel{stmt:7.3}{7.3}\textbf{Lemma 7.3} (Spacing in both directions)\textbf{.} \emph{For positive integers} $x\asymp X,y\asymp Y,u\asymp U,v\asymp V$ \emph{with}
$(x,y)=1$ \emph{and} $XU^{2}\asymp YV^{2}$\emph{, the number satisfying} $| xu^{2}- yv^{2}| \le K$ \emph{is}
\[
\ll XKU/V+\sqrt{XYUV}.
\]

\emph{Proof.} Fix $d=(u,v)$. The reduced fractions $u/v$ are distinct and spaced by $\gg d^{2}/V^{2}$, so their
squares are spaced by $\gg Ud^{2}/V^{3}$. The fractions $y/x$ are distinct and spaced by $\gg 1/X^{2}$. The
two values must be within $O(K/(XV^{2}))$ of one another. Fixing the first or the second value,
respectively, gives the bounds
\[
\frac{UV}{d^{2}}\biggl(1+\frac{KX}{V^{2}}\biggr),\qquad XY\biggl(1+\frac{KV}{XUd^{2}}\biggr)
\]
up to constants. The terms containing $K$ are comparable. Sum the smaller of the other terms
over $d$ using $\sum_{d\ge1}\min(P/d^2,Q)\ll\sqrt{PQ}$.\hfill\ensuremath{\square}\par

\fixedlabel{stmt:7.4}{7.4}\textbf{Lemma 7.4} (Near a quadratic graph)\textbf{.} \emph{Let} $Z\ge 1$, $\beta >0$, $\beta Z^{2}\gg 1$ \emph{and} $\Delta \ge 0$\emph{. The number of}
\emph{integer pairs} $(n,m)$ \emph{satisfying} $Z\le n<2Z$, $| m- \beta n^{2}| \le \Delta$ \emph{is}
\[
\ll Z\bigl(\Delta +\beta ^{1/3}\bigr)\log (2Z).
\]

\emph{Proof.} The trivial count suffices if $\Delta \ge 1/4$ or $\beta \ge 1/64$. Otherwise write $e(t)=\exp (2\pi it)$ and
$S(\lambda)=\sum_{Z\le n<2Z}e(\lambda n^2)$. For $0<\lambda \le 1/16$ we have
\[
| S(\lambda )| \ll Z\sqrt{\lambda }+1/(Z\lambda ).
\]

To see this, consider consecutive phase differences $(2n+1)\lambda$. On any block where they lie in
$[k+\delta ,k+1- \delta ]$ for a fixed integer $k$ and $0<\delta \le 1/2$, the sum is $O(1/\delta )$. Indeed, writing
$z_{n}=e(\lambda n^{2})$, sum $z_{n}=(z_{n+1}- z_{n})/(e((2n+1)\lambda )- 1)$ by parts. The reciprocal denominator has
supremum and total variation $O(1/\delta )$ on this block by the cotangent formula. If $Z\lambda <1/16$ the
differences lie between $Z\lambda$ and $1/2$, giving the second term. Otherwise they span $O(Z\lambda )$ unit
intervals. In each, at most $O(1/\sqrt{\lambda })$ indices have a difference within $\sqrt{\lambda }$ of an integer. Applying
the block bound with $\delta =\sqrt{\lambda }$ to the rest gives the first term.

Let $J=\lfloor \min (\beta ^{- 1/3},1/(2\Delta ))\rfloor$, omitting the second entry for $\Delta =0$. There is at most one $m$
for each $n$. Since $J^{-2}\bigl|\sum_{j=0}^{J-1}e(jt)\bigr|^2\gg1$ for $\Vert t\Vert _{\mathbb{R}/\mathbb{Z}}\le 1/(2J)$, expanding this square at $t=\beta n^{2}$
bounds the count by a constant times
\[
\frac ZJ+\frac1J\sum_{h=1}^{J-1}|S(h\beta)|\ll\frac ZJ+Z\sqrt{J\beta}+\frac{\log(2J)}{JZ\beta}.
\]

Here $h\beta \le \beta ^{2/3}\le 1/16$, $1/J\ll \beta ^{1/3}+\Delta$ and $J\ll Z^{2/3}$. As $\beta Z^{2}\gg 1$ this gives the assertion.\hfill\ensuremath{\square}\par

\fixedlabel{stmt:7.5}{7.5}\textbf{Lemma 7.5} (A short difference)\textbf{.} \emph{Suppose, along a sequence} $A\to \infty$\emph{, that}
\[
XY=A^{2/3+o(1)},\quad UV=A^{2/3+o(1)},\quad XU^{2}=A^{1+o(1)},\quad YV^{2}=A^{1+o(1)},\quad \max (U,V)\le A^{1/2+o(1)}.
\]

\emph{For positive integers} $x\asymp X,y\asymp Y,u\asymp U,v\asymp V$ \emph{with} $(x,y)=1$ \emph{and} $0<|xu^2-yv^2|\le A^{o(1)}$,
\emph{the number of quadruples is at most} $A^{19/30+o(1)}$.

\emph{Proof.} We use the determinant method [\bibnumber{60}, \bibnumber{86}]. In an occupied box the small difference gives $XU^2\asymp YV^2$. Put $s=uV/(vU)$ and $t=yV^2/(xU^2)$. Then
$s\asymp 1$ and $|t-s^2|\le A^{-1+o(1)}$. Each value of $s$ corresponds to at most $A^{o(1)}$ pairs $(u,v)$, as
$\gcd (u,v)^{2}$ divides the nonzero difference. Distinct $s$ are spaced by $\gg 1/(UV)$ and distinct $t$ by
$\gg V^2/(X^2U^2)=A^{-2/3+o(1)}$. Thus fixing either ratio allows at most $A^{o(1)}$ quadruples.

Let $P=\lceil A^{3/5}\rceil$ and split $s$ into intervals $[j/P,(j+1)/P)$. Within one interval all rows
$(1,s,t,st)$ have rank at most three. Indeed, in any four-row determinant we can use columns
$(1,b,c,b(t- (j/P)^{2}))$ with $b=s- j/P$ and $c=t- 2(j/P)s+(j/P)^{2}=b^{2}+O(A^{- 1+o(1)})$,
without changing the determinant. The last column is $O(P^{- 2})$, so the determinant has size at
most $A^{-14/5+o(1)}$. On the other hand a nonzero determinant has modulus $\gg (V/U)^{6}/(XV)^{4}=
A^{-8/3+o(1)}$, by clearing row denominators $xv$ after removing column scales.

Consequently there is a nonzero integral relation $xL(u,v)=yM(u,v)$ on the interval, where
$L,M$ are linear forms with coefficients bounded by a fixed power of $A$. This follows by taking
minors of the integer rows $(xv,xu,yv,yu)$. If the forms are dependent, either $s$ or $t$ is fixed on
each of at most two pieces, which suffices. Otherwise $(x,y)=(M(u,v),L(u,v))/d$ with a signed
integer $d$ dividing $\gcd (u,v)\det (M,L)$. Since $\gcd(u,v)\le A^{o(1)}$ and the nonzero determinant is fixed on the interval, the divisor bound allows only $A^{o(1)}$ values of $d$. The nonzero binary cubic
\[
F(u,v)=M(u,v)u^{2}- L(u,v)v^{2}=d(xu^{2}- yv^{2})
\]
therefore takes only $A^{o(1)}$ values among our solutions.

For each occupied interval let $1/W_{j}$ be the shortest nonzero length in $\mathbb{Z}^{2}$ for the norm
\[
\|(a,b)\|_j=\max\left(\frac PU\left|a-\frac{jU}{PV}b\right|,\frac{|b|}V\right).
\]

All counted $(u,v)$ have bounded norm. A shortest vector $w$ is primitive, and $W_{j}\gg \sqrt{UV/P}$ by
Minkowski's theorem. The determinant of $w$ with $(u,v)$ is an integer of modulus $O(UV/(PW_{j}))=
O(W_{j})$, by applying the linear map in the norm. Thus there are $O(W_{j})$ lines parallel to $w$ to
consider. Each contains $O(W_{j})$ lattice points of bounded norm by spacing. For each prescribed
value of $F$, a line contributes at most three points unless the restriction is constant. There are at
most three such exceptional lines for this value, since the equation has degree three. This proves a
bound $A^{o(1)}W_{j}$ on an interval.

Finally, if $W_{j}\ge T\ge 1$, there exist integers $a,b$ with $1\le b\le V/T$ and $| a- jUb/(PV)| \le U/(PT)$,
since $P$ is much larger than $U,V$ and we may change signs. As $j\asymp P$, we have $a\asymp Ub/V>0$.
For each $a,b$ the number of $j$ is $O(1+V/(bT))$. Hence
\[
\#\{j:W_j\ge T\}\ll\sum_{1\le b\le V/T}\frac{Ub}V\left(1+\frac V{bT}\right)\ll UV/T^2.
\]

Combining this with $O(P)$ intervals and summing dyadically yields $\sum_j W_j\ll\sqrt{PUV}=A^{19/30+o(1)}$,
as desired.\hfill\ensuremath{\square}\par

\emph{Proof of Proposition~\ref{stmt:7.2}.} Take $\delta=10^{-4}$. See Appendix~\ref{app:D} for a table of the cases. If the assertion fails, arbitrarily large $H$ admit boxes with $QD\ge H^{4/3-\delta-o(1)}$, since there are only logarithmically many choices per scale and each tuple accounts for $O(D)$ polynomials. Pass to a sequence on which the logarithms of all size parameters divided by $\log H$ converge. They are bounded since each parameter lies between one and a fixed power of $H$.

Write $P=AB$. We first check that
\[
Q\ll P^{4/3}C\log (2H).\tag{7.8}\label{eq:7.8}
\]

\emph{Comparable largest roots.} Suppose $A\le 20B$. Then $S_{i}\ll P$. Choose a pair, say $(2,3)$, with
$| D_{2}- D_{3}| \ll AC$. Since $g_{23}\ll AC$ we have $g_{12}m_{2}^{2}\gg S_{2}/(AC)$. If $S_{2}\ge AC$, one of $g_{12},m_{2}$ has
dyadic size $Y\gg(S_2/(AC))^{1/3}$. Fix all other variables. The difference condition confines this
variable to an interval of length $O(YAC/S_{2})$ by linearity or the difference of squares. Thus \eqref{eq:7.7}
gains a factor $O((AC/S_{2})^{1/3})$, which holds trivially also when $S_{2}<AC$. Hence
\[
Q\ll (S_{1}S_{2}S_{3})^{1/2}(AC/S_{2})^{1/3}\ll P^{4/3}C^{1/3},
\]
where we used $A\ll \sqrt{P}$.

\emph{A dominant root.} Suppose $A>20B$. Relabel so that $M_{1}\le M_{2}\le M_{3}$ and put $M=\sqrt{M_{1}M_{2}}$,
$Z=M_{3}$. Each $D_{i}$ has modulus comparable to $A^{2}$, by its expression as the square of a signed root
sum. The dominant root is real by conjugation and has modulus at least $A$ while the others have
sum of moduli at most $6B$. Every signed sum has nonzero real part and real square, so $D_{i}>0$.
Thus
\[
g_{ij}\asymp G_{ij}:=\frac{AM_{k}}{M_{i}M_{j}},\qquad M\le Z\ll A.\tag{7.9}\label{eq:7.9}
\]

Split according to the distinguished pair in \eqref{eq:7.5}. There are $U,V$ with $\{ U,V\} =\{ B,C\}$, counted
with multiplicity, such that
\[
| D_{1}- D_{2}| \ll AU,\qquad\min (| D_{1}- D_{3}| ,| D_{2}- D_{3}| )\ll AV.
\]

We may specify the pair in the second bound as well. Since $g_{12}\ll AU$ we have $Z\ll UM^{2}$.
Apply Lemma~\ref{stmt:7.3} to $(x,y,u,v)=(g_{13},g_{23},m_{1},m_{2})$ with $K\asymp AU/G_{12}=UM^{2}/Z$. The number
of four-tuples is
\[
\ll \frac{A}{Z}\Biggl(\frac{UM^{2}}{Z}+M\Biggr).\tag{7.10}\label{eq:7.10}
\]

There is a useful second estimate here. In the proof of Lemma~\ref{stmt:7.3}, $d^{2}$ divides $k=g_{13}m_1^2-g_{23}m_2^2\ne0$
and $| k| \le K$, so $d\le \sqrt{K}$. Summing the second spacing estimate alone therefore gives
\[
\ll \frac{AUM^{2}}{Z^{2}}+\frac{A^{2}}{Z^{2}}\sqrt{K}\ll \frac{A^{2}UM^{2}}{Z^{3}}\tag{7.11}\label{eq:7.11}
\]
four-tuples. Here $G_{13}G_{23}=A^{2}/Z^{2}$, $Z\ll A$, and $K\ge 1$ in a nonempty box.

For each four-tuple, suppose the second pair is $(1,3)$, interchanging $1,2$ if necessary. This preserves \eqref{eq:7.10}--\eqref{eq:7.11} and the inequalities $M_1,M_2\le Z$. The condition $| D_{1}- D_{3}| \ll AV$ gives
\[
\left|g_{12}-\beta m_3^2\right|\ll\frac{VZ}{M^2},\qquad\beta=\frac{g_{23}}{m_1^2}\asymp\frac{A}{ZM^2},\tag{7.12}\label{eq:7.12}
\]
since $D_1-D_3=g_{13}(g_{12}m_1^2-g_{23}m_3^2)$ and $g_{13}m_{1}^{2}\asymp AM^{2}/Z$. Note that $\beta Z^{2}\asymp G_{12}\gg 1$.

If $Z/M\le P^{1/3}$, multiply \eqref{eq:7.10} by the bound from Lemma~\ref{stmt:7.4} applied to \eqref{eq:7.12}. This yields
\[
\begin{aligned}\frac{Q}{\log(2Z)}&\ll A\left(\frac{UM^2}Z+M\right)\left(\frac{VZ}{M^2}+\left(\frac A{ZM^2}\right)^{1/3}\right)\\ &\ll AUV+AV\frac ZM+A^{4/3}U\ll P^{4/3}C.\end{aligned}
\]

For the second inequality we used $M\le Z$, and for the last one $UV=BC$ and $U,V\le B$.

If $Z/M>P^{1/3}$, then $Z\ll UM^{2}$ forces $Z\gg P^{2/3}/U$. For each $m_{3}$, \eqref{eq:7.12} gives $O(1+VZ/M^{2})$
choices of $g_{12}$. Using \eqref{eq:7.11} now gives
\[
Q\ll A^{2}U\Biggl(\frac{M^{2}}{Z^{2}}+\frac{V}{Z}\Biggr)\ll A^{2}U(1+UV)P^{- 2/3}\ll P^{4/3}C.
\]

This proves \eqref{eq:7.8}. Write $a,b,c,d,p,q$ for the limiting exponents of $A,B,C,D,P,Q$ to base $H$.
Thus $q+d\ge 4/3- \delta$ and $p+c+d\le 1$. Since $q\le 4p/3+c$, we have
\[
p\ge 1- 3\delta,\qquad c+d\le 3\delta,\qquad q\ge 4/3- 4\delta .
\]

An upper bound on an exponent means a bound on the upper limit, so factors $H^{o(1)}$ disappear.
When a new positive scale occurs we can pass to a further subsequence on which its exponent
exists. We also fix all signs and orderings this way. Write $\mu _{i},s_{i},h_{ij}$ for the exponents of $M_{i},S_{i}$
and the dyadic scale of $g_{ij}$, and put $m=(\mu _{1}+\mu _{2})/2$, $z=\mu _{3}$.

\emph{Excluding comparable roots.} Suppose $A\le 20B$. Then $a=b\le 1/2$ and $s_{i}\le 1$. Relabel so
$| D_{1}- D_{2}| \ll AC$. If $\max (s_{1},s_{2})\le a+c$, \eqref{eq:7.7} gives $q\le a+c+s_{3}/2\le 1+3\delta$. Otherwise $D_{1},D_{2}$
have the same sign and comparable sizes, so $s_{1}=s_{2}$. Apply Lemma~\ref{stmt:7.3} as in \eqref{eq:7.10}, without
ordering the $M_{i}$, with difference bound of exponent $a+c- h_{12}$. As $h_{13}+\mu _{1}- \mu _{2}=s_{3}/2- z$,
allowing $g_{12},m_{3}$ to vary freely gives
\[
q\le s_{3}/2+\max (a+c,h_{12}+m).
\]

But $h_{12}\le a+c$ and $h_{12}+2m=s_{1}- s_{3}/2+z$, so the second alternative gives $q\le s_{3}/4+(a+c+
s_{1}+z)/2\le 5/4+3\delta /2$ since $z\le a$. This is impossible.

\emph{Two possibilities for a dominant root.} Return to $A>20B$ with $M_{1}\le M_{2}\le M_{3}$. Write $u,v,r$ for
the exponents of $U,V,R=Z/M$, so $u+v=b+c$ and $r=z- m$. Keeping the powers of $R$ in the
graph estimate gives
\[
Q/\log (2Z)\ll AUV+AVR+A^{4/3}\bigl(UR^{- 4/3}+R^{- 1/3}\bigr).\tag{7.13}\label{eq:7.13}
\]

The estimate from \eqref{eq:7.11} gives, as $Z\ll UM^{2}$,
\[
Q\ll A^{2}U\bigl(R^{- 2}+V/Z\bigr)\ll A^{2}U(1+UV)R^{- 2}.
\]

Consequently $q\le 2p+c+u- b- 2r\le 2+u- b- 2r$, so $r\le 1/3+2\delta$. The first term of \eqref{eq:7.13}
has exponent at most one. If either of the last two supplies the bound, then $b+r\le 12\delta$, since
both exponents are at most $4/3- (b+r)/3$. Otherwise $q\le a+v+r$, so $r\ge 1/3- 4\delta$, $b- v\le 6\delta$,
$u\le 9\delta$ and $b- u\le 12\delta$ by the bound for $q$ above.

\emph{The case} $1/3- 4\delta \le r\le 1/3+2\delta$, $u\le 9\delta$, $b\le 21\delta$. Since $Z\ll UM^{2}$, we have $z\ge 2r- u\ge 2/3- 17\delta$.
Only the term $AVR$ in \eqref{eq:7.13} can have exponent at least $4/3- 4\delta$. It arises from multiplying the
second term of \eqref{eq:7.10} by the width term $VZ^{2}/M^{2}$ of the graph estimate. Use the smaller of the
second terms of \eqref{eq:7.10} and \eqref{eq:7.11} for this product. The latter gives
\[
\frac{A^2}{Z^2}\sqrt K\,\frac{VZ^2}{M^2}\ll\frac{A^2V\sqrt U\,R}{Z^{3/2}}.
\]

Thus $q\le 2a+v+u/2+r- 3z/2\le 2+r- 3z/2$, giving $z\le 2/3+4\delta$. In particular $m\le 1/3+8\delta$
and the exponent $k=u+z- 2r$ of $K$ is at most $21\delta$.

We record the losses in the proof of Lemma~\ref{stmt:7.5} for $(g_{13},g_{23},m_{1},m_{2})$ with $H$ as large parameter
and $\lceil H^{3/5}\rceil$ intervals. The two scale products $G_{13}G_{23}$ and $M_{1}M_{2}$ have exponents $2(a- z)$ and $2m$,
both between $0.65$ and $0.68$, since $a\ge 1- 24\delta$. Also $G_{13}M_{1}^{2}=G_{23}M_{2}^{2}=AM^{2}/Z$ has exponent
$a+z- 2r\le 1+12\delta$, so $\mu _{i}\le 1/2+6\delta$ for $i=1,2$. The error $| t- s^{2}|$ in that proof has exponent
at most $u- a\le - 1+33\delta$, so the error is smaller than either spacing. A nonzero determinant
would have exponent at least $- 4(a- r)\ge - 8/3- 16\delta$ by the row denominators, as the lower
bound there is of order $(G_{13}G_{23}M_1M_2)^{-2}$, whereas the column bound gives at most $- 14/5+33\delta$.
Thus the same linear relation holds. The gcd of $m_{1},m_{2}$ is $O(\sqrt{K})$. Thus both the multiplicity
for a fixed ratio and the number of possible signed divisors $d$ on one interval have exponent
at most $k/2$, by spacing and the divisor bound, respectively. The nonzero difference has $O(K)$
possible values. Thus the number of cubic values has exponent at most $3k/2$. For each $(m_{1},m_{2})$
the independent linear forms fix the coprime pair $(g_{13},g_{23})$ uniquely. In the dependent case the
fixed-ratio bound suffices. The same shortest-vector sum has exponent at most $3/10+m$, so
the number of four-tuples has exponent at most $3/10+m+3k/2\le 19/30+40\delta$. By \eqref{eq:7.12} the
completions have exponent at most $\max (z,v+2r)\le 2/3+25\delta$. This gives $q\le 13/10+65\delta$, a
contradiction.

\emph{The case} $b+r\le 12\delta$. By \eqref{eq:7.10} the four-tuples have exponent at most $\max (a+u- 2r,a- r)\le 1$.
We therefore need at least $H^{1/3-4\delta+o(1)}$ completions for some four-tuple. Write $h=h_{12}=a- z+2r$
and $w=v- z+2r$, the exponent of the width in \eqref{eq:7.12}. Choosing $m_{3}$ or $g_{12}$ first bounds the
exponent of the number of completions by $\max (z,v+2r)$ or $\max (h,v+2r)$, respectively. Indeed
the derivative of $\beta t^{2}$ at $t\asymp Z$ has exponent $h- z$. Since $v+2r\le 36\delta$, we get $z,h\ge 1/3- 4\delta$,
$z\le 2/3+28\delta$ and $w<0$.

Let $q_{0}$ be the reduced denominator of $\beta =g_{23}/m_{1}^{2}$, interchanging $1,2$ if needed as in \eqref{eq:7.12}.
Since $\gcd(g_{23},m_1^2)$ divides the nonzero integer $g_{13}m_1^2-g_{23}m_2^2$ of absolute value at most $K$, we have $m_{1}^{2}/K\le q_{0}\le m_{1}^{2}$. Its exponent $b_{0}$ therefore satisfies $z- 36\delta \le b_{0}\le 2z$, using $\mu _{1}\ge z- 2r$ and $K$ of exponent $u+z- 2r$. For two completions
the difference $j=m_{3}^{2}- (m_{3}^{\prime})^{2}$ satisfies $| j| \ll Z^{2}$ and $\Vert \beta j\Vert _{\mathbb{R}/\mathbb{Z}}\ll VZ/M^{2}$. Splitting into periods of
length $q_{0}$, the number of such $j$ has exponent at most
\[
2z- b_{0}+\max (0,b_{0}+w)\le z+36\delta .
\]

Each nonzero $j$ has $H^{o(1)}$ representations by factorization, and $j=0$ has $O(Z)$. As $m_{3}$ fixes $g_{12}$
for large $H$, taking square roots gives $1/3- 4\delta \le z/2+18\delta$. Hence
\[
2/3- 44\delta \le z\le 2/3+28\delta,\qquad 1/3- 4\delta \le h\le 1/3+68\delta .
\]

Write $f(t)=\sqrt{t/\beta }$ and $J=\lfloor H^{1/30}\rfloor$. An admissible $g_{12}=n\asymp G_{12}$ requires $\Vert f(n)\Vert _{\mathbb{R}/\mathbb{Z}}\ll VZ^{2}/(M^{2}G_{12})$, of exponent $v+2r- h<- 1/30$, and determines $m_{3}$. For $1\le b_{1},j\le J$ the
phase $g(t)=b_{1}(f(t+j)- f(t))$ has second derivative of constant sign and size comparable to
$\lambda=b_1 j\beta^{-1/2}G_{12}^{-5/2}$. Its exponent lies between $z- 3h$ and $z- 3h+1/15$. Writing $\lambda=H^{e+o(1)}$, we
have $- e/2\le 1/6+124\delta$ and $h+e/2\le 1/5+16\delta$. Thus on any subinterval of the dyadic range for $n$,
\[
\left|\sum_n e(g(n))\right|\ll (1+G_{12}\lambda)/\sqrt\lambda\le H^{1/5+124\delta+o(1)}.
\]

Indeed the successive differences are monotone with increments comparable to $\lambda$, so the unit-interval argument in Lemma~\ref{stmt:7.4} applies with distance $\sqrt{\lambda }$. Averaging $J$ shifts with the summand
extended by zero and using Cauchy--Schwarz gives
\[
\left|\sum_n e(b_1 f(n))\right|^2\ll G_{12}^2/J+G_{12} H^{1/5+124\delta+o(1)}\le H^{19/30+136\delta+o(1)}.
\]

Indeed, for $a_n=e(b_1 f(n))$ on the dyadic interval and zero elsewhere, write $J\sum_n a_n=\sum_n\sum_{j=1}^J a_{n+j}$. The outer sum has $O(G_{12})$ terms since $J\ll G_{12}$. On expanding after Cauchy--Schwarz, the diagonal pairs give the first term and each nonzero shift difference gives a sum just estimated.
The trigonometric polynomial in Lemma~\ref{stmt:7.4}, with zero frequency contributing $O(G_{12}/J)$, now gives at most $H^{19/60+68\delta+o(1)}$ completions,
contradicting $19/60+68\delta <1/3- 4\delta$. This completes the proof.\hfill\ensuremath{\square}\par

Combining Propositions~\ref{stmt:7.1} and~\ref{stmt:7.2} gives the two terms of Theorem~\ref{thm:5} with an unconditional
error $O(H^{4/3- \delta})$ with $\delta=10^{-4}$. Section~\ref{sec:9} gives the sharper conditional error.

\section{Quartic invariants and height bounds}\label{sec:8}

We use the classical quartic invariants and seminvariant identity [\bibnumber{34}, \S4.1.1]. The point on the cubic in \eqref{eq:8.1} comes from Mordell's correspondence [\bibnumber{80}, Ch.~25], in the normalization of [\bibnumber{2}, \S2.2]. Indeed $12^4f(X/12-a/4)=X^4-6xX^2+8yX+1728I-3x^2$.

\subsection{Invariants and the cost of translations}\label{subsec:8.1}

For $f=X^{4}+aX^{3}+bX^{2}+cX+d$ put $\Delta =\operatorname{disc} (f)$ and
\[
\begin{aligned}
 I&=b^2-3ac+12d, & x&=9a^2-24b,\\
 J&=72bd+9abc-27c^2-27a^2d-2b^3, & y&=27(a^3-4ab+8c).
\end{aligned}
\]

Write $P_{I,J}(X)=X^{3}- 432IX- 1728J$. For ordered roots $r_1,\ldots,r_4$, write $z_{1},z_{2},z_{3}$ for the three
expressions $r_{i}r_{j}+r_{k}r_{l}$ attached to partitions into two pairs.

\fixedlabel{stmt:8.1}{8.1}\textbf{Lemma 8.1.} \emph{The} $z_{i}$ \emph{have monic cubic} $Q(Z)=Z^{3}- bZ^{2}+(ac- 4d)Z+4bd- a^{2}d- c^{2}$\emph{. The roots}
\emph{of} $P_{I,J}$ \emph{are} $\alpha _{i}=12b- 36z_{i}$\emph{, and}
\[
4I^{3}- J^{2}=27\Delta,\qquad\disc(P_{I,J})=36^6\Delta,\qquad P_{I,J}(x)=y^2.\tag{8.1}\label{eq:8.1}
\]

\emph{The quantities} $x,y,I,J,\alpha _{i}$ \emph{are translation invariant. For} $\Delta\ne0$\emph{, the group} $A_{4}$ \emph{on the roots makes}
$P_{I,J}$ \emph{irreducible, whereas} $V_{4}$ \emph{makes it split completely over} $\mathbb{Q}$\emph{. In either case} $I>0$\emph{. For an integral}
\emph{monic quartic the condition} $y=0$ \emph{is equivalent to decomposition as a composition of two quadratics}
\emph{over} $\mathbb{Q}$\emph{, and then a decomposition over} $\mathbb{Z}$ \emph{exists.}

\emph{Proof.} Expanding the elementary symmetric functions of the $z_{i}$ gives $Q$. Their differences are
products of root differences, whence $\operatorname{disc} (Q)=\Delta$. Substitution gives $P_{I,J}(12b- 36Z)=- 36^{3}Q(Z)$
and $P_{I,J}(x)=y^{2}$. The cubic discriminant formula gives the remaining identities. The $\alpha _{i}$ are
centered multiples of the $z_{i}$, whose differences are unchanged by a common root shift. They
determine $I,J$. In $f(X- a/4)$ the quadratic and linear coefficients are $- x/24$ and $y/216$, so these
too are invariant. The action on the three partitions has kernel $V_{4}$. Both groups are even, so $\Delta$ is a nonzero rational square. Thus all three cubic roots are real and $\sum_i\alpha_i^2=864I$.

A composition of two quadratics is even about the critical point of the inner one, which is $- a/4$.
Conversely, if $y=0$, then $a^{3}- 4ab+8c=0$ forces $a$ even, and
\[
f(X)=(X^2+(a/2)X)^2
 +(b-a^2/4)(X^2+(a/2)X)+d.\tag*{\ensuremath{\square}}
\]

\fixedlabel{stmt:8.2}{8.2}\textbf{Lemma 8.2.} \emph{In the coefficient box of height} $H$\emph{, if} $I>0$ \emph{then} $T=\sqrt{I}\ll H$\emph{. Given} $I,J,x,y$\emph{, the}
\emph{number of possible} $f$ \emph{is} $O((H/T)^{1/2})$.

\emph{Proof.} The depressed quartic has constant term $(I- (x/24)^{2})/12$. Its roots are thus fixed, and the
shift is in $\frac{1}{4}\mathbb{Z}$. Arrange $M_{i}=\max (1,| r_{i}| )$ in decreasing order. Jensen's formula and the quadratic
mean on the unit circle give $\prod_i M_i\le (1+a^2+b^2+c^2+d^2)^{1/2}\ll H$. The formula for $I$ in the
elementary symmetric functions yields $T\ll M_{1}M_{2}$. Consequently $M_4\le (M_3M_4)^{1/2}\ll (H/T)^{1/2}$.
One of the four fixed roots must shift into this disk, giving the bound.\hfill\ensuremath{\square}\par

\subsection{An unconditional alternating-group bound}\label{subsec:8.2}

For a cyclic cubic field $K$ write $d_{K}=\sqrt{| \operatorname{disc} K| }$ and $h_{2}(K)=| \mathrm{Cl}(K)[2]|$. By the mean $2$-torsion bound of Wang and Xiao [\bibnumber{99}, v2, Theorem~1.5],
\[
\sum_{K:\,d_K\le X} h_2(K)\ll X.
\]

Here $K$ ranges over isomorphism classes. To see the scale of the bound, there are $O(X)$ such fields with $d_K\le X$. By Kronecker--Weber and the conductor--discriminant formula [\bibnumber{100}, Chs.~3 and~14], $d_K$ is the conductor of a primitive cubic character. Away from $3$ it is squarefree, with each prime factor $p\equiv1\pmod3$ admitting two choices. At $3$ the conductor divides $9$. The two choices at each $p$ correspond to the two primes above $p$ in the Eisenstein integers, so the count is bounded by a constant times the number of ideals of norm at most $X$, which is $O(X)$ by counting generators in a disk.

For each $A_{4}$ quartic, $P_{I,J}$ is irreducible of square discriminant, so a root $\alpha$ generates a cyclic cubic
field $K$. It has trace zero and Euclidean length $\sqrt{864I}$ in the real embedding lattice.

The lattice of trace-zero integers has area comparable to $d_{K}$. Indeed adjoining a lift of a positive
generator of the trace image, which divides $3$, recovers the full lattice of covolume $d_{K}$. Cyclic
permutation of coordinates rotates the trace-zero plane by $120^{\circ}$, so a shortest nonzero vector and
its rotate span a parallelogram of area at least that of the lattice. The shortest length is thus
$\gg \sqrt{d_{K}}$. By packing disks, a block $U/2<T\le U$ has no such vector unless $d_{K}\ll U^{2}$, and then
has $O(U^{2}/d_{K})$ choices. Each one determines $I,J$ by its minimal polynomial.

For $E:Y^2=P_{I,J}(X)$ use the bounds of Helfgott--Venkatesh \cite{ref61} and Brumer--Kramer \cite{ref20} as stated in [\bibnumber{16}, \mbox{Theorems~5.1--5.2}]. With $\Delta_E=16\cdot36^6\Delta$ the discriminant of
this integral model they give
\[
\begin{aligned}
 \#E(\Z)&\ll_\eta |\Delta_E|^\eta
 \exp\bigl((\beta+\eta)\operatorname{rank} E(\Q)\bigr),
 \qquad \beta=0.2782\ldots,\\
 \operatorname{rank} E(\Q)&\le \log_2 h_2(K)+2\omega_0(|\Delta_E|)+2.
\end{aligned}
\]

Here $\log_2$ denotes the logarithm to base two and $\omega_0$ counts distinct prime factors. Since $\beta <(\log 2)/2$, $| \Delta _{E}| \ll H^{6}$ and $B^{\omega_0(n)}\ll_{B,\eta} n^\eta$ for
fixed $B\ge 1$, choosing $\eta>0$ sufficiently small in terms of $\eps$ gives $\#E(\Z)\ll_\eps H^\eps h_2(K)^{1/2}$. Indeed the exponent of $h_2(K)$ is $(\beta+\eta)/\log 2<1/2$, and the factor from $\omega_0$ is $O_\eps(H^{\eps/2})$. Using $h_2(K)^{1/2}\le h_2(K)$, Lemma~\ref{stmt:8.2} and partial summation bound the block by
\[
\ll_\eps H^\eps(H/U)^{1/2}U^2
 \sum_{d_K\ll U^2}\frac{h_2(K)}{d_K}
 \ll_\eps H^{1/2+\eps}U^{3/2}\log(2U).
\]

Sum dyadically up to $U\ll H$ and decrease $\varepsilon$ to obtain $N_{A_4}(H)\ll_\eps H^{2+\eps}$.

\subsection{The height inequality and a covering lemma}\label{subsec:8.3}

Fiber powers enter the uniformity arguments of Caporaso, Harris and Mazur \cite{ref22}, Abramovich \cite{ref1} and Ascher and Turchet \cite{ref6}. For repulsion see Helfgott and Venkatesh [\bibnumber{61}, after Theorem~3.8] and McKinnon \cite{ref79}, the latter under Vojta-type and uniruledness assumptions. For uniform bounds on plane curves see Ellenberg and Venkatesh \cite{ref46}.
\par
The draft of Hu [\bibnumber{111}, \S\S4--6] uses a relative small-diagonal blowup and a common set of contact primes for Egyptian fractions. Compare [\bibnumber{112}, Proposition~9.1] for a fixed curve. Both arguments assume a height inequality. In \eqref{eq:8.3} the base twist is independent of the number of factors. This gives a covering by proper subsets in constructible families, to which we can apply induction.
\par
For the rest of Section~\ref{sec:8} and in Section~\ref{sec:9} we assume \V\ of Section~\ref{subsec:1.2}. Thus for the data there, outside a proper closed subset,
\[
h_{K_{M}+D}(q)\le N^{(1)}(D,q)+\nu h_L(q)+O(1),\qquad q\in (M\setminus D)(\Q).\tag{8.2}\label{eq:8.2}
\]

The sum $N^{(1)}$ counts each prime of contact only once, even if several components meet there. Qualitative \V\ suffices for the estimates. For computable constants we use \ve\ as explained in Section~\ref{subsec:B.4}.
\par
We use the height machine [\bibnumber{62}, Theorem~B.3.2]. For a fixed morphism of locally closed varieties, projective heights satisfy $h(\phi(q))\ll1+h(q)$ by homogeneous formulas on finitely many charts. The height of an effective divisor is bounded below off its support, and by $\log p-O(1)$ on reduction into it at a good prime $p$. Section~\ref{subsec:B.4} gives a choice of such a height. We resolve singularities and principalize ideals in characteristic zero [\bibnumber{63}, \bibnumber{104}], preserving the smooth open away from the prescribed boundary.
\par
For the genus-one estimate in Corollary~\ref{stmt:8.4} compare Heath-Brown [\bibnumber{59}, Theorem~3] and Glas and Hochfilzer [\bibnumber{51}, Proposition~1.4], who use rank hypotheses.

\fixedlabel{stmt:8.3}{8.3}\textbf{Lemma 8.3} (Covering a fiber)\textbf{.} \emph{Assume} \eqref{eq:8.2}\emph{. Let} $\pi :P\to B$ \emph{be a dominant morphism of smooth}
\emph{geometrically integral projective varieties over} $\mathbb{Q}$\emph{, with a reduced simple normal crossings divisor}
$D_{P}$ \emph{on} $P$\emph{. Suppose the generic fiber} $F$ \emph{is geometrically integral of dimension} $r>0$\emph{, and}
\[
H^0(F,K_F+D_P|_F)\ne 0.
\]

\emph{Fix} $C,\delta >0$ \emph{and projective embeddings. On a dense open of} $B$\emph{, let} $b\in B(\mathbb{Q})$ \emph{and} $S\subset (P_{b}\setminus D_{P})(\mathbb{Q})$
\emph{satisfy}
\[
h(b),h(u)\le C\log H\quad(u\in S),\qquad
 \sum_{p:\,\exists u\in S,\ \bar u\in D_P(\mathbb F_p)}\log p\le C\log H,
\]
\emph{where finitely many fixed model primes may be omitted. Then} $S$ \emph{is covered by} $O(H^{\delta})$ \emph{proper closed}
\emph{subsets of the geometric fiber. They come from finitely many fixed constructible families over} $\mathbb{Q}$
\emph{with rational parameters of height} $O(\log H)$\emph{. The open and all families are independent of} $b,S,H$.

\emph{Proof.} Shrink the base to an open $B^{\circ}$ with smooth geometrically integral fibers and with all strata
of $D_{P}$ smooth over it or absent. Write $n=\dim B$, $A$ for the very ample class of the chosen
embedding of $B$, and $P\hookrightarrow\PP^N$ for the chosen embedding of $P$.
\par\emph{A diagonal with large discrepancy.} For $k$ with $c=r(k- 1)\ge 2$, blow up the small diagonal of the
$k$-fold fiber product over $B^{\circ}$. The product is smooth and geometrically integral by smoothness
and geometric integrality of the fibers. The center is smooth of codimension $c$. Compactify the
blowup over the full fiber product and resolve to obtain $\pi _{k}:M_{k}\to B$ with $k$ maps $e_{i}:M_{k}\to P$.
For instance, take the closure of the graph of a projective embedding over the open product.
Properness there preserves the blowup. Make $D_k=\bigl(\bigcup_i e_i^{-1}D_P\bigr)_{\mathrm{red}}$ simple normal crossings. Over
$B^{\circ}$ where all factors avoid $D_{P}$, keep the blowup unchanged, including its exceptional divisor.
Denote the closure of this latter divisor by $E_{k}$. It is prime, being generically a projective bundle
over the diagonal.

The key point is that the base twist in the following effective class is independent of $k$.
\[
K_{M_{k}}+D_{k}+(n+1)\pi _{k}^{*}A- (c- 1)E_{k}.\tag{8.3}\label{eq:8.3}
\]

Apply Lemma~\ref{stmt:C.1}, proved in Appendix~\ref{app:C}. We recall the argument to emphasize the uniformity in $k$. The product of the generic fiber logarithmic top forms gives positive generic rank for $\mathcal F=(\pi_k)_*\omega_{M_k}(D_k)$. The pair is smooth with reduced simple normal crossings boundary. For $\ell\ge1$ the divisor $\ell A$ is ample. Ambro--Fujino vanishing therefore gives $H^i(B,\mathcal F(\ell A))=0$ for $i>0$. Taking $\ell=n+1-i$ for $1\le i\le n$ proves regularity, so $\mathcal F((n+1)A)$ is globally generated. In particular we obtain a nonzero section on $M_k$ before subtracting $(c-1)E_k$.
\par
Away from the boundary the top form extends on the product across the diagonal by normality and $c\ge2$. Pullback by the blowup then gives order at least $c-1$ along $E_k$, as required. The precise vanishing and generation statements and the local calculation appear in Section~\ref{subsec:C.1}. For the family argument in Proposition~\ref{stmt:8.5} and descent in Section~\ref{sec:9} see Sections~\ref{subsec:C.2}--\ref{subsec:C.3}.

\emph{Cost of congruence.} For a tuple in $S^{k}$ off the small diagonal let $q$ be its unique lift. We have
$h_{L}(q)\le C_{k}\log H$ for a fixed ample embedding of $M_{k}$, since the inverse on this open is a morphism.
For all but finitely many primes, contact with $D_{k}$ implies contact with $D_{P}$ in a factor. This follows
by spreading out the morphisms and the inclusion of supports. Thus $N^{(1)}(D_{k},q)\le C\log H+O_{k}(1)$,
independently of the number of factors in the leading term. Choose rational $\nu>0$ with $\nu C_k\le 1$ in \eqref{eq:8.2}. Combining
it with \eqref{eq:8.3} and the lower bound for the effective height gives
\[
(c- 1)h_{E_{k}}(q)\le C_{0}\log H+O_{k}(1),\qquad C_{0}=1+(n+2)C.\tag{8.4}\label{eq:8.4}
\]

Here one may enlarge $C$ to accommodate the chosen base height. The excluded tuples lie in a
fixed proper closed subset $Z_{k}$ of the fiber product over $B^{\circ}$. Take the closures of the exceptions
from \eqref{eq:8.2} and the effective support on the isomorphism locus, and include the diagonal and
boundary. Shrink $B^{\circ}$ so each geometric fiber of $Z_{k}$ is proper in the corresponding product, using
constructibility of the image of the complement.

Choose $\kappa >0$ with $N\kappa <\delta$, then $k$ with $(r(k- 1)- 1)\kappa >C_{0}+1$, and only then $\nu$ as above.
Choose $H^{\kappa}<p<2H^{\kappa}$ of good reduction for the fixed diagrams with $\bar b\in B^\circ$ and with no member
of $S$ reducing into $D_{P}$. The latter condition excludes $O(C/\kappa )$ primes in this interval. For the base,
one of finitely many homogeneous equations for the complement of $B^{\circ}$ is nonzero at primitive
coordinates of $b$. Its absolute value is at most $H^{O_k(1)}$ after clearing denominators, excluding
$O_{k}(1/\kappa )$ primes. The prime number theorem suffices for large $H$.

Partition $S$ by reduction in $\mathbb{P}^{N}(\mathbb{F}_{p})$. For a tuple in one class $S_{0}$ off the small diagonal, the
reduction of $q$ lies on $E_{k}$. Indeed the maps $e_{i}$ respect reduction by properness, and on the open
just specified the pullback of the diagonal ideal equals $\mathcal{O}(- E_{k})$. This equality persists away from
finitely many fixed model primes. Thus $h_{E_{k}}(q)\ge \log p- O_{k}(1)$, contradicting \eqref{eq:8.4} for large $H$
unless the tuple belongs to $Z_{k}$. It follows that $S_{0}^{k}\subset (Z_{k})_{b}$.
\par\emph{Proper subsets in one factor.} For each nonempty class take the largest $j$ with $S_{0}^{k- j}\times P_{b}^{j}\subset (Z_{k})_{b}$,
working over $\overline{\Q}$. Since $j<k$ there is $s\in S_0^{k-j-1}$ with $\{s\}\times P_b^{j+1}\not\subset (Z_k)_b$. The set
\[
\{ u\in P_{b}:\{ s\} \times \{ u\} \times P_{b}^{j}\subset (Z_{k})_{b}\}
\]
is proper, contains $S_{0}$, and is closed by intersecting closed conditions over the last $j$ entries. These
sets form a constructible family in $(b,s)$ by applying Chevalley's theorem to the complementary
condition. Restrict the parameters to those giving a proper subset, again a constructible condition.
The chosen parameters have height $O_{k}(\log H)$. There are $O(p^{N})$ classes. Bounded $H$ may be
handled by singletons.\hfill\ensuremath{\square}\par

\fixedlabel{stmt:8.4}{8.4}\textbf{Corollary 8.4.} \emph{Assume} \eqref{eq:8.2}\emph{. For} $I,J\in \mathbb{Q}$ \emph{of height} $\le C\log H$, $4I^3\ne J^2$\emph{, the smooth projective}
\emph{cubic with affine equation} $Y^{2}=P_{I,J}(X)$ \emph{has} $O_{C,\varepsilon}(H^{\varepsilon})$ \emph{rational points of height} $\le C\log H$ \emph{in its}
\emph{plane embedding. The same estimate holds for a fixed smooth geometrically integral projective curve of positive genus over $\Q$, with the implied constant also depending on the embedded curve.}

\emph{Proof.} Apply Lemma~\ref{stmt:8.3} with empty boundary and $r=1$. The generic fiber has a regular
differential, $\mathrm{d}X/(2Y)$ in the cubic case. For the cubic family take smooth geometrically integral
locally closed strata of the base, compactify the smooth family over each stratum and resolve,
preserving the open family. Heights on these fixed models are $O_{C}(\log H)$. Repeat on the closed sets
removed from the base, by induction on dimension. For an irreducible stratum over $\mathbb{Q}$ that splits
geometrically, rational points lie in the intersections of conjugate components, of smaller dimension.
The proper subsets of the curve in the covering lemma have uniformly bounded size, since the
zero-dimensional fibers of a fixed constructible family have bounded cardinality by stratification
and Bézout. For a fixed curve take $B=\operatorname{Spec}\mathbb{Q}$.\hfill\ensuremath{\square}\par

\subsection{Counting by a common integral coordinate}\label{subsec:8.4}

\fixedlabel{stmt:8.5}{8.5}\textbf{Proposition 8.5.} \emph{Assume} \eqref{eq:8.2}\emph{. Let} $Y$ \emph{be a geometrically integral affine variety over} $\mathbb{Q}$ \emph{with}
\emph{a nonzero coordinate function} $d$\emph{. Resolve its projective closure by} $X$\emph{, taking as} $D_{X}$ \emph{the reduced}
\emph{inverse image of infinity and} $d=0$\emph{, with simple normal crossings. Suppose} $H^0(X_\C,K_{X_\C}+(D_X)_\C)\ne 0$.
\emph{Off a fixed proper closed subset of} $Y$ \emph{, there are} $O_{Y,C,\varepsilon}(H^{\varepsilon})$ \emph{integral points of height} $\le C\log H$ \emph{with}
\emph{any one prescribed nonzero} $d$\emph{, uniformly in} $d$.

\emph{Proof.} Nonvanishing descends by base change. Work on a smooth dense open $U\subset Y$ identified
with an open of $X\setminus D_{X}$. Prove more generally the same estimate per fiber of any fixed constructible
family $\mathcal T\subset B\times U$ over $\Q$ with quasi-projective parameter space, for rational $b\in B(\Q)$, where $d$ is a function of the parameter
alone and $h(b)\le C\log H$. The bound here may also depend on the fixed family. The exception is always a fixed proper closed subset of $Y$, independent
of the parameter and of $H$. The proposition follows by taking the graph of $d$.

Induct lexicographically on the maximum geometric fiber dimension $r$ and the total dimension of
$\mathcal{T}$. Zero-dimensional fibers are uniformly bounded as above. Stratify into irreducible locally closed
pieces. If a piece does not dominate $Y$, put the closure of its image in the exception. A piece that splits geometrically reduces to smaller dimension for rational points by intersecting conjugate components.

Denote a geometrically integral dominant piece by $T$. On $T$ discard any proper closed part by induction. Its dimension drops and its maximum fiber dimension cannot increase. Replace $B$ by the closure of the parameter image and shrink to constant fiber dimension, again called $r$. If $r=0$ we are done. Normalize $B$ in the relative algebraic closure of $\Q(B)$ in $\Q(T)$. After shrinking, the new base is finite flat over the old one and a dense open of $T$ maps to it. The graph is locally closed in the new base times $U$, and the new function field extension is regular. Thus its generic fiber is geometrically integral. Each remaining rational pair under consideration lifts to a rational parameter of height $O(\log H)$ by the fixed map, since both coordinates of the pair satisfy this height bound. The finite degree bounds the number of lifts of each old parameter.

On the remaining smooth piece, take a smooth projective completion of the smooth base open.
Resolve the closure of the family in its product with $X$, retaining the smooth piece, to get a
smooth projective $P$ with maps $\pi$ to the completed base and $e$ to $X$. Set $D_P=(e^{-1}D_X)_{\mathrm{red}}$, made
simple normal crossings. The generic fiber contains the given family fiber as a dense open. We
verify the section hypothesis of Lemma~\ref{stmt:8.3}. Write $\ell=\dim X$. Over a smooth base open with $D_{P}$
relatively normal crossings the log cotangent sequence gives a quotient
\[
\Omega_P^\ell(\log D_P)\longrightarrow
 \pi^*\Omega_B^{\ell-r}\otimes\mathcal O_P(K_{P/B}+D_P)
\]
by taking the component of highest relative degree. Pull back the given section by $e$ and apply this
projection. The result is nonzero generically. Indeed $r$ independent vertical tangent vectors have
independent images because the original fibers embed in $U$, and these images extend to a basis by
dominance of $e$ in characteristic zero. Pullback has only logarithmic poles by the local monomial
description. On the whole projective generic fiber a nonzero coefficient in the base vector space
gives the required section without introducing any fiber poles.

The lifts of the integral points in one fiber have heights $O(\log H)$. At good primes reduction into
$D_{P}$ forces reduction to infinity or $d=0$ on the original closure. Affine integral coordinates
rule out infinity, so the union of all contact primes has weight at most $\log | d| +O(1)\ll \log H$.
Apply Lemma~\ref{stmt:8.3} with $\delta =\varepsilon /2$. On the original open family the resulting proper subsets give
constructible families with fiber dimension at most $r- 1$, restricting parameters to this constructible
condition. Here we shrink the base if necessary to have geometrically integral fibers containing the
original opens densely. The maps back to $B\times U$ on the smooth piece identify fibers with their
images. The new parameters include the old one and have height $O(\log H)$. Apply induction with
exponent $\varepsilon /2$ to each of the finitely many families, removing their fixed exceptional subsets of $Y$.
Each of $O(H^{\varepsilon /2})$ subsets contributes $O(H^{\varepsilon /2})$ remaining points. The finite union of exceptions is
proper by geometric integrality.\hfill\ensuremath{\square}\par

\section{The alternating and regular Klein actions}\label{sec:9}

Assume \eqref{eq:8.2}. We prove the $H^{1+\eps}$ upper bound of Theorem~\ref{thm:2} and the same bound for the
nondecomposable part of Theorem~\ref{thm:5}. In both cases we impose $y\ne 0$, automatic for $A_{4}$ by
Lemma~\ref{stmt:8.1}. The main difficulty is the proper closed exceptional set in Proposition~\ref{stmt:8.5}. Translation
lets us reduce its dimension while retaining the full Galois group condition.

\subsection{Reduction by translation}\label{subsec:9.1}

For $G\in \{ A_{4},V_{4}\}$ let $X_{G}=\mathbb{A}^{4}/G$ in ordered-root coordinates. Use integral polynomial invariant
generators, including $a,b,c,d$, as affine coordinates. Such generators exist by clearing denominators
over $\mathbb{Q}$, since the invariant ring is a submodule of the finite module of all root polynomials over
the symmetric ring. The map to coefficient space is finite. A quartic with group conjugate to
$G$ has a rational lift by choosing an ordering with image $G$. All coordinates there are rational
algebraic integers of size $H^{O(1)}$, since the roots have size $O(H)$. Each polynomial gives boundedly
many lifts. Call these points eligible, imposing also $y\ne 0$.

We aim to bound the number of eligible points on every fixed closed $\mathbb{Q}$-subvariety $Y\subset X_{G}$
stable under all translations $\tau _{t}:f(X)\mapsto f(X+t)$ by $O_{Y,\varepsilon}(H^{1+\varepsilon})$. Induct on dimension, the zero-dimensional case being immediate. Components are stable since the additive group is connected.
Rational points on an irreducible component over $\mathbb{Q}$ that splits geometrically lie in the smaller
stable union of the pairwise geometric intersections. Thus take $Y$ geometrically integral, and
suppose it has a smooth eligible point, or pass to its singular locus.

It suffices to count off a fixed proper closed subset $Z$ of $Y$. Indeed
\[
Z^*=\{q\in Y:\tau_t q\in Z\text{ for all }t\}
\]
is a proper closed stable subset, cut out by the coefficients in $t$ of the translated equations of $Z$.
If their degrees in $t$ are at most $L$, one of $t=0,...,L$ takes any $q\notin Z^*$ outside $Z$. Each shift is injective, preserves the Galois action and the condition $y\ne0$, and changes the box bound by at most a fixed factor. Apply
induction on $Z^{*}$. In particular, when the section in Proposition~\ref{stmt:8.5} exists for $Y$, summing that
proposition over $0<| d| \le H$ suffices, as irreducibility excludes zero constant terms.

\subsection{The ordered cover and descent}\label{subsec:9.2}

Work on $U=Y_{\rm sm}\cap\{\Delta y\ne0\}$, treating the complement as in Section~\ref{subsec:9.1}. The ordered roots give a finite étale $G$-torsor since the action is free. Each connected component maps onto $U$, its image being open and closed. Above a smooth eligible point the $|G|$ orderings form a single Galois orbit. Thus the cover is connected over $\Q$ and integral by smoothness. Over $\overline{\Q}$ the disjoint components are permuted transitively by $G$ (look in a fiber) and by Galois (use integrality). These actions commute. Galois transitivity makes the stabilizers in $G$ equal, and conjugacy makes the common subgroup $N$ normal. Two lifts in one component over the same point differ by a unique element of $G$, necessarily in $N$. Thus the field of $N$-invariants on a component over $\C$ is $\C(Y)$. Translations and, when applicable, scalings lift and preserve each component by connectedness.
\par
If $N=1$, each geometric component maps isomorphically to the open base. The Galois set of components therefore identifies with each rational fiber. The fixed field of the kernel of this action is therefore the common splitting field, since an element fixes an ordering precisely when it fixes every root. For each of its finitely many quartic subfields the integral roots lie in a fixed lattice in the archimedean embedding space. Group $\max(1,|r_i|)$ dyadically, with one interval per complex pair. The enclosing boxes have sides at least one and volume $O(H)$ by the product bound in the proof of Lemma~\ref{stmt:8.2}. Thickening by a bounded fundamental domain gives $O(H)$ points per box. There are $O((1+\log H)^4)$ boxes, and each root determines the monic irreducible polynomial.

For the remaining cases we construct forms on a single ordered component. An $N$-invariant
rational top form descends to $Y_{\mathbb{C}}$ by separability. To check the log condition on the resolution
of Proposition~\ref{stmt:8.5}, normalize that resolution in the ordered component field. If an ordinary top
form downstairs has order $j$ at a prime divisor, its pullback at a divisor with ramification index $e$
has order $ej+e- 1$. Indeed a parameter pulls back to a unit times an $e$-th power of a parameter
and the residue extension is separable. Consequently order at least $- 1$ upstairs implies the same
downstairs, and order at least zero also descends by integrality of $j$.

Write $\mathrm d\log r_i=\mathrm dr_i/r_i$. Wedges of these differentials have order at least $- 1$ at every prime
divisor on the normalization, since only one logarithmic differential of a uniformizer can survive in
a wedge. They are regular away from the inverse boundary, since monicity makes all roots integral
there and the unit product $d$ makes them units. This includes divisors over finite points of $\Delta =0$
with $d\ne0$.

\subsection{Curves of invariants}\label{subsec:9.3}

For $A_{4}$ use the invariant map $(I,J,W)$, where $W=\prod_{i<j}(r_i-r_j)$, so $J^{2}+27W^{2}=4I^{3}$. For $V_{4}$
use $(\alpha _{1},\alpha _{2},\alpha _{3})$, whose sum is zero. Both maps factor through the indicated quotient, have image
of dimension at most two and are constant on translation orbits. We claim that if the image
closure of $Y$ has dimension at most one, the number of invariant tuples from eligible points with
$U/2<T\le U$ is $O_{Y}(U)$.

For $V_4$ the $\alpha_i$ are integers of size $O(U)$ since $\sum_i\alpha_i^2=864I$. A nonconstant coordinate on an image curve has uniformly bounded fibers. For $A_4$ constant $I$ gives only finitely many integral $J,W$. Otherwise omit the finitely many singular image points. Each smooth rational point lifts uniquely to the smooth projective normalization. The function $I$ has degree $e\ge2$. Degree one would give $J,W\in\Q(I)$, contradicting the identity at a negative rational $I$ away from the poles. In positive genus the lifts have height $O_Y(\log(2U))$ since $|J|,|W|\ll U^3$, so Corollary~\ref{stmt:8.4} with height parameter $2U$ and exponent $1$ gives $O_Y(U)$ lifts. In genus zero a rational point identifies the normalization with $\PP^1$. Write $I=F(s,t)/G(s,t)$ in coprime integral forms of degree $e$ at primitive $(s,t)$. Bézout on both affine charts gives $Rs^M,Rt^M\in(F,G)$ for fixed $R\ne0$ and some $M$. Since $G(s,t)\mid F(s,t)$ we have $G(s,t)\mid R$. Compactness on the unit square boundary gives
\[
\max (| s| ,| t| )^{e}\ll \max (| F(s,t)| ,| G(s,t)| )\ll U^{2}.
\]

For each signed divisor $g$ of $R$, fixing one variable in $G(s,t)=g$ leaves boundedly many choices for
the other, chosen to occur with positive degree. Homogeneity and $g\ne0$ preclude an identically
zero equation on any such slice. Thus $O(U^{2/e})=O(U)$ choices suffice.

The tuples determine $I,J$, with $4I^3\ne J^2$ by \eqref{eq:8.1}. All parameters and $(x,y)$ have height
$O(\log H)$. By Corollary~\ref{stmt:8.4} and Lemma~\ref{stmt:8.2} the contribution per block is
\[
\ll_{Y,\eps} UH^\eps(H/U)^{1/2}.
\]

The geometric sum up to $U\ll H$ suffices. In particular this treats $\dim Y\le 2$ because translation orbits have dimension one, as witnessed by the change $a\mapsto a+4t$.

\subsection{Reduction to a plane curve}\label{subsec:9.4}

In dimension four the form $\Omega=\bigwedge_{i=1}^{4}\mathrm d\log r_i$ is invariant since $G$ is even. It descends and supplies
the required section by Section~\ref{subsec:9.2}. It remains to consider threefolds whose invariant image has
dimension two.

Put $E_{i}=r_{i}\partial /\partial r_{i}$. For a threefold not stable by common scaling, contract $\Omega$ on the ambient
space with $\sum_i E_i$ and then restrict to the ordered component. The form is nonzero, since tangency
of the Euler vector field would make the defining ideal stable under the degree operator, hence
homogeneous by interpolation among the degrees of each polynomial. The contraction is an
invariant sum of wedges of root logarithms, so Section~\ref{subsec:9.2} applies.

For $G=V_{4}$ it is possible that $| N| =2$, say $N=\langle (12)(34)\rangle$. Contract instead with $E_{1}+E_{2}$
or $E_{3}+E_{4}$, each of which is invariant under $N$. They cannot both be tangent. Otherwise their
brackets with the translation vector $\sum_i\partial/\partial r_i$ show that $\partial /\partial r_{1}+\partial /\partial r_{2}$ and $\partial /\partial r_{3}+\partial /\partial r_{4}$ are
tangent as well. These four vectors are independent at distinct roots.

In the remaining cases $N=V_{4}$ or $A_{4}$, by normality, and the threefold is stable under scaling
and translation. Write $h=\sum_i r_i/4$. In the plane $\Pi=\{\sum_i u_i=0\}\subset\PP^3$ the points $[r_i-h]_{i=1}^4$ on
the ordered component trace a dense subset of an irreducible curve $\Gamma$, since two tuples have the same image precisely when they differ by a common affine transformation, and these orbits have dimension two. Write $C$ for its smooth projective normalization. Using
a rational choice of representative $(u_{i})$ gives
\[
r_i=h+su_i,\qquad \C(\text{ordered component})=\C(C)(h,s),\tag{9.1}\label{eq:9.1}
\]
where $h,s$ are independent by dimension. Take coordinates $A=u_{1}+u_{2}$, $B=u_{1}+u_{3}$, $L=u_{1}+u_{4}$
on $\Pi$. Each involution in $V_{4}$ keeps one coordinate and changes the signs of the other two. None of
$A,B,L$ vanishes identically, as opposite pairs of centered roots would force $y=0$. Thus $V_{4}$ acts
faithfully on $C$, and so does $N$ since every nontrivial normal subgroup of $A_{4}$ contains $V_{4}$.

With $u_{ij}=u_{i}- u_{j}$, the cross ratio extends to a morphism
\[
\lambda =[u_{12}u_{34}:u_{13}u_{24}]=[B^{2}- L^{2}:A^{2}- L^{2}]:C\to \mathbb{P}^{1}.\tag{9.2}\label{eq:9.2}
\]

The map $\lambda$ is fixed by $V_4$. Each three-cycle in $N$ cycles $0,1,\infty$ on the target by permutation of the indices. The products are, up to signs and a common scale, two independent differences of the $\alpha_i$. If $\lambda$ were constant, the sum-zero triple $(\alpha_i)$ could vary only by a scalar, forcing the invariant image to have dimension at most one.

\subsection{Constructing a form at collisions}\label{subsec:9.5}

At $v\in C$ partition the indices by equality of the corresponding $u_{i}(v)$. A collision means a part
has size at least two. Write $(gr)_{g(i)}=r_{i}$ for the permutation action.

\fixedlabel{stmt:9.1}{9.1}\textbf{Lemma 9.1.} \emph{Suppose there are meromorphic differentials} $\omega _{i}$ \emph{on} $C$\emph{, not all zero, with} $\sum_i\omega_i=0$
\emph{and} $g^{*}\omega _{g(i)}=\omega _{i}$ \emph{for} $g\in N$\emph{. Allow simple poles only at collisions, and suppose the residues}
\emph{sum to zero separately in each part of the partition at every pole. Then $Y$ has the section in Proposition~\ref{stmt:8.5}.}

\emph{Proof.} In \eqref{eq:9.1} form the invariant differential
\[
\Theta=\sum_i\omega_i\wedge\mathrm d\log r_i\wedge\mathrm d\log d,
 \qquad d=\prod_i r_i.
\]

The coefficient of $\mathrm{d}h\wedge \mathrm{d}s$, with curve differential first, equals
\[
\sum_{i,j}\frac{(u_j-u_i)\omega_i}{r_ir_j}
 =\frac{4}{s}\sum_i\frac{\omega_i}{h+su_i}.
\]

For the equality use $(u_j-u_i)/(r_ir_j)=(1/r_i-1/r_j)/s$ and $\sum_i\omega_i=0$. This is nonzero by the distinct poles as a function of $h$. At each prime divisor on the normalization
in Section~\ref{subsec:9.2} the map to $C$ is defined on the valuation ring by properness. A form from $C$
is regular at a generic center, and a simple pole at a closed center pulls back with at most a
logarithmic pole. Thus $\Theta$ has order at least $- 1$.

Off the inverse boundary the $r_{i}$ are units. Near a pole $v$ normalize $(u_{i})$ by setting a coordinate
nonzero at $v$ equal to one. Then $s$ is integral as a difference $r_{i}- h$. Thus in each part of the
partition all $r_{i}$ have equal reductions, even if every centered root reduces to zero. For a parameter $t$
at $v$ let $b_{i}$ be the residues. In each part $B_{0}$ fix $j\in B_{0}$. The possibly singular terms before wedging
with $\mathrm d\log d$ are
\[
\frac{\mathrm dt}{t}\wedge\sum_{i\in B_0}b_i\,\mathrm d\log(r_i/r_j),
\]
since the $b_{i}$ sum to zero there. In a local uniformizer $\pi$ upstairs write $t=\pi ^{e}v_{0}$ for a unit $v_{0}$ and
$r_{i}/r_{j}=1+\pi v_{i}$ for integral $v_{i}$. The factor $\mathrm{d}\pi /\pi$ wedges to zero with the $\mathrm{d}\pi$ term and the other
term contains $\pi$. This proves regularity off the boundary, and Section~\ref{subsec:9.2} gives descent.\hfill\ensuremath{\square}\par

A sufficient condition in Lemma~\ref{stmt:9.1} is a collision $v$ and a nonzero vector $(b_{i})$ fixed by the
stabilizer $N_{v}$ with zero sum in each part. Transport these residues over the orbit by giving slot
$g(i)$ at $gv$ residue $b_{i}$. The sum over the orbit is $N$-invariant and has total sum zero, hence is zero
by transitivity on the indices. The residue theorem and Riemann--Roch give differentials $\beta _{i}$ with
precisely these residues and at most simple poles. Indeed for a reduced divisor of $t>0$ points the
space of such differentials modulo regular ones has dimension $t- 1$ and maps injectively to the
sum-zero hyperplane. Average the tuple using $|N|^{-1}\sum_{g\in N}g^*\beta_{g(i)}$ and subtract its mean over $i$.
The residues are unchanged.

\subsection{Ruling out the obstruction}\label{subsec:9.6}

Suppose no tuple as in Lemma~\ref{stmt:9.1} exists. Every collision must have nontrivial stabilizer, or one
could place residues $1,- 1$ on two equal indices. Also $V_{4}$ acts trivially on $H^{0}(C,K_{C})$. Indeed if
a nontrivial character occurred, multiply a corresponding differential by a vector of the same
character in the sum-zero permutation space. Such a vector exists because the action of $V_{4}$ on
the indices is regular. This gives a $V_{4}$-equivariant tuple, since the character has order two. For
$N=A_{4}$, sum the three translates by powers of a three-cycle. The sum is equivariant and nonzero
because its coefficient vectors are in three distinct character lines.

Invariant regular differentials descend to $C/V_4$ by the order formula in Section~\ref{subsec:9.2}. Thus the two genera agree, say $g$. In characteristic zero a point stabilizer acts faithfully on the tangent line and is cyclic. Indeed a nonidentity power series tangent to the identity has infinite order by its first nonlinear term. Riemann--Hurwitz gives ramification degree $6-6g$ for $C\to C/V_4$. Every point over $0,1,\infty$ under $\lambda$ is a collision. Common zeros in \eqref{eq:9.2} already give collisions. Otherwise an entry or the difference $-u_{14}u_{23}$ vanishes. No three-cycle fixes a point over these values, so its nontrivial stabilizer has order two in $V_4$. Ramification is positive, forcing $g=0$ and exactly six points with nontrivial $V_4$-stabilizer.

Put $q=\deg \lambda$. This is divisible by four since $\lambda$ factors through $C/V_{4}$. Applying Riemann--Hurwitz to $\lambda$ yields
\[
3q- 6\le 3q- \#\lambda ^{- 1}\{ 0,1,\infty \} \le 2q- 2.
\]

Hence $q=4$. Equality holds on both sides, so the six points with nontrivial $V_4$-stabilizer are precisely the points over $0,1,\infty$, all of them collisions. Each involution fixes two of them, since a nonidentity
finite-order automorphism of $\mathbb{P}_{\mathbb{C}}^{1}$ has exactly two eigenlines.

Write $n=\deg \Gamma$. The two quadratic entries in \eqref{eq:9.2} are sections of the square of the pullback
of $\mathcal{O}_{\Pi}(1)$, of degree $2n$. Their common zeros lie over the four triple coincidences, which are the
permutations of $[1:1:1:- 3]$ in the original coordinates. At each common zero let $m_{v}$ be the
smaller of the two orders. Removing the common divisor gives a base-point-free pencil of degree $q=4$, whence
\[
4=2n-\sum_v m_v.\tag{9.3}\label{eq:9.3}
\]

This counts each branch on the normalization. The orders are constant on $N$-orbits, since
permuting the three products of differences up to sign preserves the ideal generated by any two.
\par\emph{The case} $N=V_{4}$. A triple coincidence has trivial stabilizer in $V_{4}$, since its exceptional index would
have to be fixed. Therefore $n=2$. The irreducible invariant conic has equation $a_{0}A^{2}+b_{0}B^{2}+c_{0}L^{2}=0$ with $a_0 b_0 c_0\ne0$. Indeed its defining quadratic spans a character line, and each nontrivial character
gives only one mixed monomial, which is reducible. A diagonal form missing a term is also reducible
over $\mathbb{C}$. Each point on the conic with $A=B$ is a collision and must have nontrivial stabilizer. It
cannot have $A=B=0$, so $L=0$, giving $a_{0}+b_{0}=0$. The intersections with $A=L$ and $B=L$
give the two other pair sums zero, a contradiction.

\emph{The case} $N=A_{4}$. There is just one ordered geometric component, so $\Gamma$, its normalization $C$, and
the map $C\to \Pi$ are defined over $\mathbb{Q}$. The curve $C$ has no real point. Otherwise this genus-zero
curve would be $\mathbb{P}^{1}$ over $\mathbb{R}$. The faithful action on its real circle would preserve orientation, since
$A_{4}$ has no quotient of order two. A finite group of orientation-preserving circle homeomorphisms
is cyclic. A finite-order element fixing a point is the identity by cutting the circle there and using
monotonicity, so the group acts faithfully by cyclic permutations on a finite orbit.

The two fixed points of $\tau =(12)(34)$ on $C$ are exchanged by complex conjugation and also by
either other involution, since the involutions commute and stabilizers are cyclic. Their images are
collisions fixed by $\tau$ in $\Pi$, hence real. Indeed the fixed locus consists of $[1:0:0]$ in $(A,B,L)$ and
the line $A=0$, where the centered coordinates are $(u,- u,v,- v)$ and collision forces $uv=0$ or
$u=\pm v$. Thus the images coincide and are fixed by all of $V_{4}$. They must be a coordinate point. At either of the other two coordinate points the two equal pairs are exchanged by $\tau$, so $(1,1,- 1,- 1)$
is a permitted nonzero residue vector fixed by $\langle \tau \rangle$. This is impossible. Hence the images are both
$[1:0:0]$, and cyclic permutation gives the corresponding assertions for the other involutions.

Now count the zeros of the section $A$ on $C$. At each of the two points mapping to the $B$-axis
the local expression $A/B$ changes sign under the fixing involution. Its order is odd, since the
tangent action is $- 1$. The two orders agree by the other involutions. The same holds at the two
points mapping to the $L$-axis, using $A/L$. Together these four orders sum to a multiple of four,
and all remaining zeros occur in free $V_{4}$-orbits. Thus $4\mid n$, since the pullback of $\mathcal O_\Pi(1)$ has degree $n$.

On the other hand each branch above a triple coincidence has nontrivial stabilizer fixing its
exceptional index, necessarily the order-three subgroup for that index. Its two fixed points on $C$
are conjugate and the triple image is real, so if either lies above this triple both do, with equal
$m_{v}$. No other branch is possible over it. Transitivity on the four indices now gives either no
common zeros or eight with the same multiplicity $m$. Taking $m=0$ in the first case, \eqref{eq:9.3} yields
$2n=4+8m$, contradicting $4\mid n$.

This proves that the differentials of Lemma~\ref{stmt:9.1} always exist in the remaining threefold cases.
Proposition~\ref{stmt:8.5} and the translation induction of Section~\ref{subsec:9.1} complete the proof. Thus, under \eqref{eq:8.2},
the $A_{4}$ quartics and the nondecomposable transitive $V_{4}$ quartics each contribute $O_{\varepsilon}(H^{1+\varepsilon})$.

\section{The symmetric group}\label{sec:10}

A transitive subgroup of $S_4$ has order $4$, $8$, $12$ or $24$. At order four it acts regularly, at eight it is a Sylow subgroup, and at twelve it is the kernel of the sign character. Thus Table~\ref{tab:1} exhausts the transitive actions. Its last six rows exhaust the separable reducible quartics. The separable box has size $(2H+1)^4-Z_\Delta(H)$ with $Z_\Delta(H)=O(H^2)$ by Section~\ref{subsec:4.2}. Subtracting the other ten actions from this total gives unconditionally
\[
N_{S_{4}}(H)=(2H+1)^{4}- c_{S}H^{3}- c_{D}H^{2}(\log H)^{2}- N_{A_{4}}(H)+O(H^{2}\log H).
\]

Here the $S_{3}$ and $D_{4}$ terms are supplied by Theorems~\ref{thm:11} and~\ref{thm:4}, and the largest remaining count
apart from $A_{4}$ is that of the intransitive Klein group. Unconditionally, the first upper bound in Theorem~\ref{thm:2} absorbs both the $A_4$ term and the dihedral correction into $O_\eps(H^{2+\eps})$. Under \V, taking $\eps=1/2$ in the conditional bound for $A_4$ puts that term inside $O(H^2\log H)$. This proves Theorem~\ref{thm:1}.

\section{An unconditional asymptotic on a larger region}\label{sec:11}

The cutoff in Proposition~\ref{stmt:5.3} excludes short vectors in each dual lattice separately. We can include
many more fields by counting all the short vectors together. We do this in three ways. The first
uses a lattice in the cyclic cubic field, the second a short arc on a circle and the third a family of
integral conics. The field discriminant and the resolvent discriminant play different roles in these
counts.

\subsection{The region and the result}\label{subsec:11.1}

For an $A_{4}$ quartic field $L$ of either signature with cyclic cubic resolvent field $K$, write
\[
Y=\sqrt{D_{L}},d_{K}=\sqrt{D_{K}},x=\log _{H}Y,y=\log _{H}d_{K},\kappa =\kappa _{A_{4}},\ell =\log H.
\]

For an integral generator, sort the absolute values of the conjugates as $R_{1}\le R_{2}\le R_{3}\le R_{4}$. Let
$N_{\mathrm{av}}(H)$ count polynomials in $N_{A_{4}}(H)$ with a totally real root field, subject to
\[
R_{1}\ge \ell ^{2},H/\ell \le R_{1}R_{2}R_{3}R_{4}\le H\tag{11.1}\label{eq:11.1}
\]
and at least one of the following conditions, where $B_{H}=\exp (\ell /\sqrt{\log \ell })$ for large $H$.
\begin{align}
 Y^2&\le R_2^2R_3R_4/\ell^{16}, \tag{11.2}\label{eq:11.2}\\
 Y^2d_K&\le R_2^3R_3^2R_4/B_H \quad\text{and}\quad
 Yd_K\le R_2^3R_3/B_H, \tag{11.3}\label{eq:11.3}\\
 Y^2d_K&\le R_2^3R_3^2R_4/B_H \quad\text{and}\quad
 Y^2\le R_2^4R_3R_4/B_H, \tag{11.4}\label{eq:11.4}\\
 Y^3&\le d_KR_2^4R_3R_4/B_H. \tag{11.5}\label{eq:11.5}
\end{align}

These margins allow for divisor estimates and have no effect on the limiting region in logarithmic
coordinates.

\fixedlabel{stmt:11.1}{11.1}\textbf{Theorem 11.1.} \emph{Unconditionally,}
\[
N_{\mathrm{av}}(H)\sim \frac{34949\kappa }{126000}H(\log H)^{5}.
\]

\emph{More generally, let} $u$ \emph{be uniform on} $\{u_i\ge0,\ \sum_i u_i=1\}$\emph{, write} $r=u_{(2)},\ t=u_{(3)},\ z=u_{(4)}$ \emph{in}
\emph{increasing order, and set} $x_{0}=r+(t+z)/2$\emph{. Let} $\mathcal{R}(u)$ \emph{be the portion of} $0<y<x$ \emph{on which} $x<x_{0}$
\emph{or} $3x- y<4r+t+z$ \emph{or}
\[
2x+y<3r+2t+z\quad\text{and}\quad (x+y<3r+t\ \text{or}\ x<x_0+r).
\]

\emph{For any continuous function} $F$ \emph{on} $[0,4]^{2}$,
\[
\lim_{H\to\infty}\frac{1}{H(\log H)^5}
  \sum_{f\text{ in }N_{\mathrm{av}}(H)} F(x,y)
 =\frac{4\kappa}{3}\,\mathbb E\iint_{\mathcal R(u)} F(x,y)\,dx\,dy.\tag{11.6}\label{eq:11.6}
\]

\subsection{The joint distribution of two discriminants}\label{subsec:11.2}

The integer $q_{L}=Y/d_{K}$ is the index in $\mathcal{O}_{K}$ of the cubic resolvent order of $\mathcal{O}_{L}$, by [\bibnumber{99}, (2.1)--(2.2)].
In particular $0\le y\le x$. We need the following refinement of \eqref{eq:5.3}.

\fixedlabel{stmt:11.2}{11.2}\textbf{Lemma 11.2.} \emph{Put} $\kappa=\kappa_{A_4}$\emph{. Uniformly for} $1\le R\le T$, $T\ge 3$\emph{, the number of totally real} $A_{4}$ \emph{fields}
$L$ \emph{with} $Y\le T$ \emph{and} $d_{K}>R$ \emph{is}
\[
\frac{\kappa }{2}T\log (T/R)+O_{\varepsilon}\bigl(T(\log\log(3T))^{3+\varepsilon}\bigr).\tag{11.7}\label{eq:11.7}
\]

\emph{On every fixed triangle} $0\le y\le x\le B$\emph{, the measures}
\[
\frac{1}{(\log H)^2}\sum_{L\text{ totally real}}\frac{\delta_{(x,y)}}{Y}
 \quad\text{converge weakly to}\quad\frac{\kappa}{2}\,dx\,dy,
\]

\emph{where the sum is over isomorphism classes with} $Y\le H^{B}$ \emph{and} $\delta$ \emph{denotes a point mass. For both}
\emph{signatures combined the leading constants in both assertions are four times as large.}

\emph{Proof.} We give the cutoff argument for both signatures at once. Let $a_K^{\rm all}(m)=a_K(m)$ count fields with resolvent $K$ and $q_L=m$, and $a_K^+(m)$ the totally real ones. Write $\Psi_K(s)$ for the principal series with local factor $M_{1,K}(2^{-s})$ of Section~\ref{subsec:15.4} and factors $1+3p^{-s}$ at odd split primes, $1$ elsewhere. For $\Re s>1$ the formulas of Cohen and Thorne [\bibnumber{31}, Theorems~1.4(1) and~9.1] read
\[
 \frac13+\sum_{m\ge1}\frac{a_K^\bullet(m)}{m^s}
 =b_\bullet\bigg(\frac{\Psi_K(s)}{3}+\sum_{F\in\mathcal F_\bullet(K)}\Theta_F(s)\bigg),
 \qquad b_{\rm all}=1,\quad b_+=\tfrac14 .
\]
For both signatures together the auxiliary fields $F$ are totally real with resolvent $K$ and $q_F\in\{1,2,4,8\}$, requiring total ramification at $2$ if $q_F=8$. For the real count we drop the signature restriction on $F$. Each family has size $O(h_2(K))$, where $h_2(K)=|\Cl(K)[2]|$. Indeed the corresponding quadratic extensions of $K$ are unramified away from $2$ and infinity [\bibnumber{31}, Theorem~2.2]. Each extension determines the normal closure of $F$, hence $F$ up to isomorphism. There are at most eight parity patterns above $2$. For each, the square classes form at most one coset of the group of classes of even valuations. Mapping $(\alpha)=\mathfrak a^2$ to $[\mathfrak a]$ gives image in $\Cl(K)[2]$ and kernel the units modulo squares, of size eight.
\par
The principal contribution is $2b_\bullet\kappa T\log(T/R)+O(T)$ by \eqref{eq:15.9}, proved independently in Section~\ref{subsec:15.4} from [\bibnumber{99}, \S\S3--5]. The subtractions of $1/3$ cost $O(T)$ by [\bibnumber{99}, Theorem~1.5]. Each $\Theta_F$ is the product of $M_{2,F}(s)$ of [\bibnumber{31}, Theorem~1.4(1)], a polynomial in $2^{-s}$ of degree at most four with bounded coefficients, and the odd squarefree series with prime coefficients $3,-1,0$ for splitting types $(1111),(22)$ and all others, respectively. Thus we need its odd partial sums $S_F(t)$ at $t=T/(2^jd_K)$, $0\le j\le4$.
\par
For $d_K>T^{1/100}$ use Section~\ref{subsec:B.2} below. In $U<d_K\le2U$ there are $O(U^{3/5})$ exceptions. The trivial bound $|S_F(t)|\ll t(1+\log t)^2$ for $t\ge1$ gives total cost $O(T^{1-1/250}(\log T)^2)$. Otherwise $|S_F(t)|\ll_\eps t/(\log t)^2$ for $t\ge z_0=\exp(C_\eps(\log\log(3T))^{1+\eps/3})$. There are $O(U)$ auxiliary fields in each block by [\bibnumber{99}, Theorem~1.5]. Summing over dyadic $t\ge z_0$ costs $O_\eps(T)$. For $1\le t<z_0$ the trivial estimate costs $O(T(1+\log z_0)^3)$, as required. Terms with $t<1$ vanish.

For $R<d_K\le T^{1/100}$ follow [\bibnumber{99}, \S3 and after (6.14)]. The quadratic character of $K$ attached to $F$ is nonprincipal with bounded conductor. Its ideal sum up to $v$ is $\ll(d_Kv)^{1/2}(\log(2d_K))^3$ by Landau [\bibnumber{72}, p.~479]. Dividing $\Theta_F$ by this $L$-series gives coefficients $g(m)$ satisfying, for every $\eta>0$,
\[
\sum_{m\ge1}|g(m)|m^{-1/2-\eta/2}\ll_\eta d_K^{\eta/2}
\]
as in [\bibnumber{99}, Lemma~3.2]. Indeed, away from $2d_K$ the linear terms agree by induction of characters (Section~\ref{subsec:B.2}). Thus the local factors of the absolute series are $1+O(p^{-1-\eta})$ there, since the quotient has polynomial local factors of bounded degree and coefficients. At odd primes dividing $d_K$ the factors are $1+O(p^{-1/2})$, hence at most $p^{\eta/2}$ for all sufficiently large $p$ in terms of $\eta$. The factor at $2$ costs an absolute constant. The contribution from convolution up to $T/d_K$ is therefore
\[
\ll \sqrt T\,(\log(2d_K))^3
     \sum_{m\le T/d_K}\frac{|g(m)|}{\sqrt m}
\ll_\eta T^{1/2+\eta}
\]
per field, using $m^{\eta/2}\le (T/d_K)^{\eta/2}$ and absorbing logarithms. For $\eta=1/10$ this gives a total of $O(T^{61/100})$ over $O(T^{1/100})$ fields, by [\bibnumber{99}, Theorem~1.5]. This proves \eqref{eq:11.7} uniformly in $R$.

Finally, for $0\le a\le b\le B$ take $R=H^{a}$ and sum $1/Y$ by partial summation up to $H^{b}$. The
counting function vanishes for $T\le R$. After normalization the mass of $y>a$, $x\le b$ is
\[
\frac{\kappa}{4}(b-a)^2
 +O_{B,\eps}\left(\frac{(\log\log(3H))^{3+\eps}}{\log H}\right).
\]

This estimate is uniform, including when $H^{a}<3$ by bounding the initial interval separately.
Differences give convergence on rectangles clipped to the triangle, since $d_{K}>1$. Approximation on
a finite grid proves weak convergence and also convergence on every fixed region whose boundary
has area zero.\hfill\ensuremath{\square}\par

\subsection{A lattice in the cubic resolvent}\label{subsec:11.3}

Fix a geometric box in the four real embeddings, as in the proof of Proposition~\ref{stmt:5.2}, with ratio
$q>1$ and signs fixed. For the box estimates use $R_{i}$ for the lower endpoints of the absolute values,
relabeling the embeddings in increasing order. We allow $R_{1}\ge \ell ^{2}/q$. Write $E_{L}$ for the number of
nonzero $\beta$ in the codifferent of $L$ satisfying
\[
| \beta _{i}| \le \ell /R_{i}(1\le i\le 4).
\]

Their traces are integers of absolute value $O_{q}(1/\ell )$ and hence are zero for large $H$. Every such $\beta$
generates $L$, which has no proper intermediate field.

\fixedlabel{stmt:11.3}{11.3}\textbf{Lemma 11.3.} \emph{Fix} $K$ \emph{and a dyadic interval} $U\le Y<2U$\emph{. Set}
\[
A=\ell \sqrt{2U}/R_{2},B=\ell \sqrt{2U}/R_{3},C=\ell \sqrt{2U}/R_{4}.
\]

\emph{Summing over the totally real} $A_{4}$ \emph{fields in that interval with resolvent} $K$\emph{, we have}
\[
\sum_L E_L\ll(1+A^2)(1+AB)(1+BC).
\]

\emph{Proof.} Put $X_{i}=\sqrt{Y}\beta _{i}$ and
\[
(v_{1},v_{2},v_{3})=(X_{3}+X_{4},X_{2}+X_{4},X_{2}+X_{3}).
\]

The three squares $v_{i}^{2}$ are the conjugates of $\xi =Y(\beta _{3}+\beta _{4})^{2}\in K$. Indeed opposite pairs give the
same square by trace zero, and the action on the three pair partitions has kernel $V_{4}$. No pair sum
is zero, since the minimal polynomial of $\beta$ would then be even, giving a quadratic subfield. For a
given $\xi$ the number of possible pairs $(L,\beta )$ is absolutely bounded. To see this, the product of the
three unscaled pair sums is, up to sign, the third elementary symmetric function $e_{3}(\beta )$, so
\[
N_{K/\mathbb{Q}}\xi =Y^{3}e_{3}(\beta )^{2}.
\]

This fixes the square class of $Y$. For $p>3$ the inertia is tame, with a nonidentity generator
either a double transposition or a three-cycle. Thus $v_{p}(Y)$ is zero or one. At $2,3$ the exponents
are absolutely bounded. Indeed a local factor of ramification index $e$ has different exponent at
most $e- 1+ev_{p}(e)$, by differentiating an Eisenstein polynomial over the maximal unramified
subextension. The nonzero derivative terms at a uniformizer have distinct valuations modulo $e$.
Consequently there are $O(1)$ choices of $Y$. Choosing the signs and order of the three square roots
of the conjugates of $\xi /Y$ recovers the $\beta _{i}$ by linear inversion and trace zero. This determines the
field with its generator up to isomorphism.

Let $\mathfrak{p}$ be the product of the primes of $K$ above the ramified rational primes $p>3$ of $K$. For
some absolute integer $M$ supported on $2,3$ we have
\[
M\xi \in \mathfrak{p}^{- 1}.
\]

In fact, in the normal closure, normalize valuations by $v_{p}(p)=1$. At $p>3$ with inertia of order
two, all $\beta _{i}$ have valuation at least $- 1/2$ by the tame different formula, so $\xi$ is integral. At inertia of
order three the lower bound is $- 2/3$ and $v_{p}(\xi )\ge - 1/3$. Here $p$ is totally ramified in $K$. Unramified
primes cause no denominators and the bounds on the wild differents suffice at $2,3$.

The real embedding lattice of $\mathfrak p^{-1}$ has covolume $d_{K}/N\mathfrak{p}\asymp 1$, since each $p>3$ ramified in $K$
contributes one factor $p$ to both quantities. Its shortest vector has length $\gg 1$. Indeed its rational
elements are integers. If $w$ is nonrational and $\sigma$ generates $\operatorname{Gal}(K/\mathbb{Q})$, the vectors $1,w,\sigma w$ are
independent, since on the plane perpendicular to $1$ the cyclic permutation is a rotation by $120^{\circ}$.
Their determinant has absolute value $\gg 1$ and is $O(\Vert w\Vert ^{2})$. It follows by packing that any unit
cube contains $O(1)$ possible triples of conjugates of $\xi$, even allowing permutations.

It remains to count the unit cubes. We have
\[
| v_{1}| \le 2B,| v_{2}| ,| v_{3}| \le 2A,v_{1}+v_{2}- v_{3}=2X_{4}=O(C).
\]

Fix the signs and order of the $| v_{i}|$. The largest two moduli differ by $O(B)$, so their squares occupy
$O((1+A^{2})(1+AB))$ pairs of unit intervals. For two triples in the same such pair let $W$ be the
larger of the two minima, one from each triple. Thus $W\le 2B$. Each of the two larger signed entries changes by $O(1/(1+W))$,
by factoring the difference of their squares when $W\ge 1$. The displayed linear relation shows that
the remaining entry changes by $O(C+1/(1+W))$, hence its square changes by $O(1+BC)$. This
proves the lemma.\hfill\ensuremath{\square}\par

\subsection{An angular estimate for short dual vectors}\label{subsec:11.4}

The following normalization will serve both the angular and the conic estimates. Take $M,U,D\ge 1$
and $1\le R_{1}\le R_{2}\le R_{3}\le R_{4}$. We count pairs $(L,\beta )$ with $L$ totally real of group $A_{4}$, $M\le Y<2M$,
$D\le d_{K}<2D$, and
\[
0\ne\beta\in\mathfrak D_L^{-1},\qquad
 \operatorname{Tr}_{L/\Q}\beta=0,\qquad
 |\beta_i|\le U/R_i\quad(1\le i\le4).\tag{11.8}\label{eq:11.8}
\]

We may fix any labeling of the embeddings in each field. We will apply these estimates with $U=\ell$.

\fixedlabel{stmt:11.4}{11.4}\textbf{Lemma 11.4.} \emph{After multiplying} $\beta$ \emph{in} \eqref{eq:11.8} \emph{by the fixed integer} $2^{3}3^{2}$\emph{, let} $e_{j}$ \emph{be the elementary}
\emph{symmetric functions of the new conjugates, still denoted by} $\beta _{i}$\emph{. Then}
\[
P=Ye_{2},R=Y^{2}e_{4},C=Yde_{3}
\]

\emph{are nonzero integers, where} $d$ \emph{is the prime-to-}$6$ \emph{part of} $d_{K}$\emph{. Moreover} $4| R| <P^{2}$, $P^{2}+12R>0$
\emph{and}
\[
| P| \ll MU^{2}/R_{2}^{2},| R| \ll | P| MU^{2}/(R_{3}R_{4}).
\]

\emph{Proof.} The multiplier clears denominators at $2,3$ by the local different bound in Lemma~\ref{stmt:11.3}.
Indeed the pole order with $v_p(p)=1$ is at most $1-1/e+v_p(e)$, which for $e\le 4$
is at most $11/4$ at $2$ and $5/3$ at $3$.
At $p>3$ the valuations of the conjugates are at least $- 1/2$ for order-two inertia, $- 2/3$ for
order-three inertia and zero or greater otherwise. In either ramified case $v_{p}(Y)=1$, while $v_{p}(d)=1$
precisely in the order-three case. Since the $e_j$ are rational, we can round each lower
bound for $v_p(e_j)$ up to the nearest integer. Thus the respective lower bounds for
$v_p(e_2),v_p(e_3),v_p(e_4)$ are $(-1,-1,-2)$ for inertia of order two and
$(-1,-2,-2)$ for inertia of order three. This proves integrality. A zero $C$ would
make the minimal polynomial even, contrary to the absence of quadratic subfields. Now
$P=-Y\sum_i\beta_i^2/2<0$, and the arithmetic--geometric mean inequality on the four squares gives
$4| R| <P^{2}$, strictly since the conjugates are distinct. Apply \eqref{eq:8.1} to the roots $\sqrt{Y}\beta _{i}$. Their
discriminant is positive, whence $P^{2}+12R>0$. Trace zero gives $| \beta _{1}| \ll U/R_{2}$ and $| \beta _{1}\beta _{2}| \le | P| /Y$,
proving the size bounds.\hfill\ensuremath{\square}\par

\fixedlabel{stmt:11.5}{11.5}\textbf{Lemma 11.5.} \emph{The number of pairs in} \eqref{eq:11.8} \emph{is}
\[
\ll_\eps (2MU)^\eps\frac{M^3 U^6}{R_2^4R_3R_4}
 \left(1+D\frac{R_2}{R_3}\right).
\]

\emph{Proof.} Keep the normalization of Lemma~\ref{stmt:11.4}. Set
\[
I_0=P^2+12R,\qquad T=72PR-2P^3,\qquad
 \xi=T-27Y^3e_3^2+3\sqrt{-3}\,Y^3\prod_{i<j}(\beta_i-\beta_j).
\]

By \eqref{eq:8.1}, $N\xi =4I_{0}^{3}$ in $\mathbb{Q}(\sqrt{- 3})$. The Vandermonde is rational since the action is even, and
$dY^{3}e_{3}^{2}=(Y/d)C^{2}$ is integral. The norm equation now gives $d\xi \in \mathbb{Z}[(1+\sqrt{- 3})/2]$, since a rational
number whose square times $3$ is integral is itself integral. For fixed $P,R,\xi$, the positive rational
number $(T- \Re \xi )/27=Y^{3}e_{3}^{2}$ determines the square class of $Y$, so there are $O(1)$ choices of $Y$ by
the tame and wild bounds above. The two signs of $e_{3}$ then give at most two polynomials for the
scaled $\beta$, each determining the field and at most four generators there.

Fix $P,R$ and put $J=| P|$. In the Euclidean ring of Eisenstein integers, $d\xi$ has an integral divisor
$\alpha$ of norm $4I_{0}^{3}$. Indeed its norm is $4I_{0}^{3}d^{2}$. At a split prime select the requisite total exponent from
the two factors, at a ramified prime use the unique factor, and at an inert prime the requisite norm
exponent is even because the extra factor is a square. The number of choices of $\alpha$ is $O_{\varepsilon}((2MU)^{\varepsilon})$
by the divisor bound and finiteness of the units. For each such choice the points $\xi /\alpha$ are on the
unit circle and have integral multiples by $d\ll D$. Distinct points of this kind have distance
$\gg D^{-1}$. Indeed, for two such points $w,w'$ with respective denominators $d,d'$, the squared
distance $|w-w'|^2=2-\operatorname{Tr}_{\mathbb Q(\sqrt{-3})/\mathbb Q}(w\overline{w'})$
has denominator dividing $dd'$.

If $J$ is at most a sufficiently large fixed multiple of $MU^{2}/R_{3}^{2}$, use the full circle. Otherwise
$| R| \ll JMU^{2}/R_{3}^{2}$ implies $I_{0}\asymp J^{2}$. Five differences in the Vandermonde after scaling by $\sqrt{Y}$ are
$O(\sqrt{J})$ and the difference of the last two is $O(\sqrt{M}U/R_{3})$. Thus
\[
| \Im \xi | /| \xi | \ll \sqrt{M}U/(R_{3}\sqrt{J}).
\]

In both cases we can use arcs of total length $O(\sqrt{M}U/(R_{3}\sqrt{J}))$ about the two real directions,
rotated by $\alpha^{-1}$ on passing to the unit circle. This gives $O(1+D\sqrt{M}U/(R_{3}\sqrt{J}))$ points per choice
of $\alpha$. Sum this bound over $0<| R| \ll JMU^{2}/(R_{3}R_{4})$ and then $1\le J\ll MU^{2}/R_{2}^{2}$ to obtain the
result.\hfill\ensuremath{\square}\par

\subsection{A conic estimate for short dual vectors}\label{subsec:11.5}

\fixedlabel{stmt:11.6}{11.6}\textbf{Lemma 11.6} (Large cubic resolvent discriminant)\textbf{.} \emph{The number of pairs in} \eqref{eq:11.8} \emph{is}
\[
\ll_\eps (MU)^\eps\left(
 \frac{M^4U^6}{DR_2^4R_3R_4}+\frac{M^2U^3}{R_2^{4/3}R_3R_4^{2/3}}
 \right).
\]

\emph{Proof.} Retain the fixed multiplier, $e_{j},P,R,Y$ of Lemma~\ref{stmt:11.4}. Write $d$ for the prime-to-$6$ part of
$d_{K}$, and put $q=Y/d$. Then $d\asymp D$ and $q\asymp Q:=M/D$. Indeed the different bound in Lemma~\ref{stmt:11.3}
bounds the factors at $2,3$ absolutely. At $p>3$ the inertia generator in $A_{4}$, if nontrivial, is a double
transposition or a three-cycle. Either gives discriminant exponent two in $L$, since in the tame case
the exponent is the degree minus the number of inertia orbits. Only the three-cycle has nontrivial
image in $A_{4}/V_{4}$, and gives exponent two in $K$. Thus $d$ is squarefree and $q$ is an integer coprime to $d$.

With $C=Yde_{3}$ as before set
\[
I_{0}=P^{2}+12R,T=72PR- 2P^{3},J_{0}=dT- 27qC^{2}.
\]

Applying \eqref{eq:8.1} to the polynomial of $\sqrt{Y}\beta _{i}$ as in Lemma~\ref{stmt:11.5} gives
\[
J_0^2+27W^2=4d^2 I_0^3,\qquad
 W=dY^3\prod_{i<j}(\beta_i-\beta_j).\tag{11.9}\label{eq:11.9}
\]

Here $W$ is rational, and $3W$ is integral since $27W^{2}$ is integral. In fact $W$ is integral as well by the
fixed multiplier at $3$.

\emph{The common divisor.} Let $h=\gcd (d,J_{0},W)$. Then $h| C$ by the formula for $J_{0}$. Also $h| I_{0}$. To see
this, the cubic in Lemma~\ref{stmt:8.1} for $\beta$, with its roots multiplied by $Y$, is
\[
Z^{3}- 432I_{0}Z- 1728J_{0}/d.
\]

Each prime $p| h$ makes this a $p$-integral polynomial. Its three roots are conjugates in $K$, where
$p$ is totally ramified, so have equal reductions. Their sum is zero and $p>3$, so all reduce to
zero. This proves the divisibility as $h$ is squarefree. Since $I_{0}>0$, given $P,R$ there are $O_{\varepsilon}((MU)^{\varepsilon})$
choices of $h$.

\emph{A conic for fixed} $P,R,h,q$. Put $d^{\prime}=d/h$, $C^{\prime}=C/h$. In the Eisenstein integers $\mathcal{O}=\mathbb{Z}[(1+\sqrt{- 3})/2]$,
write
\[
(J_{0}+3\sqrt{- 3}W)/h=\alpha z^{2},Nz=d^{\prime},N\alpha =4I_{0}^{3}.
\]

Indeed each prime dividing $d^{\prime}$ divides the norm on the left to order at least two, but does not divide
the element by the definition of $h$. Hence it splits and the square of one prime above it divides the
element. The ring is Euclidean, so these choices give $z$. The possibilities for $\alpha$ number $O_{\varepsilon}((MU)^{\varepsilon})$
by dividing its norm in this ring and using the divisor bound. Write $z=x+y(1+\sqrt{- 3})/2$. Since
$d^{\prime}$ is squarefree, $(x,y)$ is primitive. Taking real parts gives the integral ternary conic
\[
F(x,y)=54qh(C^{\prime})^{2},F(x,y)=2TNz- 2\Re (\alpha z^{2}).
\]

The coefficients and the matrix of $F$ differ at most by fixed denominators. In real and imaginary
coordinates of $z$ the determinant is $4(T^{2}- N\alpha )$, and
\[
4I_{0}^{3}- T^{2}=432R(P^{2}- 4R)^{2}.
\]

In particular $A:=|R|(P^2-4R)^2\ne0$ by Lemma~\ref{stmt:11.4}. Clearing fixed denominators gives an
integral symmetric matrix with binary determinant of absolute value a fixed integer times $A$.

Let $g$ be the gcd of the entries of this last binary matrix. We have
\[
g^{1/2}\ll \gcd (P^{2},R).\tag{11.10}\label{eq:11.10}
\]

Indeed $T$ and the two rational coordinates of $\alpha$ are fixed rational linear combinations of the three
matrix entries. Thus $g| cT$ and $g^{2}| cI_{0}^{3}$ with a fixed positive integer $c$. Writing $v=v_{p}(g)$ gives
$v_{p}(I_{0})\ge 2v/3- O_{p}(1)$, where all losses are absolutely bounded and vanish for $p>3$ after restricting
the fixed denominators to powers of $2,3$. The identity $T=6PI_{0}- 8P^{3}$ implies $v_{p}(P)\ge v/3- O_{p}(1)$,
since otherwise the cubic term would have strictly smaller valuation than both other terms. Now
$12R=I_{0}- P^{2}$ gives $v_{p}(R)\ge 2v/3- O_{p}(1)$, proving \eqref{eq:11.10}.

Write $\Delta _{*}$ for the absolute determinant and $\Delta _{0}$ for the gcd of the two-rowed minors of the full
ternary matrix, again clearing fixed denominators. Its block structure gives
\[
\Delta _{*}\asymp qhA,\Delta _{0}\ll hg\gcd (q,A).
\]

The box for $x,y$ has sides $O(\sqrt{D/h})$. Since $\max _{i}| \beta _{i}| ^{2}\le 2| P| /Y$ and every triple contains an index
at least three, we have $| C^{\prime}| \ll D| P| U/(hR_{3})$. For a nonempty box these bounds can be taken at
least one since $d^{\prime}\ge 1$ and $C'\ne0$. Browning and Heath-Brown [\bibnumber{19}, Corollary 2] bound the number
of primitive conic solutions in a box of side scales with product $V$ by
\[
\ll\tau(\Delta_*)\left(1+\left(V\Delta_0^{3/2}/\Delta_*\right)^{1/3}\right).
\]

A solution determines $d^{\prime},C^{\prime}$, hence $Y$ and the minimal polynomial of $\beta$. It therefore gives at most
four pairs. Using $V\ll D^{2}| P| U/(h^{2}R_{3})$, dropping the resulting negative power of $h$, and using
\eqref{eq:11.10}, the bound per conic is
\[
\ll_\eps(MU)^\eps\left[
 1+\left(\frac{D^2|P|U}{QR_3 A}\right)^{1/3}
 \gcd(P^2,R)\gcd(q,A)^{1/2}\right].
\]

\emph{Summing the conics.} For $q\asymp Q$ the sum of $\gcd(q,A)^{1/2}$ is $O(Q\tau (A))$, by summing over divisors of
$A$. Put
\[
X=MU^{2}/R_{2}^{2},Z=MU^{2}/(R_{3}R_{4}).
\]

Then $0<| P| \ll X$ and $0<| R| \ll | P| Z$ by the bound on $\max _{i}| \beta _{i}| ^{2}$ and the two remaining factors.
The first term thus costs $O_{\varepsilon}((MU)^{\varepsilon}QX^{2}Z)$. For the second we claim
\[
\sum_{\substack{0<|R|\ll|P|Z\\4|R|<P^2}}
 \frac{\gcd(P^2,R)}{|R|^{1/3}|P^2-4R|^{2/3}}
 \ll\tau(P^2)(Z/|P|)^{2/3}.
\]

Expand the gcd from above by the sum of its positive divisors $j$. For $| R| \le P^{2}/8$ the last factor
in the denominator is $\gg|P|^{4/3}$, and summing $j|R|^{-1/3}$ over multiples of $j$ costs $O((| P| Z)^{2/3})$.
Otherwise $Z\gg | P|$ and $P^{2}- 4R$ runs through positive multiples of $j$ up to $2P^{2}$. Summing
$j(P^2-4R)^{-2/3}$ costs $O(| P| ^{2/3})$, canceled by $|R|^{-1/3}$. This proves the claim. Finally the sum over
$P$ of $|P|^{1/3}(Z/|P|)^{2/3}$ is $O((XZ)^{2/3})$. All divisor counts are absorbed by decreasing $\varepsilon$, since all
integers have polynomial size in $2MU$. The second term is therefore bounded up to $(MU)^{\varepsilon}$ by
\[
Q\left(\frac{D^2U}{QR_3}\right)^{1/3}(XZ)^{2/3}
 =\frac{M^2U^3}{R_2^{4/3}R_3R_4^{2/3}},
\]
which completes the proof.\hfill\ensuremath{\square}\par

\subsection{Controlling all generators in the exceptional fields}\label{subsec:11.6}

Write $\mathcal{B}$ for our signed box. Its lattice count satisfies
\[
\#(\Lambda_L\cap\mathcal B)\ll_q
 \frac{\operatorname{vol}(\mathcal B)}{Y}(1+E_L).\tag{11.11}\label{eq:11.11}
\]

Indeed scale by $\mathrm{diag}(R_{i}^{- 1})$ and majorize the indicator of the resulting box by a constant depending
on $q$ times $e^{-\pi\lVert v\rVert^2}$. Poisson summation gives the Gaussian sum on the scaled dual divided by
the scaled covolume. Every unit cube of that dual has at most $1+E_{L}$ points by subtraction of
one point, and the Gaussian suprema over the unit cubes are summable. If $E_{L}=0$, the covering
radius argument of Lemma~\ref{stmt:5.1} instead gives the equivalent $(1+O_{q}(1/\ell ))\operatorname{vol} (\mathcal{B})/Y$.

We may multiply the right sides of \eqref{eq:11.2}--\eqref{eq:11.5} by arbitrary fixed positive constants. In \eqref{eq:11.2}
we have $E_{L}=0$ by trace zero and the norm bound
\[
Y^{- 2}\le | N_{L/\mathbb{Q}}\beta | \le 3\ell ^{4}/(R_{2}^{2}R_{3}R_{4}).
\]

For fields outside this first range split $Y$ and $d_{K}$ into dyadic intervals $[M,2M)$ and $[D,2D)$. In
each pair of intervals we estimate $\sum_L E_L/Y$ for the indicated subset of fields.

First consider \eqref{eq:11.3}. Use $M$ for the dyadic scale called $U$ in Lemma~\ref{stmt:11.3}. Failure of \eqref{eq:11.2}
gives $M\gg R_{2}\sqrt{R_{3}R_{4}}/\ell ^{8}$, whence $A^2\ge AB\gg\ell^{-6}$ in that lemma. There are $O(D)$ cyclic cubic
fields in the latter interval by [\bibnumber{99}, Theorem 1.5]. We obtain
\[
\sum_L E_L/Y\ll \ell^{12}\frac{D}{M}(A^3B+A^3B^2C)
 \ll \ell^{18}\left(\frac{DM}{R_2^3 R_3}
 +\frac{DM^2}{R_2^3 R_3^2 R_4}\right)
 \ll \ell^{18}/B_H.
\]

For \eqref{eq:11.4} and \eqref{eq:11.5} we record the size of the divisor losses. In Lemmas~\ref{stmt:11.5} and~\ref{stmt:11.6} all factors
written as $(2MU)^{\varepsilon}$ or $(MU)^{\varepsilon}$ come from bounded products of divisor functions of positive integers
of size $(2MU)^{O(1)}$. With $U=\ell$ and $M\le H^{4}$ these losses are at most $\exp(O(\ell/\log\ell))=B_H^{o(1)}$.
Indeed in $\tau(n)=\prod_{p^a\parallel n}(a+1)$ the primes below $\sqrt{\ell }$ cost $\exp (O(\sqrt{\ell }\log \ell ))$, and for the others use
$a+1\le 2^{a}$ and $\sum a\ll\ell/\log\ell$. Fixed powers of $\ell$ can also be absorbed.

For \eqref{eq:11.4}, Lemma~\ref{stmt:11.5} now gives
\[
\sum_L E_L/Y\ll B_H^{o(1)}\left(\frac{M^2}{R_2^4R_3R_4}
 +\frac{DM^2}{R_2^3R_3^2R_4}\right)\ll B_H^{-1+o(1)}.
\]

Finally in \eqref{eq:11.5} we have $d_{K}\le Y$, hence $M^{2}\ll R_{2}^{4}R_{3}R_{4}/B_{H}$. Since $R_2^2\sqrt{R_3R_4}\le R_2^{4/3}R_3R_4^{2/3}$,
Lemma~\ref{stmt:11.6} gives
\[
\sum_L E_L/Y\ll B_H^{o(1)}\left(\frac{M^3}{DR_2^4R_3R_4}
 +\frac{M}{R_2^{4/3}R_3R_4^{2/3}}\right)\ll B_H^{-1/2+o(1)}.
\]

There are $O_{q}(\ell ^{2})$ pairs of intervals since $Y\ll H^{3}$ by the polynomial discriminant bound, also
clear for the enlarged boxes from the cutoffs. Thus both the actual lattice count for the fields
with $E_{L}>0$ and its volume prediction are $o_{q}(\operatorname{vol} (\mathcal{B}))$ after summing, by \eqref{eq:11.11}. This controls
multiplicities even in a field with many short dual vectors.

\subsection{Integration and evaluation of the constant}\label{subsec:11.7}

\emph{Proof of Theorem~\ref{stmt:11.1}}. First take $F\ge 0$. The preceding bounds allow us to use the volume
prediction in each box, with total error $o_{q}(\operatorname{vol} (\mathcal{B})\ell ^{2})$ there, uniformly. Here the total weight
$\sum_L 1/Y$ up to any fixed power of $H$ is $O(\ell ^{2})$ by \eqref{eq:5.3}. The weighted sum per unit volume divided
by $\ell ^{2}$ is therefore
\[
\frac{\kappa}{2}\iint_{\mathcal R(u)}F(x,y)\,dx\,dy+o_q(1)
\]
by Lemma~\ref{stmt:11.2}, where $V=\prod_i R_i$ and $u_{i}=\log R_{i}/\log V$ up to permutation. Indeed $\log V=\ell +O_{q}(\log \ell )$ and the thresholds in logarithmic coordinates differ from the limiting ones by
$O_{q}(1/\sqrt{\log \ell })$. The convergence is uniform in $u$: partition the compact square into a fixed fine grid.
The cells cut by the bounded number of straight boundary segments have total area uniformly
tending to zero with the mesh, and the limiting measure gives zero mass to grid edges. All fields
here lie in the square for large $H$ by the displayed cutoffs and $d_{K}\le Y$.

For precision, use the geometric intervals $[q^{j},q^{j+1})$ and inscribe and circumscribe the region
\eqref{eq:11.1}. Monotonicity in the ordered absolute values allows each field restriction to be imposed at
the lower or upper endpoints, which changes the right sides only by bounded factors. For a lower
bound discard boxes with any repeated index, so every lattice point is a generator. The discarded
boxes have total volume $O_{q}(H\ell ^{2})$ by the index sum argument in Proposition~\ref{stmt:5.2}, hence they cost
$o_{q}(H\ell ^{5})$ even in the upper bound. For large $H$ all four absolute values exceed $6$, so the product
bound suffices for the height bound. No division by an automorphism factor is needed.

Writing $\alpha _{i}$ for the real conjugates and $s=\sum_i\log|\alpha_i|$, the volume differential in all orthants is
$(16/6)e^{s}s^{3}ds$ times the uniform probability measure on the simplex of the normalized logarithms.
Replacing the box endpoints by actual coordinates changes these normalized logarithms by $O_{q}(1/\ell )$
and hence changes the limiting integral by $o_{q}(1)$. The lower product boundary costs $O_{q}(H\ell ^{2})$ in
volume and the small excluded coordinates occupy simplex strips of width $O_{q}(\log \ell /\ell )$ on the shell.
At the upper boundary the inner and outer comparisons use $H/q^{4}$ and $Hq^{4}$. Letting $q\downarrow 1$ now
proves \eqref{eq:11.6}. Subtraction of a constant extends it to all continuous $F$.

For $F=1$, the first region $x<x_{0}$ has area $x_{0}^{2}/2$ of expectation $53/360$ by Proposition~\ref{stmt:5.3}. For
$x\ge x_{0}$ write $h=x- x_{0}$ and put
\[
k=2r+(t- z)/2,p=r+t,k^{\prime}=k- r,p^{\prime}=p- 2r=t- r.
\]

Let $v_{+}=\max (v,0)$. For $0<h<r$ the conditions in Theorem~\ref{stmt:11.1} give the union, inside $0<y<x$,
of
\[
y<p- 2h,y>x_{0}- 2r+3h.
\]

The respective lengths are $p- 2h$ and $2r- 2h$ because $2r\le p\le x_{0}$. The overlap has length
$(k- 5h)_{+}$. Since $k\le 2r$, integration gives $rt+r^{2}- k_{+}^{2}/10$. For $h\ge r$ only \eqref{eq:11.3} contributes. Its
limiting region at $v=h- r\ge 0$ is $0<y<\min (p^{\prime}- 2v,k^{\prime}- v)$, of area
\[
(k_{+}^{\prime})^{2}/2- ((2k^{\prime}- p^{\prime})_{+})^{2}/4+((k^{\prime}- p^{\prime})_{+})^{2}/2.
\]

Indeed integrate the smaller of the two positive parts, splitting at $v=p^{\prime}- k^{\prime}$ if it is positive and
occurs before either vanishes.

The spacings
\[
w=(4u_{(1)},3(r- u_{(1)}),2(t- r),z- t)
\]
are uniform on the simplex by an invertible linear change on the ordered chamber. The simplex
moments $\mathbb{E}w_{i}^{2}=1/10$ and $\mathbb{E}w_{i}w_{j}=1/20$ for $i\ne j$ give $\mathbb{E}r^{2}=37/1440$ and $\mathbb{E}rt=29/720$. The
remaining evaluations are
\[
\begin{array}{ccc}
 v & \text{coefficients of }v\text{ in }w & \mathbb E(v_+)^2\\
 \hline
 k       &(1/2,2/3,0,-1/2)&323/5040\\
 k'      &(1/4,1/3,0,-1/2)&83/7200\\
 2k'-p'  &(1/2,2/3,-1/2,-1)&709/25200\\
 k'-p'   &(1/4,1/3,-1/2,-1/2)&181/36000
\end{array}
\]

For completeness, when $c_{1},c_{2}$ are distinct and positive and $c_{3},c_{4}\le 0$ the formula used here is
\[
\mathbb E(c\cdot w)_+^2=\frac{1}{10}\sum_{i=1}^2
 \frac{c_i^5}{\prod_{j\ne i}(c_i-c_j)}.
\]

Take independent exponential variables $E_{i}$ of mean one. By change of variables $S=\sum_i E_i$ is
independent of $w_{i}=E_{i}/S$, which have the required joint law, and $\mathbb{E}S^{2}=20$. Convolution gives
the tail of $c_{1}E_{1}+c_{2}E_{2}$ at $b\ge 0$ as $(c_{1}e^{- b/c_{1}}- c_{2}e^{- b/c_{2}})/(c_{1}- c_{2})$. Average at $b=v- c_{3}E_{3}- c_{4}E_{4}$,
integrate against $2vdv$ on $v\ge 0$, and divide by $20$. This proves the formula. Substitution gives
\[
\mathbb{E}\operatorname{area} (\mathcal{R}(u))=\frac{34949}{168000},\frac{4\kappa }{3}\mathbb{E}\operatorname{area} (\mathcal{R}(u))=\frac{34949\kappa }{126000},
\]
as asserted.\hfill\ensuremath{\square}\par

\section{A quantitative lower bound from varying the root sizes}\label{sec:12}

For a lower bound, an excess of generators in one box can compensate for a deficit elsewhere in the same field. To quantify this we study the successive minima under diagonal scaling, as in the parametric geometry of numbers of Schmidt and Summerer \cite{ref88}. We prove the required estimate for the volume where the last minimum is near one. No height hypothesis is used.

\subsection{The volume near a change of rank}\label{subsec:12.1}

Put $\ell =\log H$, $m=\log \ell$, taking $H$ sufficiently large. Let $\mathcal S=\{u\in\R_{\ge0}^4:\sum_i u_i=1\}$ with uniform
probability measure $\mu$. In a totally real quartic field $L$ put $Y=\sqrt{D_{L}}$. For positive scales $T_{i}$ let
$\lambda _{i}(T)$ be the successive minima in increasing order of $\mathrm{diag}(T_{i}^{- 1})\Lambda _{L}$ for the cube $[- 1,1]^{4}$. Write
\[
f_{i}(u)=\log _{H}\lambda _{i}((H^{u_{j}})_{j}),\theta =\log _{H}(H/Y),u_{(1)}=\min _{i}u_{i}.
\]

Each $f_{i}$ is $1$-Lipschitz in the sup norm by comparison of the scaled cubes. Minkowski's second
theorem gives $\sum_i f_i=-\theta+O(1/\ell)$.

\fixedlabel{stmt:12.1}{12.1}\textbf{Lemma 12.1.} \emph{For} $1/\ell \le \beta \le 1/2$\emph{, uniformly in} $L$,
\[
\mu \{ u\in \mathcal{S}:u_{(1)}\le \theta +\beta ,| f_{4}(u)| \le \beta \} \ll \beta \bigl(1+\log (1/\beta )\bigr)^{2}.
\]

\emph{Proof.} The strip condition alone suffices for $\theta \le C\beta$ with any fixed $C$. Suppose $\theta >C\beta$ for
sufficiently large $C$. On the set in question the gaps $g_{j}=f_{4}- f_{j}$ satisfy
\[
g_{1}\ge g_{2}\ge g_{3}\ge g_{4}=0,g_{1}+g_{2}+g_{3}=\theta +O(\beta ),
\]
so $g_{1}\asymp \theta$. Slice $\mathcal{S}$ by lines of direction $v=(1,1,1,- 3)$. The strip $u_{(1)}\le \theta +\beta$ meets each line in at
most four intervals of parameter length $O(\theta )$, since each coordinate is nonconstant along the line.

Round $\max (g_{j},\beta )$ down to $d_{j}\in \{ 2^{k}\beta :k\in\mathbb{Z}_{\ge 0}\}$. For a fixed tuple $d_{1}\ge d_{2}\ge d_{3}\ge d_{4}=\beta$ we
claim that on each line the corresponding set is covered by $O(1)$ intervals of length $O(\beta )$. Start
with the intervals of length $O(d_{1})$ just obtained. At step $j=1,2,3$, replace each interval of length
$O(d_{j})$ by a bounded number of intervals of length $O(d_{j+1})$ covering all its relevant points. For
$d_j\le8d_{j+1}$ nothing is needed.

Otherwise at each relevant point $f_{j+1}- f_{j}\ge 3d_{j}/4$. Subdivide the interval into boundedly
many pieces of length at most $d_{j}/100$ and take a relevant point in each piece meeting the set. On
the whole piece the first $j$ minima come from a fixed subspace in the original lattice coordinates.
Indeed vectors realizing them at any other point, measured at the chosen point, have norm at
most $H^{6d_j/100}$ times the chosen $j$th minimum by the norm comparison and the Lipschitz bound.
This is below the chosen $(j+1)$st minimum, so their span must agree.

Let $p_{I}$, $| I| =j$, be the row minors of a basis matrix for the intersection of this subspace with
$\Lambda _{L}$. On the piece,
\[
\sum_{i=1}^j f_i(u)=\max_{|I|=j}\left(
 \log_H|p_I|-\sum_{i\in I}u_i\right)+O(1/\ell)
\]
with zero minors omitted. The product of the minima is comparable to the scaled sublattice
covolume by Minkowski's second theorem and uniform equivalence of the Euclidean and sup norms.
The Gram determinant expresses this covolume as the Euclidean norm of the scaled minors. At
the relevant points the left side equals $- \theta +O(d_{j+1})$, since $| f_{4}| \le \beta$ and $g_{j+1}\le2d_{j+1}$. Each affine
function in the maximum has nonzero integral slope on the line, because every nonempty proper
subset of the entries of $v$ has nonzero sum. Consequently the allowed points lie in a bounded
number of intervals of length $O(d_{j+1})$. This proves the claim.

There are boundedly many choices for $d_{1}\asymp \theta$ and at most $O((1+\log (1/\beta ))^{2})$ choices for $d_{2},d_{3}$,
since $\theta \le 1$. Sum the length bounds and integrate over the bounded transverse projection of $\mathcal{S}$.\hfill\ensuremath{\square}\par

\fixedlabel{stmt:12.2}{12.2}\textbf{Corollary 12.2.} \emph{In any one orthant take disjoint boxes with absolute coordinate intervals} $[T_{i},qT_{i})$,
\emph{where} $1<q\le 2$ \emph{and} $T_{i}\ge 1$\emph{. Put} $V=\prod_i T_i$, $W=V/\min _{i}T_{i}$\emph{. For fixed} $B\ge 2$\emph{, the total volume}
\emph{of boxes with}
\[
H/\ell \ll V\ll H,Y\ll W,\ell ^{- B}\le \lambda _{4}(T)\le \ell ^{B}
\]

\emph{is} $O_{B}(H\ell ^{2}m^{3})$\emph{, uniformly in} $q$ \emph{and the field.}

\emph{Proof.} Put $s=\sum_i\log|x_i|$, $u_i=\log|x_i|/s$ in each box. Then $\ell-O(m)\le s\le\ell+O(1)$ and $u_i=\log_H T_i+O(m/\ell)$. Thus $u_{(1)}\le\theta+O(m/\ell)$ and $|f_4(u)|\ll_B m/\ell$. Lemma~\ref{stmt:12.1} with $\beta=C_Bm/\ell$ gives measure $O_B(m^3/\ell)$. The volume element in this orthant is $e^ss^3\,ds\,d\mu(u)/6$. Since $\int e^s\,ds\ll H$ over this range, we obtain $O_B(H\ell^2m^3)$.\hfill$\square$

\subsection{The field mass integrated over a fine grid}\label{subsec:12.2}

Put $q=\exp (1/\ell )$ and use intervals $[T_{i},qT_{i})$ with $T_{i}=8q^{j_{i}}$, $j_{i}\ge 0$, independently in each absolute
coordinate and in each orthant. Write $\mathcal{B}$ for such a box, $T_{(1)}$ for the least endpoint, $V=\prod_i T_i$
and $W=V/T_{(1)}$ as before. We use an inner collection with distinct $j_{i}$ and
\[
H/\ell \le V\le H/q^{4},Y\le W,\tag{12.1}\label{eq:12.1}
\]
and an outer one allowing repeated indices with $H/(q^{4}\ell )\le V\le H$ and $Y\le CW$ for any fixed
$C\ge 1$. In either collection
\[
\sum_{\mathcal B}\operatorname{vol}(\mathcal B)\sum_L\frac{1}{Y}
 =c_*H\ell^5+O_{\eps,C}(H\ell^4m^{3+\eps}),\qquad
 c_*=\frac{47\kappa_{A_4}}{80},\tag{12.2}\label{eq:12.2}
\]
where the inner sum is over the allowed totally real $A_{4}$ fields.

Indeed, Theorem 1.2 of [\bibnumber{99}] gives $F_{A_{4}}^{+}(Z^{2})=(\kappa _{A_{4}}/2)Z\log Z+O_{\varepsilon}(Z(\log\log(3Z))^{3+\varepsilon})$ for $Z\ge 2$.
Partial summation gives, uniformly for $2\le Z\ll H$,
\[
\sum_{Y\le Z}\frac{1}{Y}
 =\frac{\kappa_{A_4}}{4}(\log Z)^2+O_\eps(\ell m^{3+\eps}).\tag{12.3}\label{eq:12.3}
\]

At a point of the box use $s,u$ as in Corollary~\ref{stmt:12.2}. Then $\log W=s(1- u_{(1)})+O(1/\ell )$ and
$s=\ell +O(m)$. Replacing the field mass by $(\kappa _{A_{4}}/4)\ell ^{2}(1- u_{(1)})^{2}$ costs $O_{\varepsilon ,C}(\ell m^{3+\varepsilon})$ per unit volume.

Both collections have the same volume integral to the required precision. The omitted small
coordinates lie in strips $u_{i}\ll 1/\ell$ on the shell, and repeated indices in strips $| u_{i}- u_{j}| \ll 1/\ell ^{2}$.
Together they cost $O(H\ell ^{2})$ in volume. The inner boxes cover all remaining points with $q^{4}H/\ell \le e^{s}\le H/q^{4}$, and the outer ones have $e^{s}\le Hq^{4}$. The lower and upper cutoffs therefore affect
$\int_0^\ell e^s s^3\,ds=H\ell^3+O(H\ell^2)$ by $O(H\ell ^{2})$, since $q^{4}=1+O(1/\ell )$. Multiplying by $16/6$ for the orthants
and the simplex Jacobian gives the coefficient $c(0)$, where for later use we put
\[
c(\eta)=\frac{2\kappa_{A_4}}{3}\,
 \mathbb E\left[\mathbf{1}_{u_{(1)}\ge\eta}(1-u_{(1)}-\eta)^2\right],
 \qquad 0\le\eta<1/4.\tag{12.4}\label{eq:12.4}
\]

Here the expectation uses $\mu$. The tail probability $\mathrm{Pr}(u_{(1)}>v)=(1- 4v)^{3}$ for $0\le v\le 1/4$ gives
first and second moments $1/16$ and $1/160$. Hence $c(0)=c_{*}$, proving \eqref{eq:12.2}.

\subsection{A field-by-field lower bound}\label{subsec:12.3}

\fixedlabel{stmt:12.3}{12.3}\textbf{Theorem 12.3.} \emph{Let} $N_{\mathrm{base}}(H)$ \emph{count the polynomials in} $N_{A_{4}}(H)$ \emph{with totally real root field} $L$\emph{, with}
$Y=\sqrt{D_{L}}\le H$\emph{, and satisfying at least one of the conditions}
\[
|f(0)|<H/\ell\qquad\text{or}\qquad Y\le R_2R_3R_4,\tag{12.5}\label{eq:12.5}
\]

\emph{where} $R_{1}\le \cdots \le R_{4}$ \emph{are the ordered values of} $\max (1,| x_{i}| )$ \emph{for the roots} $x_{i}$\emph{. Unconditionally,}
\[
N_{\mathrm{base}}(H)\ge c_{*}H\ell ^{5}- O_{\varepsilon}(H\ell ^{4}m^{3+\varepsilon}).
\]

\emph{Proof.} For each field let $V_{L}$ be the total volume of its inner boxes in \eqref{eq:12.1}. We have $V_{L}\ll H\ell ^{3}$,
and $V_{L}>0$ forces $Y\le H$ since $T_{(1)}\ge 8$. Fix $B\ge 10$. We claim that for every such field with
$V_{L}>0$ the number of generators of height at most $H$ satisfying \eqref{eq:12.5} is at least
\[
V_{L}/Y- O_{B}(H\ell ^{2}m^{3}/Y).\tag{12.6}\label{eq:12.6}
\]

First suppose one inner box has $\lambda _{4}(T)>\ell ^{B}$. In the centered box $| x_{i}| \le T_{i}/(8\ell )$ the lattice
point count is
\[
\gg \prod_{i=1}^4\max\{1,(\ell\lambda_i(T))^{-1}\}
 \ge \frac{\lambda_4(T)}{\ell^3\prod_i\lambda_i(T)}
 \gg \ell^{B-3}V/Y.
\]

Use integer combinations of independent vectors realizing the minima, with coefficients of absolute
value at most $1/(32\ell \lambda _{i}(T))$, then apply Minkowski's second theorem. At most $O(T_{(1)})$ are rational,
negligible since $T_{(1)}\le V/Y$. Every other point generates $L$ and has height at most $6V/8^{4}\le H$
because $\max (1,| x_{i}| )\le T_{i}/8$ for all $i$. Its minimal polynomial satisfies $| f(0)| \le V/(8\ell )^{4}<H/\ell$. As
$\ell^{B-3}V\ge H\ell^{B-4}$, these generators alone suffice for \eqref{eq:12.6}. This centered box is used only once per
field.

Otherwise discard boxes with $\lambda_4(T)\ge\ell^{-2}$. Their total volume is $O_{B}(H\ell ^{2}m^{3})$ by Corollary~\ref{stmt:12.2}.
In the remaining boxes the covering radius after scaling is $O(\ell ^{- 2})$ by rounding in the sublattice
given by four independent short vectors. Each scaled side has length $q-1\asymp\ell^{-1}$. Thus the lattice
point count is $\operatorname{vol} (\mathcal{B})/Y$ with relative error $O(1/\ell )$ by the cell argument in Lemma~\ref{stmt:5.1}. All points
generate by the distinct absolute indices. Their absolute coordinates exceed $6$ and their product
in absolute value is at most $H$, so the height bound holds. The three largest absolute coordinates
have product at least $W$ because each ordered coordinate is at least its ordered lower endpoint.
Thus $Y\le W\le R_{2}R_{3}R_{4}$, proving the other alternative in \eqref{eq:12.5}. The boxes are disjoint and \eqref{eq:12.6}
follows.

A generator corresponds to one polynomial with no multiplicity, as in Proposition~\ref{stmt:5.2}. Sum
\eqref{eq:12.6} with $B=10$ using \eqref{eq:12.2} and \eqref{eq:12.3}. This proves the theorem.\hfill\ensuremath{\square}\par

\section{A larger range under the height hypothesis}\label{sec:13}

We use an upper bound for the whole count at a smaller height to obtain an asymptotic at height
$H$. Scaling the sides of a four-dimensional box centered at the origin by $0<\rho<1$
multiplies its volume by $\rho^4$. If the lattice points in the box span at most three
dimensions, the ratio of the original count to the count after shrinking is $O(\rho^{-3})$.
The argument below exploits this difference while removing the rational diagonal.

\fixedlabel{stmt:13.1}{13.1}\textbf{Theorem 13.1.} \emph{Assume} \eqref{eq:V}\emph{. Fix} $0<\eta <1/4$\emph{. Let} $N_{\mathrm{den}}(H;\eta )$ \emph{count the totally real polynomials}
\emph{in} $N_{A_{4}}(H)$ \emph{for which, with} $R_{1}\le R_{2}\le R_{3}\le R_{4}$ \emph{the ordered absolute root values,}
\[
R_{1}\ge H^{\eta},Y=\sqrt{D_{L}}\le H^{- \eta}R_{2}R_{3}R_{4}.\tag{13.1}\label{eq:13.1}
\]

\emph{Then}
\[
\begin{aligned}
 N_{\mathrm{den}}(H;\eta)&\sim c(\eta)H(\log H)^5,\\
 c(\eta)&=\frac{2\kappa_{A_4}}3(1-4\eta)^3
 \left((1-2\eta)^2-\frac{(1-2\eta)(1-4\eta)}8+\frac{(1-4\eta)^2}{160}\right).
\end{aligned}\tag{13.2}\label{eq:13.2}
\]

\emph{Here} $c(\eta )$ \emph{is the coefficient in} \eqref{eq:12.4}\emph{. The sole conditional input is} $N_{A_4}(X)\ll_\varepsilon X^{1+\varepsilon}$ \emph{from}
\emph{Section~\ref{sec:9}}.

\emph{Proof.} Fix a geometric ratio $q>1$ as in Proposition~\ref{stmt:5.2}. In a signed box use $T_{i}$ for the sorted
lower endpoints of the absolute coordinates and let $V=\prod_i T_i$. For an outer approximation it
suffices to consider
\[
T_{1}\ge H^{\eta}/q,V\le H,Y\le q^{3}H^{- \eta}T_{2}T_{3}T_{4}.
\]

For an inner approximation take boxes with distinct absolute indices and
\[
T_1\ge H^\eta,\qquad V\le H/q^4,\qquad Y\le H^{-\eta}T_2T_3T_4.
\]
Use one fixed labeling of the embeddings per field, allowing all assignments of the
ordered scales to these labels when summing over boxes.

Let $\Lambda$ be the real embedding lattice scaled by the $T_i^{-1}$, with covolume $Y/V$. Denote its successive
minima for the unit cube $[- 1,1]^{4}$ by $\lambda _{i}$ and put $A(s)=\#(\Lambda \cap [- s,s]^{4})$. Fix
\[
\rho =H^{- \eta /6},\sigma =H^{- \eta /12}.
\]

For $\lambda _{4}\le \sigma$ the covering radius in scaled coordinates is $O(\sigma )$ by rounding in the sublattice from
four independent vectors. The signed box count is therefore its volume divided by $Y$ with relative
error $O_{q}(\sigma )$.

We claim that the remaining fields, with $\lambda _{4}>\sigma$, have negligible total contribution even after
summing over the boxes. First, for every lattice,
\[
A(s)\ge s^{4}V/Y.\tag{13.3}\label{eq:13.3}
\]

Indeed some translate of a cube of side $s$ contains at least its volume divided by the covolume in
lattice points, by averaging over a fundamental domain. Subtract one of those points. At $s=\rho$
the number of rational elements is $O(1+\rho T_{1})$, whereas
\[
\frac{\rho ^{4}V/Y}{\rho T_{1}}\ge q^{- 3}\rho ^{3}H^{\eta}=q^{- 3}H^{\eta /2}.
\]

As $\rho T_{1}\to \infty$, at least half the points counted by $A(\rho )$ generate $L$. This uses the absence of proper
intermediate fields.

For $\lambda _{4}>\sigma$ one has
\[
A(q)\ll_q \sigma^{-1}\rho^{-3}A(\rho).\tag{13.4}\label{eq:13.4}
\]

Partition the large cube into $O_{q}(\sigma ^{- 4})$ cubes of side at most $\sigma$. Within each, the differences from a
fixed lattice point span a space of dimension at most three. A subset of diameter $O(\sigma )$ in such an
affine space is covered by $O((\sigma /\rho )^{3})$ sets of diameter at most $\rho$, by a Euclidean grid in the space.
Each contains at most $A(\rho )$ points by subtraction. This proves \eqref{eq:13.4}.

Every generator counted by $A(\rho )$ has coefficient height at most $6\rho ^{4}V$, since $\rho T_{i}\ge 1$ and each
elementary symmetric function has at most six summands. For one assignment of labels per
field, the generators over all fields give distinct polynomials, since the automorphism group is
trivial. Allowing all assignments costs at most $24$. Thus in a given box, by \eqref{eq:13.4}, both the actual
contribution of the remaining fields and their volume prediction, the latter by \eqref{eq:13.3}, are bounded
by
\[
\ll_q\sigma^{-1}\rho^{-3}N_{A_4}(\lceil6\rho^4 H\rceil)
\ll_{q,\varepsilon} H^{1+\varepsilon}\rho/\sigma=H^{1-\eta/12+\varepsilon}.
\]

With $\varepsilon <\eta /24$ this is negligible even over $O_{q}((\log H)^{4})$ boxes.

It remains to integrate the volume terms. The field cutoff for the inner boxes is $H^{- \eta}T_{2}T_{3}T_{4}$,
and for the outer boxes it is at most $q^{3}$ times this. By \eqref{eq:5.3}, the density per unit volume in either
case is uniformly
\[
\frac{\kappa_{A_4}}4\bigl(\log(T_2T_3T_4)-\eta\log H\bigr)^2+o_q((\log H)^2),
\]
since $H^{-\eta}T_2T_3T_4\gg_q H^{2\eta}$. One may discard boxes with repeated absolute indices and products
below $H/\log H$ at cost $o_{q}(H(\log H)^{5})$ by the volume estimates of Proposition~\ref{stmt:5.2}. Elsewhere every
point generates, and height equals absolute product. Integrating in log coordinates as in \eqref{eq:5.4},
with the upper product limit squeezed between $H/q^{4}$ and $Hq^{4}$, and then letting $q\downarrow 1$, gives the
coefficient
\[
\frac{2\kappa_{A_4}}3\mathbb E\Big[\mathbf1_{u_{(1)}\ge\eta}(1-u_{(1)}-\eta)^2\Big]
\]
for a uniform point $u$ of the simplex. The boundary $u_{(1)}=\eta$ has measure zero. Subtract $\eta$ from
every coordinate and rescale by $1- 4\eta$. The volume fraction is $(1- 4\eta )^{3}$ and the minimum of the
rescaled coordinates has tail $(1- 4v)^{3}$ for $0\le v\le 1/4$, hence moments $1/16$ and $1/160$. This
yields \eqref{eq:13.2}. In particular $c(\eta )\to 47\kappa _{A_{4}}/80$ as $\eta \downarrow 0$.\hfill\ensuremath{\square}\par

The cutoff has a direct interpretation. After projecting out translations by rational integers,
the expected count in the three remaining directions has scale $R_{2}R_{3}R_{4}/Y$. Inequality \eqref{eq:13.1}
makes this large. If $Y$ exceeds $R_{2}R_{3}R_{4}$, the lower estimate \eqref{eq:13.3} can be accounted for entirely by
rational integers. Thus the comparison with the count at a smaller height no longer controls all
contributing fields.

\section{The remaining upper bound for the alternating group}\label{sec:14}

We split the count by the dimension spanned by generators modulo translation. This treats both
signatures, including the edges where some roots are bounded. The part of full dimension admits a
sharp upper bound. For the rest we give a sufficient estimate in which each field counts only once.

Use coordinates $(z_{0},z_{1},z_{2},z_{3})$ on the embedding space of $L$. In the real case, with the embeddings
ordered in any way, take
\[
(x_{1},x_{2}- x_{1},x_{3}- x_{1},x_{4}- x_{1}).
\]

For two complex embeddings $w_{1},w_{2}$, one from each pair, take
\[
(\Re w_{1},\Im w_{1},\Re w_{2}- \Re w_{1},\Im w_{2}).
\]

Write $\Pi _{L}$ for the image of $\mathcal{O}_{L}$ in the last three coordinates. This is a lattice of covolume $2^{- r_{2}}Y$,
since the coordinate change has determinant one and $1$ is a primitive lattice vector that goes to
$(1,0,0,0)$. The kernel of the projection on $\mathcal{O}_{L}$ is precisely $\mathbb{Z}$.

\subsection{A decomposition by the dimension of the span}\label{subsec:14.1}

For a polynomial counted by $N_{A_{4}}(H)$ orient the real embeddings by increasing absolute root value.
In the imaginary case order the pairs by increasing modulus. Resolve any ties by allowing any
such ordering. Put $R_{i}=\max (1,| x_{i}| )$ in increasing order, repeating a complex modulus twice. Let
$N_{\mathrm{full}}(H)$ count those polynomials for which, for some allowed ordering, the points of $\Pi _{L}$ in the
centered box with radii $(2R_{2},2R_{3},2R_{4})$ span three dimensions. Write $N_{\mathrm{low}}=N_{A_4}-N_{\mathrm{full}}$. The
projected generator itself lies in the box, so the dimensions in $N_{\mathrm{low}}$ are one and two.

Let $N_{\mathrm{exc}}(H)$ count the polynomials in $N_{\mathrm{low}}(H)$ with totally real root field, $Y\le H$ and
$| f(0)| <H/\ell$. Recall $\ell =\log H$ and $m=\log \ell$.

\fixedlabel{stmt:14.1}{14.1}\textbf{Theorem 14.1.} \emph{Put} $c_{*}=47\kappa _{A_{4}}/80$\emph{. Unconditionally,}
\[
\begin{aligned}
 N_{\mathrm{full}}(H)&\le c_* H\ell^5+O_\varepsilon(H\ell^4m^{3+\varepsilon}),\\
 N_{\mathrm{full}}(H;\,Y>R_2R_3R_4)&\ll H\ell^4.
\end{aligned}
\]

\emph{For every fixed} $A>0$ \emph{we also have, unconditionally,}
\[
N_{\mathrm{full}}(H)=c_{*}H\ell ^{5}+O_{A,\varepsilon}\bigl(H\ell ^{4}m^{3+\varepsilon}+\ell ^{- A}N_{\mathrm{exc}}(H)\bigr).
\]

\emph{Under} \eqref{eq:V}\emph{, or just assuming} $N_{A_4}(H)\ll_\varepsilon H^{1+\varepsilon}$ \emph{for every} $\varepsilon >0$\emph{, we have}
\[
N_{\mathrm{full}}(H)\sim c_{*}H(\log H)^{5}.
\]

\emph{Thus Conjecture \ref{conj:1}} \emph{is equivalent, unconditionally, to} $N_{\mathrm{low}}(H)\ll H(\log H)^{5}$\emph{. Also unconditionally,}
\emph{an asymptotic} $N_{A_{4}}(H)\sim cH(\log H)^{5}$ \emph{with} $0<c<\infty$ \emph{is equivalent to the existence of a finite limit}
$b$ \emph{for} $N_{\mathrm{low}}(H)/(H(\log H)^{5})$\emph{, in which case} $c=c_{*}+b$.

\emph{Proof.} Use $\ell =\log H$ and $m=\log \ell$. For a box of ordered scales $1\le T_{1}\le \cdots \le T_{4}$, write $V=\prod_i T_i$
and $W=V/T_{1}$. Suppose the full-span test holds for a generator with $R_{i}\ll T_{i}$. In the projected
coordinates scaled by $(T_{2},T_{3},T_{4})$ there are three independent bounded vectors. Their determinant
gives $Y\ll W$, and they give bounded covering radius. There are $O(W/Y)$ projected points in
a bounded box. Lifting costs $O(T_{1})$ choices, so the total per field is $O(V/Y)$. In a real field the
full-span test also implies $\lambda _{4}(T)\ll 1$. Indeed lift the three projected vectors with first embedding
of absolute value at most $1/2$ by adding integers, and adjoin $1$. This conclusion holds even for
unsorted scales $T_{i}\ge 1$ satisfying $\max (1,| x_{i}| )\ll T_{i}$ in a fixed labeling. Lift using the anchor of the
test. Each other coordinate differs from the anchor by at most $2\max (1,| x_{i}| )$, so all four vectors
are bounded at the original scales irrespective of the anchor.

Use first the dyadic covering of Proposition~\ref{stmt:5.2} with $V\asymp H$, allowing all labelings. By \eqref{eq:5.3}
the imaginary count is $O(H\ell ^{3})$ and the real count with $R_{1}<8$ is $O(H\ell ^{4})$, since one may keep a
smallest scale bounded. To treat $Y>R_{2}R_{3}R_{4}$ use the actual dyadic scales $T_{i}\le R_{i}<2T_{i}$, without
enlarging the product. Necessarily $W<Y\ll W$, an interval of mass $O(\ell )$ by \eqref{eq:5.2}. Thus each
box costs $O(V\ell )$ over all fields. At fixed dyadic $V$ there are $O(\ell ^{3})$ choices of scales, so summation
over $V\ll H$ gives $O(H\ell ^{4})$ as claimed.

For the remaining real polynomials with $R_{1}\ge 8$ the height equals the absolute product.
Products below $H/\ell$ contribute $O(H\ell ^{4})$ by the same dyadic covering at height $H/\ell$.

Use now the outer grid of \eqref{eq:12.2}, with $C$ sufficiently large. Work with one labeling per field and
all coordinate boxes in that labeling, so sorting the scales for estimates introduces no multiplicity
in the main term. Where $\lambda_4(T)<\ell^{-2}$ the cell argument of Theorem~\ref{stmt:12.3} gives an upper bound
$(1+O(1/\ell ))\operatorname{vol} (\mathcal{B})/Y$, even including generators that fail the span test. For all other contributing
boxes we have $\ell ^{- 2}\le \lambda _{4}(T)\ll 1$.

To bound the latter boxes, pass back to a disjoint dyadic grid, covering their points by all dyadic
boxes meeting them. The coordinates of the new scales differ from the old ones by bounded factors.
Thus $H/\ell \ll V\ll H$, $Y\ll W$ and $\ell ^{- 3}\le \lambda _{4}(T)\le \ell ^{3}$ in the new scales. By Corollary~\ref{stmt:12.2} their
total volume per field is $O(H\ell ^{2}m^{3})$. In this coarse grid the volume of a box is $V$, so the bound
$O(V/Y)$ applies without any loss from the fine mesh. Summation over fields costs $O(H\ell ^{4}m^{3})$ by
\eqref{eq:5.3}. This and \eqref{eq:12.2} prove the stated upper bound.

For the quantitative reverse estimate use the inner boxes \eqref{eq:12.1} with $B=A+10$. If a field has
no box with $\lambda _{4}(T)>\ell ^{B}$, the proof of \eqref{eq:12.6} counts only boxes with $\lambda_4(T)<\ell^{-2}$. Every generator
in these boxes passes the full-span test. Indeed four independent vectors realizing the minima
project to a spanning set, since projection removes just one dimension. Their differences from the
smallest coordinate are bounded by $2\ell ^{- 2}T_{i}$ for each larger coordinate, and the distinct indices
ensure the required ordering.

In a field having such an exceptional box, the centered box in the proof of \eqref{eq:12.6} gives
$\gg H\ell ^{B- 4}/Y$ generators of height at most $H$. All fail the full-span test, since that test would
imply $\lambda _{4}(T)\ll 1$ at the original scales, even if the anchor changed. Each field here is totally real
with $Y\le H$ and each generator has $| f(0)| <H/\ell$. Using one centered box per field, the total of
the volume terms $V_{L}/Y$ forgone in these fields is
\[
\ll \ell ^{7- B}N_{\mathrm{exc}}(H)\ll \ell ^{- A}N_{\mathrm{exc}}(H),
\]
since $V_{L}\ll H\ell ^{3}$. Combining this with \eqref{eq:12.2} and \eqref{eq:12.3} gives the asserted two-sided estimate.

For the reverse inequality under the stated upper bound, use the inner boxes in Theorem~\ref{stmt:13.1}.
Its proof shows that the boxes with $\lambda _{4}(T)>\sigma$ contribute negligibly. In the others take four
independent lattice points of scaled length at most $\sigma$. Their projections span three dimensions and
lie in the required box since each difference is at most $2\sigma T_{i}$ for the larger of the two scales. The
absolute indices in the inner sum are distinct, so the order of the embeddings is the required one.
This gives the lower coefficient $c(\eta )$ from \eqref{eq:12.4}. Letting $\eta \downarrow 0$ gives $c_{*}$. The first equivalence follows
by addition and Theorem~\ref{stmt:12.3}. For the second, either finite limit implies $N_{\mathrm{exc}}\le N_{\mathrm{low}}\ll H\ell ^{5}$.
The two-sided estimate with $A=1$ then gives $N_{\mathrm{full}}/(H\ell ^{5})\to c_{*}$, proving both implications.\hfill\ensuremath{\square}\par

\subsection{Two independent directions at large discriminant}\label{subsec:14.2}

The same short-vector estimates used for the lower bound also give an upper bound for part of
$N_{\mathrm{low}}$. Here the scales are the actual $R_{i}=\max (1,| x_{i}| )$, in increasing order. Set
\[
a=R_{2},b=R_{3},c=R_{4},W=abc.
\]

\fixedlabel{stmt:14.2}{14.2}\textbf{Proposition 14.2.} \emph{Suppose the projected box in Section \ref{subsec:14.1}} \emph{contains two independent points.}
\emph{Then} $Y\ll W\sqrt{bc}$\emph{. For every fixed} $\delta >0$\emph{, the number of totally real polynomials in} $N_{A_4}(H)$ \emph{with this property}
\emph{and}
\[
Y\ge H^\delta W(b/a)^{2/5}c^{3/5}\tag{14.1}\label{eq:14.1}
\]

\emph{is} $O_{\delta}(H^{1- \delta /2})$\emph{. Both assertions are unconditional.}

\emph{Proof.} In the projected coordinates scale by $(a^{- 1},b^{- 1},c^{- 1})$ and write $\Gamma$ for the resulting lattice
of covolume $2^{- r_{2}}Y/W$. The cross product of two independent bounded vectors, divided by this
covolume, is a nonzero dual vector of length $O(W/Y)$. Under the trace pairing this is a trace-zero
element $\beta$ of the codifferent. In the real case the coordinates of the dual vector are $(a\beta _{2},b\beta _{3},c\beta _{4})$,
since the coefficient of $x_{1}$ in the original trace functional is $- \beta _{2}- \beta _{3}- \beta _{4}$. In the complex case
the dual coordinates are, up to signs, twice the imaginary part of the first embedding times $a$ and
the two parts of the second times $b=c$. The real parts of the two embeddings sum to zero. In
either case
\[
Y^{- 2}\le | N\beta | \ll (W/Y)^{4}/(a^{2}bc),
\]
giving the first assertion.

For the second assertion group all four root scales, $Y$ and $d_{K}$ into dyadic intervals, using $a,b,c$
now for the last three upper root scales, $T_1$ for the first, $W=abc$, and $M,D$ for the lower field scales. Take the
centered projected box of radii $(2a,2b,2c)$. Its points span exactly a plane whenever the field
contributes, since three independent points would force $Y\ll W$. Write $m$ for the number of its
lattice points, zero included. In the scaled coordinates the plane lattice has covolume $O(1/m)$
within its span. Indeed two independent bounded vectors give bounded covering radius, so $m$
times the plane covolume is bounded by the area of a fixed disk. Taking the cross product of a
basis of that lattice gives a dual vector of length $O(W/(mY))$ after division by $\det \Gamma$. Its first
$m$ positive multiples are distinct and all have length $O(W/Y)$. Thus the sum of $m$ over contributing fields is
bounded by the number of pairs in \eqref{eq:11.8} with $U=C_{0}W/M$ for an absolute $C_{0}$ and
$(R_1,R_2,R_3,R_4)=(T_1,a,b,c)$, allowing all labelings. The first coordinate bound follows
from trace zero and $T_1\le a$.

Lemmas~\ref{stmt:11.5} and~\ref{stmt:11.6} apply here also for $0<U<1$ with the prefactor replaced by $O_{\varepsilon}(H^{\varepsilon})$.
Indeed all the bounds on nonzero integers used there remain valid, and a range that misses every
such integer contributes zero. All arguments of divisor functions are polynomially bounded since
$M\ll H^{3}$. In particular the conic box has side bounds at least one whenever it is nonempty, up to
absolute constants.

Use the first term of Lemma~\ref{stmt:11.5} and the second of Lemma~\ref{stmt:11.6}, and bound the smaller of
their remaining terms by their geometric mean. Substituting $U=C_{0}W/M$ gives
\[
\frac1W\sum_L m\ll_\varepsilon H^\varepsilon
\left[\left(\frac WM\right)^3\frac{bc}{a^2}+
\left(\frac WM\right)^{5/2}\frac{bc^{3/2}}a+
\frac WM\left(\frac ca\right)^{1/3}\right].
\]

Indeed the geometric mean cancels $D$ and before substitution is $M^{7/2}U^{6}/(a^{7/2}b^{3/2}c)$ in the
unnormalized sum. Since $a\ge 1$ and $b\ge a$, both $(bc/a^2)^{1/3}$ and $(c/a)^{1/3}$ are at most $(b/a)^{2/5}c^{3/5}$.
Thus the bracket is $O(H^{- \delta})$ by \eqref{eq:14.1}. Lifting costs $O(T_{1})$ per point since the first embedding ranges over an interval of length $O(T_1)$,
and $T_{1}W\ll H$ by the Mahler bound. Take $\varepsilon =\delta /4$ and absorb the $O((\log H)^{6})$ choices
of intervals to finish.\hfill\ensuremath{\square}\par

For instance, if all four sizes are comparable to $H^{1/4}$, two independent directions require $Y\ll H$.
In the totally real case they give a power saving already for $Y\ge H^{9/10+\delta}$, after a harmless change
of $\delta$. The next estimate improves this threshold. Section~\ref{sec:15} treats a family with only one direction.

\subsection{A stronger estimate from square divisibility}\label{subsec:14.3}

There is another way to count the points on the conics in Lemma~\ref{stmt:11.6}. We fix the last coordinate
and vary the coefficient $q$. The square of that coordinate then imposes a congruence on the first
two. A restriction at the real place keeps the cost of summing these congruences small.

\fixedlabel{stmt:14.3}{14.3}\textbf{Lemma 14.3.} \emph{In the setting of} \eqref{eq:11.8}\emph{, write} $a=R_{2}$, $b=R_{3}$, $c=R_{4}$\emph{. Allow} $U>0$ \emph{and assume}
$M,U\le H^{O(1)}$\emph{. The number of pairs is}
\[
\ll_\varepsilon H^\varepsilon\left(\frac{DM^4U^9}{a^6b^2c}+\frac{M^2U^3}{abc}\right).
\]

\emph{Proof.} We first give the required congruence estimate for an integral binary quadratic form $F$ of
discriminant $\Delta_F\ne0$ and positive content $g_{0}$. Put $L_0=\prod_p p^{\lfloor v_p(g_0)/2\rfloor}$. For $n\ge 1$, the primitive
pairs $(x,y)$ satisfying $n^{2}| F(x,y)$ lie in $O_{\varepsilon}(n^{\varepsilon})$ lattices of index at least
\[
\frac{n^{2}}{\gcd (n,| \Delta _{F}| )\gcd (n,L_{0})}.\tag{14.2}\label{eq:14.2}
\]

To see this, take $p^{e}\Vert n$, $u=v_{p}(g_{0})$, and $k=\max (0,2e- u)$. For $k>0$ work in either chart where
one coordinate is a unit and use the ratio of the other to this one. The dehomogenized form $F/g_{0}$
must vanish modulo $p^{k}$. With $v=v_{p}(\Delta _{F})- 2u$, the ratios lie in at most four classes modulo $p^{j}$,
where
\[
j=k- \min (\lfloor k/2\rfloor ,\lfloor v/2\rfloor ).
\]

Indeed simple roots lift uniquely. If the quadratic coefficient is a unit, complete the square for
odd $p$, or for $p=2$ with even linear coefficient. The resulting square congruence has right side of
valuation at most $v$. If it vanishes modulo $p^{k}$, the square root is zero modulo $p^{\lceil k/2\rceil}$. Otherwise
the valuation must be even, say $2l<k$, and division by $p^{2l}$ leaves a unit with at most four square
roots modulo $p^{k-2l}$. This determines the original root modulo $p^{k-l}$ up to those choices. In the
remaining cases the derivative is a unit at any root, or the constant coefficient is the only unit and
there are no roots.

Each such ratio class gives a linear congruence of index $p^{j}$. Take $j=0$ when $k=0$. In all cases
\[
2e- j\le \min (e,v_{p}(\Delta _{F}))+\min (e,\lfloor u/2\rfloor ).
\]

For $k>0$ the loss is at most both $u+\lfloor v/2\rfloor$ and $e+\lfloor u/2\rfloor$. For $k=0$ use $u\ge 2e$. Combining the
local congruences by the Chinese remainder theorem proves \eqref{eq:14.2}, since $8^{\omega(n)}\ll_\varepsilon n^\varepsilon$ with $\omega (n)$
the number of distinct prime divisors.

Now use the notation of Lemma~\ref{stmt:11.6}, including $Q=M/D$, $X=MU^{2}/a^{2}$, $Z=MU^{2}/(bc)$. Fix
$P,R,h,\alpha$ in that proof. We have
\[
F(x,y)=2TNz- 2\Re (\alpha z^{2})=54qhn^{2},z=x+y(1+\sqrt{- 3})/2,n=| C^{\prime}| \ge 1.
\]

The remaining conditions include
\[
\gcd (x,y)=1,Nz\asymp D/h,q\asymp Q,n\ll D| P| U/(hb).
\]

In particular $\Delta_F\ne0$, and $L_{0}\ll \gcd (P^{2},R)$ by \eqref{eq:11.10}, since the content differs from the matrix
content by at most fixed factors.

Write $\theta =\arg z$. For each $n$,
\[
| 2T- 2\Re (\alpha e^{2i\theta})| \ll Qh^{2}n^{2}/D.
\]

The possible angles lie in a bounded number of arcs of total length $O(nh\sqrt{Q/D}| P| ^{- 3/2})$. Indeed
if $I_{0}\ge c_{0}P^{2}$ for a fixed small $c_{0}>0$, then $| \alpha | =2I_{0}^{3/2}\gg | P| ^{3}$, and the inverse image under cosine
of an interval of length $v$ has length $O(\sqrt{v})$ on one period. This follows by integrating $(1-t^2)^{-1/2}$
near the endpoints. Otherwise $T=6PI_{0}- 8P^{3}$ gives $| T| - | \alpha | \gg | P| ^{3}$ for $c_{0}$ small enough, so the
arc bound is trivial whenever solutions exist.

Within a lattice of index $J$ from \eqref{eq:14.2} the nonparallel directions have angular separation
$\gg Jh/D$. Indeed their determinant in the complex plane has absolute value at least $J\sqrt{3}/2$, and
their lengths are $O(\sqrt{D/h})$. Each line supplies at most two primitive vectors. Consequently the
number of choices for fixed $n$ is
\[
\ll_\varepsilon H^\varepsilon
\left(1+\frac{\sqrt M\gcd(n,|\Delta_F|)L_0}{n|P|^{3/2}}\right).
\]

The vector and $n$ determine $q$ and $d$, so there are only boundedly many pairs $(L,\beta )$ for each such
choice, as in Lemma~\ref{stmt:11.6}. For any $B\ge 1$,
\[
\sum_{n\le B}\frac{\gcd(n,|\Delta_F|)}{n}
\le \tau(|\Delta_F|)(1+\log B),
\]
by summing over divisors. There are $O_{\varepsilon}(H^{\varepsilon})$ choices of $h,\alpha$ for fixed $P,R$. Also
\[
\sum_{0<|R|\ll |P|Z}\gcd(P^2,R)\ll |P|Z\tau(P^2).
\]

All integers in divisor bounds are polynomially bounded in $H$. Summing first over $n$, then $R$ and
$P$, and decreasing the auxiliary exponents, gives a bound of
\[
\ll_\varepsilon H^\varepsilon\sum_{1\le j\ll X} jZ
\left(\frac{DjU}b+\frac{\sqrt M}{j^{3/2}}\right)
\ll_\varepsilon H^\varepsilon\left(\frac{DUX^3Z}b+\sqrt MZ\sqrt X\right),
\]
where $j=| P|$. Substitution gives the lemma.\hfill\ensuremath{\square}\par

\fixedlabel{stmt:14.4}{14.4}\textbf{Proposition 14.4.} \emph{For every fixed} $\delta >0$ \emph{the number of totally real polynomials in} $N_{A_{4}}(H)$ \emph{with}
\emph{at least two independent projected points as in Proposition \ref{stmt:14.2}} \emph{and}
\[
Y\ge H^\delta W(b^3c^4/a^4)^{1/7}\tag{14.3}\label{eq:14.3}
\]

\emph{is} $O_{\delta}(H^{1- \delta /2})$ \emph{unconditionally, where} $a=R_{2}$, $b=R_{3}$, $c=R_{4}$\emph{, and} $W=abc$.

\emph{Proof.} Use the dyadic decomposition of Proposition~\ref{stmt:14.2}, set $v=M/W$, and again take $U=C_{0}/v$
to count the multiples of the dual vector. For the number $m$ of projected lattice points including
zero, Lemmas~\ref{stmt:14.3} and~\ref{stmt:11.6} give respectively
\[
\frac1W\sum_L m \ll_\varepsilon H^\varepsilon
\min\left\{\frac{Dbc^2}{a^3v^5}+\frac1v,\,
\frac{b^2c^2}{aDv^2}+\frac{(c/a)^{1/3}}v\right\}.
\]

Taking the geometric mean of the two first terms and retaining the larger error gives
\[
\frac1W\sum_L m\ll_\varepsilon H^\varepsilon
\left(\frac{b^{3/2}c^2}{a^2v^{7/2}}+\frac{(c/a)^{1/3}}v\right).
\]

Since $(c/a)^{1/3}\le(b^3c^4/a^4)^{1/7}$, the bracket is $O(H^{- \delta})$ under \eqref{eq:14.3}. The lifting and summation are
unchanged from Proposition~\ref{stmt:14.2}.\hfill\ensuremath{\square}\par

The new threshold divided by the old one is $(b/(a^{6}c))^{1/35}\le 1$. For four root sizes comparable
to $H^{1/4}$, the result applies for $Y\ge H^{6/7+\delta}$, after decreasing $\delta$ slightly to absorb fixed factors.

\subsection{A sufficient estimate without generator multiplicities}\label{subsec:14.4}

For dyadic $1\le a\le b\le c$ put $W=abc$. For dyadic $0<s\le 1$ let $\mathcal{H}(a,b,c;s)$ count $A_{4}$ fields, once
each, such that
\[
Y>s^3W,\qquad
(\Pi_L\setminus\{0\})\cap([-sa,sa]\times[-sb,sb]\times[-sc,sc])\ne\varnothing\tag{14.4}\label{eq:14.4}
\]
for some ordering. Include the complex case only for $b=c$. The second test asks for a single
nonrational element modulo translation.

\fixedlabel{stmt:14.5}{14.5}\textbf{Proposition 14.5.} \emph{The following estimate, if valid uniformly in these parameters, implies Conjecture~\ref{conj:1}.}
\[
\mathcal{H}(a,b,c;s)\ll (1+s^{3}W)(\log (2W))^{2}.\tag{14.5}\label{eq:14.5}
\]

\emph{It suffices to establish it for} $s\gg W^{-1/2}$.

\emph{Proof.} We first show that under \eqref{eq:14.5} the total number of nonzero projected points in the box of
radii $(a,b,c)$ over all fields and allowed orderings is $O(W(\log (2W))^{2})$. The orderings give only a
bounded factor. If the points span three dimensions, three independent vectors in the unit cube
after scaling give bounded covering radius. Thus the count per field is $O(W/Y)$. Also $Y\ll W$ by
their determinant, so the assertion for these fields follows unconditionally from \eqref{eq:5.3}.

Otherwise let the least scale giving a nonzero vector lie in $(s/2,s]$. Packing points at separation
$>s/2$ in a subspace of dimension at most two inside the unit cube gives $O(s^{- 2})$ points. To bound
the range of $s$, lift such a short vector to an algebraic integer. It generates $L$ and its six conjugate
differences give
\[
1\le Y\le \sqrt{| \Delta (f)| }\ll s^{6}ab^{2}c^{3}\le s^{6}W^{3}.
\]

Indeed in the real case the two smallest indexed conjugates differ by at most $sa$, the next two
differences by at most $2sb$, and the remaining three by at most $2sc$. In the complex case the first
pair differs by at most $2sa$ and all other differences by $O(sc)$. This gives $s\gg W^{-1/2}$.

For each $s$ the fields with $Y\le s^{3}W$ number $O(s^{3}W\log (2W))$ by \eqref{eq:5.2}. On the rest use \eqref{eq:14.5}.
The total from the lower-dimensional spans is therefore
\[
\ll(\log(2W))^2
\sum_{\substack{s\ \mathrm{dyadic}\\ W^{-1/2}\ll s\le1}}(s^{-2}+sW)
\ll W(\log(2W))^2.
\]

Finally cover the Mahler region by $O((\log H)^{3})$ dyadic boxes as in Proposition~\ref{stmt:5.2}, ordering the
radii as $1\le T_{1}\le T_{2}\le T_{3}\le T_{4}$ with product $\ll H$. Take $(a,b,c)=(2T_{2},2T_{3},2T_{4})$ and pair
complex coordinates as above. Each projected point lifts to $O(T_{1})$ choices, since these differ by
integers. The resulting bound per box is $O(H(\log H)^{2})$. Summing and using the unconditional
lower bound proves the implication.\hfill\ensuremath{\square}\par

The full-dimensional spans therefore satisfy the conjectured upper bound unconditionally. In \eqref{eq:14.4} it suffices to count a field once if some ordering witnesses \eqref{eq:14.4} and makes the points at scale one span at most two dimensions. The unresolved estimate concerns the frequency of these fields, independently of the number of generators each contributes.

\section{A main term in dimension one}\label{sec:15}

A different parametrization lets us count generators even when their individual quartic lattices
have only one short direction modulo translation. We count in a fractional ideal of the \emph{cubic}
resolvent field, with its denominator as an extra variable.

\subsection{The parameters and the result}\label{subsec:15.1}

For a totally real $A_{4}$ polynomial let $x_{0}$ be the root of largest absolute value, and let $x_{1},x_{2},x_{3}$ be
the remaining roots in any order. For Theorem~\ref{stmt:15.1} we use only distinct absolute values greater
than one. For $\{ i,j,k\} =\{ 1,2,3\}$ put
\[
T=\sum_{i=0}^3x_i,\qquad t_i=x_0+x_i-x_j-x_k,\qquad z_i=t_jt_k/t_i.\tag{15.1}\label{eq:15.1}
\]

The $z_{i}$ are conjugates in the cyclic cubic resolvent $K$. As before, $Y$ and $d_K$ are the square
roots of the absolute field discriminants of $\Q(x_0)$ and $K$, respectively.
Let $N=2^{j}n$, with $n$ odd, be the least positive
integer clearing their denominators in $\mathcal{O}_{K}$. Write $r<a<b<c$ for the absolute values in increasing
order and put
\[
s=\log (rabc),\quad(e,A,B,C)=s^{-1}(\log r,\log a,\log b,\log c),\quad
(\theta,\nu)=(\log_H d_K,\log_H n).
\]

Thus $C=1- e- A- B$. In the five coordinates $(e,A,B,\theta ,\nu )$ let $\mathcal{G}$ be the open region
\[
\begin{gathered}
0<e<A<B<C,\qquad\theta>0,\quad\nu>0,\\
\nu+2\theta<3A,\\
C+2\nu<\tfrac72(A+B-\theta)\qquad\text{or}\qquad 2\nu<A+B-\theta.
\end{gathered}\tag{15.2}\label{eq:15.2}
\]

Only the last line is a choice of alternatives. Define two subregions of $\mathcal{G}$ by
\[
\mathcal{P}_{\mathrm{low}}:\nu <2C- A- B+\theta ,\mathcal{P}_{\mathrm{line}}:2\nu <3C- A- 2B+\theta .\tag{15.3}\label{eq:15.3}
\]

The second lies inside the first since $C- A+\theta >0$.

For any of these regions $\mathcal{P}$, write $\mathcal{P}[h]$ for the region with every strict inequality tightened by $h$,
using the displayed differences of the two sides, including the successive gaps in the chain.
On the last line of \eqref{eq:15.2} it suffices that one of the alternatives hold with this margin. Use
\[
\ell=\log H,\qquad h=(\log\ell)^{-1/2}
\]
for sufficiently large $H$. This convention keeps the count away from the boundary by a margin
tending to zero. Let $S(\mathcal{P})$ count the totally real polynomials in $N_{A_{4}}(H)$ satisfying
\[
H/\ell \le | f(0)| \le H,2^{j}\le \ell ,(e,A,B,\theta ,\nu )\in \mathcal{P}[h].\tag{15.4}\label{eq:15.4}
\]

Write $S_{\mathrm{low}}$ for $S(\mathcal{P}_{\mathrm{low}})$ with the additional test $Y>abc$, and $S_{\mathrm{line}}$ for $S(\mathcal{P}_{\mathrm{line}})$ with both $Y>abc$
and the requirement that the projected lattice points in the box of Section~\ref{subsec:14.1} span exactly one dimension.

\fixedlabel{stmt:15.1}{15.1}\textbf{Theorem 15.1.} \emph{Unconditionally, in each of the three cases,}
\[
S(\mathcal{P})=(192\operatorname{vol} _{5}(\mathcal{P})+O(h))\kappa _{A_{4}}H(\log H)^{5}.\tag{15.5}\label{eq:15.5}
\]

\emph{The same formula holds for} $S_{\mathrm{low}}$ \emph{and} $S_{\mathrm{line}}$ \emph{with their respective regions. The factors} $192\operatorname{vol} _{5}$ \emph{are}
\[
\begin{array}{c|ccc}
\mathcal P & \mathcal G & \mathcal P_{\mathrm{low}} & \mathcal P_{\mathrm{line}}\\[3pt]\hline
192\operatorname{vol}_5(\mathcal P) & \dfrac{55669}{776160} & \dfrac{1991198569}{34054020000} & \dfrac{6378637759}{128721285000}
\end{array}.
\]

\emph{In fact, outside} $o(H(\log H)^{5})$ \emph{exceptions in these counts,}
\[
| \log _{H}Y- (\theta +3C- \nu )| \le h/5.\tag{15.6}\label{eq:15.6}
\]

\fixedlabel{stmt:15.2}{15.2}\textbf{Corollary 15.2.} \emph{Let} $N_{\mathrm{line}}$ \emph{count all polynomials of dimension one in Section~\ref{subsec:14.1}, using the}
\emph{largest dimension over allowed orderings. Then}
\[
\begin{aligned}
\liminf_{H\to\infty}\frac{N_{\mathrm{line}}(H)}{H(\log H)^5}
&\ge\frac{6378637759}{128721285000}\kappa_{A_4}\approx0.00090314,\\
\frac{N_{A_4}(H)}{H(\log H)^5}
&\ge\left(\frac{47}{80}+\frac{1991198569}{34054020000}\right)\kappa_{A_4}-O\bigl((\log\log H)^{-1/2}\bigr).
\end{aligned}
\]

\emph{Proof.} The first bound uses $S_{\mathrm{line}}$. The set counted by $S_{\mathrm{low}}$ is disjoint from \eqref{eq:12.5} by the two
tests on $| f(0)|$ and $Y$. Adding its contribution to Theorem~\ref{stmt:12.3} gives the second bound, since
$\ell ^{- 1}(\log \ell )^{3+\varepsilon}=o(h)$. The two regions in \eqref{eq:15.3} are nested and their contributions must not be
added to each other.\hfill\ensuremath{\square}\par

In particular an estimate discarding all boxes of dimension one as a lower-order error would be
false. To prove the theorem we need the measure of the denominators, the integrality condition at
$2$ and a uniform estimate for square divisors of a cubic norm.

\subsection{The inverse transformation and its multiplicity}\label{subsec:15.2}

The three partitions in \eqref{eq:15.1} give the action of $A_{4}/V_{4}$. A double transposition changes the signs
of two $t_{i}$, and a three-cycle fixing $x_{0}$ rotates the indices. In particular the $t_{i}^{2}$ and the $z_{i}$ transform
by cyclic permutations. A vanishing $t_{i}$ would give three vanishing $t_{i}$ by conjugacy, forcing all roots
equal. Also $t_{i}^{2}=t_{j}^{2}$ for $i\ne j$ would give equal roots by taking the sum or difference. Thus the $z_{i}$
are distinct and generate $K$. The identities
\[
t_{i}^{2}=z_{j}z_{k},t_{1}t_{2}t_{3}=z_{1}z_{2}z_{3},4x_{0}=T+t_{1}+t_{2}+t_{3},4x_{i}=T+t_{i}- t_{j}- t_{k}\tag{15.7}\label{eq:15.7}
\]
give the inverse. For $T\in \mathbb{Q}$, $0\ne z\in K$ with embeddings $z_{1},z_{2},z_{3}$, take any square roots with
the indicated product. The four sign choices give the same root multiset. The Galois action on
the four labels consists of even sign changes and cyclic permutations, hence is contained in $A_{4}$.
If the $z_{i}$ are distinct, its image on the partitions is $C_{3}$. Over $K$ the splitting field is obtained by
adjoining the three square roots.

On the real regions in \eqref{eq:15.4}, $c/b\to \infty$. All $t_{i}$ and $z_{i}$ have the sign of $x_{0}$ and absolute values
$(1+o(1))c$. We always choose this common sign for the square roots, so that the large coordinate
is $x_{0}$. Fix a single representative and a single ordering of its embeddings for each $K$. In counting
$(T,z)$ over these representatives, every resulting $A_{4}$ polynomial occurs exactly three times. Indeed
the polynomial recovers the unordered triple of $z_{i}$, with precisely three choices for $z$ in that field.
Each works, since permuting the triple only permutes $x_{1},x_{2},x_{3}$. No other field gives the triple.

The absolute real Jacobian of $x\mapsto (T,z_{1},z_{2},z_{3})$ is $64$. The linear transformation to $(T,t_{1},t_{2},t_{3})$
has absolute determinant $16$. In logarithmic differentials the matrix on the last three coordinates is
the all-ones matrix minus twice the identity, of determinant $4$, and the products of the coordinates
agree. This also computes the algebraic determinant up to sign.

\subsection{Fractional ideals and exact denominators}\label{subsec:15.3}

For integer $T$, integrality of the polynomial away from $2$ is equivalent to integrality there of the
pair products $z_{j}z_{k}$. Necessity follows from \eqref{eq:15.7}. For sufficiency the $t_{i}$ are locally integral, and
division by four is allowed. At every prime, including $2$, integrality of those pair products is
necessary. At an inert or totally ramified prime the three valuations coincide, so there can be no
pole. At a split prime $p$ there is at most one negative valuation, say $- v$ at $\mathfrak{p}| p$. The others must
be at least $v$. Thus the condition for this pole is membership in
\[
p^v\mathfrak p^{-2v}\setminus p^v\mathfrak p^{-2v+1}
\]
locally. The fractional ideal before exclusion has norm $p^{v}$.

Let $N=2^j n$ be the denominator. For each prime dividing $N$ choose one prime of $K$ above it. Form $\mathfrak b$ by raising these primes to their exponents in $N$. With $\operatorname{Nm}$ denoting absolute ideal norm, put
\[
 \mathcal J=N\mathfrak b^{-2},\quad\operatorname{Nm}(\mathcal J)=N,\quad
 \mathfrak a=(z)\mathcal J^{-1},\quad m=\operatorname{Nm}(\mathfrak a)=|\mathrm N_{K/\Q} z|/N .\tag{15.8}\label{eq:15.8}
\]
Membership $z\in\mathcal J$ makes $\mathfrak a$ integral. Exactness requires $\mathfrak a$ coprime to $\mathfrak b$. At odd primes we impose this by inclusion and exclusion over squarefree subproducts $\mathfrak g$ of the odd support of $\mathfrak b$. At two we test exactness along with the remaining integrality conditions. Write $\mathcal J_2$ for the local factor of $\mathcal J$ there.

\subsection{The mass of the split denominators}\label{subsec:15.4}

For a cyclic cubic field $K$ put $d_{K}=\sqrt{D_{K}}$ and define
\[
M_{1,K}(t)=\begin{cases}
1+3t^3,&2\text{ inert in }K,\\
1+3t^2+6t^3+6t^4,&2\text{ split in }K.
\end{cases}
\]

These are the only possibilities since the conductor of a primitive cubic character is odd. Write
$\mathcal{N}_{K}$ for the positive odd integers all of whose prime divisors split completely in $K$, including $1$.
No squarefree condition is imposed.

\fixedlabel{stmt:15.3}{15.3}\textbf{Lemma 15.3.} \emph{Write} $\theta =\log _{H}d_{K}$, $\nu =\log _{H}n$, $\ell =\log H$\emph{. On each fixed triangle} $\theta ,\nu \ge 0$,
$\theta +\nu \le B$\emph{, one has weak convergence}
\[
\frac{1}{\ell^2}\sum_K\sum_{n\in\mathcal N_K}\frac{M_{1,K}(1/2)}{d_K}
\frac{3^{\omega(n)}\varphi(n)}{n^2}\,\delta_{(\theta,\nu)}
\longrightarrow 6\kappa_{A_4}\,d\theta\,d\nu.
\]

\emph{Here} $K$ \emph{ranges over isomorphism classes,} $\omega (n)$ \emph{counts distinct prime divisors and} $\varphi$ \emph{is Euler's}
\emph{totient function. The discrepancy on subregions} $\theta >u$, $\theta +\nu \le v$ \emph{is} $O_{B}(\log \ell /\ell )$ \emph{uniformly for}
\[
0\le u\le v\le B.
\]

\emph{Proof.} Let $\psi _{K}(m)$ be the coefficients of
\[
M_{1,K}(2^{-s})\prod_{\substack{p>2\\p\text{ split in }K}}(1+3p^{-s})
\]
in Wang and Xiao [\bibnumber{99}, Section 2]. We first have, uniformly for $1\le R\le T$, $T\ge 3$,
\[
\sum_{R<d_K\le T}\ \sum_{m\le T/d_K}\psi_K(m)=6\kappa_{A_4}T\log(T/R)+O(T).\tag{15.9}\label{eq:15.9}
\]

For $R\ge T^{1/100}$ use [\bibnumber{99}, (5.1) and Proposition~5.1], multiplying by three and restoring $O(T)$ constant terms.
For $R<T^{1/100}$ apply this estimate with cutoff $T^{1/100}$ and add the contribution from $R<d_K\le T^{1/100}$.
For these fields sum $3A_K T/d_K+O(T^{3/5})$ from [\bibnumber{99}, (3.6)], with $A_K$ as in their (2.6).
Their (2.11) gives the missing main term and their Theorem~1.5 bounds the number of such fields by $O(T^{1/100})$.
For an effective proof of the discrepancy bound it suffices to allow $O(T\log\log(3T))$ in \eqref{eq:15.9}, as shown in Section~\ref{subsec:B.2}.

Partial summation in $d_{K}m$ with $R=H^{u}$ and endpoint $H^{v}$ now gives
\[
\frac1{\ell^2}\sum_{\substack{d_K>H^u\\d_Km\le H^v}}\frac{\psi_K(m)}{d_Km}
=3\kappa_{A_4}(v-u)^2+O_B(1/\ell).
\]

The bounded initial interval costs $O(1/\ell ^{2})$. Replacing $m$ by its odd part $r$ in the cutoff changes $v$
by at most $\log _{H}16$, since $v_{2}(m)\le 4$ on the support. By positivity, the same formula holds with
the sum taken over squarefree $r\in \mathcal{N}_{K}$ and weight $M_{1,K}(1/2)3^{\omega (r)}/(d_{K}r)$.

For such $r$,
\[
\sum_{\operatorname{rad}(n)=r}\frac{3^{\omega(n)}\varphi(n)}{n^2}=\frac{3^{\omega(r)}}r,
\]
since $\sum_{j\ge1}(1-1/p)p^{-j}=1/p$. We control the change in the cutoff when replacing $r$ by $n$.
Weighting the last sum by $(n/r)^{1/2}$ multiplies the right side by $\prod_{p\mid r}(1+p^{-1/2})$. For any $Z\ge 1$
the sum of $3^{\omega (r)}/r$ over the permitted $r\le Z$ increases by at most an absolute factor on insertion
of this product. Indeed expand it as $\sum_{a\mid r}a^{-1/2}$ and write $r=ab$ with $(a,b)=1$. The sum over $b$
is bounded by the original sum, and the cost is at most $\prod_p(1+3p^{-3/2})<\infty$. Thus $n/r>\ell ^{4}$ costs
$O_{B}(\ell ^{- 2})$ in normalized mass. For the remaining terms the cutoff shifts by at most $4\log \ell /\ell$, proving
the discrepancy bound. Differencing in $u,v$ gives convergence on rectangles in $(\theta ,\theta +\nu )$ clipped
to the triangle, since $d_{K}>1$. The change of variables has determinant one. Grid approximation
proves the lemma.\hfill\ensuremath{\square}\par

\subsection{The local factor at two}\label{subsec:15.5}

Let $F=K\otimes \mathbb{Q}_{2}$, and use additive Haar measures giving $\mathbb{Z}_{2}$ and $\mathcal{O}_{F}$ volume one. Write $z_{1},z_{2},z_{3}$
for the embedding coordinates of $z\in F$, and put $v_{i}=z_{j}z_{k}$ for $\{ i,j,k\} =\{ 1,2,3\}$. We use the
same formulas for $T,z$ and the inverse transformation as at the real place.

\fixedlabel{stmt:15.4}{15.4}\textbf{Lemma 15.4.} \emph{The measure of} $(T,z)\in \mathbb{Z}_{2}\times F$ \emph{with all} $v_{i}$ \emph{integral and the reconstructed quartic}
\emph{in} $\mathbb{Z}_{2}[X]$ \emph{equals}
\[
\frac{M_{1,K}(1/2)}{64}=\begin{cases}
11/512,&2\text{ inert},\\
23/512,&2\text{ split}.
\end{cases}
\]

\emph{For} $j=0$ \emph{put} $\mathcal{J}_{2}=\mathcal{O}_{F}$ \emph{. For a pole of exact order} $j>0$ \emph{at a split prime} $\mathfrak{p}$ \emph{put} $\mathcal J_2=2^j\mathfrak p^{-2j}$ \emph{as a}
\emph{fractional ideal of} $\mathcal{O}_{F}$\emph{. In each case the conditions, including the specified pole, are a union of}
\emph{cosets modulo} $2^{8}(\mathbb{Z}_{2}\times \mathcal{J}_{2})$\emph{. The total measure for} $j>\log _{2}\ell$ \emph{is} $O(\ell ^{- 1})$.

\emph{Proof.} In the field case integrality of the pair products forces $z$ integral. In the split case at most
one coordinate can have a pole. After permutation the pole case has coordinates $(2^{- j}u,2^{j}v,2^{j}w)$
with $u\in \mathbb{Z}_{2}^{\times}$ and $v,w\in \mathbb{Z}_{2}$. Thus the pair products and $z_{1}z_{2}z_{3}$ are integral polynomials in the
normalized coordinates. The same holds in an integral basis for the symmetric expressions in the
integral case, by unramifiedness. With $S=\sum_i v_i$ and $P=\sum_{i<k}v_iv_k$, the reconstructed polynomial
is
\[
2^{- 8}\bigl((4X- T)^{4}- 2S(4X- T)^{2}- 8z_{1}z_{2}z_{3}(4X- T)+S^{2}- 4P\bigr).
\]

This proves the congruence assertion. Each pole lattice has volume $2^{-j}$, so the three possible pole
locations together contribute $O(\ell ^{- 1})$ above the indicated threshold.

To evaluate the measure, omit the loci where roots coincide or two complementary pair sums agree.
In the $(T,z)$ coordinates omit $z_1z_2z_3=0$ and the loci $v_i=v_j$ for $i\ne j$.
These exceptional sets have measure zero, being contained in proper algebraic hypersurfaces. For a
quartic étale algebra $E/\mathbb{Q}_{2}$ let $\operatorname{Res}(E)$ denote the cubic étale algebra of the three partitions of its
embeddings into pairs. Parametrize the admissible points by elements of $\mathcal{O}_{E}$ generating $E$ over
$\mathbb{Q}_{2}$, together with an identification of $\operatorname{Res}(E)$ with $F$. Indeed the three $z_{i}$ are indexed by those
partitions, since changing the distinguished root changes an even number of the signs of the $t_{i}$.
Conversely the $v_{i}$ have square roots $t_{i}$ with product $z_{1}z_{2}z_{3}$ and the four choices of signs give the
four roots. The squared differences of complementary pair sums recover the given partition labels,
as the $v_{i}$ are distinct. The inverse
polynomial is integral exactly when all its roots are integral. Thus for fixed $(T,z)$ its algebra $E$
is determined, and each of the $| \operatorname{Aut}E|$ isomorphisms from the algebra of this polynomial to $E$
determines one generator and one identification. The generators have full measure in $\mathcal O_E$,
since a nongenerator has two equal embedding coordinates.

The absolute Jacobian from integral basis coordinates of $E$ to $(T,z)$ is $2^{-d_E/2}/64$, with $d_E$ the discriminant exponent of $\mathcal O_E$. The embedding determinant for $F$ is a unit, that for $E$ has absolute value $2^{-d_E/2}$, and the remaining factor is $|64|_2$. The $2$-adic change of variables formula with multiplicities [\bibnumber{47}, Proposition~2.3] gives the following mass, in the notation of [\bibnumber{13}, \bibnumber{67}] but with exponent $d_E/2$. Thus $64$ times the required measure equals
\[
|\operatorname{Aut} F|\sum_{\operatorname{Res}(E)\simeq F}\frac{2^{-d_E/2}}{|\operatorname{Aut}E|}
=\frac14\sum_\rho 2^{-d(\rho)/2}.
\]

Here $\rho$ runs over continuous lifts to $S_{4}$ of one fixed action of $G_{\Q_2}$ on the three embeddings of
$F$, and $d(\rho )$ is the corresponding discriminant exponent. In fact labeling the four embeddings
gives $24/| \operatorname{Aut}E|$ distinct actions. Their images in $S_{3}$ are equally distributed among the $6/| \operatorname{Aut}F|$
labelings up to the centralizer, since $S_{4}\to S_{3}$ is surjective.

For clarity we compute the two lift sums. For an unramified extension $k/\mathbb{Q}_{2}$ of degree $f$, identify
quadratic characters including the trivial one with $k^\times/k^{\times 2}$ by Kummer theory. This group has
size $2^{f+2}$. Indeed the residue units have odd order, and for $U_{i}=1+2^{i}\mathcal{O}_{k}$ we have $U_{2}^{2}=U_{3}$ by
Hensel's lemma. The squares of $U_{1}$ modulo $U_{3}$ correspond in $U_{2}/U_{3}$ to $a^{2}+a$ in the residue field,
an image of size $2^{f-1}$. It follows that $[U_1:U_1^2]=2^{f+1}$, with another factor two from the valuation.
Of the unit classes two have discriminant exponent zero, since after normalizing the residue to
one the classes in $U_{2}$ give the separable reduction of $X^{2}- X+(1- u)/4$ for a unit $u\in U_{2}$. The
other unit classes have exponent two by the Eisenstein polynomial $(X+1)^{2}- u$. Classes of odd
valuation have exponent three by $X^{2}- u$ with $v_{2}(u)=1$.

When the partition action is trivial, the lifts take values in the regular Klein group $V_{4}$. They
correspond to two quadratic characters and their product. The discriminant exponent is the sum of
the three quadratic discriminant exponents by the decomposition of the permutation representation
and the conductor--discriminant formula [\bibnumber{89}, Chapter VI]. For $k=\mathbb{Q}_{2}$ the character groups of
exponents at most $0,2,3$ have orders $2,4,8$. In an ordered triple of product one the exponent
patterns up to permutation are $(0,0,0),(0,2,2),(0,3,3),(2,3,3)$ with multiplicities $4,12,24,24$
respectively. This gives $(4+12/4+24/8+24/16)/4=23/8$.

For inert $2$ restrict the lift to $G_{F}$. Its three characters are $\chi ,\sigma \chi ,\sigma ^{2}\chi$ with product one, where $\sigma$
generates $\operatorname{Gal}(F/\mathbb{Q}_{2})$ and we fix a cyclic ordering compatible with the prescribed partition action.
The invariant square classes form a group of order eight. They are the images of the classes of
$\mathbb{Q}_{2}$, since the norm on invariant classes is cubing and restriction from an odd degree extension is
injective. Thus the product-one kernel has size $32/8=4$. Each of these four restrictions has four
lifts. Indeed the absolute Galois group maps onto the unramified cyclic quotient of order three,
and one may send a fixed Frobenius lift to any of the four elements over its prescribed image in $S_{3}$.
They all act by the required cycle on $V_{4}$ and have order three. The cube of the chosen Frobenius
lift in $G_{F}$ has trivial image since that image is fixed by the cycle on $V_{4}$. These are the conjugation
and cube relations for the three cosets, so the four choices all extend continuously.

The three nontrivial characters in the kernel have even valuation class, by the norm condition,
and are ramified since unramified characters are invariant. Hence each has exponent two. The
discriminant exponent is unchanged by unramified base change to $F$, so the four lifts of the trivial
restriction have exponent zero and the other twelve have exponent six. The sum divided by four is
$(4+12/8)/4=11/8$, as required.\hfill\ensuremath{\square}\par

\subsection{Counting in the cubic lattice}\label{subsec:15.6}

Fix $K,N,\mathfrak{b}$ as in \eqref{eq:15.8} and abbreviate $d=d_{K}$. We give the uniform estimates needed for both
the exact denominators and the field discriminants. Use a geometric grid of ratio $\rho =1+1/\ell$
with half-open intervals for the four absolute root coordinates, specifying a sign for each.
For $2^j\le\ell$ consider a box $\mathcal B$ meeting the real conditions of \eqref{eq:15.4} at fixed $K,n$.
Use $r,a,b,c$ also for its ordered lower endpoints, so $V=rabc$ and $\operatorname{vol} (\mathcal{B})=(\rho - 1)^{4}V$. Keep $x_{0}$ largest
and, for estimates, permute the three other coordinates so that $x_{1},x_{2},x_{3}$ are in order of increasing
absolute value. Put $Z=H^{h/100}$. All such boxes satisfy
\[
\begin{gathered}
r,\ a/r,\ b/a,\ c/b\ge Z^{90},\qquad d^2N/a^3\le Z^{-90},\\
\max\left\{\frac{(ab/d)^{7/2}}{N^2c},\frac{\sqrt{ab/d}}N\right\}\ge Z^{40}
\end{gathered}\tag{15.10}\label{eq:15.10}
\]
for large $H$. Indeed $s=\ell +O(\log \ell )$, $2^{j}\le \ell$, and the last two bounds follow from \eqref{eq:15.2} with
margin $h$. In particular all divisor functions of integers of size $H^{O(1)}$, raised to any fixed power, are
$Z^{o(1)}$. For example, the primes below $\sqrt{\ell }$ cost at most $\exp (O(\sqrt{\ell }\log \ell ))$, and the sum of exponents
of the larger primes is $O(\ell /\log \ell )$.

\fixedlabel{stmt:15.5}{15.5}\textbf{Lemma 15.5.} \emph{For a nonzero integral ideal} $\mathfrak{g}$ \emph{of norm} $G$\emph{, the number of pairs} $T\in \mathbb{Z}$, $z\in \mathcal{J}\mathfrak{g}$ \emph{mapping}
\emph{back into} $\mathcal{B}$ \emph{satisfies the bound}
\[
\ll\frac V{dN}\left(\frac1G+\frac{(d^2N)^{1/3}}{aG^{2/3}}+\frac{dN^{2/3}}{abG^{1/3}}\right).\tag{15.11}\label{eq:15.11}
\]

\emph{When} $G\le Z$\emph{, the count in each single residue class modulo} $2^{8}(\mathbb{Z}\oplus \mathcal{J}\mathfrak{g})$ \emph{is}
\[
\frac{64\operatorname{vol} (\mathcal{B})}{2^{32}dNG}\bigl(1+O(Z^{- 10})\bigr).\tag{15.12}\label{eq:15.12}
\]

\emph{Proof.} The lattice $I=\mathcal{J}\mathfrak{g}$ in the three real embeddings has covolume $dNG$. Any nonzero vector
has Euclidean length $\gg(NG)^{1/3}$ by its norm. The dual is the codifferent times $I^{-1}$, and its
nonzero vectors have length $\gg(d^2NG)^{-1/3}$ by the same argument. In particular two independent
vectors of $I$ have cross product of length $\gg d^{1/3}(NG)^{2/3}$, since division by the covolume gives a
nonzero vector of the dual.

The identity
\[
z_{i}- z_{j}=(t_{j}- t_{i})(t_{j}+t_{i})t_{k}/(t_{i}t_{j})
\]
shows that $z$ lies in a fixed multiple of the parallelepiped
\[
| z_{2}- z_{1}| \le a,| z_{3}- z_{1}| \le b,| z_{1}| \le c.
\]

Here $t_{j}- t_{i}=2(x_{j}- x_{i})$ and all $| t_{i}| \asymp c$. Let $\lambda _{1}\le \lambda _{2}\le \lambda _{3}$ be the minima for this parallelepiped.
By the length and area bounds and Minkowski's second theorem,
\[
\lambda _{1}\gg (NG)^{1/3}/c,\lambda _{1}\lambda _{2}\gg d^{1/3}(NG)^{2/3}/(bc),\lambda _{1}\lambda _{2}\lambda _{3}\asymp dNG/(abc).
\]

Indeed two vectors of the unit parallelepiped span area $O(bc)$ by its three edge lengths. There
are $O\bigl(\prod_i\max(1,\lambda_i^{-1})\bigr)$ points in a fixed multiple. To see this, transform to the cube, restrict to
the span of the points there and use their bounded covering radius in that span together with
Minkowski's second theorem. If a nonzero point is present the constant term in this bound is
absorbed by $O(1/\lambda _{1})$. Only nonzero $z$ can occur in the box, and for each such $z$
the condition on $x_{1}$ gives $O(r)$ choices of $T$ by \eqref{eq:15.7}. Thus the count is
\[
\ll r\left(\frac{abc}{dNG}+\frac{bc}{d^{1/3}(NG)^{2/3}}+\frac{c}{(NG)^{1/3}}\right),
\]
which gives \eqref{eq:15.11}.

For \eqref{eq:15.12} the covering radius of $2^{8}I$ is $O((d^{2}NG)^{1/3})=O(aZ^{- 29})$. This follows from the dual
bound by the argument of Lemma~\ref{stmt:5.1} in dimension three. Write $R$ for this radius. It need not
be small compared with $r$, so we describe the rounding of the trace separately. Tile the $z$-space
by nearest-point cells of the prescribed coset. On the cell of $z^{\prime}$ use intervals in the coordinate $x_{1}$,
centered at the values $x_{1}(T^{\prime},z^{\prime})$ for the prescribed trace progression $T^{\prime}$, of length $2^{8}/4$. These
intervals tile the whole line because the coefficient of $T^{\prime}$ is $1/4$. Each product cell has volume
$2^{32}dNG$ in $(T,z)$ since $dT=4dx_{1}$ at fixed $z$.

On a neighborhood of the relevant cells the $z_{i}$ have common sign and sizes comparable with $c$.
The differences $x_{i}- x_{1}$ depend only on $z$ and have bounded derivatives there, directly from the
square roots in \eqref{eq:15.7}. Thus rounding changes $x_{1}$ by $O(1)$ and all other coordinates by $O(1+R)$.
The same bounds hold everywhere in cells centered in the box. Enlarging or contracting the four
intervals by these amounts changes volume by relative $O(\ell /r+\ell (1+R)/a)=O(Z^{- 10})$. The
Jacobian $64$ and the cell volume now give \eqref{eq:15.12}.\hfill\ensuremath{\square}\par

\subsection{Square divisors and the field discriminant}\label{subsec:15.7}

Let $\delta _{2}$ be the fraction of the $2^{32}$ classes in Lemma~\ref{stmt:15.4} allowed for the specified local ideal and
pole. Thus their Haar measure is $2^{- j}\delta _{2}$. The fraction is unchanged when imposing membership in
$\mathcal{J}\mathfrak{g}$ for an odd ideal $\mathfrak{g}$, by reduction modulo $2^{8}$.

\fixedlabel{stmt:15.6}{15.6}\textbf{Lemma 15.6.} \emph{For fixed box, field and specified primes of the denominator as above, the number}
\emph{of pairs} $(T,z)$ \emph{passing the exact denominator and polynomial integrality tests is}
\[
\frac{64\operatorname{vol} (\mathcal{B})}{dN}\frac{\varphi (n)}{n}\delta _{2}+O\biggl(\frac{V}{dN}Z^{- 1/2}\biggr).\tag{15.13}\label{eq:15.13}
\]

\emph{If we also demand that the polynomial have group} $A_{4}$ \emph{and satisfy} \eqref{eq:15.6}\emph{, the same formula holds}
\emph{with the error multiplied by} $h_{2}(K)=| \mathrm{Cl}(K)[2]|$.

\emph{Proof.} First use inclusion and exclusion over the ideals $\mathfrak{g}$ in \eqref{eq:15.8}. For $G\le Z$ use \eqref{eq:15.12}.
Completing the resulting sum of signed $1/G$ to $\varphi (n)/n$ costs $O(Z^{- 1+o(1)})$ since the number of
terms is $Z^{o(1)}$. For $G>Z$ use \eqref{eq:15.11} and \eqref{eq:15.10}. The two coefficients of $G^{-2/3}$ and $G^{-1/3}$ in
the bracket are $u=(d^2N)^{1/3}/a\le Z^{-30}$ and $u^2a/(bd^{1/3})\le Z^{-60}$,
respectively, by \eqref{eq:15.10} and $a\le b$, $d\ge1$. This gives \eqref{eq:15.13}.

We may discard the pairs for which
\[
\gcd(m,6d)>Z\qquad\text{or}\qquad l^2\mid m\text{ for some integer }l>Z,\tag{15.14}\label{eq:15.14}
\]
at the cost of the stated error including $h_{2}(K)$. To see this, for any $w| m$ choose an ideal
$\mathfrak{g}| \mathfrak{a}$ supported over the primes of $w$ with $w| G$ and $G\le w^{3}$. At a split or ramified prime
use the required exponent of the norm exactly. At an inert prime round it up to a multiple of
three, possible since that prime has exponent divisible by three in $m$. There are at most $Z^{o(1)}$
choices for the resulting ideal for each $w$, by the divisor bound. Then $z\in \mathcal{J}\mathfrak{g}$. For the first test
take $w=\gcd (m,6d)$, which itself has only $Z^{o(1)}$ possibilities, and apply \eqref{eq:15.11} as for the large
denominators.

We separate the large squares into two ranges. Put
\[
L_{1}=\frac{(ab)^{3}}{d^{3}N^{2}},L_{2}=\frac{c}{N},L=Z^{- 10}\max (L_{1},L_{2}).
\]

The first inequality involving $d$ in \eqref{eq:15.10} gives $L_{1}\ge Z^{180}d(b/a)^{3}$. In particular $L>Z^{2}$. The last
condition in \eqref{eq:15.10} is equivalent to
\[
\frac{\max (L_{1},L_{2})}{c\sqrt{d/(ab)}}\ge Z^{40}.\tag{15.15}\label{eq:15.15}
\]

First sum over $Z<l\le Z^{2}$ with $l^{2}| m$, and also over primes $Z<p\le L$ with $p^{2}| m$. In either
sum, up to an upper limit $B_{0}$, the argument with $w=l^{2}$ and \eqref{eq:15.11} gives a bound in units of
$V/(dN)$ of
\[
\ll Z^{o(1)}\left(\frac1Z+\frac{(d^2N)^{1/3}}{aZ^{1/3}}+\frac{dN^{2/3}B_0^{1/3}}{ab}\right).\tag{15.16}\label{eq:15.16}
\]

The last term is $(B_0/L_1)^{1/3}$. This suffices for the first sum and also for the second if $L_{1}\ge L_{2}$.
These two tests and the prime test above $L$ suffice. Indeed if a square root $l>Z$ of a square
divisor of $m$ has no prime factor greater than $Z$, multiplying its prime factors in turn gives a
divisor in $(Z,Z^{2}]$.

If $L_{2}>L_{1}$ we give a separate argument for the sum over primes up to $L$. Primes dividing $6dN$
cost $O(Z^{- 1/2})$ in the same units, directly by \eqref{eq:15.11} with $G\ge p^{2}$, since there are $Z^{o(1)}$ of them.
For other primes, partition the elements $z$ in the box into lines parallel to $(1,1,1)$. Their lattice
step in $\mathcal{J}$ is $N$, since $\mathcal{J}\cap \mathbb{Q}=N\mathbb{Z}$. There are $O(ab/d)$ such lines. Indeed each occupied line supplies
$\gg c/N$ points in a fixed enlargement of the parallelepiped in Lemma~\ref{stmt:15.5} since $L_{2}>L_{1}>1$. The
minima bound there gives $O(abc/(dN))$ points in the enlargement, using $d^{2}N\le a^{3}$. On each line
the possible points have the form $z_{*}+kN$ over an interval of $O(c/N)$ consecutive integers.

If $\mathfrak{p}^{2}| \mathfrak{a}$ at a split prime above $p$, this fixes one class of $k$ modulo $p^{2}$, since $p\nmid N$. Thus over all
such $p$ the cost per line is $O((c/N)/Z+L)$. If two different primes over $p$ divide $\mathfrak{a}$, or if $p$ is inert
and divides $m$, then two conjugates of $z$ agree modulo a prime above $p$. Consequently $p$ divides
the nonzero integer
\[
\prod_{i<j}(Nz_{*,i}-Nz_{*,j})^2.
\]

This integer is constant on the line, is nonzero by distinctness and is $H^{O(1)}$ in size. There are $Z^{o(1)}$
possible primes, each imposing at most three classes modulo $p$ on $k$. The additional cost per line
is $O(Z^{o(1)}(1+c/(NZ)))$. Multiplying by the number of lines and the $O(r)$ choices of trace proves
the required saving, since $L=Z^{- 10}c/N$ in this case.

It remains to treat $p>L$. Primes dividing $6dN$ are handled as above. For inert $p$ use $G=p^{3}$
in \eqref{eq:15.11}, summing over $L<p\ll H^{O(1)}$. The three sums in the bracket are
\[
\ll L^{-2}+\frac{(d^2N)^{1/3}}{aL}+\frac{dN^{2/3}\ell}{ab}\ll Z^{-1}.
\]

For split primes count by ideal classes. Write $h_2(K)=|\Cl(K)[2]|$. For $P_0<p\le2P_0$ with $P_0\ge L$, one of the following holds for an integral ideal $\mathfrak c$ and a prime $\mathfrak p$ above $p$.
\[
 \mathfrak a=\mathfrak c\,\mathfrak p^2\quad\text{or}\quad\mathfrak a=\mathfrak c\,(p)\mathfrak p^{-1},\qquad \operatorname{Nm}(\mathfrak c)\ll\frac{c^3}{NP_0^2}.\tag{15.17}\label{eq:15.17}
\]

There are $O(Z^{o(1)}c^{3}/(NP_{0}^{2}))$ possible $\mathfrak{c}$, since the number of ideals of a prescribed norm in a cubic
field is bounded by the ternary divisor function. Fix one such ideal and one of the two types.
Since $(z)=\mathcal{J}\mathfrak{a}$ is principal, there are at most $h_{2}(K)$ possible classes of $\mathfrak{p}$ in the first case, and only
one in the second.

Within each class the number of $z$ is
\[
\ll 1+\frac{P_{0}^{2/3}b}{d^{1/3}c}+\frac{P_{0}ab}{dc^{2}}.\tag{15.18}\label{eq:15.18}
\]

To prove this, consider the first type and choose an initial solution $(z^{\prime},\mathfrak{p}^{\prime})$. Write $\mathfrak{p}/\mathfrak{p}^{\prime}=(\gamma ^{\prime})$, so
$z/z^{\prime}=u(\gamma ^{\prime})^{2}$ for a unit $u$. Group the solutions by the class of $u$ modulo unit squares, of which
there are eight by the unit theorem. Absorb a square into $\gamma ^{\prime}$ so that $u$ is fixed, and group further
by the three signs of $\gamma ^{\prime}$. Choose a reference solution $(z_{0},\mathfrak{p}_{0})$ in each group, with rational prime $p_{0}$
below $\mathfrak{p}_{0}$. Taking the ratio with its chosen $\gamma _{0}^{\prime}$ gives a totally positive element $\gamma =\gamma ^{\prime}/\gamma _{0}^{\prime}$ with
\[
(\gamma )=\mathfrak{p}/\mathfrak{p}_{0},\gamma ^{2}=z/z_{0}.
\]

In the second type take a reference solution directly and put $\gamma =(p/p_{0})z_{0}/z$. This again gives
$(\gamma )=\mathfrak{p}/\mathfrak{p}_{0}$. In either case $\gamma$ determines $\mathfrak{p}$ and $z$ and belongs to $\mathfrak p_0^{-1}$. The ratios have bounded
coordinates and
\[
| \gamma _{2}- \gamma _{1}| \ll a/c,| \gamma _{3}- \gamma _{1}| \ll b/c.
\]

Indeed this follows by division of the corresponding coordinates of $z$ and $z_{0}$ using the parallelepiped
bounds and $| z_{i}| ,| z_{0,i}| \asymp c$. In the first type we take positive square roots of quantities bounded
away from zero.

Project $\mathfrak p_0^{-1}$ by the two coordinate differences. Its rational intersection is $\mathbb{Z}$ since $p_{0}$ splits. The
projected lattice has covolume $d/p_{0}$ by adjoining the first coordinate, and each point lifts to $O(1)$
bounded elements. Its shortest length is $\gg d^{1/3}P_0^{-2/3}$ by taking the cross product with $1$ in the
original lattice, as in the proof of Lemma~\ref{stmt:15.5} with ideal norm $1/p_{0}$. If the points in the projected
rectangle are collinear, use this separation and its diameter $O(b/c)$. Otherwise the two-dimensional
minima bound gives $O(P_{0}ab/(dc^{2}))$. This proves \eqref{eq:15.18}.

Including traces, the contribution of \eqref{eq:15.17} in units of $V/(dN)$ is therefore
\[
\ll h_2(K)Z^{o(1)}\left(\frac{dc^2}{abP_0^2}+\frac{d^{2/3}c}{aP_0^{4/3}}+\frac1{P_0}\right).
\]

The first term in parentheses is at most $Z^{-60}$ by \eqref{eq:15.15}. The second divided by the square root of
the first is $d^{1/6}(b/a)^{1/2}P_{0}^{- 1/3}\le 1$ since $P_{0}\ge Z^{- 10}L_{1}\ge Z^{170}d(b/a)^{3}$. Summing over $O(\ell )$ dyadic
intervals proves the claimed error with the factor $h_{2}(K)$.

It remains to identify the group and field discriminant after the exclusions. Let $\Pi_1$ be the product of primes $p\nmid 6d$ with $p\parallel m$. If $l_0^2$ is the largest square dividing $m$, then
\[
 \frac m{\Pi_1}\le l_0^3\gcd(m,6d)\le Z^4
\]
since $u\le3\lfloor u/2\rfloor$ for $u\ge2$. Thus $\Pi_1>1$, since $m\asymp c^3/N\gg Z^{90}$. Each $p\mid\Pi_1$ splits in $K$. The valuations of $\mathcal J$ at the three primes over $p$ have equal parity, even when $p\mid N$. Those of $(z)$ add a permutation of $(1,0,0)$ to them. Thus two pair products have odd valuation. The extension obtained by the square roots in \eqref{eq:15.7} is nontrivial over $K$. Its group is a nontrivial subgroup of $V_4$ stable under cycling the three nonidentity elements, hence is $V_4$. The full group is $A_4$, proving irreducibility.
\par
At $p\mid\Pi_1$ the inertia lies in $V_4$ since $p$ splits in $K$. It is nontrivial and tame, hence cyclic of order two. At $p\nmid6dm$ the pair products have even valuations and adjoining the square roots is unramified. For $p>3$ dividing $d$ the cyclic inertia surjects onto the group of order three and therefore has order three. The discriminant exponent of the quartic field is two for either nontrivial inertia type, and that of $K$ is two just for order three. At $2,3$ the local different bound gives absolute bounds. Consequently
\[
 \Pi_1\ll Y/d\ll m,\qquad
 \bigl|\log_H Y-(\theta+3C-\nu)\bigr|\le 4\log_H Z+O(\log\ell/\ell).
\]
Indeed $m\asymp c^3/N$, $2^j\le\ell$ and $s=\ell+O(\log\ell)$ give
$\log_H m=3C-\nu+O(\log\ell/\ell)$.
The downward loss from replacing $m$ by $\Pi_1$ is at most $4\log_H Z=h/25$.
This proves \eqref{eq:15.6} and the lemma.\hfill$\square$

\subsection{Integration and the dimension test}\label{subsec:15.8}

\emph{Proof of Theorem~\ref{stmt:15.1}.} Use the grid of Lemma~\ref{stmt:15.5}. For fixed $K,n$ the real conditions do not
depend on the choice of primes above $n$ or on $j$. There are $3^{\omega(n)}$ choices at the odd primes.
Summing $2^{- j}\delta _{2}$ over the allowed choices at $2$ gives $M_{1,K}(1/2)/64+O(1/\ell )$ by Lemma~\ref{stmt:15.4}. Thus
the Jacobian cancels the local denominator $64$. Dividing by three for the conjugates of $z$, the main
term per box for fixed $K,n$ is
\[
\frac{\operatorname{vol} (\mathcal{B})}{3}\frac{M_{1,K}(1/2)}{d_{K}}\frac{3^{\omega (n)}\varphi (n)}{n^{2}}\tag{15.19}\label{eq:15.19}
\]
up to relative $O(1/\ell )$. Division by three applies to the sum over all the boxes and primes, since
the conditions are invariant under cyclic permutation of the three small coordinates. The additive
errors are negligible after summation even with $h_{2}(K)$ included. Indeed $\sum_j2^{-j}\le2$ and there are
at most three choices at each $j$. The grid boxes at fixed $K,n$ meeting the shell have $\sum V\ll\ell^4H\ell^3$
by their disjointness. Moreover by [\bibnumber{99}, Theorem 1.5] and partial summation,
\[
\sum_{d_K\le H^4}\frac{h_2(K)}{d_K}\ll\ell,\qquad\sum_{n\le H^4}\frac{3^{\omega(n)}}n\ll\ell^3,
\]
the second inequality using the ternary divisor function. The total error from Lemma~\ref{stmt:15.6} is thus
\[
O(H\ell^{11} Z^{-1/2})=o(H\ell^5).
\]

For a lower estimate take boxes wholly inside the real conditions in \eqref{eq:15.4}, and for an upper
estimate take those meeting them. On such boxes $r>6$, so the product bound alone suffices for
the height condition in the inner sum. For both sums we may integrate \eqref{eq:15.19} over the limiting
region with an $O(hH\ell ^{5})$ error. Indeed the strips about the two product endpoints have thickness
$O(1/\ell )$ in $s$, hence cost $O(H\ell ^{2})$ in real volume. The normalized coordinates vary by $O(1/\ell ^{2})$ in
each box. Together with the margins this confines the remaining changes to strips of width $O(h)$
about the finitely many faces.

For a quantitative justification, divide the fixed triangle $\theta +\nu \le 4$ in coordinates $(\theta ,\theta +\nu )$
into rectangles of side at most $h$, clipped to the triangle, using $O(h^{- 2})$ cells. By differencing
Lemma~\ref{stmt:15.3}, replacing the measure of any union of cells by its limit costs $O(h^{- 2}\log \ell /\ell )=o(h)$.
At each fixed point of the ordered root simplex take both the cells contained in the required
slice and those meeting it. Their difference, integrated with respect to the simplex variables, is
bounded by the five-dimensional volume of slightly wider strips and the same discrepancy error.
This is $O(h)$, since each boundary is a portion of a fixed hyperplane. This argument allows faces
independent of the two arithmetic coordinates as well. The exceptions to \eqref{eq:15.6} are bounded by
the summed sieve error above and the boundary error.

In each orthant, after sorting the three small coordinates the volume element for one ordering
is $\exp(s)s^3\,ds\,de\,dA\,dB$. There are $16$ orthants and $3!$ orders, with $x_{0}$ already specified to be largest.
Since
\[
\int_{\ell-\log\ell}^\ell \exp(s)s^3\,ds=H\ell^3+O(H\ell^2),
\]
the coefficient is $(16\cdot3!/3)\cdot6\kappa_{A_4}$ times the five-dimensional volume. This proves \eqref{eq:15.5}.

On $\mathcal{P}_{\mathrm{low}}[h]$ the estimate \eqref{eq:15.6} gives $Y>abc\,H^{h/2}$ for large $H$, outside the indicated exceptions. The determinant argument of Theorem~\ref{stmt:14.1} excludes a three-dimensional span there. For
$\mathcal{P}_{\mathrm{line}}[h]$ we also exclude a plane. If two independent projected vectors exist, the cross product
in Proposition~\ref{stmt:14.2} gives a nonzero trace-zero codifferent element $\beta$ with conjugates bounded in
absolute value by constant multiples of
\[
U/a,\quad U/a,\quad U/b,\quad U/c,\qquad U=abc/Y.
\]

The integrality and nonvanishing in Lemma~\ref{stmt:11.4} apply to every nonzero trace-zero codifferent
element of $\Q(x_0)$. Indeed we can take all $R_i=1$ in \eqref{eq:11.8} and choose its auxiliary bound as large
as needed, independently of the present $U$. Absorbing the fixed multiplier $2^3 3^2$ into the
implied constant and using the bounds above on the original $\beta$ gives
$1\ll Yd_K|e_3(\beta)|\ll Yd_KU^3/(a^2b)$. Thus
\[
Y^{2}\ll d_{K}ab^{2}c^{3}.
\]

Taking logarithms and using \eqref{eq:15.6} would give $3C- A- 2B+\theta - 2\nu \le 2h/5+O(\log \ell /\ell )$, contrary
to the margin $h$. The generator itself gives one direction. This proves the assertions for the
dimension restrictions.

For reproducibility, the rational volumes can be evaluated by the following finite determinant
computation. Replace strict inequalities by weak ones and substitute $C=1- e- A- B$. Solve
every five linearly independent boundary equalities and retain the distinct feasible vertices. For
a face with vertex set $S$, let $d(S)$ be the rank of the rows $(v,1)$, $v\in S$, minus one. A singleton
triangulates itself. Otherwise take the lexicographically first vertex $v$ in the displayed coordinate
order. Intersect $S$ with each defining hyperplane, keeping the distinct nonempty sets $S^{\prime}$ omitting $v$
with $d(S^{\prime})=d(S)- 1$. Adjoin $v$ to each simplex obtained recursively for each $S^{\prime}$. This cones over
precisely the facets away from $v$, so interiors are disjoint. For each region apply this computation
to the two alternatives in the last line of \eqref{eq:15.2} separately, then subtract their intersection. The
triples of pairs (vertices, simplices), in that order, are
\[
\begin{array}{rccc}
\mathcal G &(12,11)&(12,9)&(22,45)\\
\mathcal P_{\mathrm{low}} &(20,38)&(16,19)&(26,75)\\
\mathcal P_{\mathrm{line}} &(20,38)&(18,27)&(28,83)
\end{array}.
\]

Summing the absolute determinants of the six rows $(v,1)$ over the simplices with these inclusion
and exclusion signs, and dividing by $5!$, gives respectively
\[
\frac{55669}{149022720},\frac{1991198569}{6538371840000},\frac{6378637759}{24714486720000}.
\]

Multiplication by $192$ gives the stated values.\hfill\ensuremath{\square}\par

The inequality on $\nu +2\theta$ in \eqref{eq:15.2} ensures that the cubic lattice has small covering radius at
the scale $a$. The alternatives on the last line control the sum over large squares. These sufficient
conditions leave open both the remaining ranges of the real parameters and the low-dimensional
contribution from complex roots.

\subsection{An asymptotic without a quartic discriminant test}\label{subsec:15.9}

If only the number of polynomials is sought, one can omit the last line in \eqref{eq:15.2} and all the
shrinking margins. In this assertion the sizes $R_{i}$ again denote the ordered values of $\max (1,| x_{i}| )$.
The denominator $N$ in \eqref{eq:15.8} is intrinsic, even when some sizes coincide.

\fixedlabel{stmt:15.7}{15.7}\textbf{Theorem 15.7.} \emph{Let} $N_{\mathrm{dom}}(H)$ \emph{count all totally real polynomials in} $N_{A_{4}}(H)$ \emph{such that}
\[
R_{4}\ge 10R_{3},D_{K}N\le R_{2}^{3}.
\]

\emph{Then, unconditionally,}
\[
N_{\mathrm{dom}}(H)\sim \frac{37\kappa_{A_4}}{480}H(\log H)^5.
\]

\emph{Proof.} Denote by $\mathcal{D}$ the polytope obtained from $\mathcal{G}$ by deleting the entire last line of \eqref{eq:15.2}.
Start with the window \eqref{eq:15.4} for $\mathcal{D}[h]$. It lies inside the stated range for large $H$. The first
assertion of Lemma~\ref{stmt:15.6} uses only the first two sets of bounds in \eqref{eq:15.10}, namely separation and
$d^2N/a^3\le Z^{-90}$. Thus we can count \emph{all} integral polynomials in this parametrization. Their groups
surject onto $C_{3}$ because the $z_{i}$ are distinct. A proper subgroup of $A_{4}$ with this property has order
three and fixes one root. Such polynomials have the same multiplicity three in the parametrization
and total $O(H\ell ^{4})$ by Theorem~\ref{thm:7}. Removing them proves the asymptotic in the smaller window by
the same integration as in \eqref{eq:15.19}. The determinant algorithm above gives eight vertices, three
simplices and $\operatorname{vol} _{5}(\mathcal{D})=37/92160$.

We justify removal of the remaining restrictions. For a dyadic box of ordered scales $r,a,b,c\ge 1$
for the $R_{i}$, let $V=rabc$. There are $O(\ell ^{3})$ such boxes per fixed $V\ll H$, by the Mahler bound.
On the part with $R_{4}\ge 10R_{3}$ we have $| t_{i}| \asymp c$, so the proof of \eqref{eq:15.11} still applies with $G=1$,
even for bounded smaller roots. The first coordinate now lies in an interval of length $O(r)$. Since
$d^{2}N\ll a^{3}$, the contribution per field and denominator is
\[
\ll V\,2^{-j}\frac{3^{\omega(n)}}{dn}.
\]

This includes the choices above $2$ and all orderings at bounded cost. Since
$dn\le d^2N\ll a^3\ll H^3$, all the terms lie in $\theta+\nu\le4$ for large $H$.

On the fixed triangle of Lemma~\ref{stmt:15.3} with bound $4$, the normalized measure with weights
$3^{\omega (n)}/(dn\ell ^{2})$ has bounded total mass. Moreover its mass on any set is $O(1)$ times the square root of
the mass there in Lemma~\ref{stmt:15.3}. Indeed apply Cauchy--Schwarz, noting that the latter weights can
be multiplied by $(n/\varphi (n))^{2}$ without losing bounded total mass. For each $K$ and cutoff on $n$, group
the modified sum by the radical $r^{\prime}$ of $n$. The full sum over powers is bounded by the squarefree
sum with the extra factor $\prod_{p\mid r'}(1-1/p)^{-2}$. Expand this product using $(1- 1/p)^{- 2}=1+O(1/p)$

as in Lemma~\ref{stmt:15.3}. The cost is at most a convergent product $\prod_p(1+O(1/p^2))$, and the squarefree
sum itself has bounded normalized mass after summing over $K$ by \eqref{eq:15.9} and partial summation.

The tail $2^j>\ell$ costs $O(H\ell^4)$ by geometric summation. Boxes with $r=1$ cost $O(H\ell^4)$ since one scale is fixed.
For $r>1$ the product is comparable with $V$, so products below $H/\ell$ cost $O(H\ell^4)$ by summing over $V$.
On the remaining shell, for fixed $V$, a smallest normalized root coordinate or adjacent gap of at most $h$
restricts one free logarithmic index to $O(1+h\ell)$ choices given the other two.
This costs $O((h+1/\ell)H\ell^5)$.
Since $d^2N\le R_2^3$ and $s\le\ell$ imply $\nu+2\theta\le3As/\ell\le3A$, the remaining strips are
$\theta\le h$, $\nu\le h$ or $|3A-2\theta-\nu|\le2h$. Fix $A$ at the lower endpoints up to $O(1/\ell)$.
Cover the strips by cells of mesh $h$ in $(\theta,\theta+\nu)$ as in Section~\ref{subsec:15.8}.
Their area is $O(h)$ uniformly, and the discrepancy is $O(h^{-2}\log\ell/\ell)=o(h)$.
Thus Lemma~\ref{stmt:15.3} gives mass $O(h)$ and Cauchy--Schwarz gives $O(\sqrt h)$ for the weights $3^{\omega(n)}/(dn\ell^2)$.
The omitted strips therefore cost $O(\sqrt h\,H\ell^5)$ in total. This proves the theorem.\hfill$\square$

This count includes the families of Theorem~\ref{stmt:15.1}. It cannot simply be added to Theorem~\ref{stmt:12.3},
since the test $D_{K}N\le R_{2}^{3}$ by itself does not place $Y$ on either side of $R_{2}R_{3}R_{4}$.

\subsection{Bounds on the part above the volume threshold}\label{subsec:15.10}

\fixedlabel{stmt:15.8}{15.8}\textbf{Corollary 15.8.} \emph{Let} $N_{\mathrm{dom}}^{>}(H)$ \emph{count the polynomials of Theorem \ref{stmt:15.7}} \emph{with} $Y>R_{2}R_{3}R_{4}$\emph{. Write}
\[
B(H)=\frac{N_{\mathrm{dom}}^{>}(H)}{\kappa _{A_{4}}H(\log H)^{5}}.
\]

\emph{Then, unconditionally,}
\[
\frac{1991198569}{34054020000}\le \liminf B(H)\le \limsup B(H)\le \frac{45239}{712800}.
\]

\emph{The ratio of the upper and lower bounds is less than} $1.086$.

\emph{Proof.} The lower bound uses $S_{\mathrm{low}}$. For the upper bound work in the smaller window of Theorem~\ref{stmt:15.7}, since the rest contributes $o(H\ell ^{5})$. Even without removing any large square divisors, the
inertia argument of Lemma~\ref{stmt:15.6} gives
\[
Y\ll d_{K}m\ll d_{K}c^{3}/N.
\]

Thus $Y>abc$ forces $\nu \le 2C- A- B+\theta +O(\log \ell /\ell )$. The integration for Theorem~\ref{stmt:15.7}
applies with this additional half-space, whose boundary has measure zero. Intersecting $\mathcal{D}$ with
$\nu <2C- A- B+\theta$ gives twelve vertices and ten simplices by the same determinant computation.
Its volume is $45239/136857600$, giving the upper bound.\hfill\ensuremath{\square}\par

In this comparison the gap can be specified exactly. Let $\mathcal{D}^{>}$ be the last intersection and denote
by $E(H)$ the number in the window $\mathcal{D}[h]$ with parameters in $\mathcal{D}^{>}$ but with $Y\le abc$. Then
\[
N_{\mathrm{dom}}^{>}(H)=\frac{45239}{712800}\kappa _{A_{4}}H(\log H)^{5}- E(H)+o(H(\log H)^{5}).
\]

Indeed the boundary strip omitted in enforcing the strict inequality is negligible in the preceding
proof. Outside another negligible set, the parameters of $E(H)$ must lie in $\mathcal{D}^{>}\backslash \mathcal{G}$, by \eqref{eq:15.6} and
the zero boundary measure. Thus proving that large square divisors are rare on this last region
would settle the constant in Corollary~\ref{stmt:15.8}.

\subsection{An upper bound using both lattices}\label{subsec:15.11}

The cubic parametrization also gives an upper bound without any restriction on $D_{K}N$. For a
totally real polynomial with $R_{4}\ge 10R_{3}$, order the three smaller roots by increasing modulus,
using the corresponding embedding order on $\mathcal{J}$. For $a=R_{2}$, $b=R_{3}$, $c=R_{4}$, consider the centered
parallelepiped
\[
|w_1|\le20c,\quad |w_2-w_1|\le20a,\quad |w_3-w_1|\le20b\qquad (w\in\mathcal J).\tag{15.20}\label{eq:15.20}
\]

Here $\mathcal{J}$ is formed from the actual poles of $z$. Since $0.7c\le | t_{i}| \le 1.3c$, the formula $| z_{i}- z_{j}| =
2| x_{i}- x_{j}| | t_{k}| | 1/t_{i}+1/t_{j}|$ places $z$ in this parallelepiped. In a tie use the largest
dimension over all allowed orderings, as in Section~\ref{subsec:14.1}. Conjugating
$z$ merely relabels the ideal and the coordinates simultaneously.

\fixedlabel{stmt:15.9}{15.9}\textbf{Proposition 15.9.} \emph{The count of totally real polynomials in} $N_{A_{4}}(H)$ \emph{with} $R_{4}\ge 10R_{3}$ \emph{for which}
\eqref{eq:15.20} \emph{spans dimension three is} $O(H(\log H)^{5})$ \emph{unconditionally. Consequently Conjecture \ref{conj:1}} \emph{is}
\emph{equivalent to this same upper bound for just the polynomials satisfying both of the following}
\emph{conditions.}

\emph{1. The quartic projection of Section~\ref{subsec:14.1} has dimension at most two.}

\emph{2. In the totally real case with $R_4\ge10R_3$, one has $D_K N>R_2^3$ and the cubic test
\textup{\eqref{eq:15.20}} also has dimension at most two.}

\emph{Proof.} Use the dyadic boxes of Theorem~\ref{stmt:15.7}, replacing $a,b,c$ in \eqref{eq:15.20} by the upper endpoints. If
the test holds then three independent points remain in this enlargement. After scaling it to a unit
cube they give bounded covering radius. The covolume of the scaled lattice is comparable with
$d_{K}N/(abc)$. The determinant test gives $d_{K}N\ll abc$, and the number of points is $O(abc/(d_{K}N))$.
Allowing $O(r)$ traces and the choices of primes above the denominator, this costs
\[
\ll V\,2^{-j}\frac{3^{\omega(n)}}{d_Kn}
\]
per $K,n,j$. The determinant condition places $(\theta ,\nu )$ in the fixed triangle of bound $4$ for large $H$,
since $abc\ll H$. The bounded-mass estimate in Theorem~\ref{stmt:15.7} and the geometric sum over $j$ give
$O(V\ell ^{2})$ per box. Summing over the $O(\ell ^{3})$ boxes per dyadic $V\ll H$ proves the assertion. For the
equivalence discard successively the polynomials counted by Theorem~\ref{stmt:14.1}, Theorem~\ref{stmt:15.7} and the
present upper bound. The reverse implication uses inclusion and the known lower bound.\hfill\ensuremath{\square}\par

In particular the case of one large real root requires control of simultaneous failures of two
spanning tests. The first takes place in the quartic ring of integers modulo the rational integers.
The second takes place in a fractional ideal of the cubic field, whose choice depends on the
generator.

\subsection{An explicit example of dimension one}\label{subsec:15.12}

The following example illustrates the pole, the group test and the dimension test without asymptotic
notation. Let $K=\mathbb{Q}(u)$ with $u^{3}+u^{2}- 2u- 1=0$. The cubic is irreducible by the rational root
test and has discriminant $49$. Translating by $2$ gives an Eisenstein polynomial at $7$, so $K$ is cyclic
with $d_{K}=7$. Set
\[
\pi =u+3,z=52(1000+\pi ^{- 2}),T=52052.
\]

Since $N_{K/\mathbb{Q}}\pi =13$, the prime $13$ splits and the three valuations of $z$ above it are $- 1,1,1$. Thus
$N=13$. The polynomial from \eqref{eq:15.7} is
\[
f(X)=X^{4}- 52052X^{3}+1416962X^{2}- 11811540X+27737189.
\]

One way to verify the substitution is to reduce $z$ to $(76u^{2}- 100u+676044)/13$ and use the
polynomial in the proof of Lemma~\ref{stmt:15.4}. Directly taking the norm gives
\[
m=\frac{| N_{K/\mathbb{Q}}z| }{13}=2^{6}\cdot 41\cdot 727\cdot 1609\cdot 3527.
\]

Each odd factor occurs exactly once. The parity argument of Lemma~\ref{stmt:15.6} proves that the group
is $A_{4}$. The four odd primes give inertia of order two and $7$ gives order three. Consequently
\[
Y\ge 7\cdot 41\cdot 727\cdot 1609\cdot 3527=1184071182007.
\]

Sign changes at the endpoints place the four roots in $(3,4),(11,12),(12,13),(52024,52025)$ respectively. In particular $D_{K}N=637<11^{3}$ and $R_{4}>10R_{3}$.

For the dimension test put $a=R_{2},b=R_{3},c=R_{4}$. If two projected vectors in the box of
radii $(2a,2b,2c)$ were independent, their unscaled cross product divided by $Y$ would give the
last three embeddings of a nonzero codifferent element. They are bounded in absolute value by
$8bc/Y,8ac/Y,8ab/Y$. The first embedding, by trace zero, is at most $24bc/Y$ in absolute value.
The norm lower bound $Y^{-2}$ would therefore imply
\[
Y\le 64\sqrt{3}abc\sqrt{bc}<64\sqrt{3}\cdot 12\cdot 13\cdot 53000\sqrt{13\cdot 53000}<8\cdot 10^{11}.
\]

This contradicts the ramification bound. The generator supplies one nonzero projected point, so
the dimension is exactly one.

\section{Combining the two lattice counts}\label{sec:16}

We enlarge the lower bound in two steps. First, we treat the overlap of the two parametrizations
in the quartic lattice, where the relevant divisibility test has codimension two. This allows us to
count in the cubic lattice without a square-divisor condition. Second, when the projected cubic
lattice has too large a covolume, we average over the cubic fields themselves.

\fixedlabel{stmt:16.1}{16.1}\textbf{Theorem 16.1.} \emph{Unconditionally,}
\[
\liminf _{H\to \infty}\frac{N_{A_{4}}(H)}{\kappa _{A_{4}}H(\log H)^{5}}\ge \frac{47}{80}+\frac{19711}{60480}+\frac{1}{2160}+\frac{29}{540}=\frac{58519}{60480}.
\]

Use $(e,A,B,C,\theta ,\nu )$ as defined in Section~\ref{subsec:15.1} for \eqref{eq:15.4}, so $e+A+B+C=1$. In all regions below impose
\[
0<e<A<B<C,\theta ,\nu >0,\nu <2C- A- B+\theta .\tag{16.1}\label{eq:16.1}
\]

Here are the two additional regions, with volume measured in $(e,A,B,\theta ,\nu )$.
\begin{align*}
\mathcal R_1:\quad &\theta<A+B,\quad\theta+\nu<A+B+C,\quad
  \bigl(\theta+\nu<C+\tfrac12\ \text{or}\ \nu<C\bigr),\tag{16.2}\label{eq:16.2}\\
\mathcal R_2:\quad &\theta>A+B,\quad\nu<A,\quad\theta<2B+2\nu.\tag{16.3}\label{eq:16.3}
\end{align*}

The last inequality of \eqref{eq:16.1} is automatic in $\mathcal{R}_{2}$. The two regions are disjoint. We will get the
first term of the theorem after removing both regions from the quartic count, the next two terms
from $\mathcal{R}_{1}$, and the last from $\mathcal{R}_{2}$. In this argument $\ell =\log H$ and $h=(\log\ell)^{-1/2}$ as before. A fixed
margin $\delta >0$ means that each strict inequality holds with slack at least $\delta$, using the differences of
the displayed sides. We let $H$ tend to infinity before decreasing the margin to zero.

\subsection{A lower bound after removing small denominators}\label{subsec:16.1}

To combine the two lattice counts it suffices to control the denominator on the quartic side. The
useful observation is that at an unramified prime, excess divisibility of $m$ requires two simultaneous
congruences in the quartic lattice. We use the sieve principle of Ekedahl [\bibnumber{44}] and the resultant
argument for relatively prime values in Poonen [\bibnumber{84}, Theorem 3.1]. We give the estimates here
since both the polynomials and the locations of the boxes vary.

\fixedlabel{stmt:16.2}{16.2}\textbf{Proposition 16.2.} \emph{From the count} $N_{\mathrm{base}}(H)$ \emph{of Theorem \ref{stmt:12.3}} \emph{remove every polynomial with}
\emph{distinct absolute root sizes} $1<r<a<b<c$ \emph{satisfying}
\[
H/\ell \le | f(0)| \le H,2^{j}\le \ell ,2C- A- B+\theta - \nu \ge h,\tag{16.4}\label{eq:16.4}
\]

\emph{using the notation of} \eqref{eq:15.4}\emph{. The remaining count is at least}
\[
\biggl(\frac{47}{80}- O(h)\biggr)\kappa _{A_{4}}H\ell ^{5}.
\]

\emph{Proof.} Repeat the field-by-field argument of Theorem~\ref{stmt:12.3} with the exponent $80$ in place of
$B$. The alternative with a last minimum greater than $\ell ^{80}$ already gives enough generators with
$| f(0)| <H/\ell$. In the other alternative discard all inner boxes with last minimum at least $\ell^{-80}$,
using Corollary~\ref{stmt:12.2} as before. The discarded volume per field is $O(H\ell ^{2}(\log \ell )^{3})$.

Fix a remaining box and a field $L$, and write $Y=\sqrt{D_{L}}$. Choose a basis $b_{1},...,b_{4}$ of $\mathcal{O}_{L}$ of
lengths $O(\ell ^{- 80})$ after applying the coordinate scaling of the box. Such a basis exists by taking a
shortest Euclidean vector, projecting orthogonally to its complement and proceeding by induction.
The shortest vector is primitive, the projected last minimum is at most the original one for the
Euclidean ball, and a lifted vector can be rounded along the shortest vector at a cost of at most
half its length. The Euclidean and cube norms are uniformly comparable here.

Write $\alpha=\sum_i w_i b_i$. Tile the real $w$-space by half-open integral cubes of side $M=\lceil \ell ^{50}\rceil$, keeping
only cubes wholly inside the box in embedding coordinates. In the scaled coordinates the diameter
of each tile is $O(\ell ^{- 30})$, whereas the side lengths of the box are $\asymp\ell^{-1}$. Thus the retained cubes
contain at least $(1- O(\ell ^{- 29}))\operatorname{vol} (\mathcal{B})/Y$ lattice points. The coefficients $w_{i}$ on them are bounded
by $H^{O(1)}$ by Cramer's rule, since the basis entries are $O(H)$ and their determinant has absolute
value $Y\ge 1$.

We use uniform probability on the integral points of any one retained cube. With the four
embeddings of $\alpha$ as roots, form $t_{i}$ as in \eqref{eq:15.1} and set
\[
P=t_{1}t_{2}t_{3},E=t_{1}^{2}t_{2}^{2}+t_{2}^{2}t_{3}^{2}+t_{3}^{2}t_{1}^{2}.
\]

These are integer polynomials in $w$ of degree $3$ and $4$, respectively, by invariance and integrality,
with coefficients bounded by $H^{O(1)}$. All our points generate $L$, so that $P\ne0$. By \eqref{eq:15.8} and
\eqref{eq:15.7}, $m=| P| /N$ is a positive integer with $\log m\ll \ell$.

For each prime $p$ let $s_{p}$ be the minimum $p$-adic valuation of the coefficients of $P$. Use the
valuation normalized by $v_{p}(p)=1$ on a fixed local splitting field. By multiplicativity of the
polynomial Gauss norm,
\[
s_p=\sum_{i=1}^3\min_k v_p(t_i(b_k))\le v_p(16Y).
\]

Indeed the matrix of $(T,t_{1},t_{2},t_{3})$ on this basis has determinant $\pm 16Y$ by \eqref{eq:15.1}. For $p>3$ with
order-two inertia exactly two sign coordinates are negated, so their coefficients have valuation at
least $1/2$ by reduction. Thus $s_{p}=1$ since $v_{p}(Y)=1$. For order-three inertia the unique letter
fixed by inertia is fixed by the decomposition group. The idempotent selecting that $\mathbb{Q}_{p}$ factor
in $\mathcal{O}_{L}\otimes \mathbb{Z}_{p}$ has $P=\pm 1$, giving $s_{p}=0$. Unramified primes $p>3$ also have $s_{p}=0$. By the
discriminant exponents used in Lemma~\ref{stmt:15.6}, including the absolute bounds at $2,3$,
\[
\sum_p s_p\log p=\log(Y/d_K)+O(1).\tag{16.5}\label{eq:16.5}
\]

At $p\nmid 6Y$ arrange the valuations of the three $t_{i}$ in decreasing order $u\ge v\ge w^{\prime}\ge 0$. They are
integers, and the pole formula for $z_{i}$ gives
\[
v_{p}(m)=u+v+w^{\prime}- \max (0,u- v- w^{\prime})\le 4v.
\]

In particular $v\ge 1$ is equivalent to $P=E=0\bmod p$. Over the residue field of the local splitting
field the three linear forms are independent since $p\nmid 16Y$. Thus the common zero set is a union of
three linear spaces of codimension two. Each contains at most $p^{2}$ points over $\mathbb{F}_{p}$, by solving for
two variables using a nonzero minor.
\emph{Primes above} $\ell ^{4}$. We show that $v_{p}(m)\le s_{p}$ simultaneously at these primes outside a set of
probability $O(\ell ^{- 3})$. Choose the last basis vector to be nonrational. Then
$P(b_4)=P(0,0,0,1)\ne0$ by primitivity of $L$ and the nonvanishing argument of Section~\ref{sec:15}
for the sign coordinates. For primes dividing $6YP(b_{4})$, excess requires the nonzero polynomial $p^{- s_{p}}P\bmod p$ to vanish.
There are $O(\ell )$ such primes. Each costs at most $3(1/p+1/M)$ by the polynomial zero bound for
independent coordinates whose residue probabilities are at most $1/p+1/M$. This bound follows by
induction on the number of variables, using the leading coefficient and the univariate root bound.

For the remaining primes use the resultant of $P,E$ with respect to $w_{4}$. It is a nonzero polynomial
in the other three variables. Indeed the independent linear forms $t_{i}$ are the only factors of $P$
over the splitting field, and none divides $E$. Its degree is bounded absolutely and its coefficients
are $H^{O(1)}$. The probability that this resultant vanishes as an integer is $O(1/M)$ by the same
polynomial zero bound. Otherwise its value has $O(\ell )$ prime factors, and every prime in question
with $v_{p}(m)>0$ divides that value. For each such prime, $P$ has nonzero leading coefficient $P(b_{4})$
in $w_{4}$ modulo $p$. Thus at most three residue classes of $w_{4}$ are possible. Conditioning on the other
coordinates proves the asserted cost.
\emph{Primes at most} $\ell ^{4}$. Choose $J_{p}$ minimal with $p^{J_{p}}\ge \ell ^{30}$, so that $p^{J_{p}}\le \ell ^{34}$. At any level $i\le J_{p}$
replacing the cube distribution modulo $p^{i}$ by uniform residues costs $O(p^{i}/M)$ in probability, by
counting in each of the four intervals. For $p\nmid 6Y$ the probability of $v\ge 1$ for uniform residues is
at most $3/p^{2}$ as above. For $i\ge 2$, the condition $v\ge i$ requires one of the linear forms to vanish
modulo $p^{i}$. Each has a unit coefficient, so the probability is at most $3/p^{i}$. Sum up to $J_{p}$ and bound
any further tail by $O(\ell )$ times the probability at $J_{p}$, using $|P|\ll H^{O(1)}$. We obtain
\[
\mathbb E\,v_p(m)\ll p^{-2}+\ell^{-8}\qquad(p\nmid 6Y).
\]

For $p| 6Y$ use $P_{0}=p^{- s_{p}}P$. For $p>3$ there is a direction in $\mathbb{Z}_{p}^{4}$ on which $P_{0}$ takes a unit
value, by the polynomial zero bound. For $p=2,3$ there is a primitive direction on which the
valuation is $O(1)$, since interpolation on $\{ 0,1,2,3\} ^{4}$ recovers every coefficient from values with
bounded denominators and $P_{0}$ has a unit coefficient. One can divide out any common power of $p$
in the direction by homogeneity. Complete this direction to a $\mathbb{Z}_{p}$-basis. Along it, for fixed other
coordinates, the leading coefficient of the resulting cubic has valuation $b=0$ for $p>3$ and $b=O(1)$
otherwise. Factoring it over $\overline{\mathbb Q}_p$, valuation at least $i>b$ requires distance at most $p^{-(i-b)/3}$ to one
of its three roots. Each such ball meets at most one class of rational integers modulo $p^{\lceil (i-b)/3\rceil}$.

The tail beyond $J_{p}$ costs $O(\ell p^{- \lceil (J_{p}- b)/3\rceil}+\ell p^{J_{p}}/M)=O(\ell ^{- 9})$ since $b=0$ for $p>3$. Summing as
before and using $v_{p}(m)\le v_{p}(P)$ gives
\[
\mathbb{E}\max (0,v_{p}(m)- s_{p})\ll p^{- 1}+\ell ^{- 8}(p| 6Y).
\]

The expectation of the total positive excess at small primes, weighted by $\log p$, is $O((\log \ell )^{2})$, using
even $\sum_{n\le\ell^4}(\log n)/n\ll(\log\ell)^2$.

By Markov's inequality, the large prime estimate and \eqref{eq:16.5}, all but an $O(h)$ fraction of each
cube satisfy
\[
\log m\le \log (Y/d_{K})+h\ell /4.
\]

Discard boxes where the ratio of the two largest absolute scales is less than $20$. Their total volume
per field is $O(H\ell ^{2})$ by the simplex strip argument in the proof of \eqref{eq:12.2} in Section~\ref{subsec:12.2}. In the remaining boxes $| P| \asymp c^{3}$
uniformly. Thus a point of \eqref{eq:16.4} would give
\[
\log _{H}m- \log _{H}(Y/d_{K})\ge 2C- A- B+\theta - \nu - O((\log \ell )/\ell )
\]
since $Y\le abc$ in our boxes, $s=\ell +O(\log \ell )$ and $2^{j}\le \ell$. This contradicts the preceding upper
bound for $m$ whenever \eqref{eq:16.4} holds. Finally sum over the retained boxes and fields exactly as in
the proof of Theorem~\ref{stmt:12.3}. The extra relative loss is $O(h)$, as required.\hfill\ensuremath{\square}\par

\subsection{A large last minimum in the cubic lattice}\label{subsec:16.2}

For the rest of the proof it suffices to work along heights satisfying
\[
N_{A_{4}}(H)\le H\ell ^{6},\tag{16.6}\label{eq:16.6}
\]
since at every other height the desired lower estimate is automatic. For a fixed margin in $\mathcal{R}_{1}$, use
the inner boxes $\mathcal{B}$ of Section~\ref{sec:15}, with the four signs fixed. Take $2^{j}\le \ell$ and $H/\ell \le rabc\le H$ up
to the endpoint conventions for inner boxes. For each choice of the field, denominator and pole
primes put $d=d_{K}$, $\mathcal J=N\mathfrak b^{-2}$. Use the coordinates in the order of Lemma~\ref{stmt:15.5} and set
\[
L(z)=\max \biggl(\frac{| z_{2}- z_{1}| }{a},\frac{| z_{3}- z_{1}| }{b},\frac{| z_{1}| }{c}\biggr),D=\frac{abc}{dN}.
\]

Write $\lambda$ for the last minimum of $\mathcal{J}$ in this norm. Here and below a datum consists of a box and the
discrete choices just specified, including the ordering. For some $\gamma >0$ depending on the margin,
the inequalities of $\mathcal{R}_{1}$ give
\[
D\ge H^\gamma,\quad ab/d\ge H^\gamma,\quad
\text{either }\ c\sqrt{rabc}/(dN)\ge H^\gamma\ \text{or }\ c/N\ge H^\gamma.\tag{16.7}\label{eq:16.7}
\]

\fixedlabel{stmt:16.3}{16.3}\textbf{Lemma 16.3.} \emph{For any sufficiently small fixed} $\tau >0$\emph{, the sum of} $rD$ \emph{over data with} $\lambda >H^{\tau}$ \emph{is}
$o(H\ell ^{5})$ \emph{along} \eqref{eq:16.6}.

\emph{Proof.} We allow extra denominators in this proof only. Take a sufficiently large absolute integer $F$
divisible by $16$ and put $(r^{\prime},a^{\prime},b^{\prime},c^{\prime})=(r,a,b,c)/F$. In the centered body $L(z)\le 1/F$ there are $\gg_F\lambda D$ points of $16\mathcal{J}$. Indeed the product of the three minima of $\mathcal{J}$ is comparable to $1/D$. Use integer
combinations of sixteen times the vectors realizing the first two minima with coefficients bounded by $1/(64F)$ times
the respective reciprocal minima, as in the proof of Theorem~\ref{stmt:12.3}. The same lower bound, with
a changed constant, holds if we further shrink the body by any fixed factor. Rational points
in $16\mathcal{J}$ belong to $16N\mathbb{Z}$ by the two positive valuations at every pole prime. Their number is
$O(1+c/N)=o(D)$ by \eqref{eq:16.7}.

For nonrational $z\in 16\mathcal{J}$ the inverse formulas \eqref{eq:15.7} with $T\in 4\mathbb{Z}$ give a monic integral
polynomial. In fact all pair products are in $16^{2}\mathcal{O}_{K}$, so the square roots divided by four are integral.
The $z_{i}$ are distinct and nonzero, whence the $t_{i}^{2}$ are distinct, and the group is $A_{4}$ or $C_{3}$ by the
inverse construction. We show that at least $\gg_F r\lambda D$ pairs yield height at most $H$.
\emph{A point far along the diagonal.} Suppose some point of the centered body in $16\mathcal{J}$ has $| z_{1}| >10b^{\prime}$.
Change its sign to make $z_{1}>0$. Add to it all points in half the body with nonnegative first
coordinate, at least half of the count there by symmetry. The sums have $z_{i}\asymp z_{1}$ positive, $z_{1}\ll c^{\prime}$,
and differences from $z_{1}$ bounded by $2a^{\prime},2b^{\prime}$. Discard the rational sums. Take the positive square
roots in \eqref{eq:15.7}. By differences of squares $| t_{1}- t_{2}| \ll a^{\prime}$ and $| t_{1}- t_{3}| \ll b^{\prime}$. For $\gg r^{\prime}$ choices of $T$,
$| x_{1}| \le r^{\prime}$, and then $| x_{2}| \ll a^{\prime}$, $| x_{3}| \ll b^{\prime}$, $| x_{0}| \ll c^{\prime}$. The height is $O(r^{\prime}a^{\prime}b^{\prime}c^{\prime})\le H$ by choice of $F$.
\emph{All points near the origin.} Otherwise $| z_{1}| \le 10b^{\prime}$ for all points. This excludes the alternative
$c/N\ge H^{\gamma}$, since positive multiples of $16N$ would reach $c^{\prime}/2$ or more on the diagonal. Put
\[
u=\min \{ a^{\prime},\sqrt{r^{\prime}a^{\prime}c^{\prime}/b^{\prime}}\} .
\]

In half the body subdivide the interval of $z_{2}- z_{1}$ into $O(a^{\prime}/u)$ pieces of length at most $u$. Subtract
one point of a most populated piece from all points of that piece. This gives $\gg_F\lambda Du/a'$ distinct
points in the original body with $| z_{2}- z_{1}| \le u$. The count tends to infinity since
\[
Du/a^{\prime}=\min \{ D,c\sqrt{rabc}/(dN)\} \ge H^{\gamma}.
\]

Only the origin can be rational. Indeed, if $16N\le c^{\prime}$, the largest multiple of $16N$ at most $c^{\prime}$ is at
least $c^{\prime}/2>10b^{\prime}$, giving a diagonal point contrary to the case assumption.

If $| z_{1}| \le 2u$, all three $t_{i}$ have modulus $O(\sqrt{ub^{\prime}})$. Use $| T| \le u$. If $U=| z_{1}| >2u$, then $z_{1},z_{2}$ have
the same sign. Choose $t_{3}$ real of that sign, and choose $t_{1},t_{2}$ both real or both purely imaginary
with the same phase and with $t_{1}t_{2}=z_{3}t_{3}$. This is possible since $t_{1}^{2}=z_{2}z_{3}$, $t_{2}^{2}=z_{1}z_{3}$. Then
\[
| t_{1}- t_{2}| \ll u\sqrt{b^{\prime}/U},| t_{1}| +| t_{2}| +| t_{3}| \ll \sqrt{b^{\prime}U}.
\]

Take $| T- t_{3}| \le u$. Two roots have modulus $O(u\sqrt{b^{\prime}/U})$ and the other two have modulus $O(\sqrt{b^{\prime}U})$.
In both cases $u\gg r^{\prime}\to \infty$ and there are $\gg u$ traces of the required parity and divisibility.
The product of the four root sizes truncated below at one is $O(u^{2}(b^{\prime})^{2})$. Thus the height is
$O(r^{\prime}a^{\prime}b^{\prime}c^{\prime})\le H$. The total number of pairs is sufficient since $u^{2}/a^{\prime}=\min (a^{\prime},r^{\prime}c^{\prime}/b^{\prime})\ge r^{\prime}$.
\emph{Multiplicity.} Every output determines $T$ and the unordered triple of $z_{i}$, since these are $t_{1}t_{2}t_{3}/t_{i}^{2}$
independently of the labeling. It determines the field and gives at most three elements $z$ in its
chosen representative. For any possible pole data, $(z)\mathcal J^{-1}$ is integral, so $N$ divides the nonzero
integer $| N_{K/\mathbb{Q}}z| \ll H^{3}$. The total number of choices of $N$ and $\mathfrak{b}$ is bounded by the sum of
$3^{\omega(N)}$ over these divisors, hence by $H^{o(1)}$. The number of boxes and orderings is polynomial in $\ell$.
Consequently
\[
H^\tau\sum_{\lambda>H^\tau}rD\ll_F H^{o(1)}
\bigl(N_{A_4}(H)+N_{C_3}(H)\bigr).
\]

Now use \eqref{eq:16.6} and Theorem~\ref{thm:7}.\hfill\ensuremath{\square}\par

\subsection{The count from the first additional region}\label{subsec:16.3}

For $i=1,2$ let $L_{i}(H)$ count the polynomials in the window \eqref{eq:15.4} with $\mathcal{P}[h]$ replaced by $\mathcal{R}_{i}[h]$.

\fixedlabel{stmt:16.4}{16.4}\textbf{Proposition 16.4.} \emph{Along} \eqref{eq:16.6},
\[
\liminf _{H\to \infty}\frac{L_{1}(H)}{\kappa _{A_{4}}H\ell ^{5}}\ge 192\operatorname{vol} _{5}(\mathcal{R}_{1}).
\]

\emph{Proof.} Use a fixed margin $\delta >0$ and $0<\tau \ll \delta$. For data with $\lambda<H^{-\tau}$ the expected main term
of \eqref{eq:15.13} is valid with additive error $o_{\tau}(\operatorname{vol} (\mathcal{B})/(dN))$, uniformly. Here are details since the norm
used for rounding is important.

Use a basis of $\mathcal{J}$ with $L$-lengths $O(H^{- \tau})$ by the basis argument in Proposition~\ref{stmt:16.2}. In its
integral coordinates tile by cubes of side $M=\lfloor H^{\tau /3}\rfloor$. For a point of a cube meeting the box,
changes in $z_{1}$, $z_{2}- z_{1}$, $z_{3}- z_{1}$ are respectively $O(H^{- 2\tau /3})$ times $c,a,b$. On this whole neighborhood
the three $z_{i}$ have the same sign and modulus comparable with $c$. Moreover
\[
x_{2}- x_{1}=\frac{t_{2}- t_{1}}{2}=\frac{z_{3}(z_{1}- z_{2})}{2(t_{2}+t_{1})}.
\]

The factor multiplying $z_{1}- z_{2}$ is smooth, homogeneous of degree zero, with derivatives $O(1/c)$ there.
The analogous identity for $x_{3}- x_{1}$ uses $z_{1}- z_{3}$. Thus the changes in these differences and in $x_{0}- x_{1}$
are $O(H^{- 2\tau /3})$ times $a,b,c$ respectively. Take products of the $z$-tiles with intervals of length $M/4$
in the $x_{1}$ coordinate. For each lattice $z$ each interval contains $M$ consecutive integer traces, using
half-open intervals. The loss at the boundary is relatively $o(1)$ since $M/r=o(1/\ell )$. The Jacobian
$64$ of Section~\ref{sec:15} and $dT=4dx_{1}$ at fixed $z$ give the unfiltered count $(64+o(1))\operatorname{vol} (\mathcal{B})/(dN)$.

In each tile impose the tests at two and at odd $p\mid n$ up to $L_0=\ell/(\log\ell)^2$. The modulus $Q=2^8\prod_{2<p\le L_0,\ p\mid n}p$ is $H^{o(1)}$ by the factorial bound. Reducing the three coordinates, then the $M$ consecutive traces, gives the product density with error $O(Q/M)$ uniformly in the trace offset. For larger $p\mid n$, loss of exactness imposes one nontrivial linear congruence and costs $O(1/p+1/M)$. By Chebyshev and partial summation $\sum_{L_0<p\le\ell}1/p\ll(\log\log\ell)/\log\ell$ and $\#\{p\mid n:p>\ell\}\ll\ell/\log\ell$. The latter primes have reciprocal sum $O(1/\log\ell)$, and $\omega(n)/M\ll\ell/M$. Thus the density is $\delta_2\phi(n)/n+o(1)$ uniformly.

The sum of the errors is $o_{\tau}(H\ell ^{5})$ by the bounded mass of the weights $3^{\omega (n)}/(dn\ell ^{2})$ proved in
Theorem~\ref{stmt:15.7}, and the geometric sum in $j$. We may restore the expected terms for $\lambda >H^{\tau}$ with
negligible cost by Lemma~\ref{stmt:16.3}. For $H^{- \tau}\le \lambda \le H^{\tau}$ the sum of expected terms is $O((\tau +o(1))H\ell ^{5})$.
Indeed for fixed arithmetic data and $s=\log (rabc)$ vary the four logarithms by $(- 3t,t,t,t)$. The
norm defining $\lambda$ changes by exactly $e^{-t}$, so the allowed length is at most $2\tau \ell$. Replacing box
endpoints by continuous variables widens this by $O(1/\ell )$ by norm comparison. Integrate over
the other two free logarithms, each of length $O(\ell )$, and then over $s$ with density $e^{s}$. This costs
$O((\tau +o(1))H\ell ^{3})$ in real volume, uniformly before multiplying by the arithmetic mass.

We have proved the lower estimate with the full expected integral, up to these errors. Each
polynomial determines its exact denominator and has at most three representatives $z$ in the
chosen cubic field, even if only some of the corresponding tiles were retained. The integral is
evaluated as in \eqref{eq:15.19}, including division by three and removal of the $O(H\ell ^{4})$
reducible polynomials. The condition of a fixed margin ensures inclusion in $L_{1}(H)$ for large $H$.
Let $\tau$ tend to zero and then $\delta$ tend to zero.\hfill\ensuremath{\square}\par

\subsection{A second averaging order in the cubic resolvent}\label{subsec:16.4}

Keep $T,z,N=2^{j}n$ from \eqref{eq:15.1} and \eqref{eq:15.8}, and write $N=2^{j}3^{k}n^{\prime}$ with $(n^{\prime},6)=1$. The integral
cubic element to be parametrized is $\xi =Nz$. Write its polynomial as $X^{3}- tX^{2}+s_{2}X- s_{3}$. We
use $t$ for its trace and $T$ for the quartic trace.

\emph{The field and the multiplicity.} Use $\mathcal{E}=\mathbb{Z}[\omega ]$ and the parametrization of Section~\ref{sec:3}, absorbing the
unit into $\lambda$. Thus
\[
\begin{gathered}
v,\lambda\in\mathcal E,\qquad v\ne0,\qquad
D_0=|\lambda|^2>1\ \text{squarefree},\qquad 3\nmid D_0,\\
W=D_0\lambda v^3,\quad I=D_0|v|^2,\quad
J_0=W+\overline W,\quad m_0=(W-\overline W)/(3\sqrt{-3}),\\
s_2=(t^2-I)/3,\qquad s_3=(t^3-3tI+J_0)/27.
\end{gathered}\tag{16.8}\label{eq:16.8}
\]

Here $I,J_{0},m_{0}$ refer only to this cubic. Choose $u^{3}=D_{0}\lambda$ with $\bar u=D_0/u$. The conjugates are
\[
\xi_i=(t+\omega^i uv+\omega^{-i}\bar u\bar v)/3,\qquad i=0,1,2.
\]

A different cube root permutes them. The cubic has discriminant $m_{0}^{2}$. At each $p| D_{0}$ the valuations
of $D_{0}\lambda$ at the two Eisenstein primes are $1$ and $2$ in some order. Thus this element is not a cube
and the cubic is irreducible. Indeed a rational root and square discriminant would force all three
roots to be rational, and Fourier inversion would give $uv\in \mathbb{Q}(\omega )$. The roots are distinct since $W$
cannot be real by the same valuations modulo three. The case $D_{0}=1$ omitted in \eqref{eq:16.8} gives only
a bounded set of fields, since then $\lambda$ is one of the six units and the displayed expressions
for the roots lie in the fixed extension obtained by adjoining cube roots of these units to
$\mathbb Q(\omega)$. For $D_0>1$ the field $K$ of one root is cyclic cubic and
\[
K(\omega )=\mathbb{Q}(\omega ,u),d_{K}\asymp D_{0}.\tag{16.9}\label{eq:16.9}
\]

Indeed outside $3$ the Kummer extension ramifies precisely at the primes over $D_{0}$ by the valuation
test and unramifiedness of adjoining cube roots of units. These primes have discriminant exponent
two in $K$. At $3$ the different exponent is absolutely bounded. In particular the field is independent
of $v,t$, since it is the unique cubic subfield of $K(\omega )$.

Each unordered cubic represented in \eqref{eq:16.8} occurs twelve times. There are two signs of $m_{0}$. For
each $W$ the ideal of $\lambda$ is fixed by its split prime exponents modulo three. Of the six associates of $\lambda$,
two allow the remaining unit to be a cube, and for each of these there are three choices of $v$. An
unordered cubic together with $N,T$ recovers a single quartic by \eqref{eq:15.7}, and that quartic recovers
the cubic once the denominator is exact. Thus the divisor for this parametrization is twelve, with
no further division by three.
\emph{The pole test.} At a rational prime $p$ let $l=v_{p}(N)$. Require $\xi$ integral, equivalently $t,s_{2},s_{3}\in \mathbb{Z}_{p}$.
For $l>0$ the exact pole and the integral pair products of $z$ are equivalent to
\[
p\nmid t,\qquad p^{2l}\mid s_2,\qquad p^{4l}\mid s_3.\tag{16.10}\label{eq:16.10}
\]

Indeed the three valuations of $\xi$ must be $0,\ge 2l,\ge 2l$ in some order. Conversely \eqref{eq:16.10} gives a
simple unit root modulo $p$ and hence a unit root over $\mathbb{Q}_{p}$. The other two have product divisible
by $p^{4l}$ and sum divisible by $p^{2l}$ by comparison of coefficients. Dividing those two roots by $p^{2l}$
therefore gives integral elements. This shows also that a pole requires splitting in $K$.

For $p>3$ dividing $n^{\prime}$ this test is equivalent to
\[
p\nmid D_0|v|^2,\quad
\lambda v^3\equiv \overline{\lambda v^3}\pmod{p^{2l}\mathcal E},\quad
t\equiv J_0/(2I)\pmod{p^{2l}}.\tag{16.11}\label{eq:16.11}
\]

In one direction two of the roots agree modulo $p^{2l}$, so $p^{2l}| m_{0}$, and the other conditions follow
from \eqref{eq:16.8}. Conversely $J_{0}^{2}+27m_{0}^{2}=4I^{3}$ gives $t^{2}\equiv I\bmod p^{2l}$ and $J_{0}^{2}\equiv 4I^{3}\bmod p^{4l}$. Now
\[
(t^{3}- 3tI)^{2}- 4I^{3}=(t^{2}- I)^{2}(t^{2}- 4I).
\]

Of the two factors $t^{3}- 3tI\pm J_{0}$, the one with minus sign is a unit, proving \eqref{eq:16.10}. Consequently
the test away from $6$, besides squarefreeness, requires $v,\lambda$ to be units modulo $n^{\prime}$, a single condition
\[
\lambda v^3\in(\mathbb Z/(n')^2\mathbb Z)^\times\quad\text{in }
(\mathcal E/(n')^2\mathcal E)^\times
\]
and one class of $t$ modulo $(n^{\prime})^{2}$.
\emph{The two remaining primes.} At $3$ require \eqref{eq:3.1} for integrality, with $J_{0}$ in place of $J$, and \eqref{eq:16.10} if
$k>0$. At $2$ impose \eqref{eq:16.10} if $j>0$, and in every case impose quartic integrality from Lemma~\ref{stmt:15.4}.
The substitutions in that lemma are
\[
S=s_{2}/N^{2},P=ts_{3}/N^{4},z_{1}z_{2}z_{3}=s_{3}/N^{3}.
\]

In particular the conditions at $2,3$ are finite residue tests on $(\lambda ,v,t,T)$ at fixed $j,k$. For instance
at either prime one can use the modulus $p^{8+4l}$ by clearing denominators. The unit part of $N$ is
immaterial once $T$ runs over all classes: multiplying $T,z$ by the same local unit scales each quartic
coefficient homogeneously. Thus for fixed $j,k$ one may use a fixed finite list of classes independent
of $n^{\prime}$, after the permutation of the $T$ classes at $2$ given by multiplication by $N/2^{j}$.

\subsection{Angles with a congruence condition}\label{subsec:16.5}

We need an extension of Lemma~\ref{stmt:3.1} in which a growing congruence modulus occurs. For $(m,6)=1$
put
\[
G_m=(\mathcal E/m\mathcal E)^\times/(\mathbb Z/m\mathbb Z)^\times,\qquad
|G_m|=m\prod_{p\mid m}(1-\chi_3(p)/p),
\]
where $\chi _{3}$ is the nonprincipal character modulo three. Extend characters by zero off the units. In
this subsection $M,m,K$ are at most fixed powers of $H$, $K\ge 1$, $M\gg 1$. All functions of a radial
variable used as smooth weights have compact support in $(0,\infty )$.

\fixedlabel{stmt:16.5}{16.5}\textbf{Lemma 16.5.} \emph{Let} $w$ \emph{be smooth, let} $b_{0}$ \emph{be a fixed positive integer supported at two and three and}
\emph{restrict} $x$ \emph{to one class modulo} $b_{0}\mathcal{E}$\emph{. Put}
\[
S_\chi(j;M)=\sum_{0\ne x\in \mathcal E} w(|x|/M)\chi(x)e^{ij\arg x}
\]

\emph{with this restriction understood. For} $K\le | j| <2K$ \emph{one has}
\[
\sum_{\chi\in\widehat G_m}\sum_{K\le|j|<2K}|S_\chi(j;M)|^2
\ll_{\varepsilon,w,b_0} H^\varepsilon KmM^2.
\]

\emph{The same estimate holds for} $j=0$ \emph{alone with} $K=1$ \emph{if the principal character is omitted. Both}
\emph{statements allow the extra condition that} $| x| ^{2}$ \emph{be squarefree away from} $2,3$.

\emph{Proof.} We first work without the squarefree test. For characters modulo $q| m$ and a radius $R\gg 1$,
arbitrary coefficients of modulus at most one, common to the characters and supported on $| x| \asymp R$,
give the bound
\[
\ll H^{\varepsilon}(Kq+R^{2})R^{2}\tag{16.12}\label{eq:16.12}
\]
for the sum of squares. One can take any partial interval of frequencies in the block. Indeed
orthogonality groups the unit vectors by their class in $G_{q}$, with a factor $| G_{q}|$. Within a class,
the determinant of two vectors in an integral basis is divisible by $q$ since they are proportional
modulo $q$. Thus distinct nonopposite directions have circular spacing $\gg q/R^{2}$ when they occur,
with opposite directions separated by $\pi$. The squared multiplicities of rays sum to $O(R^{2}\log (2R))$
over all classes, by the primitive-vector count of Lemma~\ref{stmt:3.1}. Summing the geometric series in $j$
and bounding absolute row sums proves \eqref{eq:16.12}. The proof also works for the single zero frequency
and on a rotated and dilated copy of the Eisenstein lattice with the classes taken in the original
coordinates.

Every character is induced by a primitive character of conductor $q\mathcal{E}$ for some $q| m$. Indeed at
a split prime the characters of the two components are mutually inverse by triviality on rational
units, so their conductor exponents coincide. The inert case has just one prime ideal. The inducing
character belongs to $\widehat G_q$. We may sum the estimates for distinct conductors, since the divisor
count is $H^{o(1)}$. For fixed $q$ remove the remaining unit restrictions at primes of $m$ absent from $q$
by inclusion and exclusion on prime ideals. Each substitution $x=gx^{\prime}$ for an ideal generator $g$
changes the radius to $M/| g|$, the fixed class to another fixed class, and introduces only a factor of
modulus one. The number of substitutions is $H^{o(1)}$. It suffices by the triangle inequality to treat
primitive characters with modulus $q$ at the resulting radius, again denoted by $M$.

For $M^{2}\le Kq$ use \eqref{eq:16.12}. Otherwise use Poisson summation on the classes modulo $b_{0}q\mathcal{E}$. We
detail the character dependence. Index the dual of $\mathcal{E}$ by $y\in \mathcal{E}$ via the perfect integral pairing
$\operatorname{Tr}_{\mathbb Q(\omega)/\mathbb Q}(xy/\sqrt{-3})$. The frequency vector corresponding to $y$ is a fixed similarity of $y$, possibly
reversing orientation. For $q>1$ the finite Fourier transform at $y$ of a primitive character modulo
$q\mathcal{E}$ is a constant of modulus $q$ times $\overline\chi(y)$. On units this follows by substitution. At a nonunit
it vanishes by a unit in the kernel of reduction to a proper divisor of the modulus on which the
character is nontrivial. The magnitude follows by finite Parseval since the ring has $q^{2}$ elements.
The Chinese remainder theorem adds a phase from the class modulo $b_{0}$, independent of $\chi$, and
a unit scalar depending only on the character and the moduli. Thus the transformed sum has
prefactor of magnitude $\ll_{b_0}M^2/q$, with dual character $\overline\chi(y)$, and radial integrals as in Lemma~\ref{stmt:3.1}
with frequency scale $M/(b_{0}q)$. For $q=1$ use the same formula without a character. The zero
vector contributes nothing in all cases under consideration.

For nonzero $j$ put $R=Kq/M$. The stationary range is $| y| \asymp _{b_{0},w}R$. As in Lemma~\ref{stmt:3.1}, after
removing the angular exponential in $y$ the stationary term has factor $O(M^{2}/(Kq))$ times a smooth
function of $| y| /R$ and $j/K$ with bounded first derivative in the latter argument. Apply \eqref{eq:16.12} by
partial intervals as in that lemma. Since $R^{2}<Kq$, the resulting second moment is
\[
\ll H^{\varepsilon}(M^{2}/(Kq))^{2}KqR^{2}=H^{\varepsilon}KqM^{2}.
\]

To justify this bound without summing stationary remainders by absolute values, observe that the
full angular integral after removing its phase is a radial function independent of $y$'s direction. On
the stationary range, after also removing the scalar phase $e^{\mp ij\pi/2}$, it and its derivative in $j/K$ are
$O_{w}(1/K)$, on each of the two signs of $j$. Indeed rotate the frequency onto the first axis, localize
the angle near the fixed stationary direction, and differentiate the stationary phase expansion
with respect to the parameter $j/K$. The critical phase is precisely the scalar removed, and the
Hessian is uniformly nonsingular. Equivalently, after differentiation the extra factor is $iK$ times
the angular displacement, which vanishes at the stationary point. The first stationary coefficient
therefore vanishes and the next error is $O(K\cdot K^{- 2})$. Off that angular neighborhood integrate by
parts with smooth angular charts. Thus the partial-interval argument bounds the \emph{whole} stationary
integral. For dyadic annuli $| y| \asymp R^{\prime}$ outside a fixed enlargement of this range the corresponding
bounds are $O_{w,L}((K+MR'/q)^{-L})$ for every $L$, by integration by parts, also after one parameter
derivative. To interpolate in the frequency use fixed smooth angular charts with a branch of the
angle on each, agreeing with the integral at integer frequencies. For $j=0$ use ordinary Fourier
decay $(1+MR'/q)^{-L}$ on all annuli. Apply \eqref{eq:16.12} on each annulus. After taking square roots the
bound divided by $H^{\varepsilon}\sqrt{Kq}M$ is at most a constant times
\[
\frac{MR^{\prime}}{q}\biggl(1+\frac{R^{\prime}}{\sqrt{Kq}}\biggr)(K+MR^{\prime}/q)^{- L}.
\]

Put $X=MR'/q$. Since $M^2>Kq$ and $K\ge1$, we have $R'/\sqrt{Kq}\le X$.
The bound is therefore $O(X(1+X)^{1-L})$, summable over dyadic $R'\ge1$ for $L>2$.
This also covers the case of an empty stationary range.

Finally insert the squarefree condition exactly as in Lemma~\ref{stmt:3.1}. Only divisors prime to $6m$ are
needed. For squarefree $d$ the substitutions have $| g| \ge d$ and number at most $5^{\omega(d)}$. Applying the
estimate in square root form costs at most $\sum_{d\ll M}5^{\omega(d)}/d=H^{o(1)}$. Decreasing the initial $\varepsilon$ proves
the lemma.\hfill\ensuremath{\square}\par

\fixedlabel{stmt:16.6}{16.6}\textbf{Corollary 16.6.} \emph{Let} $m=(n^{\prime})^{2}$ \emph{and impose fixed residue classes at} $2,3$ \emph{on} $v,\lambda$ \emph{as well as the}
\emph{unit and direction conditions of} \eqref{eq:16.11}\emph{. Require} $| \lambda | ^{2}$ \emph{squarefree away from} $2,3$\emph{. Use annuli of}
\emph{fixed relative widths at radii} $V,L$ \emph{respectively, and require} $3\arg v+\arg\lambda \bmod 2\pi$ \emph{to belong to any}
\emph{interval of length} $\Delta \le 2\pi$\emph{. For any fixed} $\gamma >0$\emph{, assume}
\[
V,L/\sqrt{m},VL\Delta /m\ge H^{\gamma}\tag{16.13}\label{eq:16.13}
\]

\emph{and polynomial upper bounds for} $V,L,m$\emph{. The count is asymptotic to the real volume with the two}
\emph{Eisenstein lattice densities, times the product of the local proportions of the stated conditions. This}
\emph{holds uniformly for fixed moduli at} $2,3$\emph{, interval widths in the radial variables fixed, and arbitrary}
\emph{angular centers.}

\emph{Proof.} As in Corollary~\ref{stmt:3.2}, smooth all three intervals from above and below. The indicator of the
direction and unit conditions is
\[
|G_m|^{-1}\sum_{\chi\in\widehat G_m}\chi^3(v)\chi(\lambda).
\]

Here even a principal cube character vanishes on nonunits. By the Chinese remainder theorem,
$G_m=\prod_{p^a\parallel m}G_{p^a}$. The kernel of $G_{p^a}\to G_p$ is a $p$-group and $G_p$
is cyclic. Since $p>3$, each local character of order dividing three factors through $G_p$.
Thus the fibers of $\chi\mapsto\chi^3$ have size at most $3^{\omega(m)}=H^{o(1)}$.
Cauchy--Schwarz and Lemma~\ref{stmt:16.5}, using frequencies $3j,j$, now give for all
nonzero modes together
\[
\ll_\varepsilon H^\varepsilon\sum_{K\ \mathrm{dyadic}}\Delta(1+K\Delta)^{-3}KVL
\ll_\varepsilon H^\varepsilon VL.
\]

Frequencies beyond a sufficiently large fixed power of $H$ are negligible by smooth decay. The
zero mode for $\chi^3\ne1$ costs $O_{\varepsilon}(H^{\varepsilon}\Delta VL)$ by the same proof. For the nonprincipal characters with
$\chi ^{3}=1$ it costs $O_{\varepsilon}(H^{\varepsilon}\Delta V^{2}L/\sqrt{m})$ by the trivial bound for $v$ and the zero frequency estimate for $\lambda$.

In the principal zero mode the independent radial sums each have the expected density. More
explicitly the unit proportion at $p| m$ is $\rho _{p}=(1- 1/p)(1- \chi _{3}(p)/p)$ for each variable. For $\lambda$
there is also the product of $d_{p}$ of Section~\ref{sec:3} over $p\nmid 6m$. At radius $R$ the error in either sum
is $O_{\varepsilon}(H^{\varepsilon}R)$. Indeed insert the ideal divisibilities for the excluded primes and square factors as
in Lemma~\ref{stmt:16.5}. For a resulting dilation $g$ with $| g| \ll R$ the error from a fixed lattice coset is
$O(R/| g| )$, and when $| g| \gg R$ the formal area term alone is $O(R^{2}/| g| ^{2})$. For the squarefree sieve
with $d\gg R$ sum $O(R^{2}5^{\omega (d)}/d^{2})$ directly. The unit sieve costs only $H^{o(1)}$ terms. This proves the
claimed error. Orthogonality supplies the remaining local proportions $1/| G_{m}|$. The main term
has size $\Delta V^2L^2m^{-1}H^{o(1)}$ with the factors of size $H^{o(1)}$ bounded below by $H^{-o(1)}$. All errors are
negligible by \eqref{eq:16.13}. Let the smoothing errors tend to zero.\hfill\ensuremath{\square}\par

\subsection{Evaluation of the local densities}\label{subsec:16.6}

Use probability Haar measure in $(\mathcal{E}\otimes \mathbb{Z}_{p})^{2}\times \mathbb{Z}_{p}^{2}$ for $(\lambda ,v,t,T)$. Let $\delta _{p}(l)$ denote the measure of
the conditions above at $l=v_{p}(N)$, including squarefreeness of $D_{0}$ at $p$ and $3\nmid D_0$ at $3$.
In particular $\delta_2(j)$ here includes the average over $\lambda$, whereas $\delta_2$ in
\eqref{eq:15.13} is a fraction of classes for fixed local data. For $p>3$
we have $\delta _{p}(0)=d_{p}$ from Section~\ref{sec:3}, and by \eqref{eq:16.11}
\[
\delta _{p}(l)=\rho _{p}(1- p^{- 1})p^{- 4l}(l>0),\rho _{p}=(1- p^{- 1})(1- \chi _{3}(p)/p),\tag{16.14}\label{eq:16.14}
\]
where $\chi _{3}$ is the nonprincipal character modulo three. Indeed $\rho _{p}$ is the fraction of units for $v$,
multiplication by $v^{3}$ preserves uniform measure, and $\lambda v^{3}$ must be a rational unit modulo $p^{2l}$.
The latter condition has probability $\varphi(p^{2l})/p^{4l}=(1-p^{-1})p^{-2l}$, and the
single trace class contributes another $p^{-2l}$. The remaining factors satisfy
\[
\sum_{j\ge0}2^{3j}\delta_2(j)=\frac{45}{2048},\qquad
\sum_{k\ge0}3^{3k}\delta_3(k)=\frac{28}{243}.\tag{16.15}\label{eq:16.15}
\]

To verify the first identity, $\lambda$ is a unit modulo $2$, and $K$ splits there exactly when $\lambda \equiv 1\bmod 2$.
Indeed the cube test for $D_{0}\lambda$ in the unramified quadratic extension reduces to that in $\mathbb{F}_{4}^{\times}$, where
only $1$ is a cube. The two split and inert cases have measures $1/4$ and $1/2$ in $\lambda$, respectively. For
fixed such $\lambda$, $(t,v)\mapsto \xi$ takes uniform integral measure to uniform integral measure on the local
cubic algebra. The map has integral entries and unit determinant after passing to an unramified
splitting field, since the Fourier matrix is invertible and both $u$ and $\omega-\bar\omega$ are units. Rescaling $\xi$ to
$z$ multiplies the measure of an image set by $2^{3j}$. The first identity now follows from Lemma~\ref{stmt:15.4},
since $(1/4)(23/512)+(1/2)(11/512)=45/2048$.

At $3$ the unit classes of $\lambda$ congruent to $\pm 1$ modulo $3\mathcal{E}$ have measure $2/9$, and the other unit
classes have measure $4/9$. For $k=0$ their respective fractions of admissible $(v,t)$ are $1/3$ and $1/27$
by the computation following \eqref{eq:3.2}. For $k>0$ we need the split case, which occurs just when $\lambda$ is
a rational unit modulo $9\mathcal{E}$, a set of measure $2/27$. To see this, a unit of $\mathbb{Z}_{3}[\omega ]$ is a cube exactly
when it is $\pm 1$ modulo $9$. Indeed the six roots of unity represent the unit classes modulo $3$, and
cubing maps $1+3\mathbb{Z}_{3}[\omega ]$ onto $1+9\mathbb{Z}_{3}[\omega ]$ by Hensel's lemma applied to $((1+3x)^{3}- 1)/9$. For
$D_0\lambda=\lambda^2\bar\lambda$ to be such a cube first requires $\lambda \equiv \pm 1\bmod 3$. Writing $\lambda =\pm (1+3w)$ then requires
$2w+\bar w\equiv0\bmod 3$, precisely the rationality condition. Splitting over the quadratic local extension
detects splitting of a cyclic cubic algebra since the degrees are coprime.

In this split case Fourier inversion takes every integral triple $(\xi _{i})$ to integral $(t,v)$ since $u$ is a
unit. Thus conditional on integrality the triple is uniformly distributed. Exact pole order $k>0$
has conditional measure $3(1-1/3)3^{-4k}=2\cdot3^{-4k}$ by the valuation description. This gives the
second identity in \eqref{eq:16.15}, since
\[
\frac29\cdot\frac13+\frac49\cdot\frac1{27}+\frac2{27}\cdot\frac13
\sum_{k\ge1}2\cdot3^{-k}=\frac{28}{243}.
\]

Both series in \eqref{eq:16.15} have geometric tails, at $2$ by Lemma~\ref{stmt:15.4}.

The real and finite densities combine as follows. For fixed $\lambda$ and a chosen cube root $u$ the linear
map $(t,\Re v,\Im v)\mapsto (\xi _{i})$ has determinant in absolute value $2D_{0}/(3\sqrt{3})$. Thus the change to $(T,z)$
contributes $3\sqrt{3}N^{3}/(2D_{0})$. Include the two Eisenstein lattice densities, the multiplicity twelve, the
polar integral $d^{2}\lambda /D_{0}=\frac{1}{2}d\log D_{0}d\arg\lambda$, the Jacobian $64$ of \eqref{eq:15.1}, and the $16\cdot 3!$ signed root
orderings. The coefficient multiplying $N^{3}$, per unit logarithmic interval in $D_{0}$ and unit ordered
real root volume, is then
\[
\frac{4}{3}\frac{1}{12}\frac{3\sqrt{3}}{2}\pi \cdot 64\cdot 96=1024\sqrt{3}\pi .
\]

The logarithmic coefficient for the denominator sum is
\[
\sum_{N\le U}N^3\prod_p\delta_p(v_p(N))
\sim\frac{45}{2048}\frac{28}{243}\frac13
\prod_{p>3}\Big[(1-p^{-1})d_p+(1-p^{-1})\rho_p/p\Big]\log U.
\]

To see this, factor the Dirichlet series of the summand as $\zeta (1+s)$ times an Euler product converging
absolutely near $s=0$. At $p>3$ the remaining factor is $d_{p}+p^{- 1- s}((1- p^{- 1})\rho _{p}- d_{p})$ by \eqref{eq:16.14}.
The factors $1/2$ and $2/3$ at $2,3$ give $1/3$. Convolution with the harmonic series gives the displayed
asymptotic. At a split Eisenstein prime the factor in brackets is $(1- p^{- 1})^{3}(1+3/p)$, and at an inert
prime it is $(1- p^{- 2})^{2}$. The product is therefore $16P_{3}/9$ in the notation of Theorem~\ref{thm:2}. Altogether
the coefficient is
\[
1024\sqrt{3}\pi \cdot \frac{45}{2048}\frac{28}{243}\frac{1}{3}\frac{16}{9}P_{3}=192\kappa _{A_{4}}.
\]

\subsection{The count from the second additional region}\label{subsec:16.7}

\fixedlabel{stmt:16.7}{16.7}\textbf{Proposition 16.7.} \emph{Unconditionally,}
\[
\liminf _{H\to \infty}\frac{L_{2}(H)}{\kappa _{A_{4}}H\ell ^{5}}\ge 192\operatorname{vol} _{5}(\mathcal{R}_{2}).
\]

\emph{Proof.} First keep only $j,k\le J_{*}$ for a fixed $J_{*}$, and use a fixed positive margin $\delta$ in \eqref{eq:16.1} and
\eqref{eq:16.3}. We may use $\log _{H}D_{0}$ for $\theta$ by \eqref{eq:16.9} with a change of $O(1/\ell )$, and similarly $\log _{H}N$ for $\nu$.
We verify that the real and local densities computed above give a lower bound throughout this
interior.

Write
\[
w=\frac{t}{3N},P_{0}=\frac{2| \lambda | | v| }{3N},\phi =\arg v+\tfrac{1}{3}\arg\lambda .
\]

The three $z_{i}$ are $w+P_{0}\cos (\phi +2\pi i/3)$, up to indexing. A different branch permutes them. Order
the three smaller quartic roots by increasing absolute value, relabeling the corresponding $z_{i}$ in this
paragraph. In the separated region, uniformly for some $\gamma >0$ depending on the margin,
\[
\begin{aligned}
x_0&=w(1+O(H^{-\gamma})),\\
x_2&=\tfrac14(z_1-z_2)(1+O(H^{-\gamma})),\\
x_3&=\tfrac14(z_1-z_3)(1+O(H^{-\gamma})).
\end{aligned}\tag{16.16}\label{eq:16.16}
\]

Indeed the $z_{i}$ and the $t_{i}$ are $x_{0}+O(b)$, and we can use the difference identity from Proposition~\ref{stmt:16.4},
since $|x_1|/a\ll H^{-\gamma}$. Conversely these estimates follow by the same inverse formulas if $w$ has size
$c$, the two displayed differences have sizes $a,b$ and $x_{1}$ has size $r$. Use the common sign of $w$ for the
$t_{i}$. All sizes in these comparisons are understood up to fixed factors.

In particular $P_{0}\asymp b$ and $\operatorname{dist}(3\phi ,\pi \mathbb{Z})\asymp a/b$. For the latter fact, the difference of any two
cosines above is a constant of modulus $\sqrt{3}$ times a sine. At a coincidence the difference has a
simple zero and both other differences have modulus $3/2$. Thus, with $L\asymp | \lambda |$, $V\asymp | v|$ and $\Delta$ a
fixed small multiple of $a/b$,
\[
L\asymp \sqrt{D_{0}},V\asymp Nb/\sqrt{D_{0}},L/\sqrt{m}\gg \sqrt{D_{0}}/N,VL\Delta /m\gg a/N,m=(n^{\prime})^{2}.
\]

The hypotheses of Corollary~\ref{stmt:16.6} hold with a positive power margin: $2B+2\nu >\theta$, $\theta >A+B>2\nu$
and $A>\nu$. This is why the angular average reaches beyond the first region.

Here are details of passage to the integral. Choose a small fixed mesh $\eta >0$ and use geometric
intervals of ratio $1+\eta$ for $| \lambda | ,| v| ,| w| ,| x_{1}|$ and distance of $3\phi$ to the nearest multiple of $\pi$,
distinguishing signs and sides. In a nearby pair of $z_{i}$ there are two choices for which index
gives the smallest quartic root. For each choice the other small coordinates in \eqref{eq:16.16} are
determined up to relative errors $O(\eta +H^{- \gamma})$ by the cell. The two intervals for $T$ are disjoint, since
their centers differ by order $a$ whereas their lengths are $O(r)$. These conditions are invariant under
relabeling of the triple when all choices are included. The two choices are part of the $3!$ orderings
already used in the real volume. In particular the angular intervals are conditions on $3\phi$ modulo $2\pi$.

For fixed $N,v,\lambda$, imposing each admissible class at $2,3$ and the one trace class in \eqref{eq:16.11} counts
$t$ in an interval of length $\asymp _{\eta}Nc$ with modulus $O_{J_{*}}((n^{\prime})^{2})$. For each $t$ count $T$ in the interval
specified by $x_{1}$ of length $\asymp _{\eta}r$ with fixed modulus. Both counts agree with length times density
up to relative $o(1)$ uniformly, since $c/N$ and $r$ grow by powers of $H$. The offset of the $T$ interval
is immaterial. Now sum over $v,\lambda$ in the annuli and angles by Corollary~\ref{stmt:16.6}. There are only
boundedly many classes at $2,3$ for fixed $J_{*}$. The resulting main term is precisely the product of
real volume and the local densities of Section~\ref{subsec:16.6}. Division by twelve remains valid for a lower
bound on any union of disjoint retained cells, by the multiplicity calculation in Section~\ref{subsec:16.4}.

Keep cells wholly inside the shell $H/\ell \le | f(0)| \le H$ and the region of fixed margin. In the real
integral this retains at least the part with a slightly larger margin, say $2\delta$, and the endpoints of the
product interval moved inward by factors $1+O(\eta )$. Indeed \eqref{eq:16.16} and the simple angular zeros
give the stated relative control in every such cell. The smallest root exceeds six in modulus, so the
product condition suffices for the coefficient bound. All the estimates are uniform as $H\to \infty$ with
$\delta ,\eta ,J_{*}$ fixed. Consequently one may sum the relative errors before taking limits.

As in \eqref{eq:15.19} the real volume per fixed ordering and orthant has density $e^{s}s^{3}dsdedAdB$. The
logarithmic integrals in $D_{0},N$ give two more powers of $\ell$. For $N$ use the harmonic asymptotic of
Section~\ref{subsec:16.6} with the two geometric series truncated at $J_{*}$. By differencing on fixed intervals it gives
convergence in $\log _{H}N$ to the corresponding multiple of Lebesgue measure. Grid approximation
applies to the bounded polytopes since their boundaries have measure zero. As before, the reducible
outputs cost $O(H\ell ^{4})$ by Theorem~\ref{thm:7}. Let $\eta$ tend to zero, $J_{*}$ to infinity and finally $\delta$ to zero. The
two local series converge and the real shell contributes $H\ell ^{3}(1+o(1))$ before integrating the shape.
This proves the claim with the coefficient $192\kappa_{A_4}$ calculated above.\hfill\ensuremath{\square}\par

\subsection{Evaluation and conclusion}\label{subsec:16.8}

\emph{Proof of Theorem~\ref{stmt:16.1}}. The polynomials counted in Propositions~\ref{stmt:16.4} and~\ref{stmt:16.7} all satisfy \eqref{eq:16.4},
by the last inequality of \eqref{eq:16.1} with its margin. Neither family overlaps the retained set in
Proposition~\ref{stmt:16.2}. It remains to compute two volumes.

Split $\mathcal{R}_{1}$ into the part with $\theta +\nu <C+1/2$ and the remaining part with $\nu <C$. Boundary
choices have no effect. Use the determinant algorithm following \eqref{eq:15.19}, with the same coordinate
order. The last column records the sum before division by $5!$.

\begin{center}
\begin{tabular}{lrrr}
\toprule
Region & Vertices & Simplices & $\sum|\det|$\\
\midrule
$\mathcal R_1,\ \theta+\nu<C+1/2$ & 20 & 33 & $19711/96768$\\
$\mathcal R_1,\ \theta+\nu>C+1/2$ & 6 & 1 & $1/3456$\\
$\mathcal R_2$ & 9 & 5 & $29/864$\\
\bottomrule
\end{tabular}
\end{center}

As a check, the area of the last region for fixed ordered root exponents is $\int_0^A(2B+2\nu-A-B)\,d\nu=AB$. For the uniform ordered simplex $\mathbb{E}(AB)=58/1440$ by the spacing variables in Section~\ref{subsec:17.6}.
Thus its contribution is $(4/3)\mathbb{E}(AB)=29/540$.

Multiplying the last column by $192/120$ gives the three asserted additions to $47/80$. This proves
the lower bound along \eqref{eq:16.6}, which suffices.\hfill\ensuremath{\square}\par

This argument does not establish that the two new contributions consist entirely of fields with
$Y>abc$. It estimates the overlap by removing specified generators on the quartic side. This is
enough for the total count, and leaves the more specific discriminant question in Corollary~\ref{stmt:15.8}
open.

\section{The predicted leading term for the alternating group}\label{sec:17}

The only missing half of Conjecture~\ref{conj:1} is the upper bound $N_{A_{4}}(H)\ll H(\log H)^{5}$. We give two
reasons to expect this scale. The first identifies a specific averaging estimate that would suffice.
The second computes local densities for the square-discriminant equation. We then derive the
coefficient in Conjecture~\ref{conj:2}. All the predictions are independent of \eqref{eq:V}. For broader connections
between heights on quotients and field counts see Yasuda \cite{ref108} and Loughran and Santens \cite{ref76}.

The coefficient here also uses the distribution of the sizes of the four conjugates.

\subsection{Generators averaged over fields}\label{subsec:17.1}

Write $L$ for an $A_{4}$ quartic field and $M_{L}(H)$ for the number of $\alpha \in \mathcal{O}_{L}$ generating $L$ with minimal
polynomial of height at most $H$. As $\operatorname{Aut}(L/\mathbb{Q})=1$, the sum of $M_{L}(H)$ over isomorphism classes
is exactly $N_{A_{4}}(H)$. For a totally real $L$ the region in the space of its four embeddings has volume
asymptotic to $(8/3)H(\log H)^{3}$ by \eqref{eq:5.4} and the small-coordinate estimate in Proposition~\ref{stmt:5.2}. The
three logarithms measure the freedom to distribute a fixed sum among the logarithms of four
absolute values. For signature $(0,2)$ there are only two independent moduli and the volume is
\[
O(H\log H).
\]

The lattice in the totally real case has covolume $\sqrt{D_{L}}$. A uniform random translate of a lattice
has expected point count equal to volume divided by covolume, by integration over a fundamental
domain. For $A_{4}$ the only nongenerators lie on the rational diagonal, because the point stabilizer is
maximal. This suggests using the volume estimate for generators \emph{on average over the fields}. The
relevant weighted mass of totally real fields is, by \eqref{eq:5.3},
\[
W^+_{A_4}(X)\sim\frac{\kappa_{A_4}}{16}(\log X)^2.
\]

This supplies two further logarithms for any fixed power cutoff $X=H^{t}$, $t>0$. For $0<t\le 1$ the
prediction is a theorem. Multiplying the two expressions gives exactly the term $(\kappa _{A_{4}}t^{2}/6)H(\log H)^{5}$
in Proposition~\ref{stmt:5.2}. Theorem~\ref{stmt:11.1} goes further and tests the prediction jointly in the two field
discriminants. Under \eqref{eq:V}, Theorem~\ref{stmt:13.1} confirms it throughout the interior of the range $Y<R_{2}R_{3}R_{4}$ with all four root sizes growing by fixed powers of $H$.

For larger discriminants let $\mathcal{F}(T)$ consist of the isomorphism classes of $A_4$ quartic fields with $T<D_L\le 2T$, including both signatures. A
sufficient, unproved estimate is
\[
\sum_{L\in\mathcal F(T)}M_L(H)\ll\#\mathcal F(T)\frac{H(\log H)^3}{\sqrt T}\qquad (H\le T\ll H^6).\tag{17.1}\label{eq:17.1}
\]

Indeed $D_{L}$ divides the polynomial discriminant, which is $O(H^{6})$ by \eqref{eq:8.1}. By \eqref{eq:5.2} there are
$\asymp \sqrt{T}\log T$ fields in a dyadic interval. The proposed contribution is therefore $O(H(\log H)^{3}\log T)$
per interval, and summing $\log T$ over the intervals costs $O((\log H)^{2})$.

The problem with proving \eqref{eq:17.1} is most apparent when $H(\log H)^{3}=o(\sqrt{T})$. Most fields would
then have to contribute no generator, and even a few fields with many unusually small generators
could distort the average. The integral lattices all contain $1$, so the random translation is only a
model. Discarding all $D_{L}>H$ would already miss a positive proportion on the conjectured scale.
Indeed, subtracting Proposition~\ref{stmt:5.2} at $t=1$ from the lower bound of Theorem~\ref{stmt:16.1} gives
\[
\liminf_{H\to\infty}\frac{N_{A_4}(H\,;\, D_L>H)}{H(\log H)^5}\ge\left(\frac{58519}{60480}-\frac16\right)\kappa_{A_4}=\frac{48439\kappa_{A_4}}{60480}>0.
\]

Theorem~\ref{stmt:15.1} verifies the same density on a region beyond the full-dimensional range.
Outside the exceptional set of size $o(H(\log H)^5)$ in that theorem, \eqref{eq:15.6} gives $x=\log _{H}Y=\theta +3C- \nu +o(1)$ and $y=\log _{H}d_{K}=\theta$. In the shell \eqref{eq:15.4}, $s=\log H+O(\log\ell)$, so normalizing root logarithms by $s$ instead of $\log H$ changes them by $O(\log\ell/\ell)$. For fixed limiting root exponents this
change of the two parameters has absolute Jacobian one. The proof by integration applies equally
to subpolytopes, so the coefficient per unit five-dimensional volume is $192\kappa_{A_4}$ in either pair of
coordinates. This agrees with the prediction of Lemma~\ref{stmt:11.2} times the real volume, since the sorted
simplex has probability density $144$ and $144\cdot(8/3)\cdot(\kappa_{A_4}/2)=192\kappa_{A_4}$. The agreement even in
dimension one supports the heuristic. It leaves open the frequency of those directions outside the
ranges of Section~\ref{sec:15}.

\subsection{What the recent equidistribution result averages}\label{subsec:17.2}

For cubic fields, the equidistribution theorem for packets of periodic torus orbits is due to Einsiedler, Lindenstrauss, Michel and Venkatesh \cite{ref43}. The public preprint \cite{ref113} treats totally real quartic fields without proper intermediate fields, including the $A_4$ fields here. It averages the periodic diagonal orbits of all invertible ideal classes with volume weights. In \eqref{eq:14.5} we need the principal lattice $\mathcal O_L$ at specified scales. Moreover, when $s^3W/Y$ is small, \eqref{eq:14.4} concerns sets shrinking with the discriminant. Weak convergence for fixed tests supplies no such rate. We use neither equidistribution statement in the proofs.

\subsection{A local calculation for the discriminant}\label{subsec:17.3}

The second calculation starts with $z^{2}=\Delta (f)$, $\Delta(f)\ne0$. Over $\mathbb{R}$, the two signs of $z$ contribute the
combined density $1/\sqrt{\Delta (f)}$ in coefficient space when $\Delta (f)>0$, since the derivative with respect
to $z$ is $2z$. For four distinct real roots $r_1,\dots,r_4$ the absolute Jacobian of the map from ordered roots to
coefficients is the absolute Vandermonde $\prod_{i<j}|r_i-r_j|=\sqrt{\Delta(f)}$. Thus the factors cancel. After
dividing by $4!$ for the orderings, this real integral is asymptotic to $H(\log H)^{3}/9$. For two complex
pairs the Jacobian in real and imaginary coordinates differs from the absolute Vandermonde by a
constant factor, so this part is $O(H\log H)$.

For $p>3$, with Haar volume one on $\mathbb{Z}_{p}^{4}$, define
\[
I_p=\int_{\Z_p^4}2\,\mathbf 1_{\Delta(f)\in\Q_p^{\times 2}}|\Delta(f)|_p^{-1/2}\,df,
\]
where the integrand is zero at $\Delta =0$. The factor $2$ counts the two roots and $| 2| _{p}=1$. We claim
the exact identity
\[
I_p=\begin{cases}1+3/p,&p\equiv1\pmod 3,\\1+1/p,&p\equiv2\pmod 3.\end{cases}\tag{17.2}\label{eq:17.2}
\]

The right side is the local $A_4$ mass of Loughran and Santens [\bibnumber{76}, Lemma~10.15]. To identify it with $I_p$ we use the generator map [\bibnumber{90}, Lemma~2.2]. Group the separable polynomials by $E=\Q_p[X]/(f)$. The Vandermonde detects the even action. Write $d_E=v_p(\disc\mathcal O_E)$. The characteristic polynomial map on $\mathcal O_E$ has $|\operatorname{Aut}E|$ preimages of $f$, one per isomorphism from $\Q_p[X]/(f)$ to $E$. Nongenerators have measure zero because
two embedding coordinates then coincide. In an integral basis the Jacobian has absolute value
$|\Delta(f)|_p^{1/2}p^{-d_E/2}$. The first factor is the Vandermonde and the second is the absolute determinant
of the embedding matrix. Change variables on the open set of generators, using the $p$-adic inverse
function theorem on small balls. A disjoint countable partition into such balls and the stated
multiplicity give
\[
I_p=2\sum_{E\ \mathrm{even}}\frac{p^{-d_E/2}}{|\operatorname{Aut}E|}=\frac1{12}\sum_{\rho:G_{\Q_p}\to A_4}p^{-d(\rho)/2}.
\]

Here $G_{\Q_p}$ is the absolute Galois group, $\rho$ is continuous, and $d(\rho )=d_{E}$. Indeed labeling the
embeddings gives $24/| \operatorname{Aut}E|$ distinct representations.

Use the tame description in [\bibnumber{67}, Section 3 and proof of Proposition 5.3], with half the discriminant
exponent as weight here. Inertia and Frobenius have images $\sigma ,\tau \in A_{4}$ with $\tau \sigma \tau ^{- 1}=\sigma ^{p}$, and every
such pair occurs. Then $d(\rho )$ is four minus the number of cycles of $\sigma$, including fixed points. The
identity allows twelve choices of $\tau$ and gives exponent zero. The three double transpositions each
allow four choices and give exponent two. The eight three-cycles also give exponent two. Each
allows three choices if $p\equiv 1\bmod 3$ and none otherwise, since a three-cycle and its inverse are not
conjugate in $A_{4}$. This proves \eqref{eq:17.2}.

By Mertens' theorem for arithmetic progressions \cite{ref103}, for any fixed $\eta>0$,
\[
\log\prod_{3<p\le H^\eta}I_p=
 3\sum_{\substack{3<p\le H^\eta\\p\equiv1\bmod 3}}\frac1p+
 \sum_{\substack{3<p\le H^\eta\\p\equiv2\bmod 3}}\frac1p+O(1)=2\log\log H+O_\eta(1).
\]

The match with the field calculation extends to the individual good primes. Let $\chi _{3}$ be the
nonprincipal character modulo three. Removing the two zeta factors and the character factor gives
\[
(1-p^{-1})^2(1-\chi_3(p)/p)I_p=
 \begin{cases}(1-p^{-1})^3(1+3/p),&p\equiv1\pmod 3,\\(1-p^{-2})^2,&p\equiv2\pmod 3.\end{cases}
\]

These are precisely the factors of $P_{3}$ in Section~\ref{subsec:1.3}. The prime product therefore accounts for the
same two logarithms as the field mass. Combining either calculation with the real volume predicts
$H(\log H)^{5}$ for the generic contribution.

\subsection{The proposed region of ramification}\label{subsec:17.4}

The local calculation cannot by itself determine a leading constant. The decomposable $V_4$ family already has square discriminant and order $H^{3/2}$ by Proposition~\ref{stmt:7.1}. Even for $A_4$ the two kinds of ramification depend on the root sizes. We derive four constraints, one by applying a quadratic invariant to a second triple.
\par
Write $n_j$ for the product of primes $p>3$ with inertia of order $j$, for $j=2,3$. These are the two tame ramification invariants away from $6$ in the sense of Ellenberg and Venkatesh [\bibnumber{45}, Question~4.5] and Gundlach [\bibnumber{53}, \S2]. By Lemma~\ref{stmt:15.6}, $Y/d_K\asymp n_2$ and $d_K\asymp n_3$. Put
\[
(e,A,B,C)=\bigl(\log _{H}R_{i}\bigr)_{i=1}^{4},q=\log _{H}n_{2},y=\log _{H}n_{3},
\]
where $1\le R_{1}\le R_{2}\le R_{3}\le R_{4}$ are the four numbers $\max(1,|x_j|)$, $0\le j\le3$, arranged in increasing order. Here $q,y$ are logarithmic parameters.
The variables $(x,y)$ of Lemma~\ref{stmt:11.2} equal $(q+y,y)$ up to $O(1/\log H)$. On the limiting shell
$e+A+B+C=1$. For fixed ordered exponents define the polygon
\[
\mathcal P(A,B,C)=\left\{(q,y)\in\R_{\ge0}^2:
\begin{array}{ll}
q\le3C,&y\le2B+2C,\\
q+y\le A+2B+3C,&2q+y\le2B+6C
\end{array}\right\}.\tag{17.3}\label{eq:17.3}
\]

\fixedlabel{stmt:17.1}{17.1}\textbf{Proposition 17.1.} \emph{For either signature the four upper bounds in} \eqref{eq:17.3} \emph{hold up to} $O(1/\log H)$.
\emph{More precisely,}
\[
n_{2}\ll R_{4}^{3},n_{3}\ll R_{3}^{2}R_{4}^{2},n_{2}n_{3}\ll R_{2}R_{3}^{2}R_{4}^{3},n_{2}^{2}n_{3}\ll R_{3}^{2}R_{4}^{6}.
\]

\emph{Proof.} Take the $t_{i}$ of \eqref{eq:15.1} with $x_{0}$ a largest root in modulus. Let $u_{i}=t_{i}^{2}$, and put
\[
Q(v)=\sum_i v_i^2-\sum_{i<j}v_i v_j=\tfrac12\sum_{i<j}(v_i-v_j)^2,\qquad v=(u_2u_3,u_3u_1,u_1u_2).
\]

Use the four integers
\[
P=t_1t_2t_3,\qquad Q(u),\qquad W=\prod_{0\le i<j\le3}(x_i-x_j),\qquad F=Q(v).
\]

In particular $F=e_{2}(u)^{2}- 3e_{1}(u)e_{3}(u)$, using elementary symmetric polynomials. These integers
are nonzero. Indeed $P,W$ are nonzero by primitivity and separability, and the $u_{i}$ are distinct,
nonzero and real, being conjugates in a cyclic cubic field even for nonreal roots. This gives
positivity of both quadratic expressions, since also $v_i-v_j=u_k(u_j-u_i)$ for distinct $i,j,k$. Invariance under the even permutations and integrality of the roots give rational integrality of all four expressions. By factoring the three differences $u_i-u_j$ one obtains $\prod_{i<j}|u_i-u_j|=4^3|W|$.

At a prime of order-two inertia exactly two sign coordinates are negated. Each of these two $t_{i}$
has valuation at least $1/2$, with $v_{p}(p)=1$, by reducing modulo the maximal ideal. Thus $p| P$ and
every entry of $v$ has valuation at least one, giving $p^{2}| F$. At a prime of order-three inertia the
$u_{i}$ agree on reduction, as do the entries of $v$. Hence $p$ divides both $Q(u)$ and $F$. Both types of primes divide $W$ since inertia identifies at least two roots on reduction. Finally $| t_{i}| \le 4R_{4}$ and $| u_{i}- u_{j}| \ll R_{3}R_{4}$ by factoring the difference of squares.
Consequently $| v_{i}- v_{j}| \ll R_{3}R_{4}^{3}$. Bounding the six root differences in $W$ by the larger scale in each
pair gives the remaining estimate.\hfill\ensuremath{\square}\par

For example, when $A=B=C=1/4$, the first three inequalities allow $(q,y)=(3/4,3/4)$. The
last one requires $y\le 1/2$ at $q=3/4$. Thus it changes the predicted coefficient even though the
order of growth stays the same.

\subsection{A test for further polynomial restrictions}\label{subsec:17.5}

We now give a reason for stopping at four inequalities. This argument concerns the divisibility
forced by the inertia action on polynomial monomials. It does not assert that every point of the
polygon is attained.

Consider a nonzero polynomial $G$ in the four roots with rational coefficients, invariant under $A_{4}$.
Let $w_{\infty}(G)$ be its largest monomial weight in the variables $x_{0},x_{1},x_{2},x_{3}$ with weights $C,e,A,B$,
respectively. Use $T,t_{1},t_{2},t_{3}$ from \eqref{eq:15.1} to define two further weights, always after collecting like
terms.

\textbullet{} For $s_{2}(G)$ take the smallest total degree in $t_{2},t_{3}$, divided by two. The two negated coordinates
for the other involutions give the same answer.

\textbullet{} With $\zeta$ a primitive cube root of unity put
\[
h_{0}=t_{1}+t_{2}+t_{3},v=t_{1}+\zeta t_{2}+\zeta ^{2}t_{3},w=t_{1}+\zeta ^{2}t_{2}+\zeta t_{3}.
\]

For $s_{3}(G)$ take the minimum of $(i+2j)/3$ over monomials containing $v^{i}w^{j}$ in the variables

$T,h_{0},v,w$. Rationality makes the minimum unchanged on exchanging $i,j$.

Both weights are integers by invariance. After clearing a fixed denominator, $G$ evaluated at
an $A_{4}$ quartic is a rational integer divisible by $n_2^{s_2(G)}n_3^{s_3(G)}$. The involution case follows from the
two negated coordinates. At order three we may relabel by $A_{4}$ to fix $x_{0}$, and adjoin $\zeta$ unramified
locally. The two eigenvectors have valuations at least $1/3$ and $2/3$ in some order. Indeed tame
inertia acts on a uniformizer modulo its square by a primitive cube root. On a nonzero element of
valuation $j/3$ it acts on the leading residue by the $j$th power of this root. All coordinate changes
use only denominators supported at $2,3$. Thus a nonzero value gives the necessary inequality
\[
s_{2}(G)q+s_{3}(G)y\le w_{\infty}(G)+O_{G}(1/\log H).
\]

\fixedlabel{stmt:17.2}{17.2}\textbf{Proposition 17.2.} \emph{For every such polynomial} $G$ \emph{and every} $(q,y)\in \mathcal{P}(A,B,C)$,
\[
s_{2}(G)q+s_{3}(G)y\le w_{\infty}(G).
\]

\emph{Consequently none of these polynomial tests cuts a further piece from} \eqref{eq:17.3}.

\emph{Proof.} It suffices to consider a homogeneous polynomial in the $t_{i}$ alone. Indeed passing to
any nonzero homogeneous part cannot increase the maximum weight or decrease the minima.
Differentiating that part in the common translation direction as many times as possible extracts a
nonzero multiple of its highest $T$-coefficient. It leaves the $t_{i}$ fixed and cannot raise the maximum
weight in the original variables, since all their weights are nonnegative. In the coordinates $T,t_1,t_2,t_3$ the derivative is $4\partial_T$, so neither minimum can decrease. It commutes with $A_4$.

All three weights are additive on products, by taking the product of the appropriate initial
forms. Remove all powers of $P$ and $W$. Here $W$ is a nonzero constant times $\prod_{i<j}(t_i^2-t_j^2)$. For $P$
the weights $(s_{2},s_{3},w_{\infty})$ are $(1,0,3C)$, and for $W$ they are $(1,1,A+2B+3C)$. For the latter, at
the diagonal $t_{1}=t_{2}=t_{3}$ the product of the three linear differences is proportional to $v^{3}- w^{3}$,
and the other three factors are units generically there. These two cases are covered by \eqref{eq:17.3}.
The remaining invariant contains no coordinate line or difference line $t_{i}=\pm t_{j}$ as a factor, by
transitivity on each set of lines.

Write $k$ for its degree, $m$ for the common multiplicity at the three coordinate points of $\mathbb{P}^{2}$, and
$n$ for the common multiplicity at the four points $[1:\pm 1:\pm 1]$. In particular $s_{2}=m/2$. Restriction
to a coordinate line through two coordinate points, and then to a difference line containing one
coordinate point and two of the other four points, gives
\[
2m\le k,m+2n\le k.
\]

At $[1:1:1]$ let $l$ be the multiplicity of $t_{1}- t_{2}$ in the initial binary form of degree $n$ in the two
transverse variables. The three differences have equal multiplicity by cyclic symmetry, so $(v^{3}- w^{3})^{l}$
divides that form. The largest and smallest exponents of $v$ therefore differ by at least $3l$, and
are symmetric about $n/2$ by rationality. Indeed the two extreme terms of a product of binary forms come from multiplying the respective extreme terms, and conjugating $\zeta$ interchanges $v$ and $w$. Thus $i_{\max}\ge(n+3l)/2$. Using the monomial $h_0^{k-n}v^{i_{\max}}w^{n-i_{\max}}$ gives
\[
s_3\le\frac{2n-i_{\max}}3\le\frac{n-l}2.
\]

Set $x_{1}=0$. The coefficient of $x_0^{k-n}$ is a nonzero scalar multiple of the initial form in the variables
$x_{2},x_{3}$, since $t_{1}- t_{2}=- 2x_{2}$ and $t_{1}- t_{3}=- 2x_{3}$. It contains $x_2^l x_3^{n-l}$ with nonzero coefficient, since the exact multiplicity of $x_2$ in that binary form is $l$. Hence
\[
w_{\infty}\ge (k- n)C+(n- l)B+lA.
\]

If $k>0$, then $(m/k,n/k)$ lies in the convex hull of $(0,0)$, $(1/2,0)$, $(1/2,1/4)$ and $(0,1/2)$. At each
vertex \eqref{eq:17.3} implies
\[
(m/2)q+(n/2)y\le (k- n)C+nB.
\]

In order, the nontrivial checks are $q\le 4C$, $2q+y\le 6C+2B$ and $y\le 2C+2B$. By linearity this
proves the inequality throughout the quadrilateral. It still holds with $y^{\prime}=\max (y,2(B- A))$ in
place of $y$, since $(q,2(B- A))$ lies in the polygon for $0\le q\le 3C$. Subtract $ly^{\prime}/2\ge l(B- A)$ from
the inequality with $y^{\prime}$ to obtain the claim. A constant remainder is immediate.\hfill\ensuremath{\square}\par

\subsection{From the polygon to a leading coefficient}\label{subsec:17.6}

We now make the probabilistic assumption. We expect the average generator count per field to
be given by real volume divided by $Y$, throughout the interior allowed by \eqref{eq:17.3}. We also expect
no further main term from thin sets, including complex signatures and the boundary in root or
ramification coordinates. These assumptions concern the sum over fields. In many of the individual
fields the predicted number is far below one.

More precisely, let $\mathcal{U}$ denote the region $0\le e\le A\le B\le C=1- e- A- B$. Our proposed
limit for the totally real count, weighted by a continuous test function $\Phi$ on a fixed compact set
containing the parameters, is
\[
\frac{\sum_f\Phi(e,A,B,q,y)}{H(\log H)^5}
\longrightarrow 192\kappa_{A_4}\int_{\mathcal U}\int_{\mathcal P(A,B,C)}
\Phi(e,A,B,q,y)\,dq\,dy\,de\,dA\,dB.\tag{17.4}\label{eq:17.4}
\]

The sum runs over the totally real polynomials counted by $N_{A_4}(H)$. Taking $\Phi=1$ predicts concentration on $\sum_i\log_H R_i=1+o(1)$. Indeed $\prod R_i\ll H$, while $\prod R_i\le H^{1-\delta}$ forces height $\le6H^{1-\delta}$, giving $o(H(\log H)^5)$ by \eqref{eq:17.4} at this smaller height for fixed $0<\delta<1$. The two fewer logarithms in the complex volume suggest a separate prediction of $o(H(\log H)^5)$ for the complex count.

The constant $192$ has three factors. Real volume gives $8/3$, ordering the uniformly distributed
simplex variables gives density $3!4!=144$ in $(e,A,B)$, and the field measure in Lemma~\ref{stmt:11.2} gives
$1/2$ after removing $\kappa_{A_4}$. The map $(q,y)\mapsto (q+y,y)$ has determinant one. Thus the normalization
is already forced by the parts where the volume calculation is valid.

\par\medskip\noindent\begin{minipage}{\linewidth}
{\centering\blocklabel{fig:1}{1}%
\inertiaplot\par}\medskip

\textbf{Figure 1.} Logarithms of the two tame ramification products to base $H$. The diagonal bounding the green triangle marks the threshold
$Y=R_{2}R_{3}R_{4}$ in limiting coordinates. The proposed density is constant on both sides of it inside the
polygon.
\end{minipage}\par\medskip

To evaluate \eqref{eq:17.4}, set $v=3C- q$. The available length in $y$ equals $2B+\min (2C,A+v,2v)$
for $0\le v\le 3C$. Its breakpoints are $A$ and $2C- A$. Integration gives
\[
\operatorname{area} \mathcal{P}(A,B,C)=6BC+4C^{2}+2AC- A^{2}.\tag{17.5}\label{eq:17.5}
\]

Equivalently, remove triangles of areas $(2C- A)^{2}/2$ and $A^{2}/2$ from the rectangle of area $3C(2B+2C)$.
The second triangle is precisely the effect of the mixed restriction in Proposition~\ref{stmt:17.1}.

Under uniform simplex measure, $(4e,3(A- e),2(B- A),C- B)$ is again uniform on the unit
simplex, as in Section~\ref{sec:11}. Its diagonal and off-diagonal second moments are $1/10$ and $1/20$.
Substitution gives
\[
1440\mathbb{E}(BC,C^{2},AC,A^{2})=(193,415,100,37).
\]

Thus the expected area is $2981/1440$, and our prediction is
\[
N_{A_4}(H)\sim\frac{4\kappa_{A_4}}{3}\frac{2981}{1440}H(\log H)^5=\frac{2981\kappa_{A_4}}{1080}H(\log H)^5.\tag{17.6}\label{eq:17.6}
\]

Omitting the last inequality in \eqref{eq:17.3} would instead give $5999\kappa _{A_{4}}/2160$. This difference illustrates
why the local Euler product alone cannot specify the answer.

\subsection{Checks on the prediction and the unresolved step}\label{subsec:17.7}

First, the triangle $q+y\le A+B+C$ in the positive quadrant lies in the polygon. Its expected
area is $\frac{1}{2}\mathbb{E}(1- e)^{2}$. It therefore gives precisely $47\kappa _{A_{4}}/80$, the coefficient in Theorem~\ref{stmt:14.1}. By that
theorem an unrestricted asymptotic with the proposed constant is equivalent to the single assertion
\[
N_{\mathrm{low}}(H)\sim \biggl(\frac{2981}{1080}- \frac{47}{80}\biggr)\kappa _{A_{4}}H(\log H)^{5}=\frac{4693}{2160}\kappa _{A_{4}}H(\log H)^{5}.
\]

This equivalence is unconditional. Either asymptotic bounds $N_{\rm exc}\le N_{\rm low}$ by $O(H(\log H)^5)$, making the error in Theorem~\ref{stmt:14.1} negligible on this scale. The density in the outer part of the polygon is consistent with
the independent calculation in Theorem~\ref{stmt:15.1}, which uses the cubic lattice. For the larger regions
of Section~\ref{sec:16} we have a lower bound for the total count without identifying all inertia parameters.

There is a further check in degree three. A cyclic cubic field of discriminant $d^{2}$ has a trace-zero
lattice of minimum $\gg \sqrt{d}$ by Section~\ref{subsec:8.2}. Thus a cubic generator whose largest root has size
$R$ requires $d\ll R^{2}$. Cohn's field count [\bibnumber{33}, \bibnumber{17}] gives logarithmic mass $k\,\mathrm d(\log d)$ in the limiting sense after weighting by $1/d$, with $k$ as in Section~\ref{subsec:1.6}. The real volume in degree three is $4H(\log H)^{2}$, and each polynomial has three generators
in its field. The expected maximum simplex coordinate is $11/18$. Using the whole interval
$0\le \log _{H}d\le 2\log _{H}R$ predicts
\[
\frac{4}{3}k\cdot \frac{22}{18}=\frac{44}{27}k=c_{3},
\]
exactly the coefficient proved in Proposition~\ref{stmt:3.3}.

These checks do not establish \eqref{eq:17.4}. The polynomial tests give necessary conditions, and
the lattice count verifies the density only on specified subregions. Neither rules out arithmetic
correlations that change the density elsewhere, or a family of comparable size supported on a
boundary. In particular the conditional height estimate does not establish a bound with only five
logarithms.

\subsection{The remaining region for a sharp lower bound}\label{subsec:17.8}

There is an independent way to recover the polygon. Work in the window of Section~\ref{sec:15} with all
four sizes separated by the margin $h$ and use the normalization by $s$ from that section. Replace
the inertia variables $(q,y)$ by
\[
(\widetilde q,\theta)=(3C-\nu,\theta).
\]

They need not agree pointwise. In particular a large square divisor of $m$ can affect $q$ without
changing the denominator. Nevertheless the same polygon bounds the new variables up to
\[
O(\log\ell/\ell).
\]

\fixedlabel{stmt:17.3}{17.3}\textbf{Proposition 17.3.} \emph{For} $1<r<a<b<c$ \emph{with} $c\ge 10b$\emph{, using the exact denominator} $N$ \emph{of} \eqref{eq:15.8},
\emph{one has}
\[
N\ll c^{3},d_{K}\ll b^{2}c^{2},d_{K}\ll Nab^{2},d_{K}\ll N^{2}b^{2}.
\]

\emph{Proof.} The first two follow from $N\mid |t_1t_2t_3|$ (by \eqref{eq:15.7}--\eqref{eq:15.8}) and Proposition~\ref{stmt:17.1}. Write $\xi =Nz\in \mathcal{O}_{K}$. Order the three smaller roots by increasing modulus as in Section~\ref{subsec:15.11}. The three pairwise differences of the embeddings of $\xi$ are $O(Na),O(Nb),O(Nb)$ by \eqref{eq:15.20}, applied to $z$ and scaled by $N$. Their product is divisible by $d_{K}$ by the index formula for $\mathbb{Z}[\xi ]$ (indeed $z_i=z_j$ would imply $t_i^2=t_j^2$, contradicting separability). At $p^{l}\Vert N$ two embeddings have valuations at least $2l$ by \eqref{eq:16.10}. Hence the
product is divisible by $N^{2}$, coprime to $d_{K}$ since pole primes split. This proves the third inequality.
Finally $3\xi-\operatorname{Tr}_{K/\Q}\xi$ is a nonzero trace-zero integer of length $O(Nb)$. Apply the minimum bound of
Section~\ref{subsec:8.2}.\hfill\ensuremath{\square}\par

In $(\nu ,\theta )$ coordinates the resulting limiting inequalities are
\[
0\le \nu \le 3C,0\le \theta \le \min (2B+2C,A+2B+\nu ,2B+2\nu ).\tag{17.7}\label{eq:17.7}
\]

The reflection $\widetilde q=3C-\nu$ for fixed root exponents, with $y$ replaced by $\theta$, has absolute Jacobian one. The part $\nu \ge 2C- A- B+\theta$ is the triangle
of the volume calculation reflected in the horizontal coordinate. Both regions in Theorem~\ref{stmt:16.1}
lie on the other side, within \eqref{eq:17.7}. For $\mathcal{R}_{1}$ use $\theta <A+B$ and $\nu <A+B+C$, and for $\mathcal{R}_{2}$ use
$\nu <A$ and $\theta <2B+2\nu$.

\par\medskip\noindent\begin{minipage}{\linewidth}
{\centering\blocklabel{fig:2}{2}%
\denominatorplot\par}\medskip

\textbf{Figure 2.} The shape of Figure~\ref{fig:1} in denominator coordinates. The green triangle gives the baseline volume.
Proposition~\ref{stmt:16.2} bounds the aggregate contribution.
\end{minipage}\par\medskip

Let $\mathcal{R}_{3}$ be the interior of \eqref{eq:17.7} satisfying \eqref{eq:16.1} outside the closures of $\mathcal{R}_{1},\mathcal{R}_{2}$. Define $L_3(H)$ as in \eqref{eq:15.4}, retaining the totally real $A_4$ condition, the shell and the cutoff $2^j\le\ell$, and replacing membership in $\mathcal P[h]$ by the following conditions. The point $(e,A,B,\theta,\nu)$ must be in $\mathcal R_3$, with slack at least $h$ in \eqref{eq:16.1} and Euclidean distance at least $h$ from $\overline{\mathcal R_1}\cup\overline{\mathcal R_2}$. The distance condition separates this count from $L_1(H)$ and $L_2(H)$. The last inequality of \eqref{eq:16.1} with its margin puts every such point in the set removed in \eqref{eq:16.4}, so it is disjoint from the retained count of Proposition~\ref{stmt:16.2}. Thus along \eqref{eq:16.6} we may add this contribution to the three lower bounds of Propositions~\ref{stmt:16.2},~\ref{stmt:16.4} and~\ref{stmt:16.7}. Outside \eqref{eq:16.6} the normalized count already exceeds $\ell/\kappa_{A_4}$. For the predicted lower bound it therefore suffices to prove
\[
\liminf _{H\to \infty}\frac{L_{3}(H)}{\kappa _{A_{4}}H(\log H)^{5}}\ge 192\operatorname{vol} _{5}(\mathcal{R}_{3})=\frac{2981}{1080}- \frac{58519}{60480}=\frac{36139}{20160}.
\]

Theorem~\ref{stmt:16.1} accounts for $58519/166936$, about $35.05\%$, of the predicted constant. The remaining
region includes boxes where $d_{K}N>abc$ and the modulus is too large for \eqref{eq:16.13}. The lower
estimate there remains open.

\appendix

\section{Finite counts and numerical constants}\label{app:A}
Table~\ref{tab:2} counts separable quartics by direct enumeration. For $H=2,5,10,20$ the transitive counts agree with Feuerhake [\bibnumber{48}, Table~4.1], as does the reducible total after restoring the excluded polynomials. SymPy confirms all eleven action counts for $H=2,5$.
\par
\noindent\begin{minipage}{\linewidth}
\blocklabel{tab:2}{2}%
{\small\renewcommand{\arraystretch}{1.08}%
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Action & $H=2$ & $H=5$ & $H=10$ & $H=20$ & $H=50$\\
\midrule
$S_4$ & 274 & 10\,382 & 163\,588 & 2\,601\,346 & 100\,872\,470\\
$A_4$ & 2 & 16 & 182 & 962 & 7\,138\\
$C_4$ & 2 & 28 & 108 & 406 & 1\,946\\
$D_4$ & 70 & 774 & 5\,118 & 31\,296 & 314\,844\\
$V_4$ & 6 & 46 & 218 & 994 & 6\,105\\
\midrule
$C_2\times C_2$ & 25 & 290 & 1\,889 & 10\,431 & 93\,138\\
$C_3$ & 4 & 86 & 346 & 1\,278 & 6\,912\\
$C_2$ single & 42 & 336 & 1\,718 & 7\,783 & 54\,591\\
$C_2$ double & 1 & 21 & 109 & 387 & 2\,091\\
$1$ & 2 & 11 & 50 & 183 & 881\\
$S_3$ & 158 & 2\,436 & 20\,358 & 167\,628 & 2\,681\,758\\
\midrule
Separable total & 586 & 14\,426 & 193\,684 & 2\,822\,694 & 104\,041\,874\\
Excluded ($\Delta=0$) & 39 & 215 & 797 & 3\,067 & 18\,527\\
\bottomrule
\end{tabular*}\par}

\noindent{\small\textbf{Table 2.}\enspace The eleven rows sum to the separable total. The last two rows sum to $(2H+1)^4$. The $V_4$ row includes $2,26,102,414,2181$ compositions of quadratics, respectively.\par}

\end{minipage}

\hd{Reproduction by integer tests}
Discard $f$ if $\Delta=\disc f$ vanishes. As a check on this exclusion, enumerate $(X-r)^2q$ and $q^2$ for integral $r$ and monic integral quadratics $q$, retaining each coefficient tuple in the box once.
\par
By $X\mapsto-X$ take $a\ge0$, doubling the weight for $a>0$. Test signed divisors of $d$ for a root, taking zero if $d=0$. Repeat on the cubic quotient. For an irreducible cubic or a remaining quadratic, the discriminant square test determines the group.
\par
With no linear factor try $(X^2+uX+v)(X^2+(a-u)X+w)$ for $vw=d$. If $v\ne w$ test $u=(c-av)/(w-v)$ for integrality and check $b$. If $v=w$ require $c=av$ and $a^2-4(b-2v)$ square. For the two irreducible quadratics the product of their discriminants is square exactly when their fields coincide.
\par
For an irreducible quartic test the cubic $Q$ in Lemma~\ref{stmt:8.1} for an integral root $z$, with $|z|\le2\sqrt5H$ by the Mahler bound. If none exists, square $\Delta$ gives $A_4$ and nonsquare $\Delta$ gives $S_4$. A root and square $\Delta$ give $V_4$. Otherwise put $D=a^2-4b+4z$, using $D=z^2-4d$ if the first value vanishes. The group is $C_4$ if $D\Delta$ is square and $D_4$ otherwise. Indeed these two values of $D$ are squares of differences of the linear or constant coefficients of the conjugate quadratics. At least one distinguishes the blocks. The block character equals the sign in $C_4$, whereas $D_4$ contains a transposition fixing both blocks.
\par
\hd{Numerical evaluation}
For $q=3,4$ let $\chi_q$ be the nonprincipal character modulo $q$ and $Z_q(s)=\zeta(s)\prod_{p\mid q}(1-p^{-s})$. Write $P_2,P_3$ for the prime products in Theorems~\ref{thm:7} and~\ref{thm:2}, respectively. From $P_j$ factor out $[Z_3(2)^2L(2,\chi_3)]^{1-j}$ and from the prime product in $\kappa_{C_4}$ factor out $Z_4(3/2)L(3/2,\chi_4)$. The remaining factors are $1+O(p^{-3})$ and $1+O(p^{-5/2})$, respectively, by expansion. Truncation at $10^6$ reproduces the quoted decimals. For $c_0$ use the subtraction after \eqref{eq:7.1}.

\section{Effectivity of the counting results}\label{app:B}
Fix positive rational values of the parameters in the estimates. For $A(H)\sim c\,F(H)$ with $c>0$, an effective asymptotic means that, given rational $\rho>0$, one can compute $H_0(\rho)$ such that $|A(H)/(cF(H))-1|\le\rho$ for every $H\ge H_0(\rho)$. A positive computable lower bound on $c$ converts absolute errors on the normalized count to relative ones. The series, Euler products and finite volumes here provide such bounds. Appendix~\ref{app:A} gives faster ways to evaluate the products. These procedures need not yield practical numerical cutoffs.
\par
\subsection{The cyclic, dihedral, Klein and reducible cases}\label{subsec:B.1}
\textbf{Elementary counts (Theorems~\ref{thm:4},~\ref{thm:6},~\ref{thm:8},~\ref{thm:10} and~\ref{thm:11}).}\enspace
The compactness argument in \eqref{eq:2.2} can be replaced by
\[
 \htp(P)\le 2^d M(P),\qquad M(P)\le\sqrt{d+1}\,\htp(P)
 \qquad(\deg P=d).
\]
Here $M$ is Mahler measure. The first bound follows by expanding in the roots and the second by Jensen and the quadratic mean. Now use multiplicativity. For a polygon the unit squares meeting its boundary lie in strips of width at most $2\sqrt2$ along the sides, with disks at the vertices. This gives a computable perimeter error, also for translates. The same argument with unit cubes applies to the fixed polyhedra in Section~\ref{sec:4}. The squarefree errors follow from $\sum_{n>Y}n^{-2}\le1/Y$ for integral $Y$. The independent bounds in Theorems~\ref{thm:3} and~\ref{thm:5} suffice in \eqref{eq:2.1}.
The exclusions in Sections~\ref{sec:4} and~\ref{sec:10} are effective as well. Use the same height bounds for quadratic squares and the convergent sum $\sum_{r\in\Z}\langle r\rangle^{-2}=1+2\zeta(2)$ for repeated linear factors.
\lead{Logarithmic cutoffs (Theorems~\ref{thm:7} and~\ref{thm:9})}
In Sections~\ref{sec:3} and~\ref{subsec:4.3} choose the strip width $\gamma$ and the geometric ratio $b>1$ before taking the height large. The costs after normalization are bounded by computable multiples of $\gamma$ and $b^7-1$, plus terms tending to zero. For Corollary~\ref{stmt:3.2} smooth by convolution with a fixed bump rescaled to a prescribed fraction of each interval. The derivative bounds in the integrations by parts and in stationary phase [\bibnumber{64}, Theorem~7.7.5] are then computable on the fixed annulus. For the zero mode first truncate the squarefree sieve, with tail $O(1/Y)$, and count the finitely many residue classes. The nonzero modes save a fixed power by taking the loss smaller than the separation exponent. This gives a modulus for Proposition~\ref{stmt:3.3}. In partial summation split at its threshold, bounding the finite initial sum separately.
\lead{Cyclic quartics (Theorem~\ref{thm:3})}
In Section~\ref{subsec:5.1} the terms involving a prime above $Y$ in the quartic part are bounded by a constant times $\sum_{n>Y}n^{-3/2}\le2/\sqrt Y$. For the remaining finite sets of primes the squarefree sieve is effective. With $K$ fixed, its codifferent and the trace cutoff in \eqref{eq:5.5} are computable from an integral basis. The Voronoi error in a scaled unit box of covering radius $r<1/2$ is bounded relatively by $(1+2r)^4-(1-2r)^4$. Thus the box comparisons of Section~\ref{sec:5} give computable thresholds for each fixed subfield.
\par
To pass to all subfields, split the dyadic $N$-sum of Section~\ref{subsec:6.5} at $T\ge2$. For $R\ge Z/2$ the two terms defining $M(R,N)$ give
\[
 \sum_{N\gg1}M(R,N)\ll \frac1T+
       \frac{\log^3(2T)}{\sqrt{\log Z}} .
\]
Choose $T$, then $Z$, then use only the finitely many $u<Z^2$ in Proposition~\ref{stmt:5.3}. The effective estimates needed for this argument and for Theorem~\ref{thm:5} are given below.

\subsection{Character sums and the field estimates}\label{subsec:B.2}
\textbf{The input in Section~\ref{sec:6}.}\enspace
For an elementary version of the Landau upper bound \cite{ref71} in Lemma~\ref{stmt:6.1}, let $a(n)$ indicate squarefree integers with no prime factor $3\bmod4$. A squarefree Gaussian norm has this property. For $\sigma>1$ comparison of Euler factors gives
\[
 \bigg(\sum a(n)n^{-\sigma}\bigg)^2
 \le \tfrac94\zeta(\sigma)L(\sigma,\chi_4)\le\tfrac94\zeta(\sigma)
\]
by the alternating series. Set $\sigma=1+1/\log X$, so $\sum_{n\le X}a(n)/n\ll\sqrt{\log X}$. Chebyshev's bound gives $\sum_{n\le X}a(n)\log n\le\sum_{m\le X}a(m)\sum_{p\le X/m}\log p\ll X\sqrt{\log X}$. Splitting at $\sqrt X$ suffices. In Lemma~\ref{stmt:6.2} the Jacobi characters of odd squarefree modulus $t>1$ are primitive. For Burgess's estimates with parameters two and four see [\bibnumber{21}, \bibnumber{58}] and the explicit version [\bibnumber{57}, Theorem~1.2]. Small moduli can be handled by periodicity.
\lead{The principal series in \eqref{eq:15.9}}
We use Wang and Xiao \cite{ref99}, version~2. Their mean $2$-torsion bound [\bibnumber{99}, Theorem~1.5] uses reduction, lattice counts and sieving in \S\S7--9. For the principal sums we use their (2.11), (3.6) and Proposition~5.1, with the ideal count in \cite{ref77}. We give effective estimates for the small noncubes in their \S\S4--5 [\bibnumber{75}, Lemma~3.6], [\bibnumber{70}, Lemma~4.8].
\par
For a positive noncube $n$ of polylogarithmic size, the cubic residue symbol in the ideal variable is a nonprincipal character $\chi$ of the Eisenstein ring of modulus norm $Q\ll(\log X)^C$ by cubic reciprocity [\bibnumber{75}, \S3]. Complete residue cells cancel in a disk of radius $\sqrt U$. Since the ring is principal, the cells have diameter $O(\sqrt Q)$ and each ideal has six generators. Thus $\sum_{\N I\le U}\chi(I)\ll\sqrt{QU}$, using the trivial bound for $U<Q$. Restrict to squarefree norms prime to $D\le X^C$. The resulting series divided by $L(s,\chi)$ has coefficients $b_m$ with $\sum |b_m|m^{-3/4}\ll_\delta D^\delta$. Away from $D$ the linear terms cancel and the remaining local bounds are $1+O(p^{-3/2})$. At $p\mid D$ use $1+O(p^{-3/4})$. Convolution now costs $O_\delta(\sqrt Q X^{3/4}D^\delta)$. Any required squarefree divisor $d$ of polylogarithmic size can first be split off in at most $2^{\omega(d)}$ ways, adding $d$ to the coprimality condition. Choosing $\delta$ small gives an effective power saving.
\lead{Large variables in the principal series}
For [\bibnumber{99}, (5.3)--(5.4)] we give a direct estimate. Compare the bilinear sieve of Santens \cite{ref87}. Let $B$ be the bilinear sum of the cubic symbol $\chi_I(a)$ or its conjugate with coefficients bounded by one in each variable. The integer $a$ and the ideal norm $\N I$ are squarefree, with $3\nmid\N I$. Call the shorter variable $x$ and the longer $y$, with dyadic sizes $M\le N$, using norm for size on ideals. Denote the symbol by $\alpha(x,y)$. On a rectangle Hölder gives $|B|^6\ll M^5\sum_x|\sum_y b_y\alpha(x,y)|^6$. Choose $|c_x|=1$ so $c_x(\sum_y b_y\alpha(x,y))^6$ equals the corresponding sixth absolute power. Group the products $z=y_1\cdots y_6$ and apply Cauchy--Schwarz. For $L=\log(2MN)$ this gives
\[
 |B|^{12}\ll M^{10}N^6 L^{36}
 \sum_{|z|\le(2N)^6}\Big|\sum_x c_x\alpha(x,z)\Big|^2 .
\]
Here $|z|$ is size. Extend the sum to all positive integers or to all integral ideals prime to three, using multiplicativity. Indeed the squared multiplicities are at most $\tau_6(z)^2\le\tau_{36}(z)$, by pairing the six factors in two factorizations prime by prime. Summing by convolution uses only $O(t)$ integers or ideals of size at most $t$. Indeed one may sum over the first $35$ factors with reciprocal weights and count the last trivially.

In the last display the diagonal costs $O(MN^6)$. For two distinct short ideals the characters on integers differ, since at each prime the two choices above it give inverse primitive cubic characters. Their product with one conjugated has period $O(M^2)$ and mean zero, costing $O(M^2)$ per pair. For two distinct squarefree integers the ratio is a noncube. By cubic reciprocity the character on ideals has modulus dividing a fixed multiple of their product as an ideal, of norm $O(M^4)$. The residue-cell estimate gives $O(M^2N^3)$ per pair. Thus the sum of squares is $O(MN^6+M^4N^3)=O(MN^6)$.
\par
The cutoff $|x||y|\le Z$ costs at most $O(L)$ by finite Fourier inversion. Indeed replace $Z$ by $\lfloor Z\rfloor+1/2$ and round both logarithms down in units of $1/(100MN)$. The sum of the rounded indices still decides the inequality, since the products are integers at most $4MN$. Use a cyclic group longer than the index range, of order $O(MNL)$. The normalized Fourier coefficients of an interval have absolute sum $O(L)$ by the geometric series, and the phases separate. Hence $B\ll MN M^{-1/12}L^4$. In [\bibnumber{99}, (5.2)] summing the dyadic blocks costs at most two logarithms and the other two variables at most two more by harmonic summation. A cutoff $(\log T)^{120}$ therefore suffices when $R\ge T^{1/100}$.
\par
For $a,b$ below the cutoff, the small-noncube estimate above saves a fixed power of the ideal range $\gg T^{1/100}$ on noncubes $2^ka b^2$. The only cube has $k=0$, $a=b=1$ by squarefreeness and coprimality. In the cube case of [\bibnumber{99}, (5.5)] the same convolution with the trivial character gives the main term by disk area and error $O_\delta(X^{3/4}d^\delta)$ at ideal norm $X$, where $d$ is their remaining odd variable. Indeed the unrestricted disk error is $O(\sqrt X)$ and the tail of the main term uses the absolute series at $3/4$. For $X\asymp T/d$ and $d\le T/R$ the errors sum to $O_\delta(T^{1+\delta}R^{-1/4})$, sufficient for $\delta<1/400$. The final harmonic sum uses the absolutely convergent product in [\bibnumber{99}, \S5.2].
\lead{Smaller conductors in \eqref{eq:15.9}}
Write $S(R,T)$ for the left side. For $2\le U\le V\le U^2$ put $T'=U^{100}$. Evaluate $S(U,T')-S(V,T')$ by the large-conductor estimate and also by [\bibnumber{99}, (3.6)]. The latter gives $3A_K T'/d_K+O((T')^{3/5})$ per field, since $d_K\le (T')^{1/50}$ and $\prod_{p\mid d_K}(1+p^{-1/2})\ll_\eps d_K^\eps$. There are $O(U^2)$ fields. Dividing by $3T'$ gives
\[
 \sum_{U<d_K\le V} A_K/d_K=2\ke\log(V/U)+O(1).
\]
Starting at $\max(2,R)$ and repeatedly squaring up to $T^{1/100}$, shortening the last interval, takes $O(\log\log(3T))$ steps. For $R<2$ there are no omitted conductors and the logarithm changes by $O(1)$. Apply [\bibnumber{99}, (3.6)] again at $T$ to the fields with $R<d_K\le T^{1/100}$ and add the estimate for $S(T^{1/100},T)$. This proves \eqref{eq:15.9} with effective error $O(T\log\log(3T))$, absorbed by \eqref{eq:11.7}. Partial summation gives normalized error $O_B(\log\ell/\ell)$ in Lemma~\ref{stmt:15.3}, so effectivity of the sharper error from [\bibnumber{99}, (2.11)] is unnecessary.
\lead{The auxiliary fields in Lemma~\ref{stmt:11.2}}
The odd prime coefficients are the character of the permutation representation of $A_4$ minus the trivial character, extended by zero at ramified primes. This character is faithful since its value is $3$ only at the identity. Its squared norm is $(9+3)/12=1$, so it is irreducible. It is induced from any nontrivial character of $V_4$. Indeed the induced character vanishes off $V_4$ and on $V_4$ is the sum of its three nontrivial characters, with value $-1$ at each involution. Thus at an unramified prime the coefficient equals the sum of the associated quadratic character over the degree-one primes of $K$ above it, as used in the proof of Lemma~\ref{stmt:11.2}.

The normal closure has discriminant $q_F^6d_K^8\ll d_K^8$ [\bibnumber{99}, \S6.2] and determines the isomorphism class of $F$ by conjugacy of the point stabilizers. Apply Lemke Oliver and Smith [\bibnumber{74}, Definition~1.8 and Theorem~1.9] directly to this character with parameter $1/2000$. For $U<d_K\le2U$ at most $O(U^{3/5})$ closures are exceptional, since their bound is $O((C U^8)^{1/2000+o(1)})$ with effective losses. We need only their number.
\par
For every remaining field, write $w(n)$ for the multiplicative odd squarefree coefficients, extended by zero. By [\bibnumber{74}, (1.2)] there are computable $c,C>0$ such that
\[
 \left|\sum_{p\le x} w(p)\right|\ll x\exp(-c\sqrt{\log x})
 \qquad (x\ge(\log(3T))^C).
\]
Here $d_K\le T$ and omitting $2$ costs $O(1)$. We give the deduction of [\bibnumber{99}, (6.7)] needed here, in place of the general mean-value theorem [\bibnumber{69}, Theorem~13.2]. For $t\ge z_0$ choose $1/(1+\eps/3)<a<1$ and put $y=\exp((\log t)^a)$. Increasing $C_\eps$ in $z_0$ ensures $y\ge(\log(3T))^C$. With $\sigma=1-1/\log y$ the absolute contribution of $n\le t$ supported on primes up to $y$ is at most
\[
 t^\sigma\prod_{p\le y}(1+3p^{-\sigma})
 \ll t\exp(-(\log t)^{1-a})(1+\log t)^{O(1)} .
\]
Indeed $p^{1/\log y}\le e$ and $\sum_{p\le y}1/p\ll1+\log\log y$ by Chebyshev. For the rest write $n=bp$ with $p>\max(y,P^+(b))$, where $P^+(b)$ is the largest prime factor and $P^+(1)=1$. Sum over $p$ first. The cost is
\[
 \ll t e^{-c\sqrt{\log y}}\sum_{b\le t}\frac{\tau_3(b)}b
 \le t e^{-c\sqrt{\log y}}(1+\log t)^3
\]
up to an absolute factor, since $|w|\le\tau_3$, the ternary divisor function. Both bounds are effectively $O_\eps(t/(\log t)^2)$. This proves the asserted estimate for $S_F(t)$ in each family.
\par
\subsection{Unconditional error terms and limiting counts}\label{subsec:B.3}
\textbf{The regular Klein group (Theorem~\ref{thm:5}).}\enspace
The series in \eqref{eq:7.1} has a computable tail by the mean value theorem, and Proposition~\ref{stmt:7.1} uses explicit interval and summation errors. The cases in Proposition~\ref{stmt:7.2} are tabulated in Appendix~\ref{app:D}. We eliminate subsequences as follows. Keep $\delta=10^{-4}$ fixed. Work with the actual logarithms to base $H$ in the bounded box of exponents. Split maxima into their finitely many alternatives. In comparisons such as that of $S_i$ with $AC$ in the comparable-root case of Section~\ref{subsec:7.2}, separate the cases at a fixed sufficiently large multiple, so the smaller case gives the weak limiting inequality and the larger gives comparability. Allow rational slack $\xi$ in the logarithmic inequalities for the resulting constants, powers of logarithms and divisor bounds. A factor $\tau(n)$ is effective since for large $p$ one has $j+1\le 2^j\le p^{\xi j}$ and for each smaller $p$ one can bound $\sup_j(j+1)p^{-\xi j}$.
\par
At zero slack each branch contradicts the strict numerical gaps in Section~\ref{subsec:7.2}, including the determinant comparison and $19/60+68\delta<1/3-4\delta$. The weak inequalities define closed subsets of a fixed compact box. Hence some positive slack works simultaneously. Halving $\xi$ and testing the rational linear systems by elimination finds one. The threshold absorbing the losses, including the number of boxes, is then computable. This gives the stated exponent without a limit-extraction step.

\textbf{The alternating and symmetric groups (Theorems~\ref{thm:2} and~\ref{thm:1}).}\enspace
For the unconditional upper bound there is a direct alternative to the sharper integral-point estimate in Section~\ref{subsec:8.2}. By Alpöge and Ho [\bibnumber{2}, Theorem~1.2 and Remark~1.3], for an explicit absolute $C$,
\[
 \#E(\Z)\le 2^{\operatorname{rank}E(\Q)}C^{3+2\omega_0(|\Delta_E|)}
 \ll_\eps H^\eps h_2(K).
\]
The last step uses the rank bound of [\bibnumber{16}, Theorem~5.2] and $|\Delta_E|\ll H^6$. For fixed $B$ the bound $B^{\omega_0(n)}\ll_\eta n^\eta$ follows by separating the primes below $B^{1/\eta}$. Section~\ref{subsec:8.2} sums $h_2(K)$ itself, so this weaker estimate suffices. Theorem~\ref{thm:1} follows by subtraction as in Section~\ref{sec:10}.
\lead{The restricted counts and the lower coefficient}
In Lemmas~\ref{stmt:11.2} and~\ref{stmt:15.3} the uniform discrepancies on the triangles are respectively $O_\eps((\log\ell)^{3+\eps}/\ell)$ and $O(\log\ell/\ell)$, where $\ell=\log H$. A rectangular grid of mesh $u$ costs at most a constant times $u^{-2}$ times the appropriate discrepancy. Cells touching the finitely many planar faces are covered by strips of computable volume $O(u)$ after integrating over root sizes. This gives a modulus for $N_{\rm av}$. For $N_{\rm dom}$ the strips in Section~\ref{subsec:15.9} cost $O(\sqrt h)=O((\log\ell)^{-1/4})$ after normalization, by the Cauchy--Schwarz bound there. For a general test function in \eqref{eq:11.6} use a supplied uniform bound and modulus of continuity. For $S_{\rm line}$ the normalized error in \eqref{eq:15.5} is already $O((\log\ell)^{-1/2})$. The bounds in Theorems~\ref{stmt:12.3} and~\ref{stmt:14.1} use the same effective field mass.
\par
For Theorem~\ref{stmt:16.1} choose rational interior margins so that the lost volumes cost less than a prescribed fraction of the deficit. Next choose $\tau$ in Proposition~\ref{stmt:16.4} and the finite cutoff $J_*$ in Proposition~\ref{stmt:16.7}. The omitted local tails are geometric by Section~\ref{subsec:16.6}. Fix the mesh and smoothing accuracies before $H$. The remaining errors are bounded by the displayed strip, divisor, lattice and character estimates. In particular $H^{O(1/\log\ell)}$ is eventually smaller than $H^{c/\sqrt{\log\ell}}$ for any fixed $c>0$, effectively. At heights failing \eqref{eq:16.6} the desired lower estimate already holds. Thus for every rational $\rho>0$ one can compute a threshold beyond which
\[
 N_{A_4}(H)\ge \bigl(58519/60480-\rho\bigr)\ke\, H(\log H)^5 .
\]
\par
\subsection{Conditional estimates}\label{subsec:B.4}
Assume \ve\ as specified in Section~\ref{subsec:1.2}. We explain the finite data required to propagate it through the proof. On a fixed projective embedding, let $F$ be an effective Cartier divisor. Take integral forms $f_i$ of common degree $m$ generating $\mathcal I_F(m)$, and let $A_F$ bound their coefficient $\ell^1$-norms. Off $F$ we may use
\[
 h_F(q)=m h(q)-h([f_i(q)]).
\]
Dividing the $f_i$ by the canonical section of $F$ gives a base-point-free system for $\mathcal O(m)(-F)$, so this is the restriction of a Weil height on the entire variety. At primitive coordinates this is at least $-\log A_F$. If $q$ reduces into $F$ at a good prime $p$, every value is divisible by $p$, giving instead $\log p-\log A_F$.

\textbf{The covering argument.}\enspace
In \eqref{eq:8.3} write $R_k$ for the effective divisor of a nonzero section of the displayed class. With the preceding height convention, use
\[
 (c-1)h_{E_k}+h_{R_k}-(n+1)h_A\circ\pi_k
\]
as the presentation of the log canonical height off the supports. We can include those supports in the exceptional locus on the product. Equations on finitely many charts bound the height of the lifted tuple by $C_k\log H$ and clearing denominators in the model identities gives the primes to omit. Thus the comparison in \eqref{eq:8.4} has a computable additive error.
\par
Choose rational $\kappa$ and an integer $k$ as in Lemma~\ref{stmt:8.3}, then a positive rational $\nu$ with $\nu C_k\le1$. Apply \ve\ on $M_k$ with the actual divisor, model and height data. In the prime selection one can replace the prime number theorem by Bertrand's postulate. The exclusions for contact and for the base remove at most a computable number $J$ of primes above $H^\kappa$. Use $J+1$ successive dyadic intervals beginning at $\lceil H^\kappa\rceil$. The resulting prime still satisfies $p\ll_k H^\kappa$ for the fixed data. The contradiction follows once the positive gap $((c-1)\kappa-C_0)\log H$ exceeds the computed additive errors. For smaller $H$ enumerate primitive projective coordinates within the height bound.
\lead{Exceptional loci}
Resolution and principalization are constructive \cite{ref104}. Polynomial elimination computes the constructible images, exceptional closures and degrees used in Sections~\ref{sec:8}--\ref{sec:9}. Nonzero sections in \eqref{eq:8.3} can be found by linear algebra on the projective models, or by enumerating sections and checking the gluing identities. The induction in Proposition~\ref{stmt:8.5} decreases the pair consisting of maximum fiber dimension and total dimension. The translation induction decreases dimension, with the shifts bounded by degrees of the translated equations.
\par
In Section~\ref{subsec:9.1} no general rational-point decision procedure is needed. Over the smooth open with $\Delta y\ne0$, test connectedness over $\Q$ of the finite étale ordered cover by decomposing it over $\Q$. Each component surjects onto this open. Disconnectedness precludes a connected full-group fiber, and otherwise Section~\ref{subsec:9.2} applies. For $N=1$ the finite splitting field is read off from the Galois action on the geometric components. A genus-zero normalization in Section~\ref{subsec:9.3} is a conic in its anticanonical embedding. One can decide solubility and parametrize a soluble conic over $\Q$ \cite{ref35}. The other curve cases use Corollary~\ref{stmt:8.4}. These procedures give effective $O_\eps(H^{1+\eps})$ bounds for $A_4$ and for the nondecomposable part of $V_4$.
\lead{Consequences}
For Theorem~\ref{thm:5} combine this estimate with Proposition~\ref{stmt:7.1}. In Theorem~\ref{thm:1} take, for instance, $\eps=1/2$ in the $A_4$ bound. For Theorem~\ref{stmt:13.1} with fixed rational $0<\eta<1/4$ choose $0<\eps<\eta/24$ in the application of the $A_4$ upper bound following \eqref{eq:13.4}. The exceptional boxes then cost $O_{q,\eps}(H^{1-\eta/12+\eps}(\log H)^4)$ in total. Choose the geometric ratio $q$ close to one and use the effective estimates of Sections~\ref{sec:5} and~\ref{sec:12} for the remaining boxes. Finally, for Theorem~\ref{stmt:14.1} choose a rational $\eta>0$ such that $c(0)-c(\eta)$ in \eqref{eq:12.4} is below the desired tolerance, leaving room for the two counting errors. Its proof gives the lower estimate from those same inner boxes. Together with the unconditional upper estimate this gives the claimed modulus for $N_{\rm full}$.

\section{Geometric details for Sections 8 and 9}\label{app:C}
\subsection{The section on the resolved fiber product}\label{subsec:C.1}
\fixedlabel{stmt:C.1}{C.1}\textbf{Lemma C.1.}\enspace\emph{In the construction of Lemma~\ref{stmt:8.3} take $A$ very ample on the smooth projective base $B$ of dimension $n$. If $c=r(k-1)\ge2$, the class in \eqref{eq:8.3} has a nonzero section over $\Q$. The twist $(n+1)A$ is independent of $k$.}
\par
\emph{Proof.} Over $B^\circ$ the $k$-fold product is smooth, with a smooth small diagonal of codimension $c$. Its blowup is projective over the open product and admits a projective closure over the full product, by taking the closure in the product with a projective space. Resolve this closure and principalize the ideal of the inverse boundary. We use Hironaka's theorems \cite{ref63} in the form [\bibnumber{104}, arXiv version, Theorems~1.0.1--1.0.2]. In characteristic zero an embedded variety in a smooth ambient space can be resolved by blowups preserving its smooth locus. On a smooth variety a nonzero coherent ideal can be made invertible with simple normal crossings support by smooth-center blowups over its vanishing set. Thus $M_k$ is smooth projective and $D_k$ is reduced with simple normal crossings. Where all factors avoid $D_P$ over $B^\circ$ the original blowup is unchanged.
\par
Set $f=\pi_k$ and $\mathcal F=f_*\omega_{M_k}(D_k)$. On the generic fiber take the exterior product of $k$ copies of the given nonzero logarithmic top form on $F$. Its pullback remains nonzero by birationality. Each local boundary parameter pulls back to a unit times a monomial in boundary parameters, so its logarithmic differential has only logarithmic poles. This gives a section of the log canonical bundle of the resolved generic fiber. The restriction of $\omega_{M_k}(D_k)$ differs only by the line of top differentials of $B$ at its generic point. Formation of the direct image commutes with passage to the generic point by localization. Thus $\mathcal F$ has positive generic rank.
\par
Use Ambro--Fujino vanishing [\bibnumber{3}, Theorem~3.2(ii)], [\bibnumber{49}, Theorem~6.3(ii)] in the form [\bibnumber{85}, Theorem~2.3]. For a morphism $g:Z\to W$ of complex projective varieties, $Z$ smooth, a simple normal crossings boundary $\Delta$ with coefficients in $[0,1]$, and a Cartier divisor $L\sim_{\R}K_Z+\Delta+g^*H$ with $H$ ample and $\R$-Cartier, one has $H^i(W,R^jg_*\mathcal O_Z(L))=0$ for $i>0$, $j\ge0$. Our pair is log canonical. Taking $g=f$, $\Delta=D_k$, $H=\ell A$ gives $H^i(B,\mathcal F(\ell A))=0$ for $i>0$, $\ell\ge1$ by projection. Thus $\mathcal F((n+1)A)$ is $0$-regular, since $\ell=n+1-i\ge1$ for $1\le i\le n$. As $A$ is ample and globally generated, Castelnuovo--Mumford regularity gives global generation [\bibnumber{85}, Lemma~2.4, with $H=A$ and the generating bundle $A$]. Since $\mathcal F$ has positive rank, at least one global section is nonzero. By the projection formula this gives a nonzero section upstairs with twist $(n+1)f^*A$. Existence descends from $\C$ to $\Q$ since extension of scalars commutes with global sections.
\par
To subtract $(c-1)E_k$ it suffices to compute the order at the generic point of $E_k$, since this divisor is prime. Its image is the small diagonal, which meets the open where every factor avoids $D_P$. Work there, trivializing the twist from the base. Off the center this section is an ordinary top form on the product. It extends across the center, since $c\ge2$ and on a normal variety a rational section of a line bundle regular in codimension one is regular [\bibnumber{93}, Tag~0AVC]. In smooth local coordinates with center $x_1=\cdots=x_c=0$, write $x_i=x_1u_i$ for $2\le i\le c$ on one blowup chart. The Jacobian contributes $x_1^{c-1}$. The pullback agrees with our section on a dense open, so its order on $E_k$ is at least $c-1$. This proves \eqref{eq:8.3}.\hfill$\square$

\subsection{Families and the restriction to a generic fiber}\label{subsec:C.2}
For \eqref{eq:8.4} we use [\bibnumber{62}, Theorem~B.3.2]. On smooth projective varieties over a number field, logarithmic heights of divisor classes respect addition and pullback by morphisms up to bounded functions. Thus the cost of the base twist in Lemma~\ref{stmt:C.1} is $(n+1)h_A(b)+O_k(1)$. The lower bound for an effective height off its support is made explicit in Section~\ref{subsec:B.4}.
\par
All parameter spaces in Sections~\ref{subsec:8.3}--\ref{subsec:8.4} are of finite type over $\Q$. Images of constructible sets are constructible by Chevalley's theorem [\bibnumber{93}, Tag~054K]. In particular the failure of a product inclusion in the last step of Lemma~\ref{stmt:8.3} is the projection of the locus of counterexamples. Fiber dimension has constructible level sets for morphisms of finite presentation [\bibnumber{93}, Tag~05F9]. For a constructible set take the maximum over its finitely many locally closed pieces, treating empty fibers separately. A geometrically integral generic fiber over an integral base stays geometrically integral after shrinking the base [\bibnumber{93}, Tags~0578 and 0559]. An open dense in that generic fiber remains dense after further shrinking, by applying the image assertion to the open. These facts justify the restrictions of parameters in Proposition~\ref{stmt:8.5}.
\par
For the differential in that proposition, restrict to a smooth base open where $\pi$ is smooth and all boundary strata are smooth over the base or absent. Indeed, on the smooth total space and each smooth boundary intersection the generic fiber is regular by localization, or empty. A regular variety over a field of characteristic zero is smooth. The image of the nonsmooth locus is constructible and misses the generic point, so its closure is proper. Remove the finitely many such closures. Relative normal crossings coordinates give the exact sequence
\[
 0\longrightarrow\pi^*\Omega^1_B\longrightarrow\Omega^1_P(\log D_P)
 \longrightarrow\Omega^1_{P/B}(\log D_P)\longrightarrow0.
\]
In its $\ell$th exterior power, $\ell=\dim X$, at least $\ell-r$ factors must be from the base since the quotient has rank $r$. Modulo terms with more base factors one obtains the quotient in Proposition~\ref{stmt:8.5}. The vertical tangent space injects under $de$ at the generic point by the embedding of the open family in $B\times U$. Dominance makes $de$ surjective there. Complete the images of a vertical basis to a basis of $T_X$ and lift the additional vectors. Evaluation on this tuple proves the projected form is nonzero. Taking a nonzero coefficient in a basis of the base differentials gives a log top form on the whole generic fiber.
\par
\subsection{Descent and the curve calculations}\label{subsec:C.3}
Let $K=\C(Y)$ and $L$ be the function field of the ordered component in Section~\ref{subsec:9.2}. Separability gives $\Omega^m_{L/\C}=L\otimes_K\Omega^m_{K/\C}$ for $m=\dim Y$. Taking $N$-invariants recovers $\Omega^m_{K/\C}$ since $L^N=K$. Normalize the smooth resolution $X_\C$ in $L$. At a prime divisor downstairs choose a uniformizer $t$ and lifts $z_2,\ldots,z_m$ of a separating transcendence basis of its residue field. Above it, $t=u\pi^e$ with $u$ a unit. The residue differentials $dz_i$ still form a basis by separability. Thus $dt\wedge dz_2\wedge\cdots\wedge dz_m$ has order exactly $e-1$ since $eu$ is a unit. The order $ej+e-1$ upstairs forces $j\ge-1$ over the boundary and $j\ge0$ elsewhere under the bounds of Section~\ref{subsec:9.2} or Lemma~\ref{stmt:9.1}. The codimension-one criterion [\bibnumber{93}, Tag~0AVC] gives a global section of $\omega_{X_\C}(D_X)$.
\par
On a smooth projective complex curve of genus $g$, Riemann--Roch gives $h^0(K_C+E)=g-1+\deg E$ for nonzero effective $E$ [\bibnumber{93}, Tag~0BS6]. For reduced $E$ the kernel of residues consists of regular forms, and the sum vanishes by integration around the deleted disks. This gives all residue vectors of sum zero. For a finite map of such curves the same order formula gives the Riemann--Hurwitz correction $\sum_v(e_v-1)$ [\bibnumber{93}, Tag~0C1F]. For a quotient $e_v$ is the stabilizer order, by the orbit size and the degree of the fiber.

\section{Cases in the proof of Proposition 7.2}\label{app:D}
\noindent
Use the limiting exponents of Section~\ref{subsec:7.2} with $\delta=10^{-4}$. The lower bound on $QD$ and \eqref{eq:7.8} give
\[
 \tfrac43-\delta\le q+d\le\tfrac43p+c+d\le1+p/3.
\]
Hence $p\ge1-3\delta$, $c+d\le3\delta$ and $q\ge q_*:=4/3-4\delta$. Let $\tau$ denote the exponent of the maximum number of completions $(g_{12},m_3)$ of a four-tuple $(g_{13},g_{23},m_1,m_2)$. Put $\tau_*=q_*-1$. In the dominant case $v=b+c-u$, $c\le u\le b$, $r=z-m\ge0$, and \eqref{eq:7.11} gives
\[
 q_*\le q\le 2p+c+u-b-2r\le2+u-b-2r,
 \qquad r\le\tfrac13+2\delta .
\]
The rows below use these bounds throughout. When the upper bound for a count is a sum, at least one summand must attain its required exponent.

\par\medskip\noindent
{\small\renewcommand{\arraystretch}{1.18}%
\begin{tabular}{@{}p{.247\linewidth}@{\hspace{.02\linewidth}}p{.38\linewidth}@{\hspace{.02\linewidth}}p{.333\linewidth}@{}}
\toprule
Case & Estimate or reduction & Consequence \\
\midrule
$A\le20B$,\newline $\max(s_1,s_2)\le a+c$
 & $q\le s_3/2+a+c$ by \eqref{eq:7.7}
 & $q\le1+3\delta<q_*$ \\
$A\le20B$, otherwise
 & By Lemma~\ref{stmt:7.3},\newline $q\le s_3/2+\max(a+c,h_{12}+m)$
 & $q\le5/4+3\delta/2<q_*$ \\
\midrule
$A>20B$,\newline term $AUV$ in \eqref{eq:7.13}
 & $q\le a+u+v=p+c$
 & $q\le1<q_*$ \\
Term $AVR$
 & $q_*\le a+v+r$ gives $b-v\le6\delta$ and $r\ge1/3-4\delta$
 & $u\le9\delta$, $b-u\le12\delta$. Use the determinant below. \\
Either remaining term
 & $q_*\le\max(4a/3+u-4r/3,\,4a/3-r/3)$
 & $q_*\le4/3-(b+r)/3$, so $b+r\le12\delta$. Use spacing below. \\
\midrule
Determinant, $r\ge1/3-4\delta$
 & Four-tuples have exponent $\le19/30+40\delta$ and $\tau\le2/3+25\delta$.
 & $q\le13/10+65\delta<q_*$ \\
Spacing, $b+r\le12\delta$
 & Four-tuples have exponent $\le1$ by \eqref{eq:7.10}, so $\tau\ge\tau_*$.
 & $\tau\le19/60+68\delta<\tau_*$ \\
\bottomrule
\end{tabular}}
\par\medskip
\lead{Comparable roots}
For the second row $s_1=s_2$. Substituting $h_{12}+2m=s_1-s_3/2+z$ gives $s_3/2+h_{12}+m=s_3/4+(h_{12}+s_1+z)/2$. Now use $s_i\le1$, $z\le a\le1/2$ and $h_{12}\le a+c$.
\lead{Determinant}
Put $k=u+z-2r\ge0$. The refined use of \eqref{eq:7.11} gives $q_*\le 2a+v+u/2+r-3z/2$, hence $2/3-17\delta\le 2r-u\le z\le2/3+4\delta$. Thus $m\le1/3+8\delta$ and $k\le21\delta$. The column bound $-14/5+33\delta$ is strictly below the lower bound $-8/3-16\delta$ for a nonzero determinant. The final exponents in the table follow from $3/10+m+3k/2$ and $\max(z,v+2r)$.
\lead{Spacing}
With $h=a-z+2r$, counting in either order gives $h,z\ge\tau_*$ since $v+2r\le36\delta<\tau_*$. For $w=v-z+2r$ and $z-36\delta\le b_0\le2z$ the pair count has exponent at most $\max(z,2z-b_0,2z+w)\le z+36\delta$. Thus $2\tau_*\le z+36\delta$, giving $z\ge2/3-44\delta$ and $h\le1/3+68\delta$. The two terms after differencing have exponents at most $2h-1/30$ and $h+1/5+124\delta$. Both are at most $19/30+136\delta$. Taking square roots and including the zero mode of exponent $h-1/30$ gives the last row.
\par
The accompanying \texttt{verify\_exponents.py} checks these linear comparisons by Fourier--Motzkin elimination over the rationals. The counting estimates are its inputs.

\section{Exact volumes in Sections 15--17}\label{app:E}
The two listings form a single Python~3 program using only the standard library. Each row is an affine form required to be nonnegative. We intersect five independent boundary planes and test all constraints. On each face we cone from the first vertex over the facets omitting it, as in Section~\ref{subsec:15.8}. The last two output columns are the sum of absolute determinants and its quotient by $5!$.
\par\smallskip
{\fontsize{9pt}{10.1pt}\selectfont
\begin{verbatim}
from fractions import Fraction as Q
from itertools import combinations
from functools import lru_cache
def reduce_rows(rows, cols=6):
    a = [list(t) for t in rows]
    rank, det = 0, Q(1)
    for j in range(cols):
        u = next((i for i in range(rank,len(a)) if a[i][j]), None)
        if u is None:
            continue
        a[u], a[rank] = a[rank], a[u]
        d = a[rank][j]
        det *= d if u == rank else -d
        pivot = a[rank] = [x/d for x in a[rank]]
        for i, row in enumerate(a):
            if i != rank and row[j]:
                a[i] = [x-row[j]*y for x,y in zip(row,pivot)]
        rank += 1
    return rank, det, a
def dot(h,v):
    return sum(x*y for x,y in zip(h,v))

def volume(name, forms):
    points = set()
    for active in combinations(forms,5):
        rank, _, a = reduce_rows(active,5)
        if rank == 5:
            v = tuple(-row[5] for row in a) + (Q(1),)
            if all(dot(h,v) >= 0 for h in forms):
                points.add(v)
    walls = [frozenset(v for v in points if not dot(h,v)) for h in forms]

    @lru_cache(None)
    def rank_of(face):
        return reduce_rows(face)[0]

    def cones(face):
        v = min(face)
        if len(face) == 1:
            yield (v,)
            return
        for f in {face & w for w in walls if v not in w}:
            if f and rank_of(f) == rank_of(face)-1:
                for t in cones(f):
                    yield (v,) + t
    assert rank_of(frozenset(points)) == 6
    cells = list(cones(frozenset(points)))
    total = sum(abs(reduce_rows(t)[1]) for t in cells)
    print(name, len(points), len(cells), total, total/120)
    return total/120
\end{verbatim}
}

\subsection{Region definitions and checks}\label{subsec:E.1}
The variables \texttt{t}, \texttt{n} and \texttt{o} represent $\theta$, $\nu$ and the constant $1$. The two alternatives in \eqref{eq:15.2} are combined by inclusion and exclusion. In \eqref{eq:16.2} we use two pieces with disjoint interiors. The last checks compute the volume under \eqref{eq:17.7} and the part with $\nu\ge2C-A-B+\theta$.
\par\smallskip
{\fontsize{9.6pt}{11pt}\selectfont
\begin{verbatim}
class Form(tuple):
    def __add__(self, b):
        return Form(x+y for x,y in zip(self,b))
    def __sub__(self, b):
        return Form(x-y for x,y in zip(self,b))
    def __rmul__(self, k):
        return Form(k*x for x in self)

e,A,B,t,n,o = (Form(Q(i == j) for j in range(6)) for i in range(6))
C = o-e-A-B
order = [e, A-e, B-A, C-B, t, n]
low = 2*C-A-B+t-n
line = 3*C-A-2*B+t-2*n
D = order + [3*A-2*t-n]
f = 7*(A+B-t)-2*C-4*n
g = A+B-t-2*n
for name, extra in [('G',[]), ('P_low',[low]), ('P_line',[line])]:
    r = D + extra
    x = volume(name+' first', r+[f])
    y = volume(name+' second', r+[g])
    z = volume(name+' both', r+[f,g])
    print(name, x+y-z, 192*(x+y-z))
volume('D', D)
volume('D above', D+[low])

r1 = order+[low, A+B-t, A+B+C-t-n]
cut = 2*C+o-2*t-2*n
x = volume('R1 first', r1+[cut])
y = volume('R1 rest', r1+[(-1)*cut,C-n])
z = volume('R2', order+[low, t-A-B, A-n, 2*B+2*n-t])
assert Q(47,80) + 192*(x+y+z) == Q(58519,60480)
polygon = order+[3*C-n, 2*B+2*C-t, A+2*B+n-t, 2*B+2*n-t]
assert 192*volume('17.7',polygon) == Q(2981,1080)
assert 192*volume('triangle',polygon+[(-1)*low]) == Q(47,80)
\end{verbatim}
}
\lead{Reading the output}
For $\mathcal G$, $\mathcal P_{\rm low}$ and $\mathcal P_{\rm line}$ the program prints the volume of the union and its product by $192$. The determinant sums for the two pieces of $\mathcal R_1$ and for $\mathcal R_2$ are $19711/96768$, $1/3456$ and $29/864$. The normalized lower bound is $47/80$ plus $192$ times the sum of their volumes. The final computation checks the geometry of the conjectured support only. It makes no assumption about the distribution of generators.
\par
The accompanying files include this listing as \texttt{volume\_listing.py}, an independent implementation with assertions in \texttt{verify\_volumes.py}, and the linear checks for Appendix~\ref{app:D} in \texttt{verify\_exponents.py}.

\pdfbookmark[1]{References}{bibliography}

\pdfbookmark[2]{Public releases, verification records and research drafts}{releases}
\subsection*{Public releases, verification records and research drafts}
The following sources have not been peer reviewed. Hexagon is a public research repository. The references to formal verification describe checks of specified statements.\par
\begingroup\renewcommand{\section}[2]{}\endgroup


\begin{thebibliography}{116}
\bibitem[1]{ref1}\hypertarget{bib:1}{} \href{https://arxiv.org/abs/alg-geom/9505038}{D. Abramovich}, Uniformity of stably integral points on elliptic curves, Invent. Math. 127 (1997), 307–317.
\bibitem[2]{ref2}\hypertarget{bib:2}{} \href{https://arxiv.org/abs/1807.03761v3}{L. Alpöge and W. Ho}, The second moment of the number of integral points on elliptic curves is bounded, arXiv:1807.03761v3 (2022).
\bibitem[3]{ref3}\hypertarget{bib:3}{} \href{https://arxiv.org/abs/math/0112282}{F. Ambro}, Quasi-log varieties, Proc. Steklov Inst. Math. 240 (2003), 214–233.
\bibitem[4]{ref4}\hypertarget{bib:4}{} \href{https://arxiv.org/abs/2612.11480}{T. C. Anderson}, S. Chow, R. Dietmann, D. Hokken and P. Koymans, Counting $D_4$ quartic polynomials, preprint, 2026, arXiv:2612.11480.
\bibitem[5]{ref5}\hypertarget{bib:5}{} \href{https://arxiv.org/abs/2608.22297v2}{T. C. Anderson}, S. Chow, R. Dietmann, D. Hokken, P. Koymans, R. J. Lemke Oliver, W. Sawin and M. Shusterman, The strong form of Van der Waerden’s conjecture via twisted Chowla, preprint, 2026, arXiv:2608.22297v2.
\bibitem[6]{ref6}\hypertarget{bib:6}{} \href{https://arxiv.org/abs/1506.07513}{K. Ascher and A. Turchet}, A fibered power theorem for pairs of log general type, Algebra Number Theory 10 (2016), 1581–1600.
\bibitem[7]{ref7}\hypertarget{bib:7}{} A. M. Baily, On the density of discriminants of quartic fields, J. Reine Angew. Math. 315 (1980), 190–210.
\bibitem[8]{ref8}\hypertarget{bib:8}{} \href{https://arxiv.org/abs/1305.0482}{F. Barroero}, Counting algebraic integers of fixed degree and bounded height, Monatsh. Math. 175 (2014), 25–41.
\bibitem[9]{ref9}\hypertarget{bib:9}{} \href{https://doi.org/10.1112/plms.12343}{A. Bartel and H. W. Lenstra}, Jr., On class groups of random number fields, Proc. Lond. Math. Soc. (3) 121 (2020), 927–953.
\bibitem[10]{ref10}\hypertarget{bib:10}{} \href{https://doi.org/10.1112/blms.13049}{L. Bary-Soroker}, O. Ben-Porath and V. Matei, Probabilistic Galois theory: the square discriminant case, Bull. Lond. Math. Soc. 56 (2024), 2162–2177.
\bibitem[11]{ref11}\hypertarget{bib:11}{} \href{https://arxiv.org/abs/2603.14617}{O. Ben-Porath}, Counting polynomials via Galois actions on root subsets, preprint, 2026, arXiv:2603.14617.
\bibitem[12]{ref12}\hypertarget{bib:12}{} M. Bhargava, Higher composition laws III. The parametrization of quartic rings, Ann. of Math. (2) 159 (2004), 1329–1360.
\bibitem[13]{ref13}\hypertarget{bib:13}{} \href{https://doi.org/10.1093/imrn/rnm052}{M. Bhargava}, Mass formulae for extensions of local fields, and conjectures on the density of number field discriminants, Int. Math. Res. Not. 2007 (2007), rnm052.
\bibitem[14]{ref14}\hypertarget{bib:14}{} M. Bhargava, The density of discriminants of quartic rings and fields, Ann. of Math. (2) 162 (2005), 1031–1063.
\bibitem[15]{ref15}\hypertarget{bib:15}{} \href{https://arxiv.org/abs/2111.06507}{M. Bhargava}, Galois groups of random integer polynomials and van der Waerden’s conjecture, Ann. of Math. (2) 201 (2025), 339–377.
\bibitem[16]{ref16}\hypertarget{bib:16}{} \href{https://arxiv.org/abs/1701.02458}{M. Bhargava}, A. Shankar, T. Taniguchi, F. Thorne, J. Tsimerman and Y. Zhao, Bounds on 2-torsion in class groups of number fields and integral points on elliptic curves, J. Amer. Math. Soc. 33 (2020), 1087–1099.
\bibitem[17]{ref17}\hypertarget{bib:17}{} \href{https://doi.org/10.2140/ant.2014.8.53}{M. Bhargava and A. Shnidman}, On the number of cubic orders of bounded discriminant having automorphism group $C_3$, and related problems, Algebra Number Theory 8 (2014), 53–88.
\bibitem[18]{ref18}\hypertarget{bib:18}{} \href{https://arxiv.org/abs/2310.17831v2}{S. Bhattacharya and A. O’Desky}, Counting monic abelian cubics by root height, preprint, revised 4 December 2026, arXiv:2310.17831v2.
\bibitem[19]{ref19}\hypertarget{bib:19}{} \href{https://arxiv.org/abs/math/0404456}{T. D. Browning and D. R. Heath-Brown}, Counting rational points on hypersurfaces, J. Reine Angew. Math. 584 (2005), 83–115.
\bibitem[20]{ref20}\hypertarget{bib:20}{} A. Brumer and K. Kramer, The rank of elliptic curves, Duke Math. J. 44 (1977), 715–743.
\bibitem[21]{ref21}\hypertarget{bib:21}{} \href{https://doi.org/10.1112/plms/s3-13.1.524}{D. A. Burgess}, On character sums and $L$-series. II, Proc. London Math. Soc. (3) 13 (1963), 524–536.
\bibitem[22]{ref22}\hypertarget{bib:22}{} L. Caporaso, J. Harris and B. Mazur, Uniformity of rational points, J. Amer. Math. Soc. 10 (1997), 1–35.
\bibitem[23]{ref23}\hypertarget{bib:23}{} \href{https://doi.org/10.1007/978-3-642-62035-5}{J. W. S. Cassels}, An Introduction to the Geometry of Numbers, Grundlehren der mathematischen Wissenschaften 99, Springer, 1959.
\bibitem[24]{ref24}\hypertarget{bib:24}{} \href{https://doi.org/10.1112/jlms/s1-38.1.183}{R. Chela}, Reducible polynomials, J. London Math. Soc. 38 (1963), 183–188.
\bibitem[25]{ref25}\hypertarget{bib:25}{} S.-J. Chern and J. D. Vaaler, The distribution of values of Mahler’s measure, J. Reine Angew. Math. 540 (2001), 1–47.
\bibitem[26]{ref26}\hypertarget{bib:26}{} \href{https://arxiv.org/abs/1807.05820}{S. Chow and R. Dietmann}, Enumerative Galois theory for cubics and quartics, Adv. Math. 372 (2020), 107282.
\bibitem[27]{ref27}\hypertarget{bib:27}{} \href{https://arxiv.org/abs/2106.14593}{S. Chow and R. Dietmann}, Towards van der Waerden’s conjecture, Trans. Amer. Math. Soc. 376 (2023), 2739–2785.
\bibitem[28]{ref28}\hypertarget{bib:28}{} H. Cohen, Counting $A_4$ and $S_4$ number fields with given resolvent cubic, in High Primes and Misdemeanours: Lectures in Honour of the 60th Birthday of Hugh Cowie Williams, Fields Inst. Commun. 41, Amer. Math. Soc., 2004, 159–168.

\bibitem[29]{ref29}\hypertarget{bib:29}{} \href{https://doi.org/10.5802/jtnb.503}{H. Cohen}, F. Diaz y Diaz and M. Olivier, Counting cyclic quartic extensions of a number field, J. Théor. Nombres Bordeaux 17 (2005), 475–510.
\bibitem[30]{ref30}\hypertarget{bib:30}{} \href{https://doi.org/10.1023/A:1016310902973}{H. Cohen}, F. Diaz y Diaz and M. Olivier, Enumerating quartic dihedral extensions of $\Q$, Compos. Math. 133 (2002), 65–93.
\bibitem[31]{ref31}\hypertarget{bib:31}{} \href{https://doi.org/10.1007/s40993-015-0001-y}{H. Cohen and F. Thorne}, Dirichlet series associated to quartic fields with given cubic resolvent, Res. Number Theory 2 (2016), article 29.
\bibitem[32]{ref32}\hypertarget{bib:32}{} S. D. Cohen, The distribution of Galois groups and Hilbert’s irreducibility theorem, Proc. London Math. Soc. (3) 43 (1981), 227–250.
\bibitem[33]{ref33}\hypertarget{bib:33}{} \href{https://doi.org/10.1090/S0002-9939-1954-0064076-8}{H. Cohn}, The density of abelian cubic fields, Proc. Amer. Math. Soc. 5 (1954), 476–477.
\bibitem[34]{ref34}\hypertarget{bib:34}{} \href{https://doi.org/10.1112/S1461157000000073}{J. E. Cremona}, Reduction of binary cubic and quartic forms, LMS J. Comput. Math. 2 (1999), 62–92.
\bibitem[35]{ref35}\hypertarget{bib:35}{} \href{https://johncremona.github.io/papers/conics.pdf}{J. E. Cremona and D. Rusin}, Efficient solution of rational conics, Math. Comp. 72 (2003), 1417–1441.
\bibitem[36]{ref36}\hypertarget{bib:36}{} \href{https://doi.org/10.1017/S0017089506003272}{R. Dietmann}, Probabilistic Galois theory for quartic polynomials, Glasg. Math. J. 48 (2006), 553–556.
\bibitem[37]{ref37}\hypertarget{bib:37}{} R. Dietmann, On the distribution of Galois groups, Mathematika 58 (2012), 35–44.
\bibitem[38]{ref38}\hypertarget{bib:38}{} R. Dietmann, Probabilistic Galois theory, Bull. Lond. Math. Soc. 45 (2013), 453–462.
\bibitem[39]{ref39}\hypertarget{bib:39}{} \href{https://doi.org/10.2298/AADM160714014D}{A. Dubickas}, Counting integer reducible polynomials with bounded measure, Appl. Anal. Discrete Math. 10 (2016), 308–324.
\bibitem[40]{ref40}\hypertarget{bib:40}{} \href{https://doi.org/10.1007/s00229-014-0657-y}{A. Dubickas}, On the number of reducible polynomials of bounded naive height, Manuscripta Math. 144 (2014), 439–456.
\bibitem[41]{ref41}\hypertarget{bib:41}{} \href{https://arxiv.org/abs/1803.08755}{A. Dubickas and M. Sha}, Counting decomposable polynomials with integer coefficients, Monatsh. Math. 200 (2023), 229–253.
\bibitem[42]{ref42}\hypertarget{bib:42}{} \href{https://arxiv.org/abs/1504.05144}{A. Dubickas and M. Sha}, Positive density of integer polynomials with some prescribed properties, J. Number Theory 159 (2016), 27–44.
\bibitem[43]{ref43}\hypertarget{bib:43}{} \href{https://annals.math.princeton.edu/2011/173-2/p05}{M. Einsiedler}, E. Lindenstrauss, Ph. Michel and A. Venkatesh, Distribution of periodic torus orbits and Duke’s theorem for cubic fields, Ann. of Math. (2) 173 (2011), 815–885.
\bibitem[44]{ref44}\hypertarget{bib:44}{} T. Ekedahl, An infinite version of the Chinese remainder theorem, Comment. Math. Univ. St. Paul. 40 (1991), 53–59.
\bibitem[45]{ref45}\hypertarget{bib:45}{} \href{https://doi.org/10.1007/0-8176-4417-2_7}{J. S. Ellenberg and A. Venkatesh}, Counting extensions of function fields with bounded discriminant and specified Galois group, in Geometric Methods in Algebra and Number Theory, Progr. Math. 235, Birkhäuser, 2005, 151–168.
\bibitem[46]{ref46}\hypertarget{bib:46}{} \href{https://doi.org/10.1155/IMRN.2005.2163}{J. S. Ellenberg and A. Venkatesh}, On uniform bounds for rational points on nonrational curves, Int. Math. Res. Not. 2005 (2005), 2163–2181.
\bibitem[47]{ref47}\hypertarget{bib:47}{} \href{https://doi.org/10.1214/ECP.v11-1230}{S. N. Evans}, The expected number of zeros of a random system of $p$-adic polynomials, Electron. Commun. Probab. 11 (2006), 278–290.
\bibitem[48]{ref48}\hypertarget{bib:48}{} \href{https://doi.org/10.17875/gup2020-1248}{M. Feuerhake}, Galoisgruppen von Polynomen vierten Grades, Universitätsverlag Göttingen, 2020.
\bibitem[49]{ref49}\hypertarget{bib:49}{} \href{https://arxiv.org/abs/0909.4445}{O. Fujino}, Fundamental theorems for the log minimal model program, Publ. Res. Inst. Math. Sci. 47 (2011), 727–789.
\bibitem[50]{ref50}\hypertarget{bib:50}{} P. X. Gallagher, The large sieve and probabilistic Galois theory, in Analytic Number Theory, Proc. Sympos. Pure Math. 24, Amer. Math. Soc., 1973, 91–101.
\bibitem[51]{ref51}\hypertarget{bib:51}{} \href{https://arxiv.org/abs/2401.04759}{J. Glas and L. Hochfilzer}, Rational points on del Pezzo surfaces of low degree, arXiv:2401.04759 (2024).
\bibitem[52]{ref52}\hypertarget{bib:52}{} \href{https://arxiv.org/abs/1609.08720}{R. Grizzard and J. Gunther}, Slicing the stars: counting algebraic numbers, integers, and units by degree and height, Algebra Number Theory 11 (2017), 1385–1436.
\bibitem[53]{ref53}\hypertarget{bib:53}{} \href{https://arxiv.org/abs/2211.16698}{F. Gundlach}, Malle’s conjecture with multiple invariants, arXiv:2211.16698 (2022).
\bibitem[54]{ref54}\hypertarget{bib:54}{} \href{https://people.math.carleton.ca/~williams/papers/pdf/153.pdf}{K. Hardy}, R. H. Hudson, D. Richman, K. S. Williams and N. M. Holtz, Calculation of the class numbers of imaginary cyclic quartic fields, Math. Comp. 49 (1987), 615–620.
\bibitem[55]{ref55}\hypertarget{bib:55}{} G. Harman, Prime-Detecting Sieves, London Mathematical Society Monographs 33, Princeton University Press, 2007.
\bibitem[56]{ref56}\hypertarget{bib:56}{} \href{https://doi.org/10.1017/S000497272400073X}{J. Harrington and L. Jones}, Monogenic quartic polynomials and their Galois groups, Bull. Aust. Math. Soc. 111 (2025), 244–259.
\bibitem[57]{ref57}\hypertarget{bib:57}{} \href{https://arxiv.org/abs/2511.17778v2}{E. Hasanalizade}, H. Lin, A. Luna Martínez, G. Martin and E. Treviño, Explicit Burgess inequalities for cubefree moduli, arXiv:2511.17778v2 (2026).
\bibitem[58]{ref58}\hypertarget{bib:58}{} \href{https://arxiv.org/abs/1203.5219v2}{D. R. Heath-Brown}, Burgess’s bounds for character sums, arXiv:1203.5219v2 (2012).

\bibitem[59]{ref59}\hypertarget{bib:59}{} \href{https://www.numdam.org/item/AST_1998__251__13_0/}{D. R. Heath-Brown}, Counting rational points on cubic surfaces, in Nombre et répartition de points de hauteur bornée, Astérisque 251 (1998), 13--29.
\bibitem[60]{ref60}\hypertarget{bib:60}{} \href{https://doi.org/10.4064/aa155-1-1}{D. R. Heath-Brown}, Square-free values of $n^2+1$, Acta Arith. 155 (2012), 1–13.
\bibitem[61]{ref61}\hypertarget{bib:61}{} \href{https://arxiv.org/abs/math/0405180}{H. A. Helfgott and A. Venkatesh}, Integral points on elliptic curves and 3-torsion in class groups, J. Amer. Math. Soc. 19 (2006), 527–550.
\bibitem[62]{ref62}\hypertarget{bib:62}{} M. Hindry and J. H. Silverman, Diophantine Geometry: An Introduction, Graduate Texts in Mathematics 201, Springer, 2000.
\bibitem[63]{ref63}\hypertarget{bib:63}{} H. Hironaka, Resolution of singularities of an algebraic variety over a field of characteristic zero, I, II, Ann. of Math. (2) 79 (1964), 109–203, 205–326.
\bibitem[64]{ref64}\hypertarget{bib:64}{} L. Hörmander, The Analysis of Linear Partial Differential Operators I, second edition, Grundlehren der mathematischen Wissenschaften 256, Springer, 1990.
\bibitem[65]{ref65}\hypertarget{bib:65}{} \href{https://doi.org/10.4171/RMI/1452}{O. Järviniemi and J. Teräväinen}, Gaussian almost primes in almost all narrow sectors, Rev. Mat. Iberoam. 40 (2024), 1293–1350.
\bibitem[66]{ref66}\hypertarget{bib:66}{} L.-C. Kappe and B. Warren, An elementary test for the Galois group of a quartic polynomial, Amer. Math. Monthly 96 (1989), 133–137.
\bibitem[67]{ref67}\hypertarget{bib:67}{} \href{https://arxiv.org/abs/math/0511135}{K. S. Kedlaya}, Mass formulas for local Galois representations, with an appendix by D. Gulotta, Int. Math. Res. Not. 2007 (2007), rnm021.
\bibitem[68]{ref68}\hypertarget{bib:68}{} H.-W. Knobloch, Die Seltenheit der reduziblen Polynome, Jber. Deutsch. Math.-Verein. 59 (1956), Abt. 1, 12–19.
\bibitem[69]{ref69}\hypertarget{bib:69}{} \href{https://www.ams.org/bookpages/gsm-203}{D. Koukoulopoulos}, The Distribution of Prime Numbers, Graduate Studies in Mathematics 203, American Mathematical Society, 2019.
\bibitem[70]{ref70}\hypertarget{bib:70}{} \href{https://arxiv.org/abs/2501.17619}{P. Koymans}, R. Paterson, T. Santens and A. Shute, Local solubility of generalised Fermat equations, arXiv:2501.17619 (2025).
\bibitem[71]{ref71}\hypertarget{bib:71}{} E. Landau, Über die Einteilung der positiven ganzen Zahlen in vier Klassen nach der Mindestzahl der zu ihrer additiven Zusammensetzung erforderlichen Quadrate, Arch. Math. Phys. (3) 13 (1908), 305–312.
\bibitem[72]{ref72}\hypertarget{bib:72}{} \href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN252457811_1918/PPN252457811_1918.pdf}{E. Landau}, Verallgemeinerung eines Pólyaschen Satzes auf algebraische Zahlkörper, Nachr. Ges. Wiss. Göttingen, Math.-Phys. Kl. (1918), 478–488.
\bibitem[73]{ref73}\hypertarget{bib:73}{} \href{https://doi.org/10.4064/aa-35-3-239-246}{P. Lefton}, On the Galois groups of cubics and trinomials, Acta Arith. 35 (1979), 239–246.
\bibitem[74]{ref74}\hypertarget{bib:74}{} \href{https://arxiv.org/abs/2405.08383v1}{R. J. Lemke Oliver and A. Smith}, Faithful Artin induction and the Chebotarev density theorem, arXiv:2405.08383v1 (2024).
\bibitem[75]{ref75}\hypertarget{bib:75}{} \href{https://arxiv.org/abs/2510.05248}{D. Loughran and R. Paterson}, Lower bounds for counting $A_4$-quartic fields, preprint, 2025, arXiv:2510.05248.
\bibitem[76]{ref76}\hypertarget{bib:76}{} \href{https://arxiv.org/abs/2412.04196}{D. Loughran and T. Santens}, Malle’s conjecture and Brauer groups of stacks, arXiv:2412.04196.
\bibitem[77]{ref77}\hypertarget{bib:77}{} \href{https://arxiv.org/abs/1710.02190}{D. Lowry-Duda}, T. Taniguchi and F. Thorne, Uniform bounds for lattice point counting and partial sums of zeta functions, Math. Z. 300 (2022), 2571–2590.
\bibitem[78]{ref78}\hypertarget{bib:78}{} G. Malle, On the distribution of Galois groups. II, Experiment. Math. 13 (2004), 129–135.
\bibitem[79]{ref79}\hypertarget{bib:79}{} \href{https://doi.org/10.1112/blms/bdr046}{D. McKinnon}, Vojta’s conjecture implies the Batyrev–Manin conjecture for K3 surfaces, Bull. Lond. Math. Soc. 43 (2011), 1111–1118.
\bibitem[80]{ref80}\hypertarget{bib:80}{} L. J. Mordell, Diophantine Equations, Pure and Applied Mathematics 30, Academic Press, 1969, Ch. 25.
\bibitem[81]{ref81}\hypertarget{bib:81}{} E. Nart and N. Vila, Equations with absolute Galois group isomorphic to $A_n$, J. Number Theory 16 (1983), 6–13.
\bibitem[82]{ref82}\hypertarget{bib:82}{} \href{https://arxiv.org/abs/2609.31597}{E. M. O’Dorney}, Galois groups of integer polynomials with prescribed coefficients, preprint, 2026, arXiv:2609.31597.
\bibitem[83]{ref83}\hypertarget{bib:83}{} \href{https://people.math.carleton.ca/~williams/papers/pdf/240.pdf}{Z. M. Ou and K. S. Williams}, On the density of cyclic quartic fields, Canad. Math. Bull. 44 (2001), 97–104.
\bibitem[84]{ref84}\hypertarget{bib:84}{} \href{https://doi.org/10.1215/S0012-7094-03-11826-8}{B. Poonen}, Squarefree values of multivariable polynomials, Duke Math. J. 118 (2003), 353–373.
\bibitem[85]{ref85}\hypertarget{bib:85}{} \href{https://arxiv.org/abs/1405.6125}{M. Popa and C. Schnell}, On direct images of pluricanonical bundles, Algebra Number Theory 8 (2014), 2273–2295.
\bibitem[86]{ref86}\hypertarget{bib:86}{} \href{https://arxiv.org/abs/1212.3150v2}{T. Reuss}, Pairs of $k$-free numbers, consecutive square-full numbers, preprint, arXiv:1212.3150v2.
\bibitem[87]{ref87}\hypertarget{bib:87}{} \href{https://doi.org/10.1112/S0010437X22007916}{T. Santens}, Diagonal quartic surfaces with a Brauer--Manin obstruction, Compos. Math. 159 (2023), 659--710.
\bibitem[88]{ref88}\hypertarget{bib:88}{} \href{https://doi.org/10.4064/aa140-1-5}{W. M. Schmidt and L. Summerer}, Parametric geometry of numbers and applications, Acta Arith. 140 (2009), 67–91.
\bibitem[89]{ref89}\hypertarget{bib:89}{} \href{https://doi.org/10.1007/978-1-4757-5673-9}{J.-P. Serre}, Local Fields, Graduate Texts in Mathematics 67, Springer, 1979.

\bibitem[90]{ref90}\hypertarget{bib:90}{} \href{https://doi.org/10.1112/jlms.12720}{A. Shankar and J. Tsimerman}, Heuristics for the asymptotics of the number of $S_n$-number fields, J. Lond. Math. Soc. (2) 107 (2023), 1613–1634.
\bibitem[91]{ref91}\hypertarget{bib:91}{} G. W. Smith, Some polynomials over $\Q(t)$ and their Galois groups, Math. Comp. 69 (2000), 775–796.
\bibitem[92]{ref92}\hypertarget{bib:92}{} \href{https://www.m-hikari.com/imf-password/37-40-2006/spearmanIMF37-40-2006.pdf}{B. K. Spearman}, Monogenic $A_4$ quartic fields, Int. Math. Forum 1 (2006), 1969–1974.
\bibitem[93]{ref93}\hypertarget{bib:93}{} \href{https://stacks.math.columbia.edu/}{The Stacks Project Authors}, The Stacks Project, electronic reference, cited by permanent tag.
\bibitem[94]{ref94}\hypertarget{bib:94}{} \href{https://arxiv.org/abs/1702.07407}{C. (S. Y.) Tsang and S. Y. Xiao}, Binary quartic forms with bounded invariants and small Galois groups, Pacific J. Math. 302 (2019), 249–291.
\bibitem[95]{ref95}\hypertarget{bib:95}{} \href{https://doi.org/10.1007/BF01449123}{B. L. van der Waerden}, Die Seltenheit der Gleichungen mit Affekt, Math. Ann. 109 (1934), 13–16.
\bibitem[96]{ref96}\hypertarget{bib:96}{} \href{https://doi.org/10.1007/BF01707594}{B. L. van der Waerden}, Die Seltenheit der reduziblen Gleichungen und der Gleichungen mit Affekt, Monatsh. Math. Phys. 43 (1936), 133–147.
\bibitem[97]{ref97}\hypertarget{bib:97}{} \href{https://doi.org/10.1155/S1073792898000658}{P. Vojta}, A more general ABC conjecture, Int. Math. Res. Not. 1998 (1998), no. 21, 1103–1116.
\bibitem[98]{ref98}\hypertarget{bib:98}{} \href{https://doi.org/10.4064/aa240919-10-3}{P. M. Voutier}, Families of cyclic quartic monogenic polynomials, Acta Arith. 219 (2025), 365–377.
\bibitem[99]{ref99}\hypertarget{bib:99}{} \href{https://arxiv.org/abs/2610.26510v2}{X. Wang and S. Y. Xiao}, The density of discriminants of $A_4$-quartic fields, preprint, 4 November 2026, arXiv:2610.26510v2.
\bibitem[100]{ref100}\hypertarget{bib:100}{} \href{https://doi.org/10.1007/978-1-4612-1934-7}{L. C. Washington}, Introduction to Cyclotomic Fields, 2nd ed., Graduate Texts in Mathematics 83, Springer, 1997.
\bibitem[101]{ref101}\hypertarget{bib:101}{} \href{https://arxiv.org/abs/1309.1944}{M. Widmer}, Integral points of fixed degree and bounded height, Int. Math. Res. Not. 2016 (2016), 3906–3943.
\bibitem[102]{ref102}\hypertarget{bib:102}{} M. Widmer, On number fields with nontrivial subfields, Int. J. Number Theory 7 (2011), 695–720.
\bibitem[103]{ref103}\hypertarget{bib:103}{} \href{https://doi.org/10.1016/0022-314X(74)90032-8}{K. S. Williams}, Mertens’ theorem for arithmetic progressions, J. Number Theory 6 (1974), 353–359.
\bibitem[104]{ref104}\hypertarget{bib:104}{} \href{https://arxiv.org/abs/math/0401401}{J. Włodarczyk}, Simple Hironaka resolution in characteristic zero, J. Amer. Math. Soc. 18 (2005), 779–822.
\bibitem[105]{ref105}\hypertarget{bib:105}{} \href{https://doi.org/10.1090/S0002-9939-05-07921-9}{S. Wong}, Densities of quartic fields with even Galois groups, Proc. Amer. Math. Soc. 133 (2005), 2873–2881.
\bibitem[106]{ref106}\hypertarget{bib:106}{} \href{https://doi.org/10.1112/plms/s3-58.1.17}{D. J. Wright}, Distribution of discriminants of abelian extensions, Proc. London Math. Soc. (3) 58 (1989), 17–50.
\bibitem[107]{ref107}\hypertarget{bib:107}{} \href{https://doi.org/10.1112/S0010437X22007369}{S. Y. Xiao}, On monic abelian cubics, Compos. Math. 158 (2022), 550–567.
\bibitem[108]{ref108}\hypertarget{bib:108}{} \href{https://arxiv.org/abs/1505.04555}{T. Yasuda}, Manin’s conjecture vs. Malle’s conjecture, arXiv:1505.04555.
\bibitem[109]{ref109}\hypertarget{bib:109}{} \href{https://arxiv.org/abs/1011.6465}{D. Zywina}, Hilbert’s irreducibility theorem and the larger sieve, preprint, 2010, arXiv:1011.6465.
\end{thebibliography}

\begin{thebibliography}{116}
\bibitem[110]{ref110}\hypertarget{bib:110}{} \href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/06-vojta/logs/VojtaConjecture.lean}{L. Alpöge}, an anonymous collaborator and Claude, \emph{VojtaConjecture.lean}, Lean statement released 7 December 2026. Readable edition, MIT mirror of AndrewVSutherland/alpoge-anon-claude, project 06, lines 11--27, 201--220 and 233--355.
\bibitem[111]{ref111}\hypertarget{bib:111}{} \href{https://hexagonmath.org/2612.02171v1}{X. Hu (contributor)}, Counting Egyptian fractions over all numerators via a truncated Vojta inequality, Hexagon, 14 December 2026, 2612.02171v1, 20 pp.
\bibitem[112]{ref112}\hypertarget{bib:112}{} \href{https://hexagonmath.org/2612.02629v1}{Ma Yicen (contributor)}, Weak Manin bounds in all dimensions from truncated Vojta, AI-assisted research draft, Hexagon, 16 December 2026, 2612.02629v1.
\bibitem[113]{ref113}\hypertarget{bib:113}{} OpenAI, Equidistribution of primitive quartic torus packets for arbitrary orders, OpenAI Math Release, preprint, 5 October 2026, \href{https://github.com/openai/math/blob/main/preprints/Equidistribution-of-Primitive-Quartic-Torus-Packets-for-Arbitrary-Orders-October-5-2026/quartic-torus-packets.pdf}{\textcolor{cite}{family 015}}.
\bibitem[114]{ref114}\hypertarget{bib:114}{} OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}{Vojta’s conjecture and strong Bombieri–Lang}, OpenAI Math Release, preprint, 11 December 2026, Theorem A. See also the \href{https://github.com/openai/math/blob/main/lean/docs/383.md}{\textcolor{cite}{scope of the formalization in family 383}}.
\bibitem[115]{ref115}\hypertarget{bib:115}{} \href{https://math.mit.edu/~drew/alpoge-anon-claude/projects/06-vojta/index.html}{A. V. Sutherland}, Verification of the Alpöge--Anonymous--Claude Lean proofs, MIT, project 06-vojta, 16 December 2026. Entry \texttt{VojtaConjectureProved}.
\bibitem[116]{ref116}\hypertarget{bib:116}{} \href{https://math.mit.edu/~drew/vojta/}{A. V. Sutherland}, Vojta’s conjecture and strong Bombieri--Lang, verification status, MIT, 15 December 2026. Checks for \texttt{openai/math}, family 383, commit \texttt{d8a83e95f278}.
\end{thebibliography}
\end{document}